\documentclass[11pt,reqno]{amsart}
\usepackage[T2A,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\DeclareRobustCommand{\RussianTitle}[1]{{\fontencoding{T2A}\fontfamily{cmr}\selectfont #1}}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{enumitem,tikz}
\usepackage[mathscr]{euscript}
\usepackage[unicode,colorlinks=false,pdfborder={0 0 1},linkbordercolor={1 0 0},
  citebordercolor={0 1 0},urlbordercolor={0 1 1}]{hyperref}
\usepackage{bookmark}
\hypersetup{bookmarksopen=true,bookmarksopenlevel=1,bookmarksnumbered=true}
\makeatletter
\newcommand*{\Z}{\mathbb{Z}}
\newcommand*{\Q}{\mathbb{Q}}
\newcommand*{\R}{\mathbb{R}}
\newcommand*{\Nzero}{\Z_{\ge 0}}
\newcommand*{\Npos}{\Z_{\ge 1}}
\newcommand*{\EmptySet}{\emptyset}
\newcommand*{\ind}{\mathbf{1}}
\newcommand*{\spanR}{\operatorname{span}_{\R}}
\DeclareMathOperator{\Card}{Card}
\newcommand*{\yoconti}{\mathfrak{c}}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\DeclarePairedDelimiter{\set}{\lbrace}{\rbrace}
\DeclarePairedDelimiter{\floor}{\lfloor}{\rfloor}
\newcommand*{\yoopenball}[3]{\mathrm{U}(#1,#2;#3)}
\newcommand*{\yoclosedball}[3]{\mathrm{B}(#1,#2;#3)}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\Int}{Int}
\newcommand*{\yotdim}[1]{\dim\nolimits_{\mathrm{T}}(#1)}
\DeclareMathOperator{\Met}{Met}
\newcommand*{\yometsp}[1]{\Met(#1)}
\newcommand*{\yometdis}[1]{\mathcal{D}_{#1}}
\newcommand*{\yoomega}{\omega_{0}}
\newcommand*{\CantorSpace}{{}^{\yoomega}2}
\newcommand*{\Baire}{{}^{\yoomega}\yoomega}
\newcommand*{\restr}{\mathord{\upharpoonright}}
\newcommand*{\MetricSpace}[2]{(#1,#2)}
\makeatother

\newcommand*{\BaseGlyph}[1]{#1}
\newcommand*{\FirstGlyph}[1]{\mathcal{#1}}
\newcommand*{\SecondGlyph}[1]{\mathfrak{#1}}
\newcommand*{\ThirdGlyph}[1]{\mathscr{#1}}

\newenvironment{useofai}{\par\medskip\noindent\textbf{Use of AI.}\ \ignorespaces}{\par}
\newenvironment{acknowledgements}{\par\medskip\noindent\textbf{Acknowledgements.}\ \ignorespaces}{\par}

\DeclareMathOperator{\sind}{ind}
\DeclareMathOperator{\lind}{Ind}
\DeclareMathOperator{\dens}{dens}
\newcommand*{\LineHypothesis}[1]{S(#1)}
\newcommand*{\FirstUncountable}{\omega_{1}}
\newcommand*{\CountableCard}{\aleph_0}
\newcommand*{\FirstUncountableCard}{\aleph_1}
\newcommand*{\inv}[1]{{#1}^{\leftarrow}}
\newcommand*{\InverseMap}[1]{{#1}^{-1}}
\newcommand*{\im}[1]{{#1}_{\to}}
\newcommand*{\Bisector}[3]{\mathrm{Bis}_{#1}(#2,#3)}
\newcommand*{\IsoSphere}[3]{S_{#1}(#2,#3)}
\newcommand*{\Head}[2]{#1\restr #2}
\newcommand*{\PointPairs}[1]{[#1]^2}
\newcommand*{\ContinuousFunctions}[1]{C(#1)}
\DeclareMathOperator{\proj}{pr}
\newcommand*{\FirstProjection}{\proj_{\mathrm L}}
\newcommand*{\IncidentPairs}[2]{\PointPairs{#1}_{#2}}

\newcommand*{\RoySpace}{\Delta}
\newcommand*{\OldZ}{\BaseGlyph{X}_{\mathrm{ord}}}
\newcommand*{\OldP}{P_{\mathrm O}}
\newcommand*{\OldE}{E_{1}}
\newcommand*{\StarZ}{Z^{*}}
\newcommand*{\FixedCenterSpaces}{\set{\RoySpace,\OldP,\OldZ}}
\newcommand*{\MovingCenterSpaces}{\set{\OldE,\StarZ}}
\newcommand*{\OrdB}{B_{\FirstUncountable}}
\newcommand*{\oldL}{\BaseGlyph{L}}
\newcommand*{\OrdinalLayer}[1]{\OrdS(#1)}
\newcommand*{\Cylinder}[1]{\FirstGlyph{W}(#1)}
\newcommand*{\ModifiedCantor}{M_{\mathrm C}}
\newcommand*{\ChosenSpace}{\FirstGlyph{X}}
\newcommand*{\ChosenOpen}{\FirstGlyph{V}}
\newcommand*{\Retained}{\FirstGlyph{Z}}

\newcommand*{\BinaryAlphabet}{\set{0,1}}
\newcommand*{\BinaryWords}[1]{\BinaryAlphabet^{#1}}
\newcommand*{\BinaryTree}{\WordTree{\BinaryAlphabet}}
\newcommand*{\BinarySpace}{\BaseGlyph{B}}
\newcommand*{\PrefixCylinder}[2]{[#1]_{#2}}
\newcommand*{\BinaryBasic}[1]{\PrefixCylinder{#1}{\BinarySpace}}
\newcommand*{\LetterSet}{\BaseGlyph{K}}
\newcommand*{\WordTree}[1]{#1^{<\yoomega}}
\newcommand*{\Tree}{\FirstGlyph{T}}
\newcommand*{\Concat}{^{\frown}}
\newcommand*{\AppendLetter}[2]{#1\Concat(#2)}
\newcommand*{\PrependLetter}[2]{(#1)\Concat #2}
\newcommand*{\TreeNodes}{\Tree_{+}}
\newcommand*{\ActiveNodes}[2]{\Tree_{#1}(#2)}
\newcommand*{\TreePaths}[1]{[#1]}
\newcommand*{\RepresentingBranch}{\BaseGlyph{\beta}}
\newcommand*{\OtherBranch}{\BaseGlyph{\gamma}}
\newcommand*{\BernsteinPart}[2]{\BaseGlyph{B}_{#1,#2}}
\newcommand*{\ReadBits}{\FirstGlyph{R}_{\mathrm{bit}}}
\newcommand*{\BranchClass}{\FirstGlyph{B}}
\newcommand*{\FreeFilter}{\FirstGlyph{U}_{\ast}}

\newcommand*{\Alphabet}{\set{0,1,2}}
\newcommand*{\Signs}{\set{-1,1}}
\newcommand*{\Assignments}{\SecondGlyph{Z}}
\newcommand*{\SymbolMap}{\FirstGlyph{J}}
\newcommand*{\SymbolAt}[1]{\SymbolMap_{#1}}
\newcommand*{\TruncatedAssignment}[1]{\SymbolMap^{(#1)}}
\newcommand*{\AssignmentMax}{\SymbolMap^{\ast}}
\newcommand*{\AssignmentFunctions}{\ContinuousFunctions{\Assignments}}
\newcommand*{\StateC}{\mathsf C}
\newcommand*{\StateD}{\mathsf D}
\newcommand*{\State}{\BaseGlyph{P}}
\newcommand*{\NextState}{\BaseGlyph{Q}}
\newcommand*{\StateRange}{\BaseGlyph{I}}
\newcommand*{\Coeff}{\BaseGlyph{\kappa}}
\newcommand*{\StateWord}{\BaseGlyph{\alpha}}
\newcommand*{\StateDigit}[1]{\StateWord_{#1}}
\newcommand*{\WeightedValue}[2]{\BaseGlyph{V}_{#1,#2}}
\newcommand*{\CoeffBound}[1]{\BaseGlyph{\delta}_{#1}}
\newcommand*{\TailBound}[1]{\BaseGlyph{\tau}_{#1}}
\newcommand*{\PartialSum}[1]{\Sigma_{#1}}
\newcommand*{\CoeffFunction}{\SecondGlyph{K}}
\newcommand*{\NodeMass}[1]{\BaseGlyph{m}_{#1}}
\newcommand*{\BaseSum}[1]{\BaseGlyph{S}_{#1}}
\newcommand*{\MarkedInterval}[1]{\BaseGlyph{J}^{\mathrm{sum}}_{#1}}

\newcommand*{\NodeWeight}{\FirstGlyph{H}}
\newcommand*{\OtherWeight}{\FirstGlyph{K}}
\newcommand*{\DepthNumber}{\BaseGlyph{v}}
\newcommand*{\OtherDepth}{\BaseGlyph{w}}
\newcommand*{\Weights}{\SecondGlyph{W}}
\newcommand*{\WeightDist}{d_{\Weights}}
\newcommand*{\WeightSum}[1]{\SecondGlyph{F}_{#1}}
\newcommand*{\CutWeight}[1]{\SecondGlyph{T}_{#1}}
\newcommand*{\ZeroWeight}{0_{\Weights}}
\newcommand*{\PerturbedWeight}[1]{\NodeWeight^{(#1)}}
\newcommand*{\WeightCode}{\SecondGlyph{J}}
\newcommand*{\AuxWeightDist}{d_{\WeightCode}}
\newcommand*{\WeightCoordinate}{\FirstGlyph{A}_{\mathrm{wt}}}
\newcommand*{\BoundedSeq}{\ell_\infty}
\newcommand*{\NullSeq}{c_0}
\newcommand*{\SupMetric}{d_\infty}

\newcommand*{\FilterLimsup}[1]{D_{\FreeFilter}(#1)}
\newcommand*{\NodeEncoding}{\FirstGlyph{E}_{\mathrm{bin}}}
\newcommand*{\NodeCode}[1]{\NodeEncoding(#1)}
\newcommand*{\FreeIndices}[1]{\BaseGlyph{D}_{#1}}
\newcommand*{\RowBlock}[1]{\BaseGlyph{R}^{\mathrm{row}}_{#1}}
\newcommand*{\ChoiceSymbol}{\BaseGlyph{\varphi}}
\newcommand*{\SymbolChoice}[1]{\ChoiceSymbol_{#1}}
\newcommand*{\ChoiceSign}{\BaseGlyph{\sigma}}
\newcommand*{\SignMap}[1]{\ChoiceSign_{#1}}
\newcommand*{\SignSpace}[2]{\Signs^{[#1,#2]}}
\newcommand*{\RowAssignment}[1]{\SymbolMap^{#1}}
\newcommand*{\RowEntry}[2]{\RowAssignment{#1}_{#2}}
\newcommand*{\ColumnEntry}[2]{\NodeColumn{#1}_{#2}}
\newcommand*{\ColumnSpace}{\FirstGlyph{Z}_{\mathrm{col}}}
\newcommand*{\NodeColumnMap}{\FirstGlyph{J}_{\mathrm{col}}}
\newcommand*{\NodeColumn}[1]{\NodeColumnMap(#1)}
\newcommand*{\ColumnSequence}{\Alphabet^{\yoomega}}
\newcommand*{\ColumnNull}{\FirstGlyph{D}^{\mathrm{col}}}
\newcommand*{\ColumnOpen}{\FirstGlyph{V}^{\mathrm{col}}}
\newcommand*{\FiniteNodes}{\FirstGlyph{F}_{\mathrm{fin}}}
\newcommand*{\PartialAssignment}{\SymbolMap_{\mathrm{fin}}}

\newcommand*{\QuotientMap}{\FirstGlyph{Q}_{\NullSeq}}
\newcommand*{\QuotientDist}{d_{\QuotientMap}}
\newcommand*{\DecompositionDist}{d_{\max}}
\newcommand*{\Sampling}{\ThirdGlyph{R}}
\newcommand*{\Embedding}{\SecondGlyph{E}}
\newcommand*{\Ambient}{\FirstGlyph{M}}
\newcommand*{\WeightMap}{\SecondGlyph{Q}}
\newcommand*{\Correction}{\FirstGlyph{C}}
\newcommand*{\TestFunction}{\SecondGlyph{U}_{\mathrm{test}}}
\newcommand*{\TraceMap}{\FirstGlyph{G}_{\mathrm{tr}}}
\newcommand*{\TraceOpen}{\FirstGlyph{V}^{\mathrm{tr}}}
\newcommand*{\WeightFiber}[1]{\Ambient(#1)}
\newcommand*{\AllHeights}{\FirstGlyph{D}}
\newcommand*{\DepthWeight}[1]{\AllHeights_{#1}}
\newcommand*{\Height}{\DepthWeight{1}}
\newcommand*{\RestrictedHeight}[1]{\Height\restr #1}

\newcommand*{\InputSpace}{\FirstGlyph{P}_{\mathrm{in}}}
\newcommand*{\BinarySquare}{\BinarySpace^2}
\newcommand*{\InputOpen}{\FirstGlyph{V}^{\mathrm{in}}}
\newcommand*{\PointMap}{\FirstGlyph{G}_{\mathrm{pt}}}
\newcommand*{\PathMap}{\FirstGlyph{R}_{\mathrm{br}}}
\newcommand*{\MapSpace}{\SecondGlyph{C}}
\newcommand*{\MappingSpace}[2]{\ContinuousFunctions{#1,#2}}
\newcommand*{\MapMetric}{d_{\MapSpace}}
\newcommand*{\SignChoices}[1]{\FirstGlyph{W}_{#1}}
\newcommand*{\CandidateMap}{\FirstGlyph{F}}
\newcommand*{\CandidateDomain}{\BaseGlyph{C}}
\newcommand*{\RoundDomain}[1]{\CandidateDomain_{#1}}
\newcommand*{\CandidateBranch}{\FirstGlyph{I}}
\newcommand*{\CandidatePairs}{\SecondGlyph{A}}
\newcommand*{\GraphMap}{\FirstGlyph{G}^{\mathrm{gr}}}
\newcommand*{\Selector}{\FirstGlyph{A}^{\mathrm{sel}}}
\newcommand*{\TestMap}{\FirstGlyph{H}^{\mathrm{sel}}}
\newcommand*{\TwoPathMap}{\FirstGlyph{R}^{(2)}}
\newcommand*{\TwoPointMap}{\FirstGlyph{U}^{(2)}}
\newcommand*{\VerticalPoint}[1]{\TwoPointMap_{#1}}
\newcommand*{\VerticalBranch}[1]{\TwoPathMap_{#1}}
\newcommand*{\SignedSelectors}[1]{\SecondGlyph{S}_{#1}}
\newcommand*{\SeparatingSelectors}[1]{\SecondGlyph{M}_{#1}}
\newcommand*{\GraphFunction}{\BaseGlyph{\psi}}
\newcommand*{\GraphDomain}{\CandidateDomain_{\mathrm{gr}}}

\newcommand*{\RoundIndices}{\BaseGlyph{\Lambda}}
\newcommand*{\linForm}[1]{\FirstGlyph{L}_{#1}}
\newcommand*{\RoundIndex}{\BaseGlyph{\iota}}
\newcommand*{\OtherRound}{\BaseGlyph{\lambda}}
\newcommand*{\SignPattern}{\BaseGlyph{\epsilon}}
\newcommand*{\PatternSign}[1]{\SignPattern_{#1}}
\newcommand*{\RoundSigns}[1]{\SignPattern(#1)}
\newcommand*{\InputSign}[2]{\RoundSigns{#1}_{#2}}
\newcommand*{\RoundPoint}[1]{\CandidateMap_{#1}}
\newcommand*{\RoundBranch}[1]{\CandidateBranch_{#1}}
\newcommand*{\SelectedPoint}[1]{\BaseGlyph{x}^{(#1)}}
\newcommand*{\SelectedInput}[1]{\BaseGlyph{u}_{#1}}
\newcommand*{\SelectedPath}[1]{\RepresentingBranch^{(#1)}}
\newcommand*{\RationalSpan}{\operatorname{span}_{\Q}}
\newcommand*{\OldSpan}[1]{\FirstGlyph{L}_{\Q}(#1)}
\newcommand*{\RowsMaximum}{\FirstGlyph{I}_{\mathrm{max}}}
\newcommand*{\EarlierPoints}[1]{\FirstGlyph{Y}_{<#1}}
\newcommand*{\UsedInputs}[1]{\BaseGlyph{A}_{#1}}
\newcommand*{\PairNeighborhood}[1]{\FirstGlyph{O}(#1)}
\newcommand*{\BlockedInputs}[1]{\BaseGlyph{B}_{#1}}

\newcommand*{\BranchTails}[1]{\BranchClass_{#1}}
\newcommand*{\PrefixWeights}{\BaseGlyph{\Gamma}}
\newcommand*{\LongWeights}{\BaseGlyph{\Phi}}
\newcommand*{\EndTime}{\BaseGlyph{T}}
\newcommand*{\LineOrigin}{\BaseGlyph{\chi}}
\newcommand*{\NextOrigin}{\BaseGlyph{g}}
\newcommand*{\Slope}{\BaseGlyph{G}}
\newcommand*{\HeadPath}[2]{\FirstGlyph{R}^{\mathrm{path}}_{#1}(#2)}
\newcommand*{\LimitInStrip}{z_\ast}
\newcommand*{\LinePoint}[1]{\FirstGlyph{Y}_{#1}}
\newcommand*{\Strip}{\FirstGlyph{S}}
\newcommand*{\StripDist}{d_{\Strip}}
\newcommand*{\Chart}{\FirstGlyph{P}}
\newcommand*{\TailChart}[1]{\Chart^{#1}}
\newcommand*{\IdealKernel}[2]{{#1}^{\ast}_{#2}}
\newcommand*{\SmallSets}{\SecondGlyph{I}_{\Strip}}
\newcommand*{\FiberOpen}{\FirstGlyph{O}}
\newcommand*{\LineOpen}[3]{\FiberOpen^{#1}_{#2}(#3)}
\newcommand*{\LineSlice}[4]{\LineOpen{#1}{#2,#3}{#4}}
\newcommand*{\CoverMember}{\FirstGlyph{F}^{\mathrm{cov}}}
\newcommand*{\StripPart}[2]{\FirstGlyph{Y}(#1,#2)}
\newcommand*{\FixedClosed}{\FirstGlyph{Y}_{\mathrm{cl}}}
\newcommand*{\LocalOpen}{\FirstGlyph{O}_{\mathrm{loc}}}
\newcommand*{\RelativeOpen}{\FirstGlyph{V}_{\mathrm{rel}}}
\newcommand*{\SliceKernel}{\FirstGlyph{K}_{\Strip}}
\newcommand*{\SliceSmall}{\FirstGlyph{B}_{\mathrm{rel}}}
\newcommand*{\SliceSubset}{\FirstGlyph{A}_{\Strip}}
\newcommand*{\StripClosed}{\FirstGlyph{D}_{\Strip}}
\newcommand*{\LineWeight}{\SecondGlyph{H}}

\newcommand*{\Center}{\FirstGlyph{E}}
\newcommand*{\LineCenter}[1]{\Center_{#1}}
\newcommand*{\DataCenter}[3]{\LineCenter{#1,#2,#3}}
\newcommand*{\NextHead}{\widehat{\BaseGlyph{c}}}
\newcommand*{\AvoidHead}{\widehat{\BaseGlyph{b}}}
\newcommand*{\SlopeRange}[1]{\BaseGlyph{J}_{#1}}
\newcommand*{\LineSlope}[1]{\Slope^{#1}}
\newcommand*{\LineSlopeRange}[2]{\SlopeRange{#2}^{#1}}
\newcommand*{\Allowed}{\FirstGlyph{A}}
\newcommand*{\AllowedPart}{\Allowed^{\ast}}
\newcommand*{\DropTime}{\BaseGlyph{\zeta}}
\newcommand*{\DropAt}[1]{\DropTime_{#1}}
\newcommand*{\PositiveTime}{\DropTime^{+}}
\newcommand*{\Witnesses}[1]{\FirstGlyph{Q}^{#1}}
\newcommand*{\ParameterSpace}{\SecondGlyph{P}}
\newcommand*{\ParameterMap}{\SecondGlyph{R}}
\newcommand*{\Negligible}{\FirstGlyph{I}_{\sigma}}
\newcommand*{\LargeOpen}[2]{O_{#1}(#2)}
\newcommand*{\Region}{\SecondGlyph{O}}
\newcommand*{\CommonRegion}{\Region_{\cap}}
\newcommand*{\ParameterInterval}[1]{\SecondGlyph{J}_{#1}}
\newcommand*{\ParameterSlope}{\SecondGlyph{G}}
\newcommand*{\WitnessPart}{\FirstGlyph{Y}^{\mathrm{par}}}
\newcommand*{\ParamIdeal}{\ThirdGlyph{I}}
\newcommand*{\HeadNeighborhood}{\BaseGlyph{O}}
\newcommand*{\BlockOpen}[1]{\FirstGlyph{O}^{\mathrm{row}}_{#1}}
\newcommand*{\ArrayClosed}{\SecondGlyph{D}_{\mathrm{par}}}
\newcommand*{\ArrayImage}{\SecondGlyph{B}_{\mathrm{im}}}
\newcommand*{\ArrayOpen}{\SecondGlyph{V}}
\newcommand*{\ArrayThird}{\SecondGlyph{W}_{\mathrm{par}}}
\newcommand*{\ClosedArray}{\SecondGlyph{C}^{\mathrm{nd}}}
\newcommand*{\SideSigns}{\set{+,-}}
\newcommand*{\SideSign}{\BaseGlyph{\varsigma}}

\newcommand*{\WinningSet}{\SecondGlyph{W}_{-}}
\newcommand*{\CodedWinningSet}{\widehat{\WinningSet}}
\newcommand*{\CodedGameOpen}{\widehat{\GameOpen}}
\newcommand*{\GameCode}{\SecondGlyph{B}}
\newcommand*{\GameDomain}{\ParameterSpace_{\mathrm{reg}}}
\newcommand*{\GameOpen}{\SecondGlyph{U}^{\mathrm{play}}}

\newcommand*{\PathColumns}[2]{\SecondGlyph{D}(#1,#2)}
\newcommand*{\TailOpen}[2]{\SecondGlyph{G}_{#1,#2}}
\newcommand*{\TailSection}[3]{\TailOpen{#1}{#2}(#3)}
\newcommand*{\BadColumns}[1]{\FirstGlyph{N}_{#1}}
\newcommand*{\Requests}[1]{\SecondGlyph{J}^{\mathrm{req}}_{#1}}
\newcommand*{\TailMap}[2]{\SecondGlyph{L}_{#1,#2}}
\newcommand*{\Params}[1]{\ParameterSpace_{#1}}
\newcommand*{\Forbidden}{\ThirdGlyph{N}}
\newcommand*{\Survivors}[1]{\FirstGlyph{R}_{#1}}
\newcommand*{\Good}[3]{\Region_{#1,#2}(#3)}
\newcommand*{\TailIdeal}[1]{\SecondGlyph{I}_{#1}}
\newcommand*{\ImageIdeal}[3]{\ThirdGlyph{I}_{#1,#2}(#3)}
\newcommand*{\BadBranchPart}{\FirstGlyph{D}_{\mathrm{br}}}
\newcommand*{\ColumnFailure}[3]{\FirstGlyph{N}_{#1,#2,#3}}
\newcommand*{\TailSubset}{\FirstGlyph{H}^{\mathrm{tail}}}
\newcommand*{\BadParameters}{\SecondGlyph{N}_{\mathrm{game}}}
\newcommand*{\ForbiddenSet}[1]{\SecondGlyph{N}_{#1}}
\newcommand*{\NullPart}{\SecondGlyph{D}_{\mathrm{null}}}
\newcommand*{\TailImage}{\SecondGlyph{Y}}

\newcommand*{\Side}[1]{\FirstGlyph{V}^{#1}}
\newcommand*{\Separator}{\FirstGlyph{F}^{\mathrm{sep}}}
\newcommand*{\EndpointRange}{\BaseGlyph{E}^{\mathrm{end}}}
\newcommand*{\WindowData}{\BaseGlyph{\theta}}
\newcommand*{\Window}{\FirstGlyph{N}}
\newcommand*{\FormalEnd}{\SecondGlyph{U}}
\newcommand*{\WindowDeviation}[2]{\FirstGlyph{B}_{#1}(#2)}
\newcommand*{\NewHead}{\widehat{\BaseGlyph{a}}}
\newcommand*{\EndpointFamily}[1]{\FirstGlyph{G}^{#1}}
\newcommand*{\StartData}{\WindowData_\ast}
\newcommand*{\StartWord}{\BaseGlyph{p}_\ast}
\newcommand*{\StartLength}{\BaseGlyph{r}_\ast}
\newcommand*{\StartWeights}{\PrefixWeights_\ast}
\newcommand*{\StartTime}{\EndTime_\ast}
\newcommand*{\StartPrefix}{\FirstGlyph{L}_\ast}
\newcommand*{\StartRegion}{\Window_\ast}
\newcommand*{\ClosedRegion}{\FirstGlyph{K}_\ast}
\newcommand*{\NextHeight}{\DepthWeight{\StartLength+1}}
\newcommand*{\Remainder}{\Separator_\ast}
\newcommand*{\HeadData}{\BaseGlyph{\mu}}
\newcommand*{\BoxFactor}[2]{I_{#1}(#2)}
\newcommand*{\WindowBox}[1]{\FirstGlyph{Q}_{\mathrm{box}}(#1)}
\newcommand*{\AlternateData}{\BaseGlyph{\pi}}
\newcommand*{\SegmentSet}{\FirstGlyph{D}^{\mathrm{op}}_{t}}
\newcommand*{\HeadGap}{\Delta_{\mathrm h}}

\newcommand*{\WindowPaths}{\FirstGlyph{W}_{\mathrm{seq}}}
\newcommand*{\PathMetric}{d_{\WindowPaths}}
\newcommand*{\FirstChild}[1]{\BaseGlyph{i}(#1)}
\newcommand*{\ChildPart}[1]{\FirstGlyph{D}_{\mathrm{ch}}(#1)}
\newcommand*{\ExceptionalLetters}{\LetterSet_{\mathrm{exc}}}
\newcommand*{\Eligible}[1]{\BranchTails{#1}^{\ast}}
\newcommand*{\RestrictedSurvivors}[1]{\Survivors{#1}^{\ast}}
\newcommand*{\RestrictedGood}[3]{\Region^{\ast}_{#1,#2}(#3)}
\newcommand*{\PathOpen}{\FirstGlyph{U}_{\mathrm{seq}}}

\newcommand*{\ClosedCover}{\SecondGlyph{C}^{\mathrm{cov}}}
\newcommand*{\DepthSet}[2]{\FirstGlyph{K}_{#1,#2}}
\newcommand*{\NodeVector}[1]{\BaseGlyph{c}_{#1}}
\newcommand*{\WeightPreimage}[3]{\FirstGlyph{A}^{\mathrm{lev}}_{#1}(#2,#3)}
\newcommand*{\ChildValue}[1]{\FirstGlyph{V}^{\mathrm{ch}}_{#1}}
\newcommand*{\EndClosed}{\FirstGlyph{C}_{\ast}}
\newcommand*{\FarEnd}{\FirstGlyph{H}_{\ast}}
\newcommand*{\NearEnd}{\FirstGlyph{K}_{\mathrm{end}}}
\newcommand*{\SamplePart}{\FirstGlyph{A}_{\mathrm{sub}}}
\newcommand*{\SeparatorPart}{\Retained_\ast}
\newcommand*{\SpacePart}{\FirstGlyph{Y}}

\newcommand*{\WeightCube}{[0,1]^{\Npos}}
\newcommand*{\CubeMetric}{d_{\Pi}}
\newcommand*{\PrefixSpace}[1]{\FirstGlyph{V}_{#1}}
\newcommand*{\FinitePart}[1]{{#1}_{\mathrm{fin}}}
\newcommand*{\InfinitePart}[1]{{#1}_{\infty}}
\newcommand*{\NodeSlice}[2]{{#1}(#2)}
\newcommand*{\WeightShift}[1]{\FirstGlyph{L}^{\mathrm{av}}_{#1}}
\newcommand*{\ShiftMap}[1]{\FirstGlyph{S}^{\mathrm{av}}_{#1}}
\newcommand*{\LevelSet}[2]{#1_{#2}}
\newcommand*{\PositiveRat}{\Q_{+}}
\newcommand*{\DepthTuple}[1]{\FirstGlyph{P}_{#1}}
\newcommand*{\LegalTuples}[1]{\BaseGlyph{A}^{\mathrm{wt}}_{#1}}
\newcommand*{\ZeroTuple}[1]{0_{#1}}
\newcommand*{\LevelOpen}{\FirstGlyph{W}_{\mathrm{lev}}}
\newcommand*{\PosOpenSet}{\FirstGlyph{L}^{\mathrm{op}}}
\newcommand*{\TruncatedWeights}{\FinitePart{\Weights}}

\newcommand*{\OrdS}{\BaseGlyph{S}_{\mathrm{iso}}}
\newcommand*{\Children}[1]{\operatorname{Ch}_{\BoxTree}(#1)}
\newcommand*{\BoxTree}{\FirstGlyph{Q}}
\newcommand*{\BoxProduct}{\FirstGlyph{U}}
\newcommand*{\ColumnLetter}[1]{\FirstGlyph{J}^{\mathrm{seq}}_{#1}}
\newcommand*{\PartnerLetter}{\FirstGlyph{L}}
\newcommand*{\SignedAlphabet}{\BaseGlyph{A}}
\newcommand*{\CountablePart}{\BaseGlyph{C}_{\mathrm{ev}}}
\newcommand*{\CountablePoint}[1]{\BaseGlyph{\eta}_{#1}}
\newcommand*{\IsolatedPart}{\BaseGlyph{I}_{\mathrm{iso}}}
\newcommand*{\AdmissibleChildren}{\BaseGlyph{M}}
\newcommand*{\BoxFactorSet}{\BaseGlyph{U}}
\newcommand*{\BoxNeighborhood}{\BaseGlyph{V}}
\newcommand*{\GoodChildren}{\BaseGlyph{H}}
\newcommand*{\LetterChoices}{\BaseGlyph{D}}
\newcommand*{\RootOrdinals}{\BaseGlyph{\Omega}}
\newcommand*{\RootLetters}{\BaseGlyph{R}}
\newcommand*{\AvoidTree}{\FirstGlyph{T}^{\mathrm{CF}}}
\newcommand*{\BoxTail}[1]{\BoxProduct_{> #1}}
\newcommand*{\PairBoxTail}[1]{\PairBox_{> #1}}
\newcommand*{\Plateau}{\FirstGlyph{C}_{\lim}}
\newcommand*{\SignFunction}{\FirstGlyph{G}}
\newcommand*{\SmallerBox}{\FirstGlyph{W}}
\newcommand*{\TailDomain}[2]{\FirstGlyph{S}_{#1}(#2)}
\newcommand*{\TestLevel}{\FirstGlyph{F}_{\mathrm{lev}}}
\newcommand*{\TreeEmbedding}{\FirstGlyph{E}_{\mathrm{br}}}
\newcommand*{\BoxBranches}[2]{\TreePaths{#1\mid #2}}
\newcommand*{\LetterPairs}{\BaseGlyph{P}_{01}}
\newcommand*{\ChoiceTree}{\FirstGlyph{T}_{\mathrm{sel}}}
\newcommand*{\OrdinalTree}{\WordTree{\FirstUncountable}}
\newcommand*{\ChoicePrefix}[1]{\BaseGlyph{q}_{#1}}
\newcommand*{\SelectedLetter}[2]{\BaseGlyph{a}_{#1,#2}}
\newcommand*{\ChoiceCoding}{\FirstGlyph{J}_{\mathrm{sel}}}

\newcommand*{\FixedAt}[2]{\FirstGlyph{D}^{\mathrm{fix}}_{#1}(#2)}
\newcommand*{\CopyWord}[1]{\BaseGlyph{p}_{#1}}
\newcommand*{\OrdBasic}[1]{\PrefixCylinder{#1}{\OrdB}}
\newcommand*{\ConeMetric}{d_{\mathrm{cone}}}
\newcommand*{\MetricCone}[1]{\operatorname{Cone}(#1)}
\newcommand*{\FirstVertex}{\VertexMap{0}}
\newcommand*{\NormalPart}{\FirstGlyph{N}_{\mathrm{ord}}}
\newcommand*{\OpenEvent}{\FirstGlyph{O}^{\mathrm{br}}}
\newcommand*{\PairBox}{\FirstGlyph{P}^{(2)}}
\newcommand*{\ClopenCode}[1]{\FirstGlyph{U}_{#1}}
\newcommand*{\RadialEncoding}{\FirstGlyph{H}_{F}}
\newcommand*{\ConeHeight}{\BaseGlyph{h}_{F}}
\newcommand*{\ConePullback}{\BaseGlyph{b}_{F}}
\newcommand*{\BoundedStar}[1]{\BaseGlyph{F}_{#1}}
\newcommand*{\RadialProjection}{\FirstGlyph{J}_{\mathrm{rad}}}
\newcommand*{\SecondVertex}{\VertexMap{1}}
\newcommand*{\ThirdVertex}{\VertexMap{2}}
\newcommand*{\Vertex}[1]{\FirstGlyph{X}_{#1}}
\newcommand*{\FinalHomeo}{\FirstGlyph{E}_{\mathrm{iso}}}
\newcommand*{\VertexMap}[1]{\FirstGlyph{E}^{\triangle}_{#1}}

\newcommand*{\SignedNeighborhood}[3]{\FirstGlyph{N}(#1,#2,#3)}
\newcommand*{\ListingCondition}{\textup{(C1)}}
\newcommand*{\ListingIndices}[1]{\Upsilon_{#1}}
\newcommand*{\OrdinalListing}[1]{\BaseGlyph{e}_{#1}}
\newcommand*{\RoyBijection}[1]{\FirstGlyph{J}_{\RoySpace,#1}}
\newcommand*{\CoordinatePiece}[1]{\BaseGlyph{K}_{#1}}
\newcommand*{\DensePiece}[2]{\BaseGlyph{D}_{#1,#2}}
\newcommand*{\BranchSample}{\FirstGlyph{C}_{\mathrm{br}}}
\newcommand*{\OldParameter}{\FirstGlyph{Y}_{\RoySpace}}
\newcommand*{\RoyTarget}[1]{\OldParameter(#1)}
\newcommand*{\FamilyMap}[1]{\FirstGlyph{J}^{\mathrm{emb}}_{#1}}
\newcommand*{\ThinMap}{\FirstGlyph{J}_{\ast}}

\newcommand*{\FixedSphere}{Spheres about a prescribed center}
\newcommand*{\MovingTriangle}{Three pairwise disjoint closed sets}
\newcommand*{\FiniteChoice}{Simultaneous prescriptions at finitely many nodes}
\newcommand*{\ColumnCategory}{Children outside a meager set}
\newcommand*{\IrrationalWeight}{Restriction on irrational weights}
\newcommand*{\LevelCondition}{Constancy of a linear functional}
\newcommand*{\SignExclusion}{Exclusion of a sign pattern}
\newcommand*{\DescentBounds}{Times and lengths of heads}
\newcommand*{\HeadChange}{Bound on the change of a head}
\newcommand*{\AvoidClosed}{Avoidance of closed sets}
\newcommand*{\TailInheritance}{Deletion of the first letter of a tail}
\newcommand*{\ImageCategory}{Nonmeagerness of the parameter image}
\newcommand*{\RootCase}{Keeping the initial word}
\newcommand*{\ChildCase}{Extension to a child}
\newcommand*{\JointTime}{Choice of the next time}
\newcommand*{\NegativeStep}{Descent on the negative side}
\newcommand*{\PositiveRegion}{Location of the positive parameter}
\newcommand*{\PeakGap}{A coordinate difference above the limit superior}
\newcommand*{\DistinctGaps}{Recovery of the pair and the row}
\newcommand*{\FixedInputs}{Signs determined by an initial segment}
\newcommand*{\FewChoices}{Injectivity after composition with each linear functional}
\newcommand*{\BranchChoice}{Choice of a representing branch}
\newcommand*{\MeetingPairs}{Number of points selected from each set}
\newcommand*{\TupleRange}{Range of the weight tuple}
\newcommand*{\TupleDimension}{Dimension determined by the weight tuple}

\newcommand*{\ConditionSeries}[2]{%
  \SetEnumitemKey{#1}{label=\textup{(#2\arabic*)},ref=#2\arabic*,%
    leftmargin=3.35em,labelwidth=2.8em,labelsep=.55em,align=left}}
\ConditionSeries{oldspaces}{A} %
\ConditionSeries{states}{B} %
\ConditionSeries{weighted}{D} %
\ConditionSeries{coordinates}{E} %
\ConditionSeries{rows}{F} %
\ConditionSeries{ambient}{G} %
\ConditionSeries{finitechoice}{X} %
\ConditionSeries{mapdata}{H} %
\ConditionSeries{inputs}{I} %
\ConditionSeries{selection}{J} %
\ConditionSeries{localrow}{K} %
\ConditionSeries{cover}{L} %
\ConditionSeries{descent}{M} %
\ConditionSeries{parameters}{N} %
\ConditionSeries{joint}{O} %
\ConditionSeries{tails}{P} %
\ConditionSeries{extensioncases}{Q} %
\ConditionSeries{extensionbounds}{R} %
\ConditionSeries{headchange}{S} %
\ConditionSeries{windowpaths}{T} %
\ConditionSeries{gamerules}{GM} %
\ConditionSeries{weights}{U} %
\ConditionSeries{centres}{Y} %

\ConditionSeries{vertical}{VG} %
\ConditionSeries{columns}{FC} %
\newcommand*{\NamedCondition}[2]{%
  \SetEnumitemKey{#1}{label=\textup{(#2)},ref=#2,%
    leftmargin=3.35em,labelwidth=2.8em,labelsep=.55em,align=left}}
\NamedCondition{sliceclosure}{AC} %
\NamedCondition{localimage}{LI} %
\NamedCondition{disjointslices}{DS} %
\NamedCondition{filteropen}{UF} %
\NamedCondition{gameavoid}{GA} %
\NamedCondition{avoidforbidden}{AF} %
\NamedCondition{densesections}{DC} %
\NamedCondition{initialregion}{IN} %
\NamedCondition{parameteroverlap}{PO} %
\NamedCondition{heightsides}{HS} %
\NamedCondition{weightcut}{WP} %
\NamedCondition{smallremainder}{SR} %
\NamedCondition{splitting}{LB} %
\NamedCondition{avoiding}{CF} %
\ConditionSeries{treedichotomy}{V} %
\ConditionSeries{limits}{W} %
\NamedCondition{prefixgap}{PG} %
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{problem}[theorem]{Problem}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}
\NewCommandCopy{\PaperProofStart}{\proof}
\RenewDocumentCommand{\proof}{O{\proofname}}{\PaperProofStart[\normalfont\bfseries #1]}

\makeatletter
\AddToHook{cmd/deferred@thm@head/after}{\leavevmode}
\makeatother
\title[Strongly rigid metrics and dimension]{Negative answers to two questions of Martin\\on strongly rigid metrics and dimension}
\author{Yoshito Ishiki}
\address{Department of Mathematical Sciences\\Tokyo Metropolitan University\\Minami-osawa, Hachioji, Tokyo 192-0397, Japan}
\email{ishiki-yoshito@tmu.ac.jp}
\date{}
\hypersetup{pdftitle={Negative answers to two questions of Martin on strongly rigid metrics and dimension},pdfauthor={Yoshito Ishiki}}
\begin{document}
\raggedbottom
\begin{abstract}
A metric is strongly rigid if each positive distance it realizes determines a unique unordered pair of points.
We answer two questions of Martin in the negative.
First, we construct in ZFC a strongly rigid metric space $(\mathcal{X},d)$ of small inductive dimension zero, covering dimension one and density $\mathfrak{c}$, the cardinality of the continuum.
We use a free ultrafilter to select bounded real sequences so that each positive supremum distance is attained at a unique coordinate.
To prove the lower bound on covering dimension, we find two sequences with a common limit, one in each of two disjoint open sets.
There is a continuous open surjection $\mathcal{D}_1\colon\mathcal{X}\to[0,1]$.
Let $\mathcal{Z}\subseteq\mathcal{X}$ be such that $\mathcal{X}\setminus\mathcal{Z}$ has density less than $\mathfrak{c}$.
Every nonempty relatively open subset of $\mathcal{Z}$ has density $\mathfrak{c}$ and covering dimension one, yet $\mathcal{Z}$ is the union of two disjoint dense subspaces of covering dimension zero.
The restriction of $\mathcal{D}_1$ to $\mathcal{Z}$ is open.
Each nonempty preimage of a set $A\subseteq[0,1]$ under this restriction has covering dimension one if $A$ contains a positive rational number and zero otherwise.
Second, Roy's space has small inductive dimension zero and cardinality $\mathfrak{c}$ but admits no compatible strongly rigid metric.
In fact, five spaces of Roy, Ostaszewski and Kulesza admit no compatible star rigid metric.
Fix any compatible metric on each space.
In three of them, every point is the center of spheres of arbitrarily small positive radii, each containing a closed copy of the countable power of the discrete space $\omega_1$.
In each of the other two spaces, every nonempty open set contains three pairwise disjoint closed copies of this power parametrized so that corresponding points form an isosceles triangle.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}\label{sec:intro}
Let
$\MetricSpace{X}{d}$
be a metric space.
We say that its metric is \emph{strongly rigid} if for all
$x,y,z,w\in X$
we have
\[
 d(x,y)=d(z,w)>0\quad\Longrightarrow\quad \set{x,y}=\set{z,w}.
\]
We also call the space strongly rigid when
$d$
is strongly rigid.
A metric inducing the topology of a metrizable space is said to be \emph{compatible}.
Martin \cite[p.~157]{Martin} called a space \emph{eventually strongly rigid} if it admits a compatible strongly rigid metric.
Janos proved that for nonempty separable metrizable spaces this property is equivalent to having covering dimension zero (see Theorem~\ref{cit:janos}).

For a space
$X$,
we denote its covering dimension,
small inductive dimension,
large inductive dimension and density by
$\yotdim{X}$,
$\sind X$,
$\lind X$
and
$\dens X$,
respectively.
For a set
$A$,
we denote its cardinality by
$\Card(A)$.
We denote the cardinality of the continuum by
$\yoconti$,
the least infinite ordinal by
$\yoomega$
and the least uncountable ordinal by
$\FirstUncountable$.
We identify
$\yoomega$
with
$\Nzero$
and index sequences starting at zero.
For a map
$f\colon X\to Y$
and subsets
$A\subseteq X$
and
$B\subseteq Y$,
we denote the image of
$A$
by
$\im{f}(A)$
and the inverse image of
$B$
by
$\inv{f}(B)$.
For a bijection
$f\colon X\to Y$,
we denote the inverse map by
$\InverseMap{f}\colon Y\to X$.

\subsection{Martin's two questions and the main results}\label{subsec:questions}
In a nonempty strongly rigid metric space
$\MetricSpace{X}{d}$,
for each
$a\in X$
the map
$x\mapsto d(a,x)$
is injective.
Thus
$\Card(X)$
is at most
$\yoconti$.
Martin proved that even without separability the conditions
$\yotdim{X}=0$
and
$\Card(X)\le\yoconti$
imply the existence of a compatible strongly rigid metric (see Theorem~\ref{cit:martin}).
We first consider the second of two questions Martin posed in 1977 \cite[p.~157]{Martin}.
\begin{itemize}
\item
If a nonempty metrizable space
$X$
admits a compatible strongly rigid metric,
must
$\yotdim{X}=0$
hold?
\end{itemize}
Our first main theorem answers this question in the negative in ZFC.

\begin{theorem}\label{thm:main}
There exists a strongly rigid metric space
$\MetricSpace{\ChosenSpace}{d}$
with the following property.
Let
$\Retained\subseteq \ChosenSpace$.
If
$\dens(\ChosenSpace\setminus \Retained)<\yoconti$,
then
\[
 \Card(\Retained)=\dens \Retained=\yoconti,\qquad \sind \Retained=0,\qquad \yotdim{\Retained}=1,
\]
and for every nonempty relatively open subset
$\ChosenOpen$
of
$\Retained$
we have
$\dens \ChosenOpen=\yoconti$
and
$\yotdim{\ChosenOpen}=1$.
\end{theorem}

Taking
$\Retained=\ChosenSpace$
yields a counterexample to Martin's question.
We complete the proof of Theorem~\ref{thm:main} in Section~\ref{subsec:proof-main}.

Let
$X$
be a set and let
$d$
be a metric on it.
Following Janos and Martin \cite[p.~209]{JanosMartin},
we say that the metric is \emph{star rigid} if for every
$x\in X$
the map
$X\to[0,\infty)$
defined by
$y\mapsto d(x,y)$
is injective.
They asked whether the existence of a compatible star rigid metric implies
$\sind X=0$
(see \cite[\S 3, Question~2, p.~211]{JanosMartin}).
Hattori answered this question affirmatively for nonempty spaces (see Theorem~\ref{cit:hattori}).
For covering dimension we obtain the following result.

\begin{corollary}\label{cor:star}
There exists a metrizable space
$X$
admitting a compatible star rigid metric and satisfying
$\yotdim{X}=1$.
\end{corollary}
\begin{proof}
In Theorem~\ref{thm:main} take
$\Retained=\ChosenSpace$.
Then
$\yotdim{\ChosenSpace}=1$.
If
$y\ne z$
and
$d(x,y)=d(x,z)$,
then the common distance is positive,
contrary to strong rigidity.
Thus
$d$
is star rigid.
\end{proof}

Martin \cite[p.~157]{Martin} also asked whether
$\sind X=0$
implies the existence of a compatible strongly rigid metric.
We add the necessary cardinality bound to this question.
\begin{itemize}
\item
If a metrizable space
$X$
satisfies
$\sind X=0$
and
$\Card(X)\le\yoconti$,
does
$X$
admit a compatible strongly rigid metric?
\end{itemize}
Janos and Martin mentioned this question and asked its analogue for star rigid metrics (see \cite[\S 3, Question~1 and the preceding paragraph, p.~211]{JanosMartin}).
The author asked whether Roy's space admits a compatible strongly rigid metric (see \cite[Remark~1.5, p.~128]{Ishiki}).

Roy's space
$\RoySpace$
is completely metrizable and satisfies
$\sind\RoySpace=0$
and
$\yotdim{\RoySpace}=1$
(see Theorem~\ref{cit:roy}).
We also consider the spaces
$\OldP$
of Ostaszewski and
$\OldZ$
of Kulesza with the same dimensions (see Theorem~\ref{cit:ostaszewski} and Theorem~\ref{cit:kulesza}),
and two further spaces
$\OldE,\StarZ$
of Kulesza (see Theorem~\ref{cit:cantor}).
We recall the constructions of these five spaces in Appendix~\ref{sec:classical}.

\begin{theorem}\label{thm:old}
Let
$Y$
be any one of the spaces
$\RoySpace,\OldP,\OldZ,\OldE,\StarZ$.
Then
$Y$
admits neither a compatible strongly rigid metric nor a compatible star rigid metric.
Denote the countable power of the discrete space
$\FirstUncountable$
by
$\OrdB$.
For every compatible metric
$d$
on
$Y$,
the following assertions hold.
\begin{enumerate}[oldspaces]
\item\label{item:oldfixed} \emph{\FixedSphere}.
If
$Y\in\FixedCenterSpaces$,
then for every
$a\in Y$
and every
$\varepsilon>0$
there exists
$r\in(0,\varepsilon)$
such that the sphere
$\IsoSphere{d}{a}{r}=\set{x\in Y\mid d(a,x)=r}$
contains a closed subspace of
$Y$
homeomorphic to
$\OrdB$.
\item\label{item:oldmoving} \emph{\MovingTriangle}.
If
$Y\in\MovingCenterSpaces$,
then for every nonempty open set
$W\subseteq Y$
there exist three topological embeddings
\[
 \FirstVertex,\SecondVertex,\ThirdVertex\colon\OrdB\to W
\]
whose images are closed in
$Y$
and pairwise disjoint,
and such that for every
$\xi\in\OrdB$
we have
\[
 d(\FirstVertex(\xi),\SecondVertex(\xi))
 =d(\FirstVertex(\xi),\ThirdVertex(\xi)).
\]
\end{enumerate}
\end{theorem}

Since
$\Card(\RoySpace)=\yoconti$
by Lemma~\ref{lem:roy-size},
our second main theorem,
Theorem~\ref{thm:old},
answers Martin's question with the cardinality bound,
Question~1 of Janos and Martin and the author's question in the negative.
In particular,
the space
$\ChosenSpace$
of Theorem~\ref{thm:main} and Roy's space
$\RoySpace$
have the same cardinality,
small inductive dimension and covering dimension.
Of the two,
only the space constructed here admits a compatible strongly rigid metric.
We prove Theorem~\ref{thm:old} in Section~\ref{subsec:proof-old}.

We formalized the counterexamples to Martin's two questions in Lean~4.
The proofs are available on GitHub at
\href{https://github.com/yoshito-ishiki-math/lean-strongly-rigid-metrics}{\texttt{lean-strongly-rigid-metrics}}.
The declaration corresponding to Theorem~\ref{thm:main} is
\texttt{Paper73.martin}.
For the five spaces in Theorem~\ref{thm:old},
the declaration
\texttt{Paper73.classical\_spaces} establishes the conclusion about spheres in \eqref{item:oldfixed} and the existence of an isosceles triangle in every nonempty open subset of each of the two spaces in \eqref{item:oldmoving}.

\subsection{Outline of the proofs}\label{subsec:plan}
In Section~\ref{sec:known} we recall known results on the two questions.
The proofs of the two main theorems are independent.
For Theorem~\ref{thm:main} we select a strongly rigid subspace and establish lower and upper bounds on its covering dimension separately.
For Theorem~\ref{thm:old} we distinguish the three spaces in which we may prescribe the center from the two spaces in which we must allow the center to vary.

In Section~\ref{sec:gaps} we form a tree
$\Tree$
by ordering finite sequences of Cantor letters by extension.
We call each element of
$\Tree$
a \emph{node} and the length of the sequence its \emph{depth}.
Along a branch,
starting at the root,
we take nonincreasing weights
\[
 1=\DepthNumber_0\ge \DepthNumber_1\ge \DepthNumber_2\ge\cdots\ge0.
\]
Put zero off the branch.
Denote the resulting function on the nonroot nodes by
$\NodeWeight$.
These weights correspond to placing mass
$\DepthNumber_r-\DepthNumber_{r+1}$
at the node of depth
$r$
and mass
$\lim_{r\to\infty}\DepthNumber_r$
at the infinite end of the branch.
For example,
placing half the mass at the root and half at its child yields the weights
$(1,1/2,0,\ldots)$.
In Section~\ref{sec:space} we embed the space
$\MetricSpace{\Weights}{\WeightDist}$
of such functions
$\NodeWeight$
isometrically into the space
$\MetricSpace{\BoundedSeq}{\SupMetric}$
of bounded real sequences with the supremum metric.
Each coordinate is an average,
with respect to this mass distribution,
of real numbers assigned to the nodes and the infinite end (see \eqref{eq:barycenter}).

Denote the embedding by
$\Embedding$
and the space of real sequences converging to zero by
$\NullSeq$.
We select points from the space
\[
 \Ambient=\im{\Embedding}(\Weights)+\NullSeq.
\]
Each
$x\in\Ambient$
has a unique representation
$x=\Embedding(\NodeWeight)+w$
with
$\NodeWeight\in\Weights$
and
$w\in\NullSeq$.
Put
$\WeightMap(x)=\NodeWeight$
and
$\DepthWeight{r}(x)=\DepthNumber_r$.
We call
$w$
the \emph{correction term} of
$x$
and write
$\Correction(x)=w$.
We call the weight
$\Height(x)$
at depth one the \emph{height} of
$x$.
By Proposition~\ref{prop:height} we have
\[
 \Height(x)=\dist(x,\NullSeq)=\limsup_{j\to\infty}\abs{x_j}.
\]

In Section~\ref{sec:selection} we select from
$\Ambient$
the points of
$\ChosenSpace$.
For
$x,y\in\Ambient$
put
$\NodeWeight=\WeightMap(x)$
and
$\OtherWeight=\WeightMap(y)$.
Then
\[
 \limsup_{j\to\infty}\abs{x_j-y_j}=\WeightDist(\NodeWeight,\OtherWeight).
\]
If at some row
$i$
the difference
$\abs{x_i-y_i}$
exceeds this limit superior,
then
$\abs{x_j-y_j}\ge\abs{x_i-y_i}$
holds for only finitely many rows
$j$.
Hence the supremum distance
$\SupMetric(x,y)$
is attained at one of these rows.
In Section~\ref{sec:selection} we use a single binary sequence
$u$
to select both a point
$x$
and a branch representing its weights.
\begin{itemize}
\item A finite initial segment of
$u$
prescribes signs of the correction term.
We use different binary sequences for different points.
On a single row we can then prescribe both the symbols realizing the distance between the weights and the signs of the two correction terms.
The resulting coordinate difference exceeds the limit superior.
\item We require each
$x_i$
and each
$x_i\pm x_j$
with
$i\ne j$
to be an injective function of
$u$.
By excluding those
$u$
for which any of these values belongs to the rational linear span of the coordinates of previously chosen points,
we prevent distinct unordered pairs from having the same distance.
\end{itemize}
In fact,
the row attaining the distance is unique and remains unchanged under sufficiently small perturbations of the two points (see Corollary~\ref{cor:local-row}).

Let
$\Retained\subseteq \ChosenSpace$
with
$\dens(\ChosenSpace\setminus \Retained)<\yoconti$.
Denote the set of points of
$\Retained$
of height
$s$
by
$\LevelSet{\Retained}{s}$.
In Section~\ref{sec:segments} we prove that
\[
 \dist(x,\LevelSet{\Retained}{s})=\abs{\Height(x)-s}
 \qquad (x\in \Retained,\ 0<s\le1).
\]
The distance between any two points of
$\ChosenSpace$
of different heights strictly exceeds the absolute difference of their heights.
Thus the infimum is not attained if
$\Height(x)\ne s$.
The level of height zero lies in
$\NullSeq$
and is separable.
Our density assumption therefore allows us to remove this entire level.
If
$\Card(\ChosenSpace\setminus \Retained)<\yoconti$,
then
$\LevelSet{\Retained}{0}$
is dense in
$\NullSeq$
and
$\dist(x,\LevelSet{\Retained}{0})=\Height(x)$
(see Proposition~\ref{prop:level-distance}).

We illustrate the lower bound on covering dimension by fixing only the first weight after the root.
Fix a Cantor letter
$b$
and assign weight
$1/2$
to the node
$(b)$.
Vary the weight at depth two from
$0$
to
$1/2$.
In a closed set separating the levels at which this weight is
$0$
and
$1/2$,
we find
$\yoconti$
points of
$\ChosenSpace$
whose nodes of positive weight at depth two are pairwise distinct.
In general we fix a finite word and positive rational weights along it and vary the weight at the next depth.
We work inside the regions defined in Section~\ref{sec:extension}.

We use the selection in Section~\ref{sec:selection} in two situations.
\begin{itemize}
\item In Section~\ref{sec:segments} we fix a representing branch.
We add all elements of
$\NullSeq$
to each point of a line segment along the branch.
In the resulting space we cover each closed set meeting
$\ChosenSpace$
in fewer than
$\yoconti$
points by countably many closed sets,
each satisfying one of the two conditions in Definition~\ref{def:cover}.
\item In Section~\ref{sec:separation} we vary the representing branch.
We construct a sequence of regions each meeting both of two disjoint open sets
$\Side{+},\Side{-}$.
The closures of the regions decrease and their diameters tend to zero.
The unique point in their intersection belongs to
$\Ambient\setminus(\Side{+}\cup\Side{-})$.
The map
$\PointMap$
sends each such sequence to this point.
Applying Corollary~\ref{cor:select-image} to this map,
we obtain
$\yoconti$
points of
$\ChosenSpace$
in the separator.
\end{itemize}
In both cases we select points in the image of a continuous map from a complete metric space into
$\Ambient$.
While prescribing signs of the correction term we separate the values of each linear functional at distinct inputs.
To do so we apply Lemma~\ref{lem:filter-open} on free ultrafilters to a space of continuous maps defined on the Cantor space.

To shrink the regions we extend a word by one letter while preserving the initial weights.
In Section~\ref{sec:game} we introduce a game in which the players choose times on a segment and finitely many coordinates in turn.
We use Theorem~\ref{cit:games} of Kastner and Lyons to compare the slices of two open sets.
In Section~\ref{sec:branches} we make a simultaneous choice for all finite words,
selecting for each word a family of branches that extend it.
In Section~\ref{sec:extension} we combine these results to find a segment along which we can extend the word.

By Corollary~\ref{cor:many-children} there are
$\yoconti$
children of the fixed word such that for each of them the separator contains
$\yoconti$
points of
$\ChosenSpace$
with positive weight at that child.
If
$\dens(\ChosenSpace\setminus \Retained)<\yoconti$,
then by Lemma~\ref{lem:node-count} the number of children having positive weight at some point of
$\ChosenSpace\setminus \Retained$
is less than
$\yoconti$.
Thus there remain
$\yoconti$
children such that for each of them the separator contains
$\yoconti$
points of
$\Retained$
with positive weight at that child.
In Section~\ref{sec:dimension} we use this fact to establish the lower bound on covering dimension.

For the upper bound we separate the points whose weights eventually vanish from those whose weights are positive at every depth.
As long as the weight is positive,
the node carrying it at each depth is unique.
Fixing a node determines the finitely many coefficient vectors along the path from the root to that node.
Since all correction terms belong to the separable space
$\NullSeq$,
adding them to these partial sums produces points in a single separable subspace.
The remaining sums tend uniformly to zero as the depth increases.

This approximation and Hattori's construction of clopen neighborhoods yield partitions into open sets of small diameter (see Lemma~\ref{lem:weight-cut}).
It follows that both subspaces have covering dimension at most zero (see Proposition~\ref{prop:upper}).
By the addition theorem their union has covering dimension at most one.
Since every nonempty open subset of
$\Retained$
has positive covering dimension,
both subspaces are dense in
$\Retained$
(see Corollary~\ref{cor:dense-parts}).

In Section~\ref{sec:weight-levels} we map each point to the sequence of its weights at successive depths.
Forgetting the positions of the nodes and the correction term does not lower the covering dimension.
Indeed,
this map is uniformly zero-dimensional,
so that Theorem~\ref{cit:uniform} of Katětov applies.
We determine which tuples of weights occur in
$\Retained$
and compute the covering dimension of subspaces defined by restrictions on the weights.
For the height we obtain Corollary~\ref{cor:height-parts} and Corollary~\ref{cor:height-preimage}.
For instance,
every nonempty relatively open subset of
$\LevelSet{\Retained}{1/2}$
has covering dimension one.
The subspace of points of height zero or irrational height has covering dimension zero.
In Theorem~\ref{thm:height-criterion} we select finitely many depths and consider all points whose tuple of weights at these depths belongs to a prescribed set.
A nonempty relatively open subset of this subspace has covering dimension one if and only if it contains a point at which all the selected weights are positive rational numbers.

We next outline the proof of Theorem~\ref{thm:old}.
In Section~\ref{sec:fibers} we use trees associated with the positive and negative sets of a continuous real-valued function to construct a subspace of its zero set homeomorphic to
$\OrdB$.
We call a subspace homeomorphic to
$\OrdB$
a \emph{copy} of
$\OrdB$.
Either we extend finite words so that both signs still occur,
or we construct two sequences converging to the same point,
one avoiding positive values and the other avoiding negative values.
In
$\RoySpace,\OldP,\OldZ$
we fix a center and subtract a constant from the distance to that center.

In either of the spaces
$\OldE,\StarZ$,
for each
$\sigma$-compact
closed set
$F$
there exists a compatible metric
$d$
assigning distinct distances to distinct unordered pairs meeting
$F$.
In
$\StarZ$
we may take any separable subset as
$F$
(see Proposition~\ref{prop:one}).
For this metric,
if
$x\in F$
and
$y\ne z$,
then
$d(x,y)\ne d(x,z)$.
Thus in Section~\ref{sec:triangles} we let the center
$x$
vary along with the two other points.
For triples
$x,y,z$
we study the zero set of
$d(x,y)-d(x,z)$.
A copy of
$\OrdB$
in this zero set yields three coordinate embeddings.
We apply Proposition~\ref{lem:closedcopy} to restrict their common domain once so that all three images are closed.

\par\medskip\noindent\textbf{Organization.}\ Sections~\ref{sec:known}--\ref{sec:selection} lead from the known dimension bounds to the selection of the strongly rigid space.
Sections~\ref{sec:segments}--\ref{sec:dimension} establish its dimension,
and Section~\ref{sec:weight-levels} treats prescribed weights.
Sections~\ref{sec:fibers} and~\ref{sec:triangles} prove the nonexistence results for the five spaces constructed in the appendix.
In Section~\ref{sec:open-problems} we discuss covering dimension,
changing the metric,
algebraic independence of distances and the choice of center in
$\OldE$.
We conclude with Problem~\ref{prob:topological-characterization} on a topological characterization of the metrizable spaces admitting a compatible strongly rigid metric.\par\medskip\noindent\textbf{Conventions and notation.}\ We work in ZFC.
We use the discrete topology on the letters of the tree and the product topology on the binary sequences used as inputs in the selection.

\begin{useofai}
The author used OpenAI Codex based on GPT-6 to explore and examine proof constructions,
search the literature,
prepare the Japanese manuscript,
translate it into English and prepare the \LaTeX{} source.
\end{useofai}

\begin{acknowledgements}
Early in this research,
Shuhei Segawa told the author that he had learned by consulting an AI system that Roy's space admits no compatible strongly rigid metric.
\par
Yusuke Onishi drew the author's attention to counterexamples of the same kind as Roy's example.
It had long been open whether,
for each integer
$n\ge 2$,
there exists in ZFC a metric space
$\MetricSpace{X}{d}$
with
$\sind X=0$
and
$\lind X=n$.
On December 13,
2026,
Onishi told the author that he had asked Astra 6.3 this question and obtained an affirmative answer.
Onishi later informed the author that Lucas Wiman had already made a \href{https://github.com/DRMacIver/topology-by-example/pull/613}{Lean proof} of this result publicly available on December 12,
2026 (UTC).
See \textit{Topology by Example},
\href{https://topologybyexample.com/problems/tbe-op-0084.html}{TBE-OP-0084}.
\par
The author is deeply grateful to Shuhei Segawa and Yusuke Onishi.
\par
This work was supported by OpenAI's ChatGPT for Academic Researchers program.
The author was supported by JSPS KAKENHI Grant Number JP24KJ0182.
\end{acknowledgements}
\section{Known results on strongly rigid metrics and dimension}\label{sec:known}
We recall the dimension theorems and the results on rigid metrics used below.
\subsection{Strongly rigid metrics on spaces of covering dimension zero}\label{subsec:known-rigid}
For a metrizable space
$X$,
the equality
$\sind X=0$
means that
$X$
is nonempty and has a clopen base.
The equality
$\lind X=0$
means that
$X$
is nonempty and any two disjoint closed sets can be separated by a clopen set.
For nonempty metrizable spaces,
this separation property is equivalent to
$\yotdim{X}=0$
by the following theorem.

\begin{theorem}[{Kat\v{e}tov \cite[Theorem~3.4]{Katetov}, Morita \cite[Theorem~8.6]{Morita}, Engelking \cite[Theorem~4.1.3]{Engelking}}]\label{cit:katetov-morita}
For every metrizable space
$X$,
we have
$\lind X=\yotdim{X}$.
\end{theorem}

In the separable case,
the existence of a compatible strongly rigid metric characterizes covering dimension zero.

\begin{theorem}[{Janos \cite[Theorem, p.~268]{Janos}}]\label{cit:janos}
Let
$X$
be a nonempty separable metrizable space.
Then
$X$
admits a compatible strongly rigid metric if and only if
$\yotdim{X}=0$.
\end{theorem}

For sufficiency,
Martin replaced separability by a cardinality bound and showed that we can also restrict the range of the metric in advance.

\begin{theorem}[{Martin \cite[Theorem, p.~158]{Martin}}]\label{cit:martin}
Let
$X$
be a metrizable space satisfying
$\yotdim{X}=0$
and
$\Card(X)\le\yoconti$.
Let
$G$
be an open subset of
$(0,\infty)$.
If
$0$
is an accumulation point of
$G$,
then
$X$
admits a compatible strongly rigid metric
$d$
such that
$\im{d}(X\times X)\subseteq G\cup\set{0}$.
\end{theorem}

The sufficiency part of the next theorem follows from Theorem~\ref{cit:martin} by taking
$G=(0,\infty)$.

\begin{theorem}[{Ishiki \cite[Corollary~4.22]{Ishiki}}]\label{cit:cardinality}
Let
$X$
be a metrizable space satisfying
$\yotdim{X}=0$.
Then it admits a compatible strongly rigid metric if and only if
$\Card(X)\le\yoconti$.
\end{theorem}

We next consider uniform approximation of compatible metrics under the assumptions
$\yotdim{X}=0$
and
$\Card(X)\le\yoconti$.
For a space
$X$
denote the set of all compatible metrics on it by
$\yometsp{X}$.
For
$d,e\in\yometsp{X}$
put
\[
 \yometdis{X}(d,e)=\sup_{x,y\in X}\abs{d(x,y)-e(x,y)}.
\]
The metric
$\yometdis{X}$
may take the value infinity.
We equip
$\yometsp{X}$
with the topology of uniform convergence induced by this metric.

\begin{theorem}[{Ishiki \cite[Theorem~1.2]{Ishiki}}]\label{cit:density}
Let
$X$
be a metrizable space satisfying
$\yotdim{X}=0$
and
$\Card(X)\le\yoconti$.
Then the set of all compatible strongly rigid metrics is dense in
$\yometsp{X}$.
If
$X$
is
$\sigma$-compact,
then this dense set is a
$G_\delta$
set.
\end{theorem}

Denote by
$\PointPairs{X}$
the set of all two-element subsets of
$X$.
For a metric
$e$
on
$X$
and for
$u=\set{x,y}\in\PointPairs{X}$,
write
$e(u)=e(x,y)$.
Then
$e$
is strongly rigid if and only if the map
$\PointPairs{X}\to(0,\infty)$
defined by
$u\mapsto e(u)$
is injective.
In the next theorem we require the family
$\set{e(u)}_{u\in\PointPairs{X}}$
to be algebraically independent over the rationals.

\begin{theorem}[{Ishiki \cite[Theorem~1.2]{IshikiAlgebraic}}]\label{cit:algebraic}
Let
$X$
be a metrizable space satisfying
$\yotdim{X}=0$
and
$\Card(X)\le\yoconti$.
Then for every
$d\in\yometsp{X}$
and every
$\varepsilon>0$
there exists
$e\in\yometsp{X}$
such that
$\yometdis{X}(d,e)<\varepsilon$
and the family
$\set{e(u)}_{u\in\PointPairs{X}}$
is algebraically independent over
$\Q$.
If
$X$
is completely metrizable,
then we can choose
$e$
to be complete.
\end{theorem}

By Theorem~\ref{thm:old},
Roy's space
$\RoySpace$
admits no compatible strongly rigid metric.
Thus in Theorem~\ref{cit:density} and Theorem~\ref{cit:algebraic} we cannot replace
$\yotdim{X}=0$
by
$\sind X=0$
even for completely metrizable spaces (see \cite[Remark~1.5]{Ishiki}).

\subsection{Bisectors and star rigid metrics}\label{subsec:known-star}
In a metric space
$\MetricSpace{X}{d}$,
for distinct points
$x,y$
we define
\[
 \Bisector{d}{x}{y}=\set{z\in X\mid d(z,x)=d(z,y)}.
\]
We call this set the \emph{bisector} of
$x,y$.
The metric
$d$
is star rigid if and only if all these bisectors are empty.

\begin{theorem}[{Janos--Martin \cite[Theorem~1]{JanosMartin}}]\label{cit:bisectors}
Let
$X$
be a separable metrizable space and let
$n$
be a nonnegative integer.
Then
$\yotdim{X}\le n$
if and only if
$X$
admits a totally bounded compatible metric
$d$
such that for all distinct
$x,y\in X$
we have
$\yotdim{\Bisector{d}{x}{y}}\le n-1$.
\end{theorem}

We assign covering dimension
$-1$
to the empty set.
Thus for
$n=0$
the condition on bisectors in Theorem~\ref{cit:bisectors} is equivalent to the assertion that all bisectors are empty.

\begin{theorem}[{Janos--Martin \cite[Theorem~2]{JanosMartin}}]\label{cit:totally-bounded}
Let
$X$
be a nonempty separable metrizable space.
Then
$\yotdim{X}=0$
if and only if
$X$
admits a totally bounded compatible star rigid metric.
\end{theorem}

Janos and Martin asked whether the small inductive dimension must vanish without either total boundedness or separability (see \cite[Question~2, p.~211]{JanosMartin}).
Hattori answered this question affirmatively.

\begin{theorem}[{Hattori \cite[Theorem~2]{Hattori}, see also \cite[Observation~3.1]{BBKL}}]\label{cit:hattori}
Let
$X$
be a nonempty metrizable space.
If
$X$
admits a compatible star rigid metric,
then
$\sind X=0$.
\end{theorem}

Hattori used both the fact that each sphere contains at most one point and the emptiness of the bisectors.
Bargetz,
Bartoš,
Kubiś and Luggin call a metric space containing no isosceles triangle \emph{isosceles-free} and present Hattori's argument in terms of the boundaries of open balls.
By Corollary~\ref{cor:star},
the conclusion of Theorem~\ref{cit:hattori} cannot be strengthened to
$\yotdim{X}=0$.

\subsection{Spaces with different inductive dimensions}\label{subsec:known-gap}
The first three spaces in Theorem~\ref{thm:old} were constructed to show that the two inductive dimensions can differ even on completely metrizable spaces.

\begin{theorem}[{Roy \cite[Theorem, p.~117]{Roy}}]\label{cit:roy}
The space
$\RoySpace$
of Appendix~\ref{app:signed} is completely metrizable and satisfies
$\sind\RoySpace=0$
and
$\yotdim{\RoySpace}=1$.
\end{theorem}

We check the cardinality bound added to Martin's question.

\begin{lemma}\label{lem:roy-size}
Roy's space
$\RoySpace$
has cardinality and weight both equal to
$\yoconti$.
\end{lemma}
\begin{proof}
We use the notation of Appendix~\ref{app:signed}.
For each
$r\in(0,\infty)$,
the set
$\Cylinder{+r}$
of points starting with the signed letter
$+r$
is nonempty and open.
These sets are disjoint for distinct
$r$.
Thus both the cardinality and the weight are at least
$\yoconti$.
Points of either kind can be represented by countable sequences of real numbers,
so
$\Card(\RoySpace)\le\yoconti^{\CountableCard}=\yoconti$.
Taking the union of countable neighborhood bases at all points bounds the weight by
$\yoconti$
as well.
\end{proof}

By different methods,
Ostaszewski and Kulesza reduced the weight to the least uncountable cardinal
$\FirstUncountableCard$.
The next dimension theorem requires condition \ListingCondition{} on the enumerations.
For the argument about metrics in Section~\ref{sec:fibers} it suffices that every
$\OrdinalListing{\alpha}$
be a bijection.

\begin{theorem}[{Ostaszewski \cite[p.~102, Theorem~4.4]{Ostaszewski}}]\label{cit:ostaszewski}
If the enumerations in Appendix~\ref{app:signed} satisfy \ListingCondition,
then the space
$\OldP$
is completely metrizable,
has weight
$\FirstUncountableCard$
and satisfies
$\sind\OldP=0$
and
$\lind\OldP=1$.
\end{theorem}

\begin{theorem}[{Kulesza \cite[pp.~109--115, \S 6.1]{Kulesza}}]\label{cit:kulesza}
The space
$\OldZ$
of Appendix~\ref{app:ord} is completely metrizable,
has weight
$\FirstUncountableCard$
and satisfies
$\sind\OldZ=0$
and
$\lind\OldZ=1$.
\end{theorem}

The pairs of spaces
$\RoySpace,\OldZ$
and
$\OldE,\StarZ$
differ in their behavior under embeddings into products of discrete spaces.
Equip
$\yoomega$
with the discrete topology.
A space homeomorphic to a closed subspace of a power of
$\yoomega$
is said to be \emph{$N$-compact}.

\begin{theorem}[{Nyikos \cite[pp.~197--198]{Nyikos}, Kulesza \cite[\S 6.2]{Kulesza}}]\label{cit:nyikos}
Neither Roy's space
$\RoySpace$
nor Kulesza's space
$\OldZ$
is
$N$-compact.
\end{theorem}

Kulesza outlined a proof for
$\OldZ$
using Nyikos's method.
From
$\OldZ$
he constructed the space
$\StarZ$,
which is
$N$-compact.

\begin{theorem}[{Kulesza \cite[pp.~771--772, Corollary~4.2]{KuleszaTrans}, \cite[\S 2]{KuleszaMore}}]\label{cit:cantor}
The spaces
$\OldE$
and
$\StarZ$
of Appendix~\ref{app:cantor} are metrizable and
$N$-compact,
and each has a clopen base.
\end{theorem}

The space
$\StarZ$
is obtained from
$\OldZ$
by adjoining a Cantor space coordinate.
Using the projection onto this coordinate,
for each separable subset
$F\subseteq\StarZ$
we can choose a single compatible metric
$d$
such that for every
$a\in F$
the map
$x\mapsto d(a,x)$
is injective (see Proposition~\ref{prop:one},
\eqref{item:centres-separable}).
In Theorem~\ref{thm:old},
\eqref{item:oldmoving},
we first fix a compatible metric
$d$.
As the center
$a$
varies over a suitable closed copy of
$\OrdB$,
we can choose two distinct points equidistant from the center continuously as functions of
$a$.

\subsection{Arbitrary finite dimensions}\label{subsec:higher-gap}
Let
$A$
be a discrete space of cardinality
$\yoconti$.
In
$A^{\yoomega}$,
fixing all but coordinate
$i$
defines a \emph{line} parallel to coordinate
$i$.
Following Kulesza \cite[p.~63]{KuleszaSurvey},
we denote by
$\LineHypothesis{\yoconti}$
the assertion that every countable closed cover of
$A^{\yoomega}$
has a member
$F$
with the following property.
\begin{itemize}
\item For every
$i\in\yoomega$
there exists a line
$L$
parallel to coordinate
$i$
such that
$F\cap L$
is uncountable.
\end{itemize}

\begin{theorem}[{Kulesza \cite[\S 2, p.~67]{KuleszaSurvey}}]\label{cit:powers}
If
$\LineHypothesis{\yoconti}$
holds,
then for every positive integer
$n$
there exists a metrizable space
$X_n$
such that
$\sind X_n=0$
and for every positive integer
$k$
we have
$\yotdim{X_n^k}=n$.
\end{theorem}

For the dimension of the space itself,
Wiman has made a Lean proof of the following result publicly available.

\begin{theorem}[{Wiman \cite{Wiman}, \texttt{DimensionGap.exists\_gap}}]\leavevmode\label{cit:wiman}
For each positive integer
$n$
there exists in ZFC a metrizable space
$X$
such that
$\sind X=0$
and
$\yotdim{X}=\lind X=n$.
\end{theorem}

In Theorem~\ref{cit:wiman} there is no restriction on the values of a compatible metric.
In Theorem~\ref{thm:main} we treat
$n=1$
and require a compatible strongly rigid metric.
Both dimension values persist after the removal of any subspace of density less than
$\yoconti$.

\subsection{Meager sets and Cantor spaces}\label{subsec:category-facts}
In Section~\ref{sec:gaps} we partition the branches into two families,
and in Appendix~\ref{app:cantor} we use a countable partition for the coordinates of
$\OldE$.
We use Bernstein sets for both purposes.

A separable completely metrizable space is called a \emph{Polish space}.
A set is \emph{nowhere dense} if its closure has empty interior.
A countable union of nowhere dense sets is called \emph{meager}.
We always consider meagerness in the specified ambient space.

\begin{theorem}[{Baire category theorem, Kechris \cite[Theorem~8.4]{Kechris}}]\label{cit:baire}
In a completely metrizable space the intersection of countably many dense open sets is dense.
\end{theorem}

\begin{theorem}[{Kechris \cite[Theorem~3.11]{Kechris}}]\label{cit:polish}
Every
$G_\delta$
subset of a Polish space is Polish in its subspace topology.
\end{theorem}

\begin{theorem}[{Kechris \cite[Theorem~6.2]{Kechris}}]\label{cit:perfect}
Let
$P$
be a nonempty Polish space.
If
$P$
has no isolated points,
then
$P$
contains a copy of the Cantor space.
\end{theorem}

We use the next consequence in Section~\ref{sec:separation} and Section~\ref{sec:fibers}.

\begin{corollary}\label{cor:comeager-cantor}
Let
$P$
be a nonempty Polish space and assume that
$P$
has no isolated points.
If
$M$
is meager in
$P$,
then
$P\setminus M$
contains a copy of the Cantor space.
\end{corollary}
\begin{proof}
Cover
$M$
by countably many closed nowhere dense sets and denote their complements by
$G_n$
for
$n\in\yoomega$.
By Theorem~\ref{cit:baire},
the set
$D=\bigcap_{n\in\yoomega}G_n$
is dense in
$P$.
Thus
$D$
is nonempty and has no isolated points.
Since
$D$
is a
$G_\delta$
set,
it is Polish by Theorem~\ref{cit:polish}.
Since
$D\subseteq P\setminus M$,
we obtain the assertion from Theorem~\ref{cit:perfect}.
\end{proof}

Let
$P$
be an uncountable Polish space.
A subset
$A$
is a \emph{Bernstein set} if every copy of the Cantor space in
$P$
meets both
$A$
and
$P\setminus A$.
We state the part of Kuba's theorem concerning partitions.

\begin{theorem}[{Kuba \cite[arXiv version, Theorem~6]{Kuba}}]\label{cit:bernstein}
Let
$P$
be an uncountable Polish space.
If a cardinal
$\kappa$
satisfies
$2\le\kappa\le\yoconti$,
then
$P$
admits a partition into
$\kappa$
Bernstein sets.
\end{theorem}
\section{The tree of Cantor letters and a metric on weights}\label{sec:gaps}

We use different typefaces to indicate how the objects in our construction are related.
We use ordinary mathematical italics for Cantor letters,
finite words
$i$
and individual branches
$\RepresentingBranch$.
We use calligraphic letters for the tree
$\Tree$
of finite words,
its branch space
$\TreePaths{\Tree}$,
and maps
$\SymbolMap,\NodeWeight$
assigning symbols or weights to the nonroot nodes.
For the space
$\Assignments$
of assignments
$\SymbolMap$,
the space
$\Weights$
of weights
$\NodeWeight$
and maps on these spaces we use Fraktur letters.
At the next level we use script letters,
as in Section~\ref{sec:space} for the map
$\Sampling$
on
$\AssignmentFunctions$.
The typeface of a node is independent of its depth.

We place nonincreasing weights along a branch.
To compare weights,
we assign one of three symbols to each nonroot node.
Each assignment determines a weighted sum along a branch.
We define the distance between two weights to be the maximum of the absolute difference between the two sums over all assignments.
In Section~\ref{sec:space} we reduce the assignments to a countable family without changing distances.

\subsection{Finite words and the space of branches}\label{subsec:words}
Consider all infinite sequences with values in
$\BinaryAlphabet$.
We denote the set
$\CantorSpace$
of these sequences by
$\LetterSet$
and call its elements \emph{Cantor letters}.
For a sequence
$u$,
we call the sequence of its first
$n$
terms the \emph{initial segment} of
$u$
of length
$n$
and denote it by
$\Head{u}{n}$.

Equip
$\CantorSpace$
with the product topology of the discrete two-point space and denote the resulting space by
$\BinarySpace$.
Then
$\BinarySpace$
is the \emph{Cantor space},
homeomorphic to the usual ternary Cantor set.
For a finite binary sequence
$t$,
write
$\abs{t}$
for its length.
The sets
\[
 \BinaryBasic{t}=\set{u\in\BinarySpace\mid\Head{u}{\abs{t}}=t}
 \qquad(t\in\BinaryTree)
\]
form a clopen base of
$\BinarySpace$.

We call a finite sequence of Cantor letters a \emph{finite word}.
Denote the set of words of length
$r$
by
$\LetterSet^r$
and put
$\LetterSet^0=\set{\EmptySet}$.
For a finite sequence
$s$
and a finite or infinite sequence
$t$,
write
$s\Concat t$
for their concatenation.
Since a Cantor letter
$b$
is itself an infinite binary sequence,
we distinguish
$b$
from the word
$(b)$
of length one.

We order the set of all finite words
\[
 \Tree=\WordTree{\LetterSet}=\bigcup_{r\in\yoomega}\LetterSet^r
\]
by extension.
For
$p,q\in\Tree$,
the conditions
$\abs{p}\le\abs{q}$
and
$\Head{q}{\abs{p}}=p$
mean that
$p$
is an initial segment of
$q$.
We write
$p\preceq q$
in this case.
Then
$(\Tree,\preceq)$
is the infinite tree generated by the Cantor letters.

We call each element of the tree a \emph{node}.
Thus a node of
$\Tree$
is a finite word in Cantor letters.
The \emph{depth} of a node
$p$
is its length
$\abs{p}$.
The only node of depth zero is the empty word
$\EmptySet$,
called the \emph{root}.
Put
$\TreeNodes=\Tree\setminus\set{\EmptySet}$.

Appending one Cantor letter
$b\in\LetterSet$
to a node
$p$
produces a word
$\AppendLetter{p}{b}$,
called a \emph{child} of
$p$.
For instance,
a child of the root is a word
$(b)$
of length one,
whose children are the words
$(b,c)$
of length two with
$c\in\LetterSet$.

An infinite sequence
$\RepresentingBranch=(b_0,b_1,\ldots)\in\LetterSet^{\yoomega}$
of Cantor letters determines a unique path starting at the root,
\[
 \EmptySet,\quad (b_0),\quad (b_0,b_1),\quad (b_0,b_1,b_2),\quad\ldots.
\]
Conversely,
an infinite path that starts at the root and proceeds to a child at each step determines the successive letters.
We therefore call each element of
$\LetterSet^{\yoomega}$
a \emph{branch} of the infinite tree
$\Tree$
generated by the Cantor letters.
For the branches of
$\Tree$
we write
\[
 \TreePaths{\Tree}=\set{\RepresentingBranch\in\LetterSet^{\yoomega}\mid
    \Head{\RepresentingBranch}{r}\in\Tree\ \text{for every }r\in\yoomega}
 =\LetterSet^{\yoomega}.
\]

In other trees,
when no confusion arises between a term
$\alpha$
and the one-term sequence
$(\alpha)$,
we also write
$s\Concat\alpha$
for the result of appending one term.
The following two initial segments count different objects.
\begin{itemize}
\item For a branch
$\RepresentingBranch\in\TreePaths{\Tree}$,
the initial segment
$\Head{\RepresentingBranch}{r}=(b_0,\ldots,b_{r-1})$
is a node consisting of
$r$
Cantor letters.
\item For a Cantor letter
$b\in\LetterSet$,
the initial segment
$\Head{b}{t}=(d_0,\ldots,d_{t-1})$
is the binary sequence consisting of the first
$t$
digits of
$b$.
\end{itemize}

We equip
$\TreePaths{\Tree}$
with the product topology of the discrete space
$\LetterSet$.
A basic neighborhood in
$\BinarySpace$
fixes finitely many initial digits.
A basic neighborhood in
$\TreePaths{\Tree}$
fixes finitely many initial Cantor letters and hence all the digits of each of these letters.

In Section~\ref{sec:selection} we shall sometimes select points along a fixed branch and sometimes select a new branch with each point.
We partition the branch space accordingly.

\begin{lemma}\label{lem:branch-split}
There exists
$\BranchClass\subseteq\TreePaths{\Tree}$
such that for every subspace
$\BranchSample\subseteq\TreePaths{\Tree}$
homeomorphic to the Cantor space we have
\[
 \Card(\BranchSample\cap \BranchClass)=\Card(\BranchSample\setminus \BranchClass)=\yoconti.
\]
\end{lemma}
\begin{proof}
Apply Theorem~\ref{cit:bernstein} to
$\BinarySpace$
with
$\kappa=2$
and let
$A$
be one piece of the partition.
Fix a bijection
$\nu\colon\yoomega\times\yoomega\to\yoomega$.
For a branch
$\RepresentingBranch=(b_n)_{n\in\Nzero}$
define
\[
 \ReadBits\colon\TreePaths{\Tree}\to\BinarySpace,\qquad
 \ReadBits(\RepresentingBranch)(\nu(n,k))=b_n(k)
 \quad(n,k\in\yoomega).
\]
Each digit depends on one Cantor letter and all the digits together determine the branch.
Thus
$\ReadBits$
is a continuous injection.
Put
$\BranchClass=\inv{\ReadBits}(A)$.

If
$\BranchSample\subseteq\TreePaths{\Tree}$
is homeomorphic to
$\BinarySpace$,
then
$\BranchSample$
is compact,
so the restriction of
$\ReadBits$
to
$\BranchSample$
is an embedding.
Since
$\BinarySpace$
is homeomorphic to
$\BinarySpace\times\BinarySpace$,
we may partition
$\BranchSample$
into
$\yoconti$
copies of
$\BinarySpace$
by fixing the first coordinate of the product.
The image of each piece meets both
$A$
and
$\BinarySpace\setminus A$.
Thus
$\BranchSample\cap\BranchClass$
and
$\BranchSample\setminus\BranchClass$
both have cardinality
$\yoconti$.
\end{proof}

Fix a family
$\BranchClass$
as in Lemma~\ref{lem:branch-split}.

\subsection{Coefficients determined by three symbols and their sums}\label{subsec:coefficients}
At each node
$i\in\TreeNodes$
we choose one of
$0,1,2$.
Denote the set of all assignments by
$\Assignments=\Alphabet^{\TreeNodes}$
and regard each assignment as a map
$\SymbolMap\colon\TreeNodes\to\Alphabet$.
Write
$\SymbolAt{i}=\SymbolMap(i)$
for its value at
$i$.
A Cantor letter determines which child to visit.
The \emph{symbol}
$\SymbolAt{i}$
assigned to the child determines which column of the following table to read.

For each real number
$a$
we use two \emph{states}
$\StateC(a),\StateD(a)$.
The state at the root is
$\StateC(1)$.
In the row for the state
$\State$
of the parent,
take the column for the symbol
$\SymbolAt{i}$
of the child
$i$.
If the entry is
$(\Coeff,\NextState)$,
then at
$i$
we set the coefficient equal to
$\CoeffFunction_i(\SymbolMap)=\Coeff$
and take
$\NextState$
as the new state.
The last column lists the range
$\StateRange(\State)$
of sums of coefficients starting from each state.
\begin{equation}\label{eq:table}
\begin{array}{c|ccc|c}
 \State\ \backslash\ \SymbolAt{i}&0&1&2&\StateRange(\State)\\ \hline
 \StateC(a)&(0,\StateC(a/2))&(a/2,\StateC(-a/2))&(-a,\StateD(a/2))&[-\abs{a},\abs{a}]\\
 \StateD(a)&(0,\StateC(0))&(a,\StateC(-a))&(a,\StateC(-a))&a[0,2]
\end{array}
\end{equation}
Here for a real number
$a$
and an interval
$J$
we put
$aJ=\set{au\mid u\in J}$.
For example,
starting at
$\StateC(1)$
and reading
$1,2,0$
in this order,
we obtain the successive states
\[
 \StateC(1)\longrightarrow\StateC(-1/2)
 \longrightarrow\StateD(-1/4)\longrightarrow\StateC(0)
\]
and the coefficients
$1/2,1/2,0$.
After reaching
$\StateC(0)$
all subsequent coefficients vanish for every choice of the symbols.

To estimate the coefficients at depth
$r\ge1$,
put
\[
 \CoeffBound{r}=2^{-\floor{(r-1)/2}},\qquad
 \TailBound{r}=\sum_{h>r}\CoeffBound{h}.
\]
Define
$\TailBound{0}$
by the same sum.

\begin{lemma}\label{lem:coeff-bound}
Let the initial state be
$\StateC(1)$.
Then for every assignment of symbols,
each coefficient at depth
$r\ge1$
has absolute value at most
$\CoeffBound{r}$.
\end{lemma}
\begin{proof}
By Table~\eqref{eq:table},
one step from
$\StateC(a)$
halves the absolute value of the argument.
A step from
$\StateD(a)$
does not increase the absolute value and always leads to a state of type
$\StateC$.
Thus the absolute value decreases by a factor of at least two every two steps.
The coefficient at depth
$r$
is determined by the state after
$r-1$
steps and is bounded in absolute value by the absolute value of the argument of that state.
\end{proof}

We have
$\CoeffBound{2j+1}=\CoeffBound{2j+2}=2^{-j}$
for
$j\in\yoomega$.
To estimate the sum after the term at depth
$r$
we shall use
$\TailBound{r}\to0$.

Fix a real number
$a$
and let the initial state
$\State$
be
$\StateC(a)$
or
$\StateD(a)$.
Read the symbols along a branch.
Put
$\State_0=\State$.
At step
$j$,
where
$j\in\yoomega$,
write
$(c_j,\State_{j+1})$
for the entry we read.

\begin{lemma}\label{lem:table}
Starting at
$\State$,
we have the following properties.
\begin{enumerate}[states]
\item\label{item:state-one} In Table~\eqref{eq:table},
for every entry
$(\Coeff,\NextState)$
of row
$\State$
we have
$0\in\Coeff+\StateRange(\NextState)\subseteq\StateRange(\State)$.
\item\label{item:state-series} For every sequence of symbols,
each finite sum
$\sum_{j=0}^m c_j$
and the infinite sum
$\sum_{j\in\yoomega}c_j$
belong to
$\StateRange(\State)$.
\item\label{item:state-represent} For each
$y\in\StateRange(\State)$
there exists a sequence of symbols such that
$\sum_{j\in\yoomega}c_j=y$.
\end{enumerate}
\end{lemma}
\begin{proof}
From each entry of Table~\eqref{eq:table} we compute the corresponding interval
$\Coeff+\StateRange(\NextState)$
as follows.
\[
 \begin{array}{c|ccc}
 \State\ \backslash\ \text{symbol}&0&1&2\\ \hline
 \StateC(a)&a[-1/2,1/2]&a[0,1]&a[-1,0]\\
 \StateD(a)&\set{0}&a[0,2]&a[0,2]
 \end{array}
\]
Each interval contains zero and the union in each row is
$\StateRange(\State)$.
This proves \eqref{item:state-one}.

For the first
$j$
symbols put
\[
 \BaseSum{j}=\sum_{i<j}c_i,\qquad
 \MarkedInterval{j}=\BaseSum{j}+\StateRange(\State_j).
\]
We call
$\BaseSum{j}$
the \emph{base point} of
$\MarkedInterval{j}$.
By \eqref{item:state-one} we have
$\BaseSum{j},\BaseSum{j+1}\in\MarkedInterval{j+1}\subseteq\MarkedInterval{j}$.
In Figure~\ref{fig:state} the arrow for
$\StateC(a)$
starts at displacement
$-a$
from the base point and ends at displacement
$a$
from the same point.
The arrow for
$\StateD(a)$
starts at the base point and indicates a displacement of
$2a$.
All partial sums lie in the closed interval
$\MarkedInterval{0}$.
The bound on the absolute values of the coefficients halves every two steps,
so the series converges absolutely.
This proves \eqref{item:state-series}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.35cm,y=.63cm,>=stealth,font=\small]
\foreach \u/\v in {-1/{-1},-.5/{-1/2},0/0,.5/{1/2},1/1}{
 \draw[densely dotted,gray] (\u,.33)--(\u,-3.32);
 \node[above] at (\u,.36) {$\v$};}
\foreach \j/\v/\x in {0/{\StateC(1)}/0,1/{\StateC(-1/2)}/{1/2},2/{\StateD(-1/4)}/1,3/{\StateC(0)}/1}{
 \node[anchor=east] at (-1.18,-\j) {$\v$};
 \node[anchor=west] at (1.16,-\j) {$\BaseSum{\j}=\x$};}
\draw[->,thick] (-1,0)--(1,0);
\draw[->,thick] (1,-1)--(0,-1);
\draw[->,thick] (1,-2)--(.5,-2);
\draw[dashed] (0,0)--(.5,-1)--(1,-2)--(1,-3);
\foreach \x/\y in {0/0,.5/-1,1/-2,1/-3}{\fill (\x,\y) circle (2pt);}
\end{tikzpicture}
\caption{Starting from state
$\StateC(1)$,
we read the symbols
$1,2,0$
in order.
The arrows indicate the orientations of the intervals and the solid dots mark the successive base points.
The last interval is a singleton.}\label{fig:state}
\end{figure}

Finally,
take
$y\in\StateRange(\State)$.
Assume that we have chosen the first
$j$
symbols with
$y\in\MarkedInterval{j}$.
The three intervals in row
$\State_j$
have union
$\StateRange(\State_j)$.
Thus we can choose an entry with
$y-\BaseSum{j}\in c_j+\StateRange(\State_{j+1})$.
Appending its symbol yields
$y\in\MarkedInterval{j+1}$.
Repeat the procedure starting from
$\MarkedInterval{0}=\StateRange(\State)$.
Since the absolute value of the argument of the state at least halves every two steps,
we obtain
\[
 \abs{y-\BaseSum{j}}\le\diam\MarkedInterval{j}
 \le 2\abs{a}\,2^{-\floor{j/2}}\longrightarrow0.
\]
Thus
$\sum_{j\in\yoomega}c_j=y$,
which proves \eqref{item:state-represent}.
\end{proof}

We now multiply the coefficients by nonincreasing weights.
\begin{theorem}[{Summation by parts, Rudin \cite[Theorem~3.41]{Rudin}}]\label{cit:abel}
For two real sequences
$\set{c_j}_{j\in\Nzero}$
and
$\set{u_j}_{j\in\Nzero}$,
put
$\PartialSum{j}=\sum_{i=0}^j c_i$.
For every
$m\in\yoomega$
we have
\[
 \sum_{j=0}^m u_jc_j
 =\sum_{j<m}(u_j-u_{j+1})\PartialSum{j}+u_m\PartialSum{m}.
\]
\end{theorem}
\begin{lemma}\label{lem:weighted}
Let
$a$
be a real number and let
$u=\set{u_j}_{j\in\Nzero}$
be a real sequence.
Let the initial state
$\State$
be either
$\StateC(a)$
or
$\StateD(a)$.
For each symbol sequence
$\StateWord=(\StateDigit{j})_{j\in\Nzero}\in\ColumnSequence$,
put
$\State_0=\State$
and denote the entry in row
$\State_j$
and column
$\StateDigit{j}$
of Table~\eqref{eq:table} by
$(c_j(\StateWord),\State_{j+1})$.
If
\[
 0\le u_{j+1}\le u_j\qquad(j\in\yoomega),
\]
then the following hold.
\begin{enumerate}[weighted]
\item\label{item:weighted-bound} For every
$\StateWord\in\ColumnSequence$
the series
\[
 \WeightedValue{\State}{u}(\StateWord)=\sum_{j\in\yoomega}u_jc_j(\StateWord)
\]
converges absolutely and its sum belongs to
$u_0\StateRange(\State)$.
\item\label{item:weighted-max} There is a word of at most three symbols such that at every sequence
$\StateWord$
beginning with this word,
$\WeightedValue{\State}{u}$
attains its maximum on
$\ColumnSequence$.
\item\label{item:weighted-min} There is a word of at most three symbols such that at every sequence
$\StateWord$
beginning with this word,
$\WeightedValue{\State}{u}$
attains its minimum on
$\ColumnSequence$.
\end{enumerate}
\end{lemma}
\begin{proof}
We first prove \eqref{item:weighted-bound}.
Fix a sequence
$\StateWord$
and put
$c_j=c_j(\StateWord)$.
Every two steps the absolute value of the argument of the state decreases by a factor of at least two.
Hence
\[
 \sum_{j\in\yoomega}\abs{u_j c_j}
 \le 2u_0\abs{a}\sum_{k\in\yoomega}2^{-k}<\infty.
\]
Put
$\PartialSum{j}=\BaseSum{j+1}$,
$\PartialSum{\infty}=\sum_{j\in\yoomega}c_j$
and
$u_\infty=\lim_{j\to\infty}u_j$.
Letting
$m\to\infty$
in Theorem~\ref{cit:abel} and using
$u_m\PartialSum{m}\to u_\infty\PartialSum{\infty}$,
we obtain
\begin{equation}\label{eq:barycenter}
 \sum_{j\in\yoomega}u_jc_j
 =\sum_{j\in\yoomega}(u_j-u_{j+1})\PartialSum{j}
       +u_\infty\PartialSum{\infty}.
\end{equation}
The coefficients of the partial sums and the infinite sum on the right are nonnegative and sum to
$u_0$.
By Lemma~\ref{lem:table} all these sums belong to
$\StateRange(\State)$.
Thus the left-hand side belongs to
$u_0\StateRange(\State)$.

We prove \eqref{item:weighted-max} and \eqref{item:weighted-min}.
By \eqref{eq:barycenter} any symbol sequence simultaneously maximizing all the partial sums
$\PartialSum{j}$
also maximizes the weighted sum.
The same holds for minima.
For
$a\ge0$
we prescribe the following four words.
Reading Table~\eqref{eq:table} in turn,
we obtain the partial sums in the last two columns.
\[
 \begin{array}{c|c|c|cc}
 \State&\text{extreme}&\text{initial symbols}&\PartialSum{0}&\PartialSum{j}\ (j\ge1)\\ \hline
 \StateC(a)&\text{minimum}&2,0&-a&-a\\
 \StateC(a)&\text{maximum}&1,2,0&a/2&a\\
 \StateD(a)&\text{minimum}&0&0&0\\
 \StateD(a)&\text{maximum}&1,2,0&a&2a
 \end{array}
\]
In each row the state immediately after the last prescribed symbol is
$\StateC(0)$,
so all subsequent coefficients vanish.
The value of
$\PartialSum{0}$
is the least or the greatest of the three coefficients in the corresponding row of Table~\eqref{eq:table}.
For
$j\ge1$
the partial sum
$\PartialSum{j}$
equals the lower or upper endpoint of
$\StateRange(\State)$
and is therefore extremal by Lemma~\ref{lem:table}.
Thus the ordered pair consisting of the minimum and maximum of the weighted sum is
\[
 \begin{cases}
 (-au_0,\,a(u_0+u_1)/2)& \State=\StateC(a),\\
 (0,\,a(u_0+u_1))& \State=\StateD(a)
 \end{cases}.
\]
For
$a<0$
use the same sequence of symbols.
Each coefficient is then the corresponding coefficient for the initial state
$\abs{a}$
multiplied by
$-1$.
We therefore interchange the prescriptions for the maximum and minimum.
\end{proof}

\subsection{Weights along a branch and the definition of the metric}\label{subsec:weights}
Fix a branch
$\RepresentingBranch\in\TreePaths{\Tree}$.
At each depth
$r\ge1$
assign a real number
$\DepthNumber_r$
to the node
$\Head{\RepresentingBranch}{r}$
and zero to all other nodes.
We require
\[
 1=\DepthNumber_0\ge \DepthNumber_1\ge \DepthNumber_2\ge\cdots\ge0.
\]
Here
$\DepthNumber_0$
is the constant at the root.
We call
$\DepthNumber_r$
the \emph{weight} at depth
$r$
and record the values at the nonroot nodes by a function
$\NodeWeight\colon\TreeNodes\to[0,1]$.
Thus
$\NodeWeight(\Head{\RepresentingBranch}{r})=\DepthNumber_r$
for
$r\ge1$,
and
$\NodeWeight(i)=0$
at every node
$i$
off the branch.
Let
$\Weights$
be the set of all functions so obtained.
If
$\NodeWeight$
arises from a branch
$\RepresentingBranch$,
we call that branch a \emph{representing branch} of
$\NodeWeight$.
At each depth
$r\ge1$
at most one node has positive weight.
Hence
\[
 \DepthNumber_r=\max\set{\NodeWeight(i)\mid i\in\TreeNodes,\ \abs{i}=r}
\]
is independent of the representing branch.
For functions
$\NodeWeight,\OtherWeight$
we denote the respective weights at depth
$r$
by
$\DepthNumber_r,\OtherDepth_r$.

For example,
let
$\DepthNumber_1>0$
and
$\DepthNumber_2=0$.
Write the representing branch as
$\RepresentingBranch=(b_0,b_1,\ldots)$.
Every node of depth one has the form
$(b)$
with
$b\in\LetterSet$,
and
\[
 \NodeWeight((b))=\begin{cases}
 \DepthNumber_1 & (b=b_0),\\
 0   & (b\ne b_0)
 \end{cases}.
\]
Thus
$\NodeWeight$
determines the unique Cantor letter
$b=b_0$
for which
$\NodeWeight((b))>0$.
For
$r\ge2$
we have
$0\le \DepthNumber_r\le \DepthNumber_2=0$,
so every choice of
$b_1,b_2,\ldots$
yields the same function
$\NodeWeight$.

We can describe the weights by distributing a unit mass along a branch.
For each
$r\in\yoomega$
put
$p_r=\Head{\RepresentingBranch}{r}$.
In particular,
$p_0=\EmptySet$
is the root.
Let
$\NodeMass{r}$
be the mass retained at the node
$p_r$
and
$\NodeMass{\infty}$
the mass at the \emph{infinite end}
$\RepresentingBranch$
of the branch.
Define
\[
 \NodeMass{r}=\DepthNumber_r-\DepthNumber_{r+1},\qquad
 \NodeMass{\infty}=\lim_{r\to\infty}\DepthNumber_r.
\]
For
$0\le r<k$
we have
$\sum_{j=r}^{k-1}\NodeMass{j}=\DepthNumber_r-\DepthNumber_k$.
Letting
$k\to\infty$
and using
$\DepthNumber_0=1$,
we obtain
\[
 \sum_{j\in\yoomega}\NodeMass{j}+\NodeMass{\infty}=1,\qquad
 \DepthNumber_r=\sum_{j\ge r}\NodeMass{j}+\NodeMass{\infty}.
\]
Thus
$\DepthNumber_r$
is the mass reaching depth
$r$.
Conversely,
fix a branch
$\RepresentingBranch$
and assign nonnegative masses with sum one to its nodes and its infinite end.
For each
$r\in\yoomega$
place the weight
$\DepthNumber_r=\sum_{j\ge r}\NodeMass{j}+\NodeMass{\infty}$
at
$\Head{\RepresentingBranch}{r}$
and assign zero off the branch.
This defines an element of
$\Weights$.
If
$\DepthNumber_r=0$,
no mass reaches that depth or any greater depth.

Equip
$\Assignments$
with the product topology of copies of the discrete three-point space.
Denote the space of real-valued continuous functions on this compact space by
$\AssignmentFunctions$
and equip it with the supremum norm.
For each
$\NodeWeight\in\Weights$
choose a representing branch
$\RepresentingBranch$.
For
$\SymbolMap\in\Assignments$
put
\[
 \WeightSum{\NodeWeight}(\SymbolMap)=\sum_{r\ge1}\DepthNumber_r \CoeffFunction_{\Head{\RepresentingBranch}{r}}(\SymbolMap).
\]
Since the absolute value of the term of index
$r$
is at most
$\CoeffBound{r}$,
the series converges absolutely and the absolute value of its sum is at most
$\TailBound{0}$.
For
$\NodeWeight,\OtherWeight\in\Weights$
define
\[
 \WeightDist(\NodeWeight,\OtherWeight)=\sup_{\SymbolMap\in\Assignments}\abs{\WeightSum{\NodeWeight}(\SymbolMap)-\WeightSum{\OtherWeight}(\SymbolMap)}.
\]
We show below that the supremum is attained and that
$\WeightDist$
is a metric.

For each
$r\in\yoomega$
let
$\BaseSum{r}$
denote the sum of the coefficients along the path from the root to
$p_r$.
Let
$\BaseSum{\infty}$
be the limit of these sums.
At the root we have
$\BaseSum{0}=0$.
Taking
$u_j=\DepthNumber_{j+1}$
in \eqref{eq:barycenter},
we obtain
\[
 \WeightSum{\NodeWeight}(\SymbolMap)=
 \sum_{r\in\yoomega}\NodeMass{r}\BaseSum{r}+\NodeMass{\infty}\BaseSum{\infty}.
\]
Thus
$\WeightSum{\NodeWeight}(\SymbolMap)$
is the barycenter of the partial sums and the infinite sum with respect to the masses on the branch.

\begin{proposition}\label{lem:coordinate}
Let
$\NodeWeight\in\Weights$
and define
$\WeightSum{\NodeWeight}$
using a representing branch.
Then the following hold.
\begin{enumerate}[coordinates]
\item\label{item:value-cont} The values of
$\WeightSum{\NodeWeight}$
are independent of the choice of representing branch.
The function
$\WeightSum{\NodeWeight}$
is continuous on
$\Assignments$.
\item\label{item:coordinate-distance} The function
$\WeightDist$
is a metric on
$\Weights$.
For all
$\NodeWeight,\OtherWeight\in\Weights$,
$i\in\TreeNodes$
and integers
$r\ge1$
we have
\[
 \abs{\NodeWeight(i)-\OtherWeight(i)}\le 2^{\abs{i}}\WeightDist(\NodeWeight,\OtherWeight),\qquad
 \abs{\DepthNumber_r-\OtherDepth_r}\le 2^r\WeightDist(\NodeWeight,\OtherWeight).
\]
\end{enumerate}
\end{proposition}
\begin{proof}
We first show that the choice of representing branch does not affect
$\WeightSum{\NodeWeight}$.
If some node at depth
$r$
has positive weight,
this node
$i$
is unique and every representing branch passes through
$i$.
Hence the term of index
$r$
is always
$\NodeWeight(i)\CoeffFunction_i(\SymbolMap)$.
If no such node exists,
the term of index
$r$
vanishes for every representing branch.

To prove continuity of
$\WeightSum{\NodeWeight}$,
let
$\SymbolMap$
vary.
To compute the coefficient at
$i$
using Table~\eqref{eq:table} we read only the symbols along the path from the root to
$i$.
Thus the partial sum through depth
$r$
is constant once we fix the first
$r$
symbols along the representing branch.
It is therefore continuous in the product topology.
By Lemma~\ref{lem:coeff-bound} and
$0\le \DepthNumber_h\le1$
we have
\[
 \abs*{\WeightSum{\NodeWeight}(\SymbolMap)-
 \sum_{h=1}^{r}\DepthNumber_h\CoeffFunction_{\Head{\RepresentingBranch}{h}}(\SymbolMap)}
 \le\sum_{h>r}\CoeffBound{h}=\TailBound{r}
\]
for every
$\SymbolMap$.
The right-hand side tends to zero.
Thus
$\WeightSum{\NodeWeight}$
is a uniform limit of continuous functions and is continuous.
This proves \eqref{item:value-cont}.
Consequently
$\abs{\WeightSum{\NodeWeight}-\WeightSum{\OtherWeight}}$
is continuous on the compact space
$\Assignments$
and its maximum equals
$\WeightDist(\NodeWeight,\OtherWeight)$.

Finally,
assign to the node
$i$
the symbol
$1$
and to every other node the symbol
$0$.
The state immediately before
$i$
is
$\StateC(2^{1-\abs{i}})$,
so the coefficient at
$i$
is
$2^{-\abs{i}}$.
All other coefficients vanish.
Hence
\[
 2^{-\abs{i}}\abs{\NodeWeight(i)-\OtherWeight(i)}
 =\abs{\WeightSum{\NodeWeight}(\SymbolMap)-\WeightSum{\OtherWeight}(\SymbolMap)}
 \le\WeightDist(\NodeWeight,\OtherWeight).
\]
Thus
$\abs{\NodeWeight(i)-\OtherWeight(i)}\le 2^{\abs{i}}\WeightDist(\NodeWeight,\OtherWeight)$.
In particular,
if
$\WeightDist(\NodeWeight,\OtherWeight)=0$,
the weights agree at every node.
At each depth
$r\ge1$
we have
$\DepthNumber_r=\sup_{\abs{i}=r}\NodeWeight(i)$,
whence
$\abs{\DepthNumber_r-\OtherDepth_r}\le 2^r\WeightDist(\NodeWeight,\OtherWeight)$.
Symmetry and the triangle inequality follow from the corresponding properties of the supremum metric.
\end{proof}

\subsection{Comparing metrics by means of the weights at the nodes}\label{subsec:weight-coordinates}
For a set
$I$
let
$\NullSeq(I)$
consist of the functions
$a\colon I\to\R$
such that for every
$\varepsilon>0$
the set
$\set{i\in I\mid\abs{a(i)}\ge\varepsilon}$
is finite.
Equip the space
$\BoundedSeq(I)$
of bounded real-valued functions and its subspace
$\NullSeq(I)$
with the supremum metric
$\SupMetric(a,b)=\norm{a-b}_\infty$.
For
$\NodeWeight,\OtherWeight\in\Weights$
put
\[
 \WeightCode(\NodeWeight)(i)=2^{-\abs{i}}\NodeWeight(i)\quad(i\in\TreeNodes),\qquad
 \AuxWeightDist(\NodeWeight,\OtherWeight)=\SupMetric(\WeightCode(\NodeWeight),\WeightCode(\OtherWeight)).
\]

\begin{proposition}\label{prop:weight-code}
The map
$\WeightCode$
is an injection from
$\Weights$
into
$\NullSeq(\TreeNodes)$
with closed image in the supremum norm.
For all
$\NodeWeight,\OtherWeight\in\Weights$
we have
\begin{equation}\label{eq:weight-comparison}
 \AuxWeightDist(\NodeWeight,\OtherWeight)\le\WeightDist(\NodeWeight,\OtherWeight)
 \le 28\sqrt{\AuxWeightDist(\NodeWeight,\OtherWeight)}.
\end{equation}
The exponent
$1/2$
on the right is optimal.
Indeed,
if
$\alpha>1/2$,
then for every constant
$C>0$
there are two points
$\NodeWeight,\OtherWeight$
such that
$\WeightDist(\NodeWeight,\OtherWeight)>C\AuxWeightDist(\NodeWeight,\OtherWeight)^\alpha$.
\end{proposition}
\begin{proof}
At a node
$i$
of depth
$r$
we have
$0\le\WeightCode(\NodeWeight)(i)\le2^{-r}$,
and at most one node at each depth has positive weight.
Thus
$\WeightCode(\NodeWeight)\in\NullSeq(\TreeNodes)$.
Each coordinate determines
$\NodeWeight(i)$,
so
$\WeightCode$
is injective.

Let
$\WeightCoordinate\in\NullSeq(\TreeNodes)$.
For each
$i\in\TreeNodes$
put
$\NodeWeight(i)=2^{\abs{i}}\WeightCoordinate(i)$.
Then
$\WeightCoordinate\in\im{\WeightCode}(\Weights)$
if and only if the following three conditions hold.
\begin{itemize}
\item For every
$i\in\TreeNodes$
we have
$0\le\NodeWeight(i)\le1$.
\item For each
$i\in\TreeNodes$
and each child
$j$
of this node we have
$\NodeWeight(j)\le\NodeWeight(i)$.
\item If neither of the nodes
$i,j\in\TreeNodes$
is an initial segment of the other, then
$\NodeWeight(i)\NodeWeight(j)=0$.
\end{itemize}
Necessity follows from the definition of the weights.
Conversely,
the three conditions imply that the nodes of positive weight are linearly ordered by extension.
If there are infinitely many,
take their union as the representing branch.
If the set of such nodes is finite and nonempty,
extend its longest word to an arbitrary infinite sequence.
If there are none,
take any branch.
In each case the weights along this branch are nonincreasing starting from
$1$
at the root,
and all weights off the branch vanish.
Hence
$\NodeWeight\in\Weights$.
Continuity of the coordinate evaluations implies that each of the three conditions defines a closed subset of
$\NullSeq(\TreeNodes)$.
Thus the image is closed.

Put
$s=\AuxWeightDist(\NodeWeight,\OtherWeight)$.
The left inequality follows from Proposition~\ref{lem:coordinate}.
At each depth
$j$
at most two nodes satisfy
$\NodeWeight(i)\ne\OtherWeight(i)$
and the absolute difference at each is at most
$\min\set{1,2^j s}$.
Estimating the difference of the two sums for each assignment,
we obtain
\[
 \WeightDist(\NodeWeight,\OtherWeight)
 \le 2\sum_{j\ge1}\CoeffBound{j}\min\set{1,2^js}.
\]
If
$s>0$,
choose
$n\in\yoomega$
such that
$2^{-n-1}<s\le 2^{-n}$.
Since
$\CoeffBound{j}\le 2\cdot2^{-j/2}$,
we obtain
\[
 \WeightDist(\NodeWeight,\OtherWeight)
 \le 4\left(s\sum_{j=1}^n2^{j/2}+\sum_{j>n}2^{-j/2}\right)
 \le \frac{8\sqrt{2}}{\sqrt{2}-1}\sqrt{s}<28\sqrt{s}.
\]
If
$s=0$,
then
$\NodeWeight=\OtherWeight$.

Along a single branch let
$\NodeWeight$
have weight one through depth
$2m+1$
and let
$\OtherWeight$
have weight one through depth
$2m$.
Set all later weights equal to zero.
Then
$s=2^{-(2m+1)}$.
Repeating the pair of symbols
$2,1$
in this order
$m$
times leads by Table~\eqref{eq:table} to the state
$\StateC((-1/2)^m)$.
If the next symbol is
$2$,
the only terms at which the two sums differ have absolute difference
$2^{-m}=\CoeffBound{2m+1}$.
Thus
$\WeightDist(\NodeWeight,\OtherWeight)=2^{-m}=\sqrt{2s}$.
Letting
$m\to\infty$
proves optimality.
\end{proof}

\begin{proposition}\label{lem:complete}
The metric space
$\MetricSpace{\Weights}{\WeightDist}$
is complete.
\end{proposition}
\begin{proof}
First we verify that for every set
$I$
the space
$\NullSeq(I)$
is complete in the supremum norm.
Let
$a\in\cl_{\BoundedSeq(I)}(\NullSeq(I))$.
For
$\varepsilon>0$
choose
$b\in\NullSeq(I)$
such that
$\norm{a-b}_\infty<\varepsilon/2$.
Then
\[
 \set{i\in I\mid\abs{a(i)}\ge\varepsilon}
 \subseteq\set{i\in I\mid\abs{b(i)}>\varepsilon/2}.
\]
The right-hand side is finite,
so
$a\in\NullSeq(I)$.
Thus
$\NullSeq(I)$
is a closed subspace of the Banach space
$\BoundedSeq(I)$.

By Proposition~\ref{prop:weight-code} the map
\[
 \WeightCode\colon\MetricSpace{\Weights}{\AuxWeightDist}
 \longrightarrow\MetricSpace{\NullSeq(\TreeNodes)}{\SupMetric}
\]
is an isometric embedding with closed image.
Hence
$\MetricSpace{\Weights}{\AuxWeightDist}$
is complete.
By the left inequality in \eqref{eq:weight-comparison} every Cauchy sequence with respect to
$\WeightDist$
is Cauchy with respect to
$\AuxWeightDist$.
By the right inequality it converges to its limit in
$\AuxWeightDist$
also with respect to
$\WeightDist$.
\end{proof}

\subsection{Approximation at finite depth and attainment of the maximum}\label{subsec:finite-depth}
Fix a word of length
$n$
and set all weights beyond depth
$n$
equal to zero.
The possible distributions of mass form the simplex
\[
 \set{(\NodeMass{0},\ldots,\NodeMass{n})\in[0,1]^{n+1}\mid
          \NodeMass{0}+\cdots+\NodeMass{n}=1}.
\]
The simplices associated with two words intersect in the face corresponding to their longest common initial segment.

\begin{proposition}\label{prop:truncate}
Let
$n\in\yoomega$.
Let
$\CutWeight{n}\colon\Weights\to\Weights$
set all weights beyond depth
$n$
equal to zero.
Then for all
$\NodeWeight,\OtherWeight\in\Weights$
we have
\[
 \WeightDist(\CutWeight{n}\NodeWeight,\CutWeight{n}\OtherWeight)\le\WeightDist(\NodeWeight,\OtherWeight),\qquad
 \WeightDist(\CutWeight{n}\NodeWeight,\NodeWeight)\le\TailBound{n}.
\]
In particular,
if
$\TruncatedWeights$
denotes the union of the simplices corresponding to finite words,
the metric space
$\MetricSpace{\Weights}{\WeightDist}$
is the completion of the metric space
$\MetricSpace{\TruncatedWeights}{\WeightDist\restr(\TruncatedWeights\times \TruncatedWeights)}$.
\end{proposition}
\begin{proof}
In
$\SymbolMap$
replace every symbol beyond depth
$n$
by
$0$
and denote the resulting assignment by
$\TruncatedAssignment{n}$.
The coefficient of
$0$
is zero in every state,
so
\[
 \WeightSum{\CutWeight{n}\NodeWeight}(\SymbolMap)=\WeightSum{\NodeWeight}(\TruncatedAssignment{n}).
\]
Applying this identity to
$\NodeWeight$
and
$\OtherWeight$,
we obtain
\[
 \abs{\WeightSum{\CutWeight{n}\NodeWeight}(\SymbolMap)
       -\WeightSum{\CutWeight{n}\OtherWeight}(\SymbolMap)}
 \le\WeightDist(\NodeWeight,\OtherWeight).
\]
The maximum of the left-hand side over
$\SymbolMap$
equals
$\WeightDist(\CutWeight{n}\NodeWeight,\CutWeight{n}\OtherWeight)$.
Moreover,
$\CutWeight{n}\NodeWeight$
and
$\NodeWeight$
can differ only beyond depth
$n$.
Each weight is at most one and the sum of the absolute values of the remaining coefficients is at most
$\TailBound{n}$.
Hence
$\WeightDist(\CutWeight{n}\NodeWeight,\NodeWeight)\le\TailBound{n}$.
For every
$\NodeWeight\in\Weights$
we have
$\CutWeight{n}\NodeWeight\in \TruncatedWeights$
and,
since
$\TailBound{n}\to0$,
also
$\CutWeight{n}\NodeWeight\to \NodeWeight$.
Thus
$\TruncatedWeights$
is dense in
$\Weights$
and the conclusion follows from Proposition~\ref{lem:complete}.
\end{proof}

So far we have compared the two sums after assigning symbols to all nodes.
In the next lemma we prescribe symbols at only finitely many nodes so that every extension of the prescription maximizes the absolute difference of the sums.

\begin{lemma}\label{lem:extreme}
Let
$\NodeWeight,\OtherWeight\in \Weights$
have representing branches
$\RepresentingBranch,\OtherBranch$,
respectively.
Assume that either
$\RepresentingBranch\ne\OtherBranch$
or both weight sequences are eventually constant.
Then we can prescribe symbols at finitely many nodes and choose
$\eta\in\Signs$
so that every assignment
$\SymbolMap$
extending the prescription satisfies
\begin{equation}\label{eq:extreme}
 \eta\bigl(\WeightSum{\NodeWeight}(\SymbolMap)-\WeightSum{\OtherWeight}(\SymbolMap)\bigr)=\WeightDist(\NodeWeight,\OtherWeight).
\end{equation}
\end{lemma}
\begin{proof}
By the proof of Proposition~\ref{lem:coordinate} there is an assignment
$\AssignmentMax$
maximizing the absolute difference.
If
$\WeightSum{\NodeWeight}(\AssignmentMax)-\WeightSum{\OtherWeight}(\AssignmentMax)$
is nonnegative,
put
$\eta=1$.
Otherwise put
$\eta=-1$.
Then
$\AssignmentMax$
satisfies \eqref{eq:extreme}.
We fix
$\eta$
and show that prescribing finitely many symbols suffices to ensure \eqref{eq:extreme}.

First assume that the branches are distinct.
Let
$k$
be the length of their longest common initial segment.
At the common nodes of depths
$1$
through
$k$
retain the symbols of
$\AssignmentMax$.
If the first Cantor letters differ,
then
$k=0$
and we have prescribed no symbols so far.
This fixes the state immediately before the split.
For each assignment
$\SymbolMap$
extending this prescription put
\begin{align*}
 C&=\sum_{r=1}^{k}(\DepthNumber_r-\OtherDepth_r)
                \CoeffFunction_{\Head{\RepresentingBranch}{r}}(\AssignmentMax),\\
 R&=\sum_{r>k}\DepthNumber_r\CoeffFunction_{\Head{\RepresentingBranch}{r}}(\SymbolMap),\qquad
 S=\sum_{r>k}\OtherDepth_r\CoeffFunction_{\Head{\OtherBranch}{r}}(\SymbolMap).
\end{align*}
For
$1\le r\le k$
we have
$\Head{\RepresentingBranch}{r}=\Head{\OtherBranch}{r}$,
and the coefficient at this node is the same for
$\AssignmentMax$
and
$\SymbolMap$.
Thus the left-hand side of \eqref{eq:extreme} equals
$\eta C+\eta R-\eta S$.
The value of
$C$
is independent of
$\SymbolMap$,
and if
$k=0$,
then
$C=0$.
Beyond the split the branches have no common nodes.
We may therefore choose the symbols determining
$R$
independently of those determining
$S$.

If
$\eta=1$,
maximize
$R$
and minimize
$S$.
If
$\eta=-1$,
minimize
$R$
and maximize
$S$.
By Lemma~\ref{lem:weighted} applied to the weights
$\DepthNumber_{k+1},\DepthNumber_{k+2},\ldots$
on the representing branch of
$\NodeWeight$
and to
$\OtherDepth_{k+1},\OtherDepth_{k+2},\ldots$
on that of
$\OtherWeight$,
it suffices to prescribe at most three symbols on each branch after the split.
The left-hand side is then at least its value at
$\AssignmentMax$.
By the definition of
$\WeightDist(\NodeWeight,\OtherWeight)$
it cannot exceed that value.
Thus \eqref{eq:extreme} holds regardless of the remaining symbols.

Now assume that the branches coincide.
By hypothesis there are an index
$k$
and a real number
$b$
such that for
$r>k$
we have
$\DepthNumber_r-\OtherDepth_r=b$.
Retain the symbols through depth
$k$
from
$\AssignmentMax$.
The only undetermined part of the left-hand side is
\[
 \eta b\sum_{r>k}\CoeffFunction_{\Head{\RepresentingBranch}{r}}(\SymbolMap).
\]
If
$\eta b>0$,
maximize the sum of the coefficients.
If
$\eta b<0$,
minimize it.
In either case Lemma~\ref{lem:weighted} with all weights equal to one requires at most three symbols.
If
$b=0$,
we need no further symbols.
Again the left-hand side is at least its value at
$\AssignmentMax$
and hence equals the maximum.
\end{proof}
\section{An isometric embedding into the space of bounded real sequences}\label{sec:space}

We represent the metric
$\WeightDist$
of Section~\ref{sec:gaps} by the supremum metric on bounded real sequences.
We also arrange that the limit superior of the absolute coordinate differences equals the same distance.
This allows us to recover the distance between the original weights even after adding a null sequence to each image.

\subsection{A free ultrafilter and an array of symbols}\label{subsec:rows}
We call the coordinates of
$\BoundedSeq$
\emph{rows}.
To construct row
$j$
we choose an assignment
$\RowAssignment{j}$
of symbols to all nonroot nodes
$\TreeNodes$.
The entry in row
$j$
and column
$i$
of the resulting array is
$\RowEntry{j}{i}=\RowAssignment{j}(i)$.
Reading across a row,
we see the symbol at each node.
Reading down the column of a node
$i$,
we obtain a sequence of symbols.
Write
\[
 \NodeColumn{i}=(\RowEntry{j}{i})_{j\in\Nzero}\in\ColumnSpace,\qquad
 \ColumnSpace=\ColumnSequence.
\]
Equip
$\ColumnSpace$
with the product topology of copies of the discrete three-point space.

In a single row we will realize prescribed symbols at finitely many nodes together with prescribed signs for the correction term.
For the columns,
fix a parent
$p$
and a nonempty open set
$\ColumnOpen\subseteq\ColumnSpace$.
For each meager set
$\ColumnNull\subseteq\ColumnSpace$
we require that
$\yoconti$
distinct children
$i$
of
$p$
satisfy
$\NodeColumn{i}\in\ColumnOpen\setminus\ColumnNull$.
We count children,
allowing distinct children to have the same column.
To meet both requirements we group the rows into finite intervals and use a free ultrafilter on the set of interval indices.

Fix a \emph{free ultrafilter}
$\FreeFilter$
on
$\yoomega$
by extending the cofinite filter to a maximal proper filter by Zorn's lemma.
Every finite intersection of members of
$\FreeFilter$
belongs to
$\FreeFilter$
and is infinite.

We use the next lemma to choose symbols here and to prescribe signs for the correction term in Section~\ref{sec:selection}.
For indices of rows or intervals we use
$[a,b]$
and
$[a,b)$
to mean
$\set{j\in\yoomega\mid a\le j\le b}$
and
$\set{j\in\yoomega\mid a\le j<b}$,
respectively.
\begin{lemma}\label{lem:filter-open}
Let
$\MetricSpace{H}{d}$
be a nonempty complete metric space.
For each
$n\in\yoomega$
let
$E_n$
be an open subset of
$H$.
Consider the following condition.
\begin{enumerate}[filteropen]
\item\label{cond:filter-open} For each nonempty open set
$V\subseteq H$
there exists
$N\in\yoomega$
such that for every integer
$m\ge N$
we have
\[
 V\cap\bigcap_{n=N}^m E_n\ne\EmptySet.
\]
\end{enumerate}
If \eqref{cond:filter-open} holds,
then the intersection of the set
\[
 \FilterLimsup{E}=\set{x\in H\mid \set{n\in\yoomega\mid x\in E_n}\in\FreeFilter}
\]
with every nonempty open subset of
$H$
is nonmeager.
\end{lemma}
\begin{proof}
Fix a nonempty open set
$V\subseteq H$
and a meager set
$F\subseteq H$.
Choose a decreasing sequence
$\set{G_j}_{j\in\Nzero}$
of dense open sets such that
$\bigcap_jG_j\subseteq H\setminus F$.
Put
$V^0_0=V^1_0=V$.
We shrink the two open sets alternately.

Apply \eqref{cond:filter-open} to
$V^0_0$
to obtain a starting index
$N_0$.
At stage
$j$
choose
$i\in\BinaryAlphabet$
by
$i\equiv j\pmod{2}$.
We have already chosen a starting index
$N_j$
for
$V^i_j$.
First put
$V^{1-i}_{j+1}=V^{1-i}_j$
and choose a starting index
$N_{j+1}>N_j$
for this open set.
This is possible because increasing the starting index removes factors from the intersection in \eqref{cond:filter-open} and can only enlarge that intersection.
Next choose a nonempty open ball satisfying
\[
 \cl_H(V^i_{j+1})\subseteq V^i_j\cap G_j
          \cap\bigcap_{N_j\le n<N_{j+1}}E_n,\qquad
 \diam_d V^i_{j+1}<2^{-j}.
\]
Such a ball
$V^i_{j+1}$
exists because
$V^i_j\cap\bigcap_{N_j\le n<N_{j+1}}E_n$
is nonempty and open and therefore meets the dense open set
$G_j$.

Fix
$i\in\BinaryAlphabet$.
The closed sets
$\cl_H(V^i_j)$
decrease as
$j$
increases.
Whenever
$j\equiv i\pmod 2$
we have
$\diam_d\cl_H(V^i_{j+1})<2^{-j}$,
so their diameters tend to zero.
By completeness of
$\MetricSpace{H}{d}$
we have
\[
 \bigcap_{j\in\Nzero}\cl_H(V^i_j)=\set{x_i}
\]
for some
$x_i$.
Whenever
$j\equiv i\pmod 2$
we have
$x_i\in V^i_j\cap G_j$.
Since the sets
$G_j$
decrease,
$x_i\in V\cap\bigcap_{j\in\Nzero}G_j$.
Moreover,
\[
 \bigcup_{r\in\yoomega}[N_{2r+i},N_{2r+i+1})
       \subseteq\set{n\in\yoomega\mid x_i\in E_n}.
\]
The two sets on the left for
$i=0,1$
partition the cofinite set
$[N_0,\infty)\cap\yoomega$.
Hence one of them belongs to
$\FreeFilter$.
For this
$i$
we have
$x_i\in V\cap\FilterLimsup{E}$
and
$x_i\notin F$.
\end{proof}

Since
$\Card(\TreeNodes)=\yoconti$,
choose an injection
$\NodeEncoding\colon\TreeNodes\to\BinarySpace$.
We will read the first
$t$
digits of the binary sequence assigned to each node.
Partition the rows in order into nonempty finite intervals
$\RowBlock{0},\RowBlock{1},\ldots$.
To each
$j\in\RowBlock{t}$
associate two maps
\[
 \SymbolChoice{j}\colon\BinaryWords{t}\to\Alphabet,\qquad
 \SignMap{j}\colon\BinaryWords{t}\to\Signs.
\]
We use
$\SymbolChoice{j}$
to prescribe the symbols at the nodes and
$\SignMap{j}$
to prescribe signs for the correction term in Section~\ref{sec:selection}.
Take the length of each interval to be the number of possible pairs of maps.

\begin{lemma}\label{lem:rows}
Let
$\FreeFilter$
be a free ultrafilter on
$\yoomega$.
Let
$\set{\RowBlock{t}}_{t\in\Nzero}$
be a partition of the row indices into nonempty finite intervals.
If for each
$t\in\yoomega$
the map
\[
 \RowBlock{t}\to\Alphabet^{\BinaryWords{t}}\times\Signs^{\BinaryWords{t}},
 \qquad j\mapsto(\SymbolChoice{j},\SignMap{j})
\]
is bijective,
then we can choose a map
$\RowAssignment{j}\colon\TreeNodes\to\Alphabet$
for each row
$j$
so that the following conditions hold simultaneously.
\begin{enumerate}[rows]
\item\label{item:finite} \emph{\FiniteChoice}.
For every finite set
$\FiniteNodes\subseteq\TreeNodes$
there is
$A\in\FreeFilter$
such that for every
$t\in A$
and all maps
$\PartialAssignment\colon \FiniteNodes\to\Alphabet$
and
$\ChoiceSign\colon\BinaryWords{t}\to\Signs$
there exists
$j\in \RowBlock{t}$
with
$\RowAssignment{j}\restr \FiniteNodes=\PartialAssignment$
and
$\SignMap{j}=\ChoiceSign$.
\item\label{item:category} \emph{\ColumnCategory}.
For every
$p\in\Tree$,
every nonempty open set
$\ColumnOpen\subseteq\ColumnSpace$
and every meager set
$\ColumnNull\subseteq\ColumnSpace$
we have
\[
 \Card\bigl(\set{b\in\LetterSet\mid
   \NodeColumn{\AppendLetter{p}{b}}\in\ColumnOpen\setminus\ColumnNull}\bigr)=\yoconti.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
For each
$\alpha\in\ColumnSpace$
put
$d_{\ColumnSpace}(\alpha,\alpha)=0$.
For distinct
$\alpha,\beta\in\ColumnSpace$
put
\[
 n=\min\set{j\in\yoomega\mid\alpha_j\ne\beta_j},\qquad
 d_{\ColumnSpace}(\alpha,\beta)=2^{-n}.
\]
This metric induces the product topology and the metric space
$\MetricSpace{\ColumnSpace}{d_{\ColumnSpace}}$
is complete.

Fix a parent
$p$.
Consider all pairs consisting of a nonempty basic open set in
$\ColumnSpace$
and a meager
$F_\sigma$
set.
Since
$\ColumnSpace$
has a countable base,
it has at most
$\yoconti$
closed sets and at most
$\yoconti^{\CountableCard}=\yoconti$
countable unions of closed sets.
The node
$p$
has
$\yoconti$
children.
Since
$\yoconti\cdot\yoconti=\yoconti$,
we can assign to each child
$i$
a pair
$(\ColumnOpen_i,\ColumnNull_i)$
so that each pair occurs at
$\yoconti$
distinct children.
Do this for every parent.

For each
$i\in\TreeNodes$
put
\[
 \BlockOpen{t}(i)=\set{z\in\ColumnSpace\mid
     z_j=\SymbolChoice{j}(\Head{\NodeCode{i}}{t})\quad(j\in\RowBlock{t})}.
\]
This sequence of open sets satisfies \eqref{cond:filter-open}.
Indeed,
let
$V\subseteq\ColumnSpace$
be nonempty and open and choose a nonempty basic open set
$U$
contained in it.
Since
$U$
prescribes symbols in only finitely many rows,
we can choose
$N$
so that for every
$t\ge N$
the block
$\RowBlock{t}$
misses those rows.
For each
$m\ge N$
the prescriptions of
$U$
and of
$\BlockOpen{t}(i)$
for
$N\le t\le m$
concern pairwise disjoint sets of rows.
Thus
\[
 \EmptySet\ne U\cap\bigcap_{t=N}^m\BlockOpen{t}(i)
 \subseteq V\cap\bigcap_{t=N}^m\BlockOpen{t}(i).
\]
By Lemma~\ref{lem:filter-open} we can therefore choose column
$i$
to be a sequence
$\NodeColumn{i}\in \ColumnOpen_i\setminus \ColumnNull_i$
such that
\begin{equation}\label{eq:row}
 \FreeIndices{i}=\set{t\in\yoomega\mid \NodeColumn{i}\in \BlockOpen{t}(i)}\in\FreeFilter.
\end{equation}
Put
$\RowEntry{j}{i}=\ColumnEntry{i}{j}$.

We prove \eqref{item:finite}.
Fix a finite set
$\FiniteNodes\subseteq\TreeNodes$.
Since
$\NodeEncoding$
is injective,
for any distinct
$i,i_1\in\FiniteNodes$
there is a first digit at which
$\NodeCode{i}$
and
$\NodeCode{i_1}$
differ.
Choose
$t_0\in\yoomega$
greater than all these finitely many indices.
Then for every
$t\ge t_0$
the sequences
$\Head{\NodeCode{i}}{t}$,
$i\in \FiniteNodes$,
are pairwise distinct.
By \eqref{eq:row} we have
\[
 A=\set{t\in\yoomega\mid t\ge t_0}\cap\bigcap_{i\in \FiniteNodes}\FreeIndices{i}\in\FreeFilter.
\]
Fix
$t\in A$
and maps
$\PartialAssignment\colon\FiniteNodes\to\Alphabet$
and
$\ChoiceSign\colon\BinaryWords{t}\to\Signs$.
For each
$i\in\FiniteNodes$
put
$\ChoiceSymbol(\Head{\NodeCode{i}}{t})=\PartialAssignment(i)$
and assign arbitrary symbols to the remaining binary sequences of length
$t$.
By the assumed bijection there exists
$j\in\RowBlock{t}$
such that
$(\SymbolChoice{j},\SignMap{j})=(\ChoiceSymbol,\ChoiceSign)$.
Since
$t\in\FreeIndices{i}$,
we have
$\RowEntry{j}{i}=\ColumnEntry{i}{j}=\ChoiceSymbol(\Head{\NodeCode{i}}{t})=\PartialAssignment(i)$.
If
$\FiniteNodes=\EmptySet$,
it suffices to prescribe
$\ChoiceSign$.

To prove \eqref{item:category},
take a parent
$p\in\Tree$,
a nonempty open set
$\ColumnOpen\subseteq\ColumnSpace$
and a meager set
$\ColumnNull\subseteq\ColumnSpace$.
Inside
$\ColumnOpen$
choose a nonempty basic open set
$\ColumnOpen_0$.
Enlarge
$\ColumnNull$
to a meager
$F_\sigma$
set
$\ColumnNull_0$.
The pair
$(\ColumnOpen_0,\ColumnNull_0)$
was assigned to
$\yoconti$
children
$i$
of
$p$.
Each satisfies
\[
 \NodeColumn{i}\in\ColumnOpen_0\setminus\ColumnNull_0
             \subseteq\ColumnOpen\setminus\ColumnNull.
\]
\end{proof}

\subsection{Unique decomposition into a weight and a correction term}\label{subsec:embedding}
Let
$\NullSeq$
be the space of real null sequences.
Define a map
$\Embedding\colon \Weights\to\BoundedSeq$
and a subspace
$\Ambient\subseteq\BoundedSeq$
by
\[
 \Embedding(\NodeWeight)_j=\WeightSum{\NodeWeight}(\RowAssignment{j}),\qquad \Ambient=\im{\Embedding}(\Weights)+\NullSeq.
\]
Equip
$\BoundedSeq$
and its subspaces with the supremum metric
$\SupMetric$.
The quotient norm expresses a quantity invariant under addition of an element of
$\NullSeq$.

\begin{theorem}[{Quotient norm formula, Špakula--Zhang \cite[\S 2.1, p.~4]{SpakulaZhang}}]\label{cit:quotient}
Let
$\QuotientMap\colon\BoundedSeq\to\BoundedSeq/\NullSeq$
be the quotient map.
Then for every
$u\in\BoundedSeq$
we have
\[
 \norm{\QuotientMap u}=\inf_{w\in\NullSeq}\norm{u-w}_\infty
 =\limsup_{j\to\infty}\abs{u_j}.
\]
\end{theorem}
On the quotient
$\BoundedSeq/\NullSeq$
use the metric
$\QuotientDist(u,v)=\norm{u-v}$.
On
$\Weights\times\NullSeq$
use the metric
\[
 \DecompositionDist((\NodeWeight,w),(\OtherWeight,z))
 =\max\set{\WeightDist(\NodeWeight,\OtherWeight),\SupMetric(w,z)}.
\]

\begin{proposition}\label{prop:ambient}
The space
$\Ambient$
and the map
$\Embedding$
have the following properties.
\begin{enumerate}[ambient]
\item\label{item:ambient-unique} Each
$x\in\Ambient$
has a unique representation
$x=\Embedding(\NodeWeight)+w$
with
$\NodeWeight\in\Weights$
and
$w\in\NullSeq$.
We call
$\NodeWeight$
the \emph{weight} of
$x$
and
$w$
the \emph{correction term} of
$x$.
Write
$\WeightMap(x)=\NodeWeight$
and
$\Correction(x)=w$.
\item\label{item:ambient-embedding} For every
$x,y\in\Ambient$
we have
\begin{equation}\label{eq:limsup}
 \limsup_{j\to\infty}\abs{x_j-y_j}
 =\norm{\Embedding(\WeightMap(x))-\Embedding(\WeightMap(y))}_\infty=\WeightDist(\WeightMap(x),\WeightMap(y)).
\end{equation}
In particular,
$\Embedding\colon\MetricSpace{\Weights}{\WeightDist}\to\MetricSpace{\BoundedSeq}{\SupMetric}$
is an isometric embedding.
\item\label{item:ambient-lipschitz} The maps
$\WeightMap\colon\Ambient\to\Weights$
and
$\Correction\colon\Ambient\to\NullSeq$
are Lipschitz continuous.
For all
$x,y\in\Ambient$
we have
\begin{align*}
 \WeightDist(\WeightMap(x),\WeightMap(y))&\le\SupMetric(x,y),\\
 \norm{\Correction(x)-\Correction(y)}_\infty&\le2\SupMetric(x,y).
\end{align*}
\item\label{item:ambient-product} The map
\[
 \MetricSpace{\Ambient}{\SupMetric}\longrightarrow
 \MetricSpace{\Weights\times\NullSeq}{\DecompositionDist},
 \qquad x\longmapsto(\WeightMap(x),\Correction(x))
\]
is a homeomorphism.
\end{enumerate}
\end{proposition}
\begin{proof}
For every
$N\in\yoomega$
the set
$\set{\RowAssignment{j}\mid j\ge N}$
is dense in
$\Assignments$.
Indeed,
apply \eqref{item:finite} of Lemma~\ref{lem:rows} to the prescription on finitely many nodes defining a nonempty basic open set.
The resulting set
$A\in\FreeFilter$
is infinite.
Choose
$t\in A$
with
$\min\RowBlock{t}\ge N$.
Then
$\RowBlock{t}$
contains a row realizing the prescription.

Define
$\Sampling\colon \AssignmentFunctions\to\BoundedSeq$
by
$(\Sampling \TestFunction)_j=\TestFunction(\RowAssignment{j})$.
By this density and continuity of
$\TestFunction$
we have
\[
 \sup_{j\ge N}\abs{\TestFunction(\RowAssignment{j})}=\norm{\TestFunction}_\infty
 \qquad(N\in\yoomega).
\]
By Theorem~\ref{cit:quotient} it follows that
\[
 \norm{\QuotientMap\Sampling \TestFunction}
 =\limsup_{j\to\infty}\abs{\TestFunction(\RowAssignment{j})}
 =\norm{\TestFunction}_\infty=\norm{\Sampling \TestFunction}_\infty.
\]
Take
$\TestFunction=\WeightSum{\NodeWeight}-\WeightSum{\OtherWeight}$.
Since
$\Embedding(\NodeWeight)=\Sampling\WeightSum{\NodeWeight}$,
we obtain
\begin{align*}
 \WeightDist(\NodeWeight,\OtherWeight)
 &=\SupMetric(\Embedding(\NodeWeight),\Embedding(\OtherWeight))\\
 &=\QuotientDist(\QuotientMap\Embedding(\NodeWeight),\QuotientMap\Embedding(\OtherWeight)).
\end{align*}
Hence both
$\Embedding$
and
$\QuotientMap\circ\Embedding$
are isometric embeddings.

If
$x=\Embedding(\NodeWeight)+w$
with
$w\in\NullSeq$,
the identity
$\QuotientMap x=\QuotientMap\Embedding(\NodeWeight)$
uniquely determines
$\NodeWeight$
and hence also
$w=x-\Embedding(\NodeWeight)$.
This proves \eqref{item:ambient-unique}.
Applying Theorem~\ref{cit:quotient} to
$\norm{\QuotientMap(x-y)}=\WeightDist(\WeightMap(x),\WeightMap(y))$
proves \eqref{item:ambient-embedding}.
This norm is at most
$\SupMetric(x,y)$,
and
\[
 \norm{\Correction(x)-\Correction(y)}_\infty
 \le\SupMetric(x,y)+\WeightDist(\WeightMap(x),\WeightMap(y)).
\]
Thus \eqref{item:ambient-lipschitz} holds.
Conversely,
the triangle inequality and the fact that
$\Embedding$
preserves distances yield
\begin{align*}
 \SupMetric(\Embedding(\NodeWeight)+w,\Embedding(\OtherWeight)+z)
 &\le\WeightDist(\NodeWeight,\OtherWeight)+\SupMetric(w,z)\\
 &\le2\DecompositionDist((\NodeWeight,w),(\OtherWeight,z)).
\end{align*}
This proves continuity of the map in \eqref{item:ambient-product} and of its inverse.
\end{proof}

\begin{corollary}\label{cor:ambient-complete}
The space
$\MetricSpace{\Ambient}{\SupMetric}$
is a complete metric space of cardinality
$\yoconti$.
\end{corollary}
\begin{proof}
By Proposition~\ref{lem:complete} the image of the isometric embedding
$\QuotientMap\circ\Embedding$
is complete and hence closed.
Since the quotient map
$\QuotientMap$
is continuous,
the inverse image
$\Ambient=\inv{\QuotientMap}(\im{\QuotientMap\circ\Embedding}(\Weights))$
is closed in the complete metric space
$\MetricSpace{\BoundedSeq}{\SupMetric}$
and is therefore complete.
Since
$\NullSeq\subseteq\Ambient\subseteq\BoundedSeq$,
we have
$\Card(\Ambient)=\yoconti$.
\end{proof}

For
$x\in\Ambient$
denote the weight of
$\NodeWeight=\WeightMap(x)$
at depth
$r$
by
$\DepthNumber_r$
and put
$\DepthWeight{r}(x)=\DepthNumber_r$.
In particular,
$\DepthWeight{0}(x)=1$.
We call the weight
$\Height(x)$
at depth one the \emph{height} of
$x$.
Each
$\DepthWeight{r}$
is continuous by Proposition~\ref{lem:coordinate} and Proposition~\ref{prop:ambient}.
For
$\NodeWeight\in\Weights$
denote the set of points with weight
$\NodeWeight$
by
\[
 \WeightFiber{\NodeWeight}=\inv{\WeightMap}(\set{\NodeWeight})=\Embedding(\NodeWeight)+\NullSeq.
\]
To fix only the height,
for
$\SpacePart\subseteq\Ambient$
and
$s\in[0,1]$
we write
$\LevelSet{\SpacePart}{s}=\set{x\in \SpacePart\mid\Height(x)=s}$
and call this the \emph{level set} of
$\SpacePart$
at height
$s$.

\begin{proposition}\label{prop:height}
For every
$x\in\Ambient$
and
$\NodeWeight\in\Weights$
we have
\[
 \dist(x,\WeightFiber{\NodeWeight})=\WeightDist(\WeightMap(x),\NodeWeight),\qquad
 \Height(x)=\dist(x,\NullSeq)=\limsup_{j\to\infty}\abs{x_j}.
\]
\end{proposition}
\begin{proof}
By Theorem~\ref{cit:quotient} and Proposition~\ref{prop:ambient} we have
\[
 \dist(x,\WeightFiber{\NodeWeight})
 =\norm{\QuotientMap(x-\Embedding(\NodeWeight))}
 =\WeightDist(\WeightMap(x),\NodeWeight).
\]

To prove the height formula,
denote by
$\ZeroWeight$
the weight vanishing at every nonroot node.
Then
$\WeightFiber{\ZeroWeight}=\NullSeq$.
Taking
$\NodeWeight=\ZeroWeight$
in the distance formula just proved yields
\[
 \dist(x,\NullSeq)=\WeightDist(\WeightMap(x),\ZeroWeight).
\]
Put
$\OtherWeight=\WeightMap(x)$.
Then
$\OtherDepth_1=\Height(x)$.
By Lemma~\ref{lem:weighted} we have
$\abs{\WeightSum{\OtherWeight}(\SymbolMap)}\le \OtherDepth_1$,
and choosing
$2,0$
as the first two symbols on a representing branch yields
$\WeightSum{\OtherWeight}(\SymbolMap)=-\OtherDepth_1$.
The function
$\WeightSum{\ZeroWeight}$
vanishes identically and the isometric embedding
$\Embedding$
sends
$\ZeroWeight$
to the zero sequence.
Thus
$\norm{\Embedding(\OtherWeight)}_\infty=\WeightDist(\OtherWeight,\ZeroWeight)=\OtherDepth_1$.
By Theorem~\ref{cit:quotient} we obtain
\[
 \Height(x)=\dist(x,\NullSeq)=\norm{\QuotientMap x}=\limsup_{j\to\infty}\abs{x_j}.
\]
\end{proof}

\subsection{Counting nodes of positive weight}\label{subsec:node-count}
For
$\SpacePart\subseteq\Ambient$
and a positive integer
$r$
put
\[
 \ActiveNodes{r}{\SpacePart}
 =\set{i\in\LetterSet^r\mid \text{for some }x\in \SpacePart\ \WeightMap(x)(i)>0}.
\]
If the weights eventually vanish,
the choice of representing branch beyond that depth does not affect this set.

\begin{lemma}\label{lem:node-count}
Let
$Y$
be a topological space and let
$\TraceMap$
be a continuous map into
$\Ambient$.
Then for each positive integer
$r$
we have
\[
 \Card(\ActiveNodes{r}{\im{\TraceMap}(Y)})\le\dens Y.
\]
In particular,
for every
$\SpacePart\subseteq\Ambient$
we have
$\Card(\ActiveNodes{r}{\SpacePart})\le\dens \SpacePart$.
\end{lemma}
\begin{proof}
For each
$i\in\ActiveNodes{r}{\im{\TraceMap}(Y)}$
the set
\[
 \TraceOpen_i=\set{y\in Y\mid\WeightMap(\TraceMap(y))(i)>0}
\]
is nonempty and is open by \eqref{item:coordinate-distance} of Proposition~\ref{lem:coordinate} and \eqref{item:ambient-lipschitz} of Proposition~\ref{prop:ambient}.
Each point has positive weight at at most one node of depth
$r$,
so these open sets are pairwise disjoint.
Since every dense subset of
$Y$
meets them all,
the inequality follows.
For the last assertion use the inclusion
$\SpacePart\to\Ambient$.
\end{proof}
\section{Selecting a strongly rigid subspace}\label{sec:selection}
We select points in two stages. We first construct families of candidates and then use transfinite recursion to prevent equal distances.
\subsection{Choosing a point and a branch from a single binary sequence}\label{subsec:candidate}
A \emph{linear functional} is a linear map from a real vector space to
$\R$.
We use the following linear functionals on
$\BoundedSeq$.
\[
 x\longmapsto x_i,\qquad x\longmapsto x_i+x_j,\qquad
 x\longmapsto x_i-x_j\qquad(i,j\in\yoomega,\ i\ne j)
\]
Enumerate them as
$\set{\linForm{h}}_{h\in\Nzero}$.
Each
$\linForm{h}\colon\BoundedSeq\to\R$
is continuous since for all
$x,y\in\BoundedSeq$
we have
\[
 \abs{\linForm{h}(x)-\linForm{h}(y)}\le 2\norm{x-y}_\infty.
\]
On the subset
$\Ambient\subseteq\BoundedSeq$
we also denote the restriction
$\linForm{h}\restr\Ambient$
by
$\linForm{h}$.

For example,
if
$x_i-a_i=\pm(x_j-b_j)$
with
$i\ne j$,
then
$x_i\mp x_j=a_i\mp b_j$.
For previously chosen points
$a,b$,
we can therefore exclude both signs in the original equality by requiring that
$x_i-x_j$
differ from
$a_i-b_j$
and that
$x_i+x_j$
differ from
$a_i+b_j$
when we choose
$x$.

We use a single binary sequence
$u$
to specify a point
$\CandidateMap(u)$
and a representing branch
$\CandidateBranch(u)$
of its weight.
Initial segments of
$u$
determine the signs of the correction term.
By making each
$\linForm{h}\circ\CandidateMap$
injective,
we need to exclude at most one input
$u$
to avoid any prescribed value.

\begin{definition}\label{def:inputs}
For each
$u\in\BinarySpace$,
$t\in\yoomega$
and row
$j\in\RowBlock{t}$
put
\begin{equation}\label{eq:signs-row}
 \InputSign{u}{j}=\SignMap{j}(\Head{u}{t}).
\end{equation}
Consider a subspace
$\CandidateDomain$
of
$\BinarySpace$
homeomorphic to
$\BinarySpace$
and two continuous maps
\[
 \CandidateMap\colon \CandidateDomain\to\Ambient,\qquad
 \CandidateBranch\colon \CandidateDomain\to\TreePaths{\Tree}.
\]
Denote the family of all triples
$(\CandidateDomain,\CandidateMap,\CandidateBranch)$
satisfying the following four conditions by
$\CandidatePairs$.
\begin{enumerate}[inputs]
\item\label{item:input-point} For each
$u\in \CandidateDomain$
the branch
$\CandidateBranch(u)$
represents
$\WeightMap(\CandidateMap(u))$,
and at most one distinct irrational number occurs in the weight sequence.
\item\label{item:input-sign} \emph{\FixedInputs}.
There exists
$A\in\FreeFilter$
such that for every
$u\in \CandidateDomain$
and all
$t\in A$
and
$j\in\RowBlock{t}$
we have
\[
 \InputSign{u}{j}\Correction(\CandidateMap(u))_j>0.
\]
\item\label{item:input-count} \emph{\FewChoices}.
For every
$h\in\yoomega$
the map
$\linForm{h}\circ\CandidateMap\colon \CandidateDomain\to\R$
is injective.
\item\label{item:input-branch} \emph{\BranchChoice}.
Either
$\CandidateBranch$
is injective or it is constant with value a branch in
$\BranchClass$.
If
$\CandidateBranch$
is constant,
then for each
$u\in \CandidateDomain$
the weight sequence of
$\WeightMap(\CandidateMap(u))$
is eventually constant.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:count-trees}
We have
$\Card(\CandidatePairs)\le\yoconti$.
\end{lemma}
\begin{proof}
The set
$\CandidateDomain$
is compact and hence closed in
$\BinarySpace$.
Since
$\BinarySpace$
is second countable,
there are at most
$\yoconti$
choices of
$\CandidateDomain$.
For each
$\CandidateDomain$
fix a countable dense subset
$D$.
Since
$\Ambient$
and
$\TreePaths{\Tree}$
are Hausdorff,
the maps
$\CandidateMap,\CandidateBranch$
are determined by their restrictions to
$D$.
By Corollary~\ref{cor:ambient-complete} we have
$\Card(\Ambient)=\yoconti$,
and also
$\Card(\TreePaths{\Tree})=\yoconti$.
Hence the number of triples is at most
$\yoconti\cdot\yoconti^{\CountableCard}=\yoconti$.
\end{proof}

\begin{proposition}\label{lem:input-copy}
If
$(\CandidateDomain,\CandidateMap,\CandidateBranch)\in\CandidatePairs$,
then
$\CandidateMap$
is a homeomorphism onto its image.
\end{proposition}
\begin{proof}
By \eqref{item:input-count} the map
$\linForm{0}\circ\CandidateMap$
is injective,
so
$\CandidateMap$
is injective.
The conclusion follows since
$\CandidateDomain$
is compact and
$\Ambient$
is Hausdorff.
\end{proof}

\subsection{Simultaneous selection in a function space}\label{subsec:maps}
The next lemma allows us to choose the two maps specifying points and representing branches simultaneously.
In \eqref{item:input-sign} of Definition~\ref{def:inputs} the same set
$A$
of block indices must work for all inputs.
To achieve this we apply Lemma~\ref{lem:filter-open} to a space of continuous maps.

\begin{lemma}\label{lem:select-map}
Let
$\MetricSpace{\InputSpace}{d}$
be a nonempty complete metric space and let
\[
 \PointMap\colon \InputSpace\to\Ambient,\qquad
 \PathMap\colon \InputSpace\to\TreePaths{\Tree}
\]
be continuous maps.
Consider the following three conditions.
\begin{enumerate}[mapdata]
\item\label{item:map-branch} For each
$w\in \InputSpace$
the branch
$\PathMap(w)$
represents
$\WeightMap(\PointMap(w))$
and at most one distinct irrational number occurs in the weight sequence.
Moreover,
either
$\PathMap$
is nonconstant on every nonempty open set or it is constant with value a branch in
$\BranchClass$.
If
$\PathMap$
is constant,
then the weight sequence is eventually constant for each
$w\in \InputSpace$.
\item\label{item:map-form} For each
$h\in\yoomega$
the map
$\linForm{h}\circ\PointMap$
is nonconstant on every nonempty open subset of
$\InputSpace$.
\item\label{item:map-sign} For every nonempty open set
$\InputOpen\subseteq \InputSpace$
there is
$N\in\yoomega$
such that for each integer
$m\ge N$
and each
$\SignPattern\in\SignSpace{N}{m}$
we have
\[
 \PatternSign{j}\Correction(\PointMap(w))_j>0\qquad(N\le j\le m)
\]
for some
$w\in \InputOpen$.
\end{enumerate}
If \eqref{item:map-branch},
\eqref{item:map-form} and \eqref{item:map-sign} hold,
then there exists a continuous map
$\Selector\colon\BinarySpace\to \InputSpace$
such that
\[
 (\BinarySpace,\PointMap\circ \Selector,\PathMap\circ \Selector)\in\CandidatePairs.
\]
\end{lemma}
\begin{proof}
Equip the space
$\MapSpace=\MappingSpace{\BinarySpace}{\InputSpace}$
of continuous maps with the uniform metric
\[
 \MapMetric(\Selector_0,\Selector_1)
 =\max_{u\in\BinarySpace}d(\Selector_0(u),\Selector_1(u)).
\]
Since
$\BinarySpace$
is compact and
$\MetricSpace{\InputSpace}{d}$
is a nonempty complete metric space,
$\MetricSpace{\MapSpace}{\MapMetric}$
is also a nonempty complete metric space.

Take all the maps
$\linForm{h}\circ\PointMap$
for
$h\in\yoomega$.
If
$\PathMap$
is nonconstant,
include
$\PathMap$
as well.
Enumerate these maps as
$\TestMap_0,\TestMap_1,\ldots$.
By \eqref{item:map-branch} and \eqref{item:map-form} each
$\TestMap_i$
is continuous and nonconstant on every nonempty open set.
Thus for every
$i$
the inverse image of each singleton under
$\TestMap_i$
is closed and nowhere dense.

For
$t\in\yoomega$
let
$\SignedSelectors{t}$
consist of all
$\Selector\in\MapSpace$
satisfying the following two conditions.
\begin{enumerate}[finitechoice]
\item\label{item:block-sign} For each binary word
$s$
of length
$t$
and all
$u\in\BinaryBasic{s}$
and
$j\in\RowBlock{t}$
we have
\[
 \SignMap{j}(s)\,\Correction(\PointMap(\Selector(u)))_j>0.
\]
\item\label{item:block-split} Let
$0\le i\le t$.
For any two distinct binary words
$s,v$
of length
$t$
we have
\[
 \im{(\TestMap_i\circ\Selector)}(\BinaryBasic{s})
 \cap\im{(\TestMap_i\circ\Selector)}(\BinaryBasic{v})=\EmptySet.
\]
\end{enumerate}
Since
$\BinaryBasic{s}$
is compact,
the requirement that
$\im{\Selector}(\BinaryBasic{s})$
lie in a prescribed open subset of
$\InputSpace$
is open in
$\MapSpace$.
Condition \eqref{item:block-sign} is a finite intersection of such open conditions.
The two images in \eqref{item:block-split} are disjoint compact sets and hence have disjoint open neighborhoods.
Taking inverse images of these neighborhoods under
$\TestMap_i$
shows that \eqref{item:block-split} is also an open condition.
Thus
$\SignedSelectors{t}$
is open.

We verify \eqref{cond:filter-open} of Lemma~\ref{lem:filter-open}.
Fix
$\Selector_0\in\MapSpace$
and
$\varepsilon>0$.
By uniform continuity of
$\Selector_0$,
choose
$\ell$
such that every binary word
$s$
of length
$\ell$
satisfies
$\diam_d\im{\Selector_0}(\BinaryBasic{s})<\varepsilon/3$.
For each such
$s$
choose
$u_s\in\BinaryBasic{s}$
and put
\[
 \InputOpen_s=\yoopenball{\Selector_0(u_s)}{\varepsilon/3}{d}.
\]
Apply \eqref{item:map-sign} to
$\InputOpen_s$
and denote the resulting starting index by
$N_s$.
Choose
$t_0\ge\ell$
such that
$\min\RowBlock{t_0}\ge\max_{\abs{s}=\ell}N_s$.

Fix an integer
$b\ge t_0$.
For each binary word
$v$
of length
$b$
put
$s=\Head{v}{\ell}$.
Consider the inequalities for all
$t_0\le t\le b$
and
$j\in\RowBlock{t}$,
\[
 \SignMap{j}(\Head{v}{t})\Correction(\PointMap(w))_j>0.
\]
Let
$\SignChoices{v}$
consist of all
$w\in\InputOpen_s$
satisfying these inequalities.
Assign arbitrary signs to the rows from
$N_s$
up to but excluding
$\min\RowBlock{t_0}$.
Applying \eqref{item:map-sign} with
$m=\max\RowBlock{b}$
shows that
$\SignChoices{v}$
is nonempty.
All inequalities prescribing signs are strict,
so
$\SignChoices{v}$
is open.

We now separate the values of
$\TestMap_0,\ldots,\TestMap_b$
without changing the signs.
Consider the binary words of length
$b$
in turn and choose
$w_v\in\SignChoices{v}$.
For each previously selected
$w_u$
corresponding to a word
$u$
and each
$0\le i\le b$,
avoid the closed nowhere dense set
$\inv{\TestMap_i}(\set{\TestMap_i(w_u)})$.
The union of finitely many such sets cannot contain the nonempty open set
$\SignChoices{v}$.

On each
$\BinaryBasic{v}$
define
$\Selector$
to be the constant
$w_v$.
Then
$\Selector$
is continuous and
$\MapMetric(\Selector,\Selector_0)\le2\varepsilon/3$.
Let
$t_0\le t\le b$.
The definition of
$\SignChoices{v}$
ensures \eqref{item:block-sign}.
Extensions of two distinct words of length
$t$
to length
$b$
are distinct.
Thus the choice of
$w_v$
ensures \eqref{item:block-split} as well.
Consequently
\[
 \Selector\in\yoopenball{\Selector_0}{\varepsilon}{\MapMetric}
       \cap\bigcap_{t=t_0}^b\SignedSelectors{t},
\]
which proves \eqref{cond:filter-open}.

By Lemma~\ref{lem:filter-open} choose
$\Selector$
such that
$A=\set{t\in\yoomega\mid\Selector\in\SignedSelectors{t}}\in\FreeFilter$.
Since
$\FreeFilter$
is a free ultrafilter,
$A$
is infinite.
For distinct
$u,v\in\BinarySpace$
and any
$i\in\yoomega$
choose
$t\in A$
with
$t\ge i$
and
$\Head{u}{t}\ne\Head{v}{t}$.
By \eqref{item:block-split} we have
$\TestMap_i(\Selector(u))\ne\TestMap_i(\Selector(v))$.
Thus each
$\TestMap_i\circ\Selector$
is injective.

Put
$\CandidateMap=\PointMap\circ\Selector$
and
$\CandidateBranch=\PathMap\circ\Selector$.
Condition \eqref{item:input-point} follows from \eqref{item:map-branch},
and by \eqref{item:block-sign} the condition \eqref{item:input-sign} holds with the same
$A$
for all inputs.
Injectivity of each
$\TestMap_i\circ\Selector$
together with \eqref{item:map-branch} implies \eqref{item:input-count} and \eqref{item:input-branch}.
\end{proof}

\subsection{A coordinate difference above the limit superior}\label{subsec:peak}
We choose a row on which the correction terms increase a coordinate difference that already realizes the distance between the weights.
\begin{lemma}\label{lem:pair}
For
$i=0,1$
take
$(\RoundDomain{i},\RoundPoint{i},\RoundBranch{i})\in\CandidatePairs$
and
$u_i\in \RoundDomain{i}$.
Put
$x=\RoundPoint{0}(u_0)$
and
$y=\RoundPoint{1}(u_1)$
and assume that
$u_0\ne u_1$.
If
$\RoundBranch{0}(u_0)\ne\RoundBranch{1}(u_1)$
or both weight sequences are eventually constant,
then
\[
 \limsup_{j\to\infty}\abs{x_j-y_j}<\SupMetric(x,y)=\max_{i\in\yoomega}\abs{x_i-y_i}.
\]
\end{lemma}
\begin{proof}
For each
$i=0,1$
choose
$A_i\in\FreeFilter$
satisfying \eqref{item:input-sign}.
Put
$\NodeWeight=\WeightMap(x)$
and
$\OtherWeight=\WeightMap(y)$.
In either case Lemma~\ref{lem:extreme} yields a prescription at finitely many nodes and a sign
$\eta$
ensuring \eqref{eq:extreme}.
Denote the set of these nodes by
$\FiniteNodes$.
Apply \eqref{item:finite} of Lemma~\ref{lem:rows} to
$\FiniteNodes$
to obtain
$A\in\FreeFilter$.
Since
$A\cap A_0\cap A_1\in\FreeFilter$,
this intersection is infinite.
As
$u_0\ne u_1$,
we can choose
$t\in A\cap A_0\cap A_1$
with
$\Head{u_0}{t}\ne\Head{u_1}{t}$.
By \eqref{item:finite} the block
$\RowBlock{t}$
contains a row realizing both the prescription on
$\FiniteNodes$
and the equalities
\[
 \SignMap{j}(\Head{u_0}{t})=\eta,\qquad
 \SignMap{j}(\Head{u_1}{t})=-\eta.
\]
Denote this row by
$j$.
After multiplication of both coordinates by
$\eta$,
the correction terms move the coordinate of
$y$
to the left and that of
$x$
to the right (see Figure~\ref{fig:peak-gap}).
By \eqref{eq:signs-row},
\eqref{item:input-sign} and \eqref{eq:limsup} we have
\[
 \eta(x_j-y_j)=\WeightDist(\NodeWeight,\OtherWeight)+\eta \Correction(x)_j-\eta \Correction(y)_j
 > \WeightDist(\NodeWeight,\OtherWeight)=\limsup_{i\to\infty}\abs{x_i-y_i}.
\]
Hence
\[
 I=\set{i\in\yoomega\mid\abs{x_i-y_i}\ge\abs{x_j-y_j}}
\]
is a finite set containing
$j$.
For
$i\notin I$
we have
$\abs{x_i-y_i}<\abs{x_j-y_j}$,
so
$\SupMetric(x,y)=\max_{i\in I}\abs{x_i-y_i}$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
 \draw[->] (-.55,0)--(10.35,0);
 \draw[very thick] (2.62,0)--(7.18,0);
 \foreach \x in {0,2.62,7.18,9.8} \fill (\x,0) circle (1.75pt);
 \node[below=2pt] at (0,0) {$\eta y_j$};
 \node[below=2pt] at (2.62,0) {$\eta\Embedding(\OtherWeight)_j$};
 \node[below=2pt] at (7.18,0) {$\eta\Embedding(\NodeWeight)_j$};
 \node[below=2pt] at (9.8,0) {$\eta x_j$};
 \draw[thick,->] (2.62,.28)--(0,.28) node[midway,above] {$\eta\Correction(y)_j$};
 \draw[thick,->] (7.18,.28)--(9.8,.28) node[midway,above] {$\eta\Correction(x)_j$};
 \node at (4.9,.51) {$\WeightDist(\NodeWeight,\OtherWeight)$};
 \draw[<->] (0,-.86)--(9.8,-.86) node[midway,fill=white] {$\abs{x_j-y_j}$};
\end{tikzpicture}
\caption{The thick segment joining the two uncorrected values has length
$\limsup_{i\to\infty}\abs{x_i-y_i}$.
The absolute difference after correction is this length plus the lengths of both arrows.
If
$\NodeWeight=\OtherWeight$,
the endpoints of the thick segment coincide.}\label{fig:peak-gap}
\end{figure}

\subsection{Transfinite selection of points}\label{subsec:choose}
For each triple
$(\CandidateDomain,\CandidateMap,\CandidateBranch)\in\CandidatePairs$
we select from
$\im{\CandidateMap}(\CandidateDomain)$
a set of
$\yoconti$
points.
At each stage we use rational linear combinations of coordinates of previously chosen points to prevent repetitions among the distances from the new point to previously chosen points.
\begin{theorem}\label{thm:choose}
There exists a subspace
$\MetricSpace{\ChosenSpace}{\SupMetric\restr(\ChosenSpace\times \ChosenSpace)}$
of
$\MetricSpace{\Ambient}{\SupMetric}$
that is strongly rigid and has the following properties.
\begin{enumerate}[selection]
\item\label{item:irrational} \emph{\IrrationalWeight}.
For each
$x\in \ChosenSpace$
at most one distinct irrational number occurs among the weights of
$\WeightMap(x)$.
\item\label{item:meet-pairs} \emph{\MeetingPairs}.
For every
$(\CandidateDomain,\CandidateMap,\CandidateBranch)\in\CandidatePairs$
we have
$\Card(\ChosenSpace\cap\im{\CandidateMap}(\CandidateDomain))=\yoconti$.
\item\label{item:gaps} \emph{\DistinctGaps}.
The map
\[
 \PointPairs{\ChosenSpace}\times\yoomega\to(0,\infty),\qquad
 (\set{x,y},j)\mapsto\abs{x_j-y_j}
\]
is injective.
\item\label{item:peak} \emph{\PeakGap}.
For every pair of distinct points
$x,y\in \ChosenSpace$
we have
\[
 \limsup_{j\to\infty}\abs{x_j-y_j}<\SupMetric(x,y)
       =\abs{x_{\RowsMaximum(x,y)}-y_{\RowsMaximum(x,y)}}
\]
for a unique row
$\RowsMaximum(x,y)$.
\end{enumerate}
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:count-trees} we can take some
$\RoundIndices\subseteq\yoconti$
and enumerate
\[
 \CandidatePairs\times\yoconti
 =\set{((\RoundDomain{\RoundIndex},\RoundPoint{\RoundIndex},\RoundBranch{\RoundIndex}),\alpha_{\RoundIndex})
                  \mid\RoundIndex\in\RoundIndices}
\]
without repetitions.
Each triple occurs
$\yoconti$
times.
In the order of
$\RoundIndices$
we use transfinite recursion to choose from each
$\RoundDomain{\RoundIndex}$
one input
$\SelectedInput{\RoundIndex}$.
With each input we record
\[
 \SelectedPoint{\RoundIndex}=\RoundPoint{\RoundIndex}(\SelectedInput{\RoundIndex}),\qquad
 \SelectedPath{\RoundIndex}=\RoundBranch{\RoundIndex}(\SelectedInput{\RoundIndex}).
\]
At stage
$\RoundIndex$
the set of previously chosen points is
$\EarlierPoints{\RoundIndex}=\set{\SelectedPoint{\OtherRound}\mid\OtherRound\in\RoundIndices,\ \OtherRound<\RoundIndex}$.
We have
$\Card(\EarlierPoints{\RoundIndex})\le\Card(\RoundIndex)<\yoconti$.
First restrict the possible inputs
$u\in \RoundDomain{\RoundIndex}$
according to \eqref{item:input-branch} as follows.
\begin{itemize}
\item If
$\RoundBranch{\RoundIndex}$
is constant,
retain every input
$u$.
The constant value of the branch map belongs to
$\BranchClass$.
\item If
$\RoundBranch{\RoundIndex}$
is injective,
require
\[
 \RoundBranch{\RoundIndex}(u)\notin\BranchClass
 \cup\set{\SelectedPath{\OtherRound}\mid\OtherRound\in\RoundIndices,\ \OtherRound<\RoundIndex}
\]
for the inputs
$u$
we retain.
Thus we exclude branches in
$\BranchClass$
and all previously recorded branches.
\end{itemize}
In the injective case
$\RoundBranch{\RoundIndex}$
is a continuous injection from a copy
$\RoundDomain{\RoundIndex}$
of Cantor space into
$\TreePaths{\Tree}$.
Its image is therefore a copy of Cantor space.
By Lemma~\ref{lem:branch-split} this image contains
$\yoconti$
branches outside
$\BranchClass$.
Fewer than
$\yoconti$
branches have been recorded.
Since
$\RoundBranch{\RoundIndex}$
is injective,
we again retain
$\yoconti$
inputs
$u$.

Denote the rational linear span of all coordinates of previously chosen points by
\[
 \OldSpan{\EarlierPoints{\RoundIndex}}=\RationalSpan\set{y_j\mid y\in \EarlierPoints{\RoundIndex},\ j\in\yoomega}.
\]
Define two sets of excluded inputs by
\[
 \begin{aligned}
 \UsedInputs{\RoundIndex}&=\set{\SelectedInput{\OtherRound}\mid \OtherRound\in\RoundIndices,\ \OtherRound<\RoundIndex},\\
 \BlockedInputs{\RoundIndex}&=\bigcup_{h\in\yoomega}\set{u\in \RoundDomain{\RoundIndex}\mid\linForm{h}(\RoundPoint{\RoundIndex}(u))\in\OldSpan{\EarlierPoints{\RoundIndex}}}
 \end{aligned}.
\]
The first set consists of the inputs already used.
The second consists of the inputs for which at least one linear functional takes a value in this span.
Since each rational linear combination is a finite sum, we have
\[
 \Card(\OldSpan{\EarlierPoints{\RoundIndex}})\le\max\set{\CountableCard,\Card(\RoundIndex)}.
\]
By \eqref{item:input-count},
for each
$h$
and each
$c\in\OldSpan{\EarlierPoints{\RoundIndex}}$
at most one input satisfies
$\linForm{h}(\RoundPoint{\RoundIndex}(u))=c$.
Hence
\[
 \Card(\UsedInputs{\RoundIndex}\cup\BlockedInputs{\RoundIndex})
 \le\max\set{\CountableCard,\Card(\RoundIndex)}<\yoconti.
\]
From the
$\yoconti$
retained inputs choose one outside
$\UsedInputs{\RoundIndex}\cup\BlockedInputs{\RoundIndex}$
and denote it by
$\SelectedInput{\RoundIndex}$.
Put
$x=\SelectedPoint{\RoundIndex}$.
For every
$h$
we have
$\linForm{h}(x)\notin\OldSpan{\EarlierPoints{\RoundIndex}}$.
In particular,
$x$
differs from every earlier point in every coordinate.

Let
$\ChosenSpace$
consist of all the points selected in this way.
Each is distinct from all its predecessors,
so we have selected
$\yoconti$
points from each image.
This proves \eqref{item:meet-pairs}.
Condition \eqref{item:irrational} follows from Definition~\ref{def:inputs}.

We prove injectivity in \eqref{item:gaps}.
Take
$u,v\in\PointPairs{\ChosenSpace}$
and
$i,j\in\yoomega$
and assume that the map in \eqref{item:gaps} takes the same value at
$(u,i)$
and
$(v,j)$.
Among the points of
$u\cup v$
let
$x$
be the last chosen and let
$\RoundIndex$
be its stage.
The set of points chosen before this stage is
$\EarlierPoints{\RoundIndex}$.
Interchanging
$(u,i)$
and
$(v,j)$
if necessary,
write
$u=\set{x,a}$.
If
$x\notin v$,
write
$v=\set{b,c}$.
Then
$a,b,c\in\EarlierPoints{\RoundIndex}$
and
\[
 x_i=a_i\pm(b_j-c_j)\in\OldSpan{\EarlierPoints{\RoundIndex}},
\]
contrary to the choice of
$x$.
Thus we may write
$v=\set{x,b}$
and obtain
\[
 x_i-a_i=\pm(x_j-b_j).
\]
Here we allow
$a=b$.
If
$i\ne j$,
then
$x_i\mp x_j\in\OldSpan{\EarlierPoints{\RoundIndex}}$.
If
$i=j$
and the sign is negative,
then
$2x_i=a_i+b_i$.
Both contradict the choice of
$x$.
Only the positive sign in the same row remains,
so
$a_i=b_i$.
Previously chosen points differ in every coordinate,
whence
$a=b$.

Finally,
let
$\OtherRound<\RoundIndex$
and assume that
$\SelectedPath{\OtherRound}=\SelectedPath{\RoundIndex}$.
At stage
$\RoundIndex$
we could select an earlier branch only if
$\RoundBranch{\RoundIndex}$
was constant.
Thus the common branch belongs to
$\BranchClass$.
Since in the injective case we selected a branch outside
$\BranchClass$,
the map
$\RoundBranch{\OtherRound}$
must also have been constant.
Thus both weight sequences are eventually constant.

The inputs
$\SelectedInput{\OtherRound},\SelectedInput{\RoundIndex}$
are distinct.
Hence Lemma~\ref{lem:pair} applies whether or not the recorded branches coincide.
For any two distinct points their distance therefore exceeds the limit superior and is attained in some row.
By \eqref{item:gaps} the distance determines both this row and the pair of points uniquely.
This proves \eqref{item:peak} and strong rigidity.
\end{proof}

\begin{corollary}\label{cor:local-row}
In the space
$\ChosenSpace$
of Theorem~\ref{thm:choose} fix distinct points
$x,y$.
There exists
$\varepsilon>0$
such that if we put
\[
 \PairNeighborhood{x}=\ChosenSpace\cap\yoopenball{x}{\varepsilon}{\SupMetric},\qquad
 \PairNeighborhood{y}=\ChosenSpace\cap\yoopenball{y}{\varepsilon}{\SupMetric},
\]
then the following hold.
\begin{enumerate}[localrow]
\item\label{item:locally-fixed-row} For all
$a\in \PairNeighborhood{x}$
and
$b\in \PairNeighborhood{y}$
we have
$a\ne b$
and
$\RowsMaximum(a,b)=\RowsMaximum(x,y)$.
\item\label{item:four-distances} For all
$a,c\in \PairNeighborhood{x}$
and
$b,d\in \PairNeighborhood{y}$
we have
\[
 \SupMetric(a,b)+\SupMetric(c,d)=\SupMetric(a,d)+\SupMetric(c,b).
\]
\end{enumerate}
\end{corollary}
\begin{proof}
Put
$i=\RowsMaximum(x,y)$.
By \eqref{item:peak} we have
\[
 \limsup_{j\to\infty}\abs{x_j-y_j}<M<\SupMetric(x,y)
\]
for some real number
$M$.
Only finitely many rows satisfy
$\abs{x_j-y_j}>M$,
and among them only row
$i$
attains the maximum.
Thus
\[
 \delta=\SupMetric(x,y)-\sup_{j\ne i}\abs{x_j-y_j}>0.
\]
Put
$\varepsilon=\delta/4$.
If
$a\in\PairNeighborhood{x}$
and
$b\in\PairNeighborhood{y}$,
then for every
$j\in\yoomega$
we have
\[
 \bigl|\abs{a_j-b_j}-\abs{x_j-y_j}\bigr|
 \le\abs{a_j-x_j}+\abs{b_j-y_j}<\delta/2.
\]
Hence
$\abs{a_i-b_i}>\SupMetric(x,y)-\delta/2>0$,
whereas for
$j\ne i$
we have
$\abs{a_j-b_j}<\SupMetric(x,y)-\delta/2$.
This proves \eqref{item:locally-fixed-row}.

Moreover,
since
$\abs{(a_i-b_i)-(x_i-y_i)}<\delta/2$,
the difference
$a_i-b_i$
has the same sign as
$x_i-y_i$.
Thus the four distances in \eqref{item:four-distances} are absolute values of differences of the same sign in row
$i$.
Adding the coordinates in row
$i$
on both sides proves the identity.
\end{proof}

\begin{corollary}\label{cor:select-image}
Let
$\ChosenSpace$
be the space in Theorem~\ref{thm:choose}.
If
$\MetricSpace{\InputSpace}{d}$
and two continuous maps
$\PointMap,\PathMap$
satisfy the hypotheses of Lemma~\ref{lem:select-map},
then
\[
 \Card(\ChosenSpace\cap\im{\PointMap}(\InputSpace))=\yoconti.
\]
\end{corollary}
\begin{proof}
Take
$\Selector$
as in Lemma~\ref{lem:select-map}.
By \eqref{item:meet-pairs} of Theorem~\ref{thm:choose} and by Corollary~\ref{cor:ambient-complete} we have
\[
 \yoconti=\Card(\ChosenSpace\cap\im{(\PointMap\circ \Selector)}(\BinarySpace))
 \le\Card(\ChosenSpace\cap\im{\PointMap}(\InputSpace))\le\Card(\Ambient)=\yoconti.
\]
\end{proof}

\subsection{Restricting maps of two variables to a graph}\label{subsec:graphs}
By allowing a subspace
$\CandidateDomain$
of
$\BinarySpace$
in Definition~\ref{def:inputs} we can also apply Theorem~\ref{thm:choose} when we first fix the input prescribing the signs and then select a point using a second variable.

\begin{corollary}\label{cor:vertical}
Let
$\ChosenSpace$
be the space of Theorem~\ref{thm:choose}.
For continuous maps
$\TwoPointMap\colon\BinarySquare\to\Ambient$
and
$\TwoPathMap\colon\BinarySquare\to\TreePaths{\Tree}$
put
$\VerticalPoint{u}(v)=\TwoPointMap(u,v)$
and
$\VerticalBranch{u}(v)=\TwoPathMap(u,v)$.
Consider the following conditions.
\begin{enumerate}[vertical]
\item\label{item:graph-point} For every
$u\in\BinarySpace$
the triple
$(\BinarySpace,\VerticalPoint{u},\VerticalBranch{u})$
satisfies \eqref{item:input-point} and \eqref{item:input-branch}.
\item\label{item:graph-sign} For some
$A\in\FreeFilter$
and for all
$u,v\in\BinarySpace$,
$t\in A$
and
$j\in\RowBlock{t}$
we have
$\InputSign{u}{j}\Correction(\TwoPointMap(u,v))_j>0$.
\item\label{item:graph-count} For each
$u\in\BinarySpace$
and
$h\in\yoomega$
every fiber of
$\linForm{h}\circ \VerticalPoint{u}$
is finite.
\end{enumerate}
If \eqref{item:graph-point},
\eqref{item:graph-sign} and \eqref{item:graph-count} hold,
then
$\Card(\ChosenSpace\cap\im{\TwoPointMap}(\BinarySquare))=\yoconti$.
\end{corollary}
\begin{proof}
If
$\TwoPathMap$
is constant on a nonempty open set,
take there a nonempty product
$\InputSpace$
of basic clopen sets.
The second factor of
$\InputSpace$
contains at least two points.
Thus for each
$u$
in the first factor of
$\InputSpace$,
condition \eqref{item:graph-point} implies that
$\VerticalBranch{u}$
is constant with value in
$\BranchClass$
and that the weight sequence of
$\WeightMap(\VerticalPoint{u}(v))$
is eventually constant.
If
$\TwoPathMap$
is nonconstant on every nonempty open set,
put
$\InputSpace=\BinarySquare$.

Let
$\FirstProjection\colon\InputSpace\to\BinarySpace$
be the first projection.
Then
$\FirstProjection$
is nonconstant on every nonempty open subset of
$\InputSpace$.
For each
$h\in\yoomega$
the same holds for
$\linForm{h}\circ\TwoPointMap$.
Indeed,
inside a nonempty open set take a nonempty product of basic clopen sets and fix
$u$
in the first factor.
The second factor is infinite,
so by \eqref{item:graph-count} the map
$\linForm{h}\circ\VerticalPoint{u}$
is nonconstant on that factor.

List
$\FirstProjection$
and
$\linForm{h}\circ\TwoPointMap$
for
$h\in\yoomega$.
Include
$\TwoPathMap\restr\InputSpace$
precisely when this restriction is nonconstant.
Denote the resulting sequence of maps by
$\TestMap_0,\TestMap_1,\ldots$.

Equip
$\InputSpace$
with a compatible complete metric and,
as in the proof of Lemma~\ref{lem:select-map},
equip
$\MapSpace=\MappingSpace{\BinarySpace}{\InputSpace}$
with the uniform metric
$\MapMetric$.
Then
$\MapSpace$
is complete.
For each
$t\in\yoomega$
let
$\SeparatingSelectors{t}$
consist of the elements of
$\MapSpace$
satisfying \eqref{item:block-split}.
We can omit \eqref{item:block-sign} here since only the first variable determines the signs and we can use \eqref{item:graph-sign} directly.

The set
$\SeparatingSelectors{t}$
is open and dense in
$\MapSpace$.
For openness separate two disjoint compact sets by open sets as in the proof of Lemma~\ref{lem:select-map}.
To prove density,
approximate any continuous map uniformly to arbitrary accuracy by a map that,
for some length
$b\ge t$
and each binary word
$v$
of that length,
is constant on
$\BinaryBasic{v}$.
Choose the constant values successively in arbitrarily small open neighborhoods of the original values.
For each previously chosen value
$w$
and each
$i\le t$
avoid the set
\[
 \inv{\TestMap_i}(\set{\TestMap_i(w)}).
\]
This set is closed and has empty interior because
$\TestMap_i$
is nonconstant on every nonempty open set.
At each stage only finitely many closed nowhere dense sets have to be avoided,
so the choice is possible.

By the Baire category theorem (Theorem~\ref{cit:baire}) we may choose
\[
 \GraphMap\in\bigcap_{t\in\yoomega}\SeparatingSelectors{t}.
\]
For any
$i$
and distinct
$v,w\in\BinarySpace$
choose
$t\ge i$
with
$\Head{v}{t}\ne\Head{w}{t}$.
By \eqref{item:block-split} the map
$\TestMap_i\circ\GraphMap$
takes distinct values at
$v,w$.

In particular,
$\FirstProjection\circ\GraphMap$
is injective.
Denote its image by
\[
 \GraphDomain=\im{(\FirstProjection\circ\GraphMap)}(\BinarySpace).
\]
The domain
$\BinarySpace$
is compact and
$\GraphDomain$
is Hausdorff.
Hence the continuous bijection
$\FirstProjection\circ\GraphMap\colon\BinarySpace\to\GraphDomain$
is a homeomorphism.
We can thus define a continuous map
$\GraphFunction\colon\GraphDomain\to\BinarySpace$
by
\[
 \bigl(\GraphMap\circ\InverseMap{(\FirstProjection\circ\GraphMap)}\bigr)(u)
 =(u,\GraphFunction(u))\qquad(u\in\GraphDomain).
\]
For
$u\in\GraphDomain$
put
\[
 \CandidateMap(u)=\TwoPointMap(u,\GraphFunction(u)),\qquad
 \CandidateBranch(u)=\TwoPathMap(u,\GraphFunction(u)).
\]
Conditions \eqref{item:graph-point} and \eqref{item:graph-sign} imply \eqref{item:input-point} and \eqref{item:input-sign}.
Each
$\TestMap_i\circ\GraphMap$
is injective,
so for every
$h$
the map
$\linForm{h}\circ\CandidateMap$
is injective.
This proves \eqref{item:input-count}.
The map
$\CandidateBranch$
is constant if
$\TwoPathMap\restr\InputSpace$
is constant and is injective otherwise.
In the constant case the choice of
$\InputSpace$
ensures the remaining requirement of \eqref{item:input-branch}.
Hence
$(\GraphDomain,\CandidateMap,\CandidateBranch)\in\CandidatePairs$.
Since
$\im{\CandidateMap}(\GraphDomain)\subseteq\im{\TwoPointMap}(\BinarySquare)$,
the conclusion follows from \eqref{item:meet-pairs}.
\end{proof}
\section{Covering closed sets along line segments and distances to level sets}\label{sec:segments}
Fix a space
$\ChosenSpace$
as in Theorem~\ref{thm:choose} for the rest of the paper.
We first study closed sets meeting
$\ChosenSpace$
in fewer than
$\yoconti$
points by restricting them to line segments.
For any
$\Retained\subseteq \ChosenSpace$
with
$\dens(\ChosenSpace\setminus \Retained)<\yoconti$
we then show that the distance to each level set of positive height is the absolute difference of the heights.
We also exhibit a failure of this identity at height zero.

\subsection{Line segments along which the weights vary and their slices}\label{subsec:segments}
Take a finite word
$p\in\Tree$
of length
$r$
and a sequence
$\PrefixWeights=(\DepthNumber_0,\ldots,\DepthNumber_r)$
of rational numbers satisfying
$1=\DepthNumber_0\ge \DepthNumber_1\ge\cdots\ge \DepthNumber_r>0$.
At depth
$j$
assign to
$\Head{p}{j}$
the weight
$\DepthNumber_j$.
For the empty word put
$r=0$
and
$\PrefixWeights=(1)$.
Denote by
$\LineOrigin$
the value of
$\Embedding$
when all later weights vanish.
In row
$i$
denote the state at
$p$
by
$\State_i$.
Fix a rational number
$0<\EndTime\le \DepthNumber_r$.

Every branch
$\RepresentingBranch=(b_j)_{j\in\Nzero}\in\TreePaths{\Tree}$
extending
$p$
has a unique expression
$\RepresentingBranch=p\Concat\gamma$.
We call
$\gamma=(b_{r+j})_{j\in\Nzero}$
the \emph{tail} obtained from
$\RepresentingBranch$
by deleting its initial segment of length
$r$,
namely
$p$.
Put
\[
 \BranchTails{p}=\set{\gamma\in\TreePaths{\Tree}\mid p\Concat\gamma\in\BranchClass}.
\]
An element of
$\BranchTails{p}$
is a tail
$\gamma$.
The element of
$\BranchClass$
is the full branch
$p\Concat\gamma$.

Keep the weights through depth
$r$
fixed.
At
$t=0$
the mass retained at
$p$
is
$\DepthNumber_r$.
Transferring mass
$t$
to the infinite end of the branch leaves mass
$\DepthNumber_r-t$
at
$p$
and makes every weight beyond depth
$r$
equal to
$t$.
Put
$p_j=\Head{p}{j}$
for
$0\le j\le r$.
For example,
in Figure~\ref{fig:mass} the weights
$\DepthNumber_1=3/4$
and
$\DepthNumber_2=1/2$
stay fixed and only those starting with
$\DepthNumber_3$
vary.
When
$r=0$,
the mass
$t$
transferred from the root is the height itself.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.32cm,y=.65cm,font=\small,>=stealth]
\draw[gray] (0,0)--(.55,.68) (1,0)--(1.55,.68) (2,0)--(2.55,.68);
\draw[thick] (0,0)--(2.28,0) (2.82,0)--(3.22,0);
\draw[densely dotted,thick] (2.28,0)--(2.82,0);
\foreach \x/\n/\m in {0/{\EmptySet}/{1/4},1/{p_1}/{1/4},2/{p_2}/{1/2-t},3.22/{\RepresentingBranch}/t}{
 \fill (\x,0) circle (1.7pt);
 \node at (\x,.8) {$\n$};
 \node at (\x,-.72) {$\m$};}
\draw[->] (2,-1.24) to[bend right=19] node[below] {$t$} (3.22,-1.24);
\node[anchor=east] at (-.32,.8) {nodes and end};
\node[anchor=east] at (-.32,-.72) {mass};
\end{tikzpicture}
\caption{The masses corresponding to the weight sequence
$(1,3/4,1/2,t,t,\ldots)$.
For
$0\le t\le1/2$,
mass is transferred from the node
$p_2$
to the infinite end of the branch.}\label{fig:mass}
\end{figure}

Fix
$\gamma\in\BranchTails{p}$.
On the branch
$p\Concat\gamma$
set all weights beyond depth
$r$
equal to
$t\in[0,\EndTime]$.
The corresponding sequence has the form
\[
 \LinePoint{t}=\LineOrigin+t\Slope,\qquad \Slope_i\in \StateRange(\State_i),\qquad \norm{\Slope}_\infty\le2.
\]
Indeed,
$\Slope_i$
is the sum of the coefficients starting from
$\State_i$
with all subsequent weights equal to one.
Put
\[
 \Strip=[0,\EndTime]\times \NullSeq,\qquad \Chart(t,w)=\LinePoint{t}+w.
\]
Thus
$\LinePoint{t}=\Chart(t,0)$.
Equip
$\Strip$
with the metric
\[
 \StripDist((t,u),(s,w))=\max\set{\abs{t-s},\norm{u-w}_\infty}.
\]
The metric space
$\MetricSpace{\Strip}{\StripDist}$
is separable and complete.

\begin{lemma}\label{lem:chart}
The map
$\Chart\colon \Strip\to \Ambient$
is a homeomorphism onto a closed subspace of
$\Ambient$.
\end{lemma}
\begin{proof}
Along
$p\Concat\gamma$
set all weights beyond depth
$r$
equal to
$t$
and denote the resulting weight by
$\LineWeight(t)$.
Since
$\Embedding(\LineWeight(t))=\LinePoint{t}$,
we have
\[
 (\WeightMap,\Correction)\circ\Chart(t,w)=(\LineWeight(t),w),\qquad
 \WeightDist(\LineWeight(t),\LineWeight(s))=\abs{t-s}\norm{\Slope}_\infty.
\]
The map
$t\mapsto \LineWeight(t)$
is continuous and injective since the weight at depth
$r+1$
is
$t$.
It is therefore a homeomorphism from the compact interval
$[0,\EndTime]$
onto a closed subspace of
$\Weights$.
Take the product with the identity on
$\NullSeq$
and apply \eqref{item:ambient-product} of Proposition~\ref{prop:ambient}.
\end{proof}

Using the map
$\Chart$
of Lemma~\ref{lem:chart} we regard slices as subsets of
$\Ambient$.
For
$\FiberOpen\subseteq\Strip$
denote its \emph{slice} at time
$t$
by
$\FiberOpen_t=\set{\LinePoint{t}+w\mid (t,w)\in\FiberOpen}$.
At fixed time
$t$
we have
$\StripDist((t,u),(t,w))=\SupMetric(\Chart(t,u),\Chart(t,w))$.

\subsection{Closed sets with a fixed representing branch}\label{subsec:fixed}
To apply Corollary~\ref{cor:select-image} we examine the two kinds of closed sets corresponding to failure of its hypotheses.

\begin{definition}\label{def:cover}
For a closed subset
$\CoverMember$
of
$\Ambient$
consider two conditions.
\begin{enumerate}[cover]
\item\label{item:plane} \emph{\LevelCondition}.
For some
$h\in\yoomega$
the functional
$\linForm{h}$
is constant on
$\CoverMember$.
\item\label{item:blocked} \emph{\SignExclusion}.
For every
$N\in\yoomega$
and
$\delta>0$
there exist
$m\ge N$
and
$\SignPattern\in\SignSpace{N}{m}$
such that
\begin{equation}\label{eq:sign}
 \PatternSign{i}\Correction(x)_i>\delta\qquad(N\le i\le m)
\end{equation}
holds for no
$x\in\CoverMember$.
\end{enumerate}
For a closed subset
$\StripClosed$
of
$\Strip$
we use the same two conditions.
By Lemma~\ref{lem:chart} the set
$\im{\Chart}(\StripClosed)$
is closed in
$\Ambient$.
For
$\StripClosed$
we interpret \eqref{item:plane} and \eqref{item:blocked} as the corresponding conditions on
$\CoverMember=\im{\Chart}(\StripClosed)$,
namely \eqref{item:plane} and \eqref{item:blocked},
respectively.
For
$x=\Chart(t,w)$
we have
$\Correction(x)=w$,
so \eqref{eq:sign} becomes
$\PatternSign{i} w_i>\delta$
for
$N\le i\le m$.
\end{definition}

\begin{lemma}\label{lem:fixed}
Let
$\FixedClosed$
be a nonempty closed subset of
$\Ambient$.
Assume that a single branch
$\RepresentingBranch\in\BranchClass$
represents the weight
$\WeightMap(x)$
for every
$x\in \FixedClosed$.
For each
$x\in \FixedClosed$
assume that the weight sequence is eventually constant and contains at most one distinct irrational number.
If for every nonempty relatively open subset
$\LocalOpen$
of
$\FixedClosed$
its closure
$\cl_{\Ambient}(\LocalOpen)$
satisfies neither \eqref{item:plane} nor \eqref{item:blocked},
then
$\Card(\FixedClosed\cap \ChosenSpace)=\yoconti$.
\end{lemma}
\begin{proof}
Since
$\FixedClosed$
is closed in the complete metric space
$\MetricSpace{\Ambient}{\SupMetric}$,
the metric space
$\MetricSpace{\FixedClosed}{\SupMetric}$
is complete.
Fix the branch
$\RepresentingBranch$
in the hypothesis and define
\begin{align*}
 \PointMap&\colon\FixedClosed\to\Ambient, & \PointMap(x)&=x,\\
 \PathMap&\colon\FixedClosed\to\TreePaths{\Tree}, & \PathMap(x)&=\RepresentingBranch.
\end{align*}
Both maps are continuous and satisfy \eqref{item:map-branch} by hypothesis.

Fix a nonempty relatively open set
$\LocalOpen\subseteq \FixedClosed$.
If
$\linForm{h}$
were constant on
$\LocalOpen$,
then by continuity
$\cl_{\Ambient}(\LocalOpen)$
would satisfy \eqref{item:plane},
contrary to the hypothesis.
Thus \eqref{item:map-form} holds.
Moreover,
since
$\cl_{\Ambient}(\LocalOpen)$
fails \eqref{item:blocked},
there exist
$N\in\yoomega$
and
$\delta>0$
such that for every
$m\ge N$
and
$\SignPattern\in\SignSpace{N}{m}$
we have
\[
 \cl_{\Ambient}(\LocalOpen)\cap
 \bigcap_{i=N}^m\set{x\in\Ambient\mid \PatternSign{i}\Correction(x)_i>\delta}
 \ne\EmptySet.
\]
For each
$i$
the map
$x\mapsto\PatternSign{i}\Correction(x)_i$
is continuous by \eqref{item:ambient-lipschitz} of Proposition~\ref{prop:ambient}.
Hence the set defined by these finitely many strict inequalities is open in
$\Ambient$.
It meets
$\cl_{\Ambient}(\LocalOpen)$
and therefore meets
$\LocalOpen$.
Thus for every
$m,\SignPattern$
there is a point of
$\LocalOpen$
satisfying \eqref{eq:sign}.
This proves \eqref{item:map-sign}.
By Corollary~\ref{cor:select-image} we obtain
$\Card(\FixedClosed\cap \ChosenSpace)=\yoconti$.
\end{proof}

\subsection{Covers and slices along a line segment}\label{subsec:slice-cover}
For a subset
$\SliceSubset$
of
$\Strip$
we write
$\SliceSubset\in\SmallSets$
if there is a sequence
$\set{\CoverMember_j}_{j\in\Nzero}$
of closed subsets of
$\Strip$
such that each
$\CoverMember_j$
satisfies \eqref{item:plane} or \eqref{item:blocked} and
$\SliceSubset\subseteq\bigcup_{j\in\yoomega}\CoverMember_j$.
A nonempty family closed under taking subsets and countable unions is a \emph{$\sigma$-ideal}.
For a
$\sigma$-ideal
$\Negligible$
on a topological space
$P$
and a set
$A\subseteq P$
put
\[
 \IdealKernel{A}{\Negligible}=\set{x\in P\mid
     \text{for every open neighborhood $V$ of $x$, } V\cap A\notin\Negligible}.
\]

\begin{theorem}[{Balcerzak \cite[Proposition~I (a), (g)]{Balcerzak}}]\label{cit:ideal}
Let
$\MetricSpace{P}{d}$
be a complete separable metric space without isolated points.
On
$P$
let the
$\sigma$-ideal
$\Negligible$
contain all singletons and no nonempty open set.
If
$A\subseteq P$
and
$A\notin\Negligible$,
then
$\IdealKernel{A}{\Negligible}$
is a nonempty closed subset of
$\cl_P(A)$
and none of its nonempty relatively open subsets belongs to
$\Negligible$.
\end{theorem}

\begin{lemma}\label{lem:thin-fiber}
Let
$\CoverMember$
be a closed set satisfying \eqref{item:plane} or \eqref{item:blocked} in
$\Ambient$.
Then for every
$\NodeWeight\in\Weights$
the set
$\CoverMember\cap\WeightFiber{\NodeWeight}$
is nowhere dense in
$\WeightFiber{\NodeWeight}$.
\end{lemma}
\begin{proof}
In
$\WeightFiber{\NodeWeight}=\Embedding(\NodeWeight)+\NullSeq$
take an open ball with center
$\Embedding(\NodeWeight)+w$
and radius
$a>0$.
We show that it is not contained in
$\CoverMember$.
In case \eqref{item:plane} take one of the rows used by
$\linForm{h}$
and increase that coordinate of
$w$
alone by
$a/2$.
This changes the value of
$\linForm{h}$
within the ball.

In case \eqref{item:blocked} choose
$N$
such that for
$i\ge N$
we have
$\abs{w_i}<a/4$.
Put
$\delta=a/4$
and take
$m,\SignPattern$
as in \eqref{item:blocked}.
In
$w$
replace the entries from row
$N$
through row
$m$
by
$\PatternSign{i} a/2$
and denote the resulting sequence by
$u$.
Since
$\norm{u-w}_\infty<3a/4$,
the point
$x=\Embedding(\NodeWeight)+u$
lies in the ball.
But
$\PatternSign{i}\Correction(x)_i=a/2>\delta$
for
$N\le i\le m$,
so
$x\notin\CoverMember$.
\end{proof}

\begin{corollary}\label{lem:small-slices}
For every
$\SliceSubset\in\SmallSets$
and
$t\in[0,\EndTime]$
the set
$\set{w\in\NullSeq\mid(t,w)\in \SliceSubset}$
is meager in
$\NullSeq$.
\end{corollary}
\begin{proof}
Using the definition of
$\SmallSets$,
choose a sequence
$\set{\CoverMember_j}_{j\in\Nzero}$
of closed sets covering
$\SliceSubset$.
For the weight
$\LineWeight(t)$
in the proof of Lemma~\ref{lem:chart} we have
$\WeightFiber{\LineWeight(t)}=\LinePoint{t}+\NullSeq$.
For each
$j$
we have
\[
 \set{w\in\NullSeq\mid (t,w)\in\CoverMember_j}
 =\bigl(\im{\Chart}(\CoverMember_j)\cap\WeightFiber{\LineWeight(t)}\bigr)-\LinePoint{t}.
\]
By Lemma~\ref{lem:thin-fiber} the right-hand side is closed and nowhere dense in
$\NullSeq$.
The union of these sets covers the translate of the slice of
$\SliceSubset$
at time
$t$,
namely
$\set{w\in\NullSeq\mid(t,w)\in \SliceSubset}$.
\end{proof}

\begin{proposition}\label{prop:thin}
Let
$\Separator$
be closed in
$\Ambient$.
If
$\Card(\Separator\cap \ChosenSpace)<\yoconti$,
then for every choice of
$p,\PrefixWeights,\EndTime,\gamma$
as in this section we have
$\inv{\Chart}(\Separator)\in\SmallSets$.
\end{proposition}
\begin{proof}
The space
$\MetricSpace{\Strip}{\StripDist}$
is a complete separable metric space without isolated points.
The
$\sigma$-ideal
$\SmallSets$
contains all singletons by \eqref{item:plane}.
Every nonempty open set has a nonempty open slice at some time.
By Corollary~\ref{lem:small-slices} and the Baire category theorem (Theorem~\ref{cit:baire}) such a set cannot belong to
$\SmallSets$.

The set
$\SliceSubset=\inv{\Chart}(\Separator)$
is closed.
For the sake of contradiction,
suppose that
$\SliceSubset\notin\SmallSets$.
By Theorem~\ref{cit:ideal} the set
$\SliceKernel=\IdealKernel{\SliceSubset}{\SmallSets}$
is a nonempty closed subset of
$\SliceSubset$.
Every nonempty relatively open subset
$\SliceSmall$
of
$\SliceKernel$
lies outside
$\SmallSets$.
Thus
$\cl_{\Strip}(\SliceSmall)$
satisfies neither \eqref{item:plane} nor \eqref{item:blocked}.
By Lemma~\ref{lem:chart} the set
$\im{\Chart}(\SliceKernel)$
is closed in
$\Ambient$
and
\[
 \cl_{\Ambient}(\im{\Chart}(\SliceSmall))=\im{\Chart}(\cl_{\Strip}(\SliceSmall)).
\]
The right-hand side satisfies neither \eqref{item:plane} nor \eqref{item:blocked}.
Since
$\Chart$
is an embedding,
every nonempty relatively open subset of
$\im{\Chart}(\SliceKernel)$
has the form
$\im{\Chart}(\SliceSmall)$.
For
$(t,w)\in \SliceKernel$
the weight of
$\Chart(t,w)$
lies on the branch
$p\Concat\gamma\in\BranchClass$.
The weights through depth
$\abs{p}$
are rational and all subsequent weights equal
$t$.
Applying Lemma~\ref{lem:fixed} to
$\im{\Chart}(\SliceKernel)$
yields
$\Card(\im{\Chart}(\SliceKernel)\cap \ChosenSpace)=\yoconti$.
Since
$\im{\Chart}(\SliceKernel)\subseteq\Separator$,
this contradicts the hypothesis.
\end{proof}

\begin{corollary}\label{cor:slice}
Let
$\Separator$
be closed in
$\Ambient$.
If
$\Card(\Separator\cap \ChosenSpace)<\yoconti$,
then for each
$t\in[0,\EndTime]$
the set
$(\LinePoint{t}+\NullSeq)\setminus \Separator$
is dense in
$\LinePoint{t}+\NullSeq$.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:thin} and Corollary~\ref{lem:small-slices} the set
$\set{w\in\NullSeq\mid\LinePoint{t}+w\in\Separator}$
is meager in
$\NullSeq$.
By the Baire category theorem (Theorem~\ref{cit:baire}) its complement is dense in
$\NullSeq$.
Translation
$w\mapsto\LinePoint{t}+w$
is a homeomorphism from
$\NullSeq$
onto
$\LinePoint{t}+\NullSeq$.
Hence in the identity
\[
 \LinePoint{t}+\set{w\in\NullSeq\mid\LinePoint{t}+w\notin\Separator}
 =(\LinePoint{t}+\NullSeq)\setminus\Separator
\]
the right-hand side is dense in
$\LinePoint{t}+\NullSeq$.
\end{proof}

\subsection{Fixed weights and fixed heights}\label{subsec:levels}
In
$\WeightFiber{\NodeWeight}$
we fix the weights at all nodes.
In a level set
$\LevelSet{\Ambient}{s}$
we fix only the weight at depth one.
We first establish a sufficient condition for
$\ChosenSpace$
to meet every nonempty relatively open subset of
$\WeightFiber{\NodeWeight}$.

\begin{proposition}\label{lem:dense-fiber}
Let
$\NodeWeight\in\Weights$
and assume that its weight sequence contains at most one distinct irrational number.
If this sequence is eventually constant and some representing branch of
$\NodeWeight$
belongs to
$\BranchClass$,
then every nonempty relatively open subset of
$\WeightFiber{\NodeWeight}$
meets
$\ChosenSpace$
in
$\yoconti$
points.
If the sequence is eventually zero,
the condition on the representing branch holds automatically.
\end{proposition}
\begin{proof}
Take a nonempty relatively open subset
$\LocalOpen$
of
$\WeightFiber{\NodeWeight}$.
Since
$\WeightFiber{\NodeWeight}=\Embedding(\NodeWeight)+\NullSeq$
is closed in
$\Ambient$,
there exists a nonempty relatively open subset
$\SliceSmall$
of
$\WeightFiber{\NodeWeight}$
with
$\FixedClosed=\cl_{\Ambient}(\SliceSmall)\subseteq \LocalOpen$.
For each nonempty relatively open subset
$\RelativeOpen$
of
$\FixedClosed$
the set
$\RelativeOpen\cap \SliceSmall$
is nonempty and relatively open in
$\WeightFiber{\NodeWeight}$.
Thus by Lemma~\ref{lem:thin-fiber} the set
$\cl_{\Ambient}(\RelativeOpen)$
satisfies neither \eqref{item:plane} nor \eqref{item:blocked}.
Applying Lemma~\ref{lem:fixed} to
$\FixedClosed$
yields
\[
 \yoconti=\Card(\FixedClosed\cap \ChosenSpace)\le\Card(\LocalOpen\cap \ChosenSpace)\le\Card(\ChosenSpace)=\yoconti.
\]

Assume that the weight sequence is eventually zero.
Since
$\DepthNumber_0=1$,
the index
$r=\max\set{j\in\yoomega\mid\DepthNumber_j>0}$
exists.
Fix a representing branch of
$\NodeWeight$
and denote its initial segment of length
$r$
by
$p$.
If
$r=0$,
then
$p$
is the root.
All weights beyond depth
$r$
vanish,
so every branch through
$p$
represents
$\NodeWeight$.
Fix two distinct Cantor letters and allow either letter at every position after
$p$.
The resulting subspace is homeomorphic to Cantor space.
By Lemma~\ref{lem:branch-split} we can choose a representing branch in
$\BranchClass$.
\end{proof}

Consider a subspace
$\Retained$
of
$\ChosenSpace$.
If
$\Card(\ChosenSpace\setminus \Retained)<\yoconti$,
the conclusion of Proposition~\ref{lem:dense-fiber} remains true with
$\ChosenSpace$
replaced by
$\Retained$.
However,
$\WeightFiber{\NodeWeight}$
is a translate of the separable metric space
$\MetricSpace{\NullSeq}{\SupMetric}$,
so
$\ChosenSpace\cap\WeightFiber{\NodeWeight}$
is separable.
For example,
if
$\Retained=\ChosenSpace\setminus\WeightFiber{\NodeWeight}$,
then
$\dens(\ChosenSpace\setminus\Retained)<\yoconti$
but
$\Retained\cap\WeightFiber{\NodeWeight}=\EmptySet$.
In Proposition~\ref{cor:dense} we keep the height fixed at a positive value and vary the nodes bearing the weights.

\begin{proposition}\label{cor:dense}
Let
$\Retained\subseteq \ChosenSpace$
and
$0<s\le1$.
If
$\dens(\ChosenSpace\setminus \Retained)<\yoconti$,
then for each nonempty relatively open subset
$\LocalOpen$
of
$\LevelSet{\Ambient}{s}$
we have
\[
 \dens(\LevelSet{\Retained}{s}\cap \LocalOpen)=\yoconti.
\]
In particular,
$\LevelSet{\Retained}{s}$
is dense in
$\LevelSet{\Ambient}{s}$.
\end{proposition}
\begin{proof}
Take
$x\in \LocalOpen$
and choose
$\varepsilon>0$
such that
$\LevelSet{\Ambient}{s}\cap\yoopenball{x}{\varepsilon}{\SupMetric}\subseteq \LocalOpen$.
Fix a representing branch of
$\NodeWeight=\WeightMap(x)$.
Since
$\sum_{j\ge1}\CoeffBound{j}$
converges,
we can choose
$n\ge2$
such that
\[
 2^{-n}\le s,\qquad 2^{-n}\sum_{j=2}^n\CoeffBound{j}+2\TailBound{n}<\varepsilon.
\]

Denote the first
$n$
letters of this branch by
$p$.
For each
$b\in\LetterSet$
assign weights along the path to
$\AppendLetter{p}{b}$
by
\[
 u_1=s,\qquad
 u_j=\max\set{2^{-n},\,2^{-n}\floor{2^n\DepthNumber_j}}\quad(2\le j\le n),
 \qquad u_{n+1}=2^{-n}.
\]
Put
$1$
at the root and zero off this path and beyond depth
$n+1$.
Denote the resulting weight by
$\PerturbedWeight{b}$.
Since
$2^{-n}\le s$,
the weights are nonincreasing and the only possible irrational value is
$s$.
Through depth
$n$
the change of weight at each node is at most
$2^{-n}$.
Hence
\[
 \SupMetric(x,\Embedding(\PerturbedWeight{b})+\Correction(x))
 \le 2^{-n}\sum_{j=2}^n\CoeffBound{j}+2\TailBound{n}<\varepsilon.
\]
Since
$\WeightFiber{\PerturbedWeight{b}}\subseteq\LevelSet{\Ambient}{s}$,
the set
$\WeightFiber{\PerturbedWeight{b}}\cap \LocalOpen$
is nonempty and open in
$\WeightFiber{\PerturbedWeight{b}}$.
By Proposition~\ref{lem:dense-fiber} this open set contains a point of
$\ChosenSpace$.

By Lemma~\ref{lem:node-count} the relation
$\AppendLetter{p}{b}\in\ActiveNodes{n+1}{\ChosenSpace\setminus \Retained}$
holds for fewer than
$\yoconti$
letters
$b$.
For each remaining
$b$
the node
$\AppendLetter{p}{b}$
has positive weight,
so
\[
 \EmptySet\ne \ChosenSpace\cap\WeightFiber{\PerturbedWeight{b}}\cap \LocalOpen\subseteq\LevelSet{\Retained}{s}\cap \LocalOpen.
\]
Thus
$\ActiveNodes{n+1}{\LevelSet{\Retained}{s}\cap \LocalOpen}$
contains
$\yoconti$
nodes.
Apply Lemma~\ref{lem:node-count} again and use
$\Card(\Ambient)=\yoconti$.
\end{proof}

\subsection{Distances to level sets and images of balls}\label{subsec:height-image}
The level set at height zero is
$\LevelSet{\Ambient}{0}=\NullSeq$.
If
$\Card(\ChosenSpace\setminus \Retained)<\yoconti$,
applying Proposition~\ref{lem:dense-fiber} to
$\NodeWeight=\ZeroWeight$
shows that
$\LevelSet{\Retained}{0}$
is dense in
$\NullSeq$.

\begin{proposition}\label{prop:level-distance}
Let
$\Retained\subseteq \ChosenSpace$,
$\dens(\ChosenSpace\setminus \Retained)<\yoconti$
and
$s\in[0,1]$.
If
$s>0$
or
$\cl_{\NullSeq}(\LevelSet{\Retained}{0})=\NullSeq$,
then for every
$x\in\Ambient$
we have
\[
 \dist(x,\LevelSet{\Retained}{s})=\abs{\Height(x)-s}.
\]
Moreover,
if
$x\in \Retained$
and
$\Height(x)\ne s$,
no point of
$\LevelSet{\Retained}{s}$
attains this infimum.
\end{proposition}
\begin{proof}
Put
$h=\Height(x)$.
By Proposition~\ref{prop:height} for every
$z\in\LevelSet{\Retained}{s}$
we have
\[
 \abs{h-s}=\abs{\dist(x,\NullSeq)-\dist(z,\NullSeq)}\le\SupMetric(x,z).
\]
Thus
$\abs{h-s}\le\dist(x,\LevelSet{\Retained}{s})$.

For the reverse inequality we construct in
$\LevelSet{\Ambient}{s}$
a point
$y$
at distance
$\abs{h-s}$
from
$x$.
If
$h>0$,
keep the weight at the root equal to one and multiply every nonroot weight of
$\WeightMap(x)$
by
$s/h$.
Denote the result by
$\NodeWeight$.
Since the weight at depth one is
$s\le1$,
we have
$\NodeWeight\in\Weights$.
By
$\Embedding(\NodeWeight)=(s/h)\Embedding(\WeightMap(x))$
and
$\norm{\Embedding(\WeightMap(x))}_\infty=h$
we obtain
\[
 y=\Embedding(\NodeWeight)+\Correction(x)\in\LevelSet{\Ambient}{s},\qquad
 \SupMetric(x,y)=\abs{h-s}.
\]
If
$h=0$,
we have
$x=\Correction(x)$.
Choose one node of length one.
Assign
$s$
to this node,
$1$
to the root and zero elsewhere.
Denote this weight by
$\NodeWeight$.
Put
$y=\Embedding(\NodeWeight)+x$.
Then
$\Height(y)=s$
and
$\SupMetric(x,y)=\norm{\Embedding(\NodeWeight)}_\infty=s$.

If
$s>0$,
use Proposition~\ref{cor:dense}.
If
$s=0$,
use the hypothesis.
In either case
$\LevelSet{\Retained}{s}$
is dense in
$\LevelSet{\Ambient}{s}$.
Hence
$\dist(x,\LevelSet{\Retained}{s})\le\SupMetric(x,y)=\abs{h-s}$.

If
$x\in \Retained$
and
$y\in\LevelSet{\Retained}{s}$
have different heights,
then by Proposition~\ref{prop:height},
\eqref{eq:limsup} and \eqref{item:peak} of Theorem~\ref{thm:choose} we have
\[
 \abs{\Height(x)-s}\le\WeightDist(\WeightMap(x),\WeightMap(y))
 =\limsup_{j\to\infty}\abs{x_j-y_j}<\SupMetric(x,y).
\]
\end{proof}

\begin{corollary}\label{cor:ball-image}
Let
$\Retained\subseteq \ChosenSpace$
and
$\dens(\ChosenSpace\setminus \Retained)<\yoconti$
and put
$d=\SupMetric\restr(\Retained\times \Retained)$.
For every
$x\in \Retained$,
$\rho>0$
and
$s\in(0,1]$
we have
\[
 \begin{aligned}
  s\in\im{\Height}(\yoopenball{x}{\rho}{d})
  &\iff \abs{\Height(x)-s}<\rho,\\
  s\in\im{\Height}(\yoclosedball{x}{\rho}{d})
  &\iff \abs{\Height(x)-s}<\rho
 \end{aligned}.
\]
If
$\LevelSet{\Retained}{0}$
is dense in
$\NullSeq$,
both equivalences also hold for
$s=0$.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:level-distance} we have
$r=\dist(x,\LevelSet{\Retained}{s})=\abs{\Height(x)-s}$.
If
$r<\rho$,
then the open ball
$\yoopenball{x}{\rho}{d}$
meets
$\LevelSet{\Retained}{s}$,
so the closed ball
$\yoclosedball{x}{\rho}{d}$
containing it also meets
$\LevelSet{\Retained}{s}$.
If
$r>\rho$,
even the closed ball misses
$\LevelSet{\Retained}{s}$.
If
$r=\rho$,
then
$\rho>0$
implies
$\Height(x)\ne s$.
In this case Proposition~\ref{prop:level-distance} shows that the infimum
$r$
is not attained,
so again the closed ball misses
$\LevelSet{\Retained}{s}$.
\end{proof}

\begin{corollary}\label{cor:height-map}
Let
$\Retained\subseteq \ChosenSpace$.
If
$\dens(\ChosenSpace\setminus \Retained)<\yoconti$,
then
$\RestrictedHeight{\Retained}\colon \Retained\to[0,1]$
is continuous and open with image
\[
 \im{\Height}(\Retained)=
 \begin{cases}
 (0,1] &\text{if }  \LevelSet{\Retained}{0}=\EmptySet,\\
 [0,1] &\text{if }  \LevelSet{\Retained}{0}\ne\EmptySet
 \end{cases}.
\]
\end{corollary}
\begin{proof}
Continuity follows from Proposition~\ref{prop:height}.
Put
$d=\SupMetric\restr(\Retained\times \Retained)$.
Let
$x\in \Retained$
and
$\rho>0$
and put
$I=(\Height(x)-\rho,\Height(x)+\rho)$.
By Corollary~\ref{cor:ball-image} we have
\[
 \im{\Height}(\yoopenball{x}{\rho}{d})\cap(0,1]=I\cap(0,1].
\]
If
$\Height(x)>0$,
the right-hand side is a neighborhood of
$\Height(x)$
in
$[0,1]$.
If
$\Height(x)=0$,
the image of the open ball also contains zero,
the image of
$x$,
so it contains
$I\cap[0,1]$.
Thus
$\RestrictedHeight{\Retained}$
is open.

For each
$s\in(0,1]$
we can put weight
$s$
at a single node of length one and zero from depth two onward.
Thus
$\LevelSet{\Ambient}{s}\ne\EmptySet$.
Applying Proposition~\ref{cor:dense} with
$\LocalOpen=\LevelSet{\Ambient}{s}$
yields
$\LevelSet{\Retained}{s}\ne\EmptySet$.
This determines the image.
\end{proof}

Even if the height takes every value in
$[0,1]$,
the equivalences of Corollary~\ref{cor:ball-image} need not extend to
$s=0$.

\begin{corollary}\label{cor:zero-balls}
There exists a subspace
$\Retained\subseteq \ChosenSpace$
satisfying
$\dens(\ChosenSpace\setminus \Retained)<\yoconti$
and
$\im{\Height}(\Retained)=[0,1]$
such that for some
$x\in \Retained$
and
$\rho>0$
we have
\[
 0\in\im{\Height}(\yoclosedball{x}{\rho}{d})
      \setminus\im{\Height}(\yoopenball{x}{\rho}{d}),
\]
where
$d=\SupMetric\restr(\Retained\times \Retained)$.
\end{corollary}
\begin{proof}
Applying Proposition~\ref{lem:dense-fiber} with
$\NodeWeight=\ZeroWeight$
shows that
$\LevelSet{\ChosenSpace}{0}$
is dense in
$\NullSeq$.
Choose
$x_0\in\LevelSet{\ChosenSpace}{0}$
and put
\[
 \Retained=(\ChosenSpace\setminus\LevelSet{\ChosenSpace}{0})\cup\set{x_0}.
\]
Then
$\ChosenSpace\setminus \Retained\subseteq\NullSeq$
is separable.
Since
$\LevelSet{\Retained}{0}=\set{x_0}$,
we have by Corollary~\ref{cor:height-map} that
$\im{\Height}(\Retained)=[0,1]$.
Take
$x\in\LevelSet{\Retained}{1}$
and put
$\rho=d(x,x_0)$.
The only point at height zero is
$x_0$.
This point
$x_0$
lies in the closed ball
$\yoclosedball{x}{\rho}{d}$
and outside the open ball
$\yoopenball{x}{\rho}{d}$.
\end{proof}
\section{Descent along line segments and comparison of two open sets}\label{sec:game}
Divide a family of line segments with a common starting point into two families,
positive and negative.
Associate an open set with each segment.
Under hypotheses on the endpoint of each segment,
the boundary of its open set and the closures of its slices,
Proposition~\ref{prop:parameters} shows that disjointness of the time-zero slices on opposite sides implies disjointness of the two parameter regions.
The proof uses a game in which both players choose times and heads.
Legality of a move depends only on the parameters.
The open set associated with a segment determines how to play to win on that segment.

\subsection{Descent along one segment and avoidance of the boundary}\label{subsec:descent}
We use the notation of Section~\ref{sec:segments}.
Fix
$\LineOrigin,\EndTime$
and a finite rational sequence
$a\in\Q^k$
and vary the slope
$\Slope$.
Represent a point
$(t,w)$
of
$\Strip=[0,\EndTime]\times \NullSeq$
by the time
$t$
and the sequence
$x=\LinePoint{t}+w$,
where
$\LinePoint{t}=\LineOrigin+t\Slope$
and
$\norm{\Slope}_\infty\le2$.
In a slice at time
$t$
we take open balls and closures in
$\LinePoint{t}+\NullSeq$
with the restriction of
$\SupMetric$.

Let
$\ell\ge k$.
We call a finite rational sequence
$c\in\Q^\ell$
a \emph{head} and put
\[
 \Center(t,c)_i=
 \begin{cases}
 c_i & i<\ell,\\
 \LinePoint{t}(i)& i\ge\ell
 \end{cases}
 \qquad\text{and}\qquad
 \HeadPath{c}{t}=(t,\Center(t,c)-\LinePoint{t})\in\Strip.
\]
Thus for an open subset
$\FiberOpen$
of
$\Strip$
we have
$\HeadPath{c}{t}\in\FiberOpen$
if and only if
$\Center(t,c)\in\FiberOpen_t$.

\begin{lemma}\label{lem:dense-centers}
For every
$t\in[0,\EndTime]$
and integer
$L\ge k$
the set
\[
 \set{\Center(t,c)\mid \ell\ge L,\ c\in\Q^\ell}
\]
is dense in
$\LinePoint{t}+\NullSeq$.
\end{lemma}
\begin{proof}
Take
$x=\LinePoint{t}+w$
with
$w\in\NullSeq$
and let
$\varepsilon>0$.
Choose
$\ell\ge L$
with
$\sup_{i\ge\ell}\abs{w_i}<\varepsilon$.
For
$i<\ell$
choose a rational
$c_i$
such that
$\abs{c_i-x_i}<\varepsilon$.
Then
$\SupMetric(x,\Center(t,c))<\varepsilon$.
\end{proof}

For each
$i\ge k$
take a closed interval
$\SlopeRange{i}$
with
$0,\Slope_i\in \SlopeRange{i}\subseteq[-2,2]$.
For a time
$u\in[0,\EndTime]$,
a head
$c$,
an integer
$N\ge\ell$
and
$\rho>0$
put
\begin{equation}\label{eq:allowed}
 \begin{split}
 \Allowed(u,c;N,\rho)=\lbrace x\in \LinePoint{u}+\NullSeq\mid{}&
 \norm{\Head{x}{N}-\Head{\Center(u,c)}{N}}_\infty<\rho,\\
 &\sup_{i\ge N}\dist(x_i,\LineOrigin_i+u\SlopeRange{i})<\rho\rbrace.
 \end{split}
\end{equation}
The empty head has norm zero.
For
$i\ge N$
we measure the distance to the interval
$\LineOrigin_i+u\SlopeRange{i}$
in place of the distance to the center.

\begin{definition}\label{def:descent-open}
For an open set
$\FiberOpen\subseteq\Strip$
define the \emph{slice closure condition} as follows.
\begin{enumerate}[sliceclosure]
\item\label{cond:slice-closure} For every rational
$0<u<\EndTime$
and every head
$c$,
if
$\Center(u,c)\in\FiberOpen_u$,
then there exist
$N\ge\abs{c}$
and a positive rational
$\rho$
such that
\begin{equation}\label{eq:condition}
 \Allowed(u,c;N,\rho)\subseteq\cl_{\LinePoint{u}+\NullSeq}(\FiberOpen_u).
\end{equation}
\end{enumerate}
\end{definition}

For the rest of this subsection let
$\FiberOpen$
be open in
$\Strip$
with
$\Center(\EndTime,a)\in \FiberOpen_{\EndTime}$
and
$\partial_{\Strip} \FiberOpen\in\SmallSets$.
Use closed sets satisfying \eqref{item:plane} or \eqref{item:blocked} of Definition~\ref{def:cover} to cover
$\partial_{\Strip} \FiberOpen$.
List them in a sequence
$\set{\CoverMember_j}_{j\in\Nzero}$
in which each occurs infinitely often.
We may insert empty sets.
\begin{definition}\label{def:descent}
A \emph{state of descent}
$s$
consists of a finite strictly decreasing sequence of rational times from
$\EndTime$
to
$t>0$
and a head
$c$.
If
$\Center(t,c)\in \FiberOpen_t$,
we say that
$\FiberOpen$
\emph{admits}
$s$.
For an admitted state
$s$
define the \emph{descent time} by
\[
 \DropAt{\FiberOpen}(s)=\max\set{0,t-2^{-n}},
\]
where
$n\in\yoomega$
is the least integer such that throughout
$\max\set{0,t-2^{-n}}\le v\le t$
we have
$\Center(v,c)\in \FiberOpen_v$.
Since
$v\mapsto\HeadPath{c}{v}$
is continuous and
$\HeadPath{c}{t}$
belongs to the open set
$\FiberOpen$,
such an
$n$
exists.

The initial state has time
$\EndTime$
and head
$a$.
Let the next rational time be
$0<u<t$.
Assign no index to the initial time
$\EndTime$.
Whenever we append a time,
consider the pair
\[
 (j,\floor{2^j u}).
\]
Choose the least
$j\in\yoomega$
for which this pair is unused and mark the pair as used.
Put
$h=2^{-j}$.
Append
$u$
to the time sequence and replace the head by
$\NextHead$
to obtain the state
$s_1$.
If
$\FiberOpen$
admits
$s,s_1$
and the following conditions hold,
we say that
$s$
\emph{descends} to
$s_1$
\emph{along}
$\FiberOpen$.
\begin{enumerate}[descent]
\item\label{item:time} \emph{\DescentBounds}.
We have
$\DropAt{\FiberOpen}(s)\le u$
and
$L=\abs{\NextHead}>\ell=\abs{c}$.
\item\label{item:play} \emph{\HeadChange}.
The change of head satisfies
\[
 \norm{\Head{\NextHead}{\ell}-c}_\infty<2^{-\ell},\qquad
 \abs{\NextHead_i-\LinePoint{u}(i)}<3h\quad(\ell\le i<L).
\]
\item\label{item:avoid} \emph{\AvoidClosed}.
For every
$\max\set{0,u-h}\le v\le u$
and
$x\in \LinePoint{v}+\NullSeq$
we have
\[
 \norm{\Head{x}{L}-\NextHead}_\infty\le 2^{1-L}
 \quad\Longrightarrow\quad (v,x-\LinePoint{v})\notin \CoverMember_j.
\]
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:limit}
In any infinite descent along
$\FiberOpen$
from a state admitted by
$\FiberOpen$,
the equality
$u=\DropAt{\FiberOpen}(s)$
holds only finitely often.
\end{lemma}
\begin{proof}
Fix a head
$c$.
The sequence
$\Center(t,c)-\LinePoint{t}$
has entry in row
$i$
equal to
$c_i-\LineOrigin_i-t\Slope_i$
if
$i<\abs{c}$
and zero otherwise.
Thus for all
$t,v\in[0,\EndTime]$
we have
\[
 \StripDist(\HeadPath{c}{t},\HeadPath{c}{v})\le2\abs{t-v}.
\]
This estimate and openness of
$\FiberOpen$
ensure the existence of an admissible integer
$n$
in Definition~\ref{def:descent},
so
$\DropAt{\FiberOpen}(s)$
is well defined.

Fix
$J\in\yoomega$.
If
$j\le J$,
then
$0\le\floor{2^ju}\le\floor{2^J\EndTime}$.
Thus only finitely many pairs are available with
$j\le J$.
Since each pair is used at most once,
$j\to\infty$
along the descent.

Let
$v_*$
be the limit of the times.
Once we have chosen a head of length
$L$,
the total subsequent change in each of its entries is at most
$\sum_{m\ge L}2^{-m}=2^{1-L}$
by \eqref{item:play} of Definition~\ref{def:descent}.
Denote the limit in each row by
$x_i$
and put
$x=(x_i)_{i\in\Nzero}$.
For each row first added to the head at time
$u$
we have
\[
 \abs{x_i-\LinePoint{v_*}(i)}\le3h+2^{1-L}+2(u-v_*).
\]
The right-hand side tends to zero along the descent,
so
$x-\LinePoint{v_*}\in\NullSeq$.
The absolute difference between
$\Center(u,\NextHead)-\LinePoint{u}$
and
$x-\LinePoint{v_*}$
is at most
$2^{1-L}+2(u-v_*)$
in the first
$L$
rows and equals
$\abs{x_i-\LinePoint{v_*}(i)}$
in row
$i$
for
$i\ge L$.
Consequently in the metric space
$\MetricSpace{\Strip}{\StripDist}$
we have
\[
 \HeadPath{\NextHead}{u}\longrightarrow \LimitInStrip=(v_*,x-\LinePoint{v_*}).
\]

Take a closed set
$\StripClosed$
in the cover of the boundary
$\partial_{\Strip}\FiberOpen$.
In the sequence
$\set{\CoverMember_j}_{j\in\Nzero}$
the set
$\StripClosed$
occurs infinitely often.
Choose an index
$j$
unused at the start with
$\CoverMember_j=\StripClosed$.
Since the times converge from above,
$\floor{2^ju}$
eventually equals
$\floor{2^jv_*}$.
If the pair
$(j,\floor{2^jv_*})$
were never used,
after the floor stabilized every chosen index would be at most
$j$,
contradicting divergence to infinity.
At the step using this pair let
$u$
be the time and
$\NextHead$
the head,
of length
$L$.
As shown in Figure~\ref{fig:dyadic-limit},
the times
$v_*$
and
$u$
lie in the same half-open interval.
Equality of the floors and the bound on subsequent changes in each row yield
\[
 0\le u-v_*<2^{-j},\qquad
 \norm{\Head{x}{L}-\NextHead}_\infty\le 2^{1-L}.
\]
Applying \eqref{item:avoid} of Definition~\ref{def:descent} with
$v=v_*$
and the limiting sequence
$x$
yields
$\LimitInStrip\notin\CoverMember_j=\StripClosed$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
 \draw[->] (-.45,0)--(10,0) node[right] {time};
 \draw[very thick] (1.95,0)--(8.25,0);
 \fill (1.95,0) circle (2pt);
 \draw[fill=white] (8.25,0) circle (2pt);
 \node[below=3pt] at (1.95,0) {$m h$};
 \node[below=3pt] at (8.25,0) {$(m+1)h$};
 \draw[densely dashed] (.28,-.81)--(.28,.14) (6.58,-.81)--(6.58,.90)
     (3.38,-.81)--(3.38,.90);
 \fill (3.38,0) circle (1.8pt) (6.58,0) circle (1.8pt);
 \node[above=1pt,fill=white] at (3.38,.10) {$v_*$};
 \node[above=1pt,fill=white] at (6.58,.10) {$u$};
 \draw[->,thick] (6.58,.93)--(3.38,.93) node[midway,above] {$u-v_*<h$};
 \draw[|-|,thick] (.28,-.87)--(6.58,-.87);
 \fill (3.38,-.87) circle (1.8pt);
 \node[below=2pt] at (.28,-.87) {$u-h$};
 \node[below=2pt] at (3.38,-.87) {$v_*$};
 \node[below=2pt] at (6.58,-.87) {$u$};
\end{tikzpicture}
\caption{Put
$h=2^{-j}$
and
$m=\floor{2^jv_*}$.
The thick upper segment represents
$[mh,(m+1)h)$
and the lower segment represents
$[u-h,u]$.
Both contain
$v_*$.
Even when
$u-h<0$,
replacing the left endpoint of the lower interval by
$0$
leaves
$v_*$
in the interval.}\label{fig:dyadic-limit}
\end{figure}

Thus
$\LimitInStrip\notin\partial_{\Strip}\FiberOpen$.
Since at every stage the point
$\HeadPath{c}{t}$
belongs to
$\FiberOpen$,
we have
\[
 \LimitInStrip\in\cl_{\Strip}(\FiberOpen)\setminus\partial_{\Strip}\FiberOpen=\FiberOpen.
\]
Choose
$n\in\yoomega$
such that
$\yoopenball{\LimitInStrip}{4\cdot 2^{-n}}{\StripDist}\subseteq\FiberOpen$.
At every sufficiently late stage we have
$\StripDist(\HeadPath{c}{t},\LimitInStrip)<2^{-n}$
and
$t-u<2^{-n}$.
At such a stage,
for
$\max\set{0,t-2^{-n}}\le v\le t$
we have
\[
 \StripDist(\HeadPath{c}{v},\LimitInStrip)
 \le 2\abs{v-t}+\StripDist(\HeadPath{c}{t},\LimitInStrip)<3\cdot2^{-n},
\]
so
$\HeadPath{c}{v}\in\FiberOpen$.
By the definition of the descent time and since
$u>0$,
we obtain
$\DropAt{\FiberOpen}(s)\le\max\set{0,t-2^{-n}}<u$.
\end{proof}

Fix a rational
$0<u<\EndTime$
and a head
$c$
of length
$\ell$
with
$\Center(u,c)\in\FiberOpen_u$.
In the next lemma assume that the integer
$N\ge\ell$
and the positive rational
$\rho$
satisfy \eqref{eq:condition}.
If
$N_1\ge N$
and
$0<\rho_1\le\rho$,
then
\[
 \Allowed(u,c;N_1,\rho_1)\subseteq\Allowed(u,c;N,\rho).
\]
Indeed,
for
$N\le i<N_1$
we have
$\Center(u,c)_i=\LinePoint{u}(i)\in\LineOrigin_i+u\SlopeRange{i}$,
whence
\[
 \dist(x_i,\LineOrigin_i+u\SlopeRange{i})\le\abs{x_i-\Center(u,c)_i}.
\]
Thus \eqref{eq:condition} persists when we increase
$N$
and decrease
$\rho$.
Let
$j\in\yoomega$,
$h=2^{-j}$
and
$v_0=\max\set{0,u-h}$,
and put
\[
 \AllowedPart=\Allowed(u,c;N,\rho)\cap
 \set{x\in \LinePoint{u}+\NullSeq\mid\sup_{i\ge\ell}\abs{x_i-\LinePoint{u}(i)}<3h}.
\]
Then
$\AllowedPart$
is open in
$\LinePoint{u}+\NullSeq$
and contains
$\Center(u,c)$.
By \eqref{eq:condition} we have
$\AllowedPart\subseteq\cl_{\LinePoint{u}+\NullSeq}(\FiberOpen_u)$.
In particular,
$\FiberOpen_u\cap\AllowedPart$
is open and dense in
$\AllowedPart$.

\begin{lemma}\label{lem:avoid}
Let
$b$
be a rational head of length
$\ell_0=\abs{b}\ge N$
and let
$r>0$.
If
$\Center(u,b)\in\AllowedPart$,
then there exist a rational head
$\AvoidHead$
of length
$\ell_{1}>\ell_{0}$
and a positive rational
$r_1$
such that
$\Center(u,\AvoidHead)\in\AllowedPart$
and for every
$v_0\le v\le u$
and
$x\in \LinePoint{v}+\NullSeq$
we have
\begin{equation}\label{eq:avoid}
 \norm{\Head{x}{\ell_{1}}-\AvoidHead}_\infty\le r_1
 \quad\Longrightarrow\quad
 \norm{\Head{x}{\ell_{0}}-b}_\infty<r,\quad (v,x-\LinePoint{v})\notin \CoverMember_j.
\end{equation}
\end{lemma}
\begin{proof}
First assume that
$\CoverMember_j$
satisfies \eqref{item:plane}.
By Definition~\ref{def:cover} there exist
$n\in\yoomega$
and
$\lambda_j\in\R$
such that
$x\in\im{\Chart}(\CoverMember_j)$
implies
$\linForm{n}(x)=\lambda_j$.
Choose
$\ell_1>\ell_0$
larger than all row indices used by
$\linForm{n}$.
The equation
$\linForm{n}(x)=\lambda_j$
depends only on
$\Head{x}{\ell_1}$
and defines a proper hyperplane in
$\R^{\ell_1}$
independent of time
$v$.
Since
$\AllowedPart$
is open,
we may choose a rational head
$\AvoidHead$
outside this hyperplane with
$\Center(u,\AvoidHead)\in\AllowedPart$
and
$\norm{\Head{\AvoidHead}{\ell_0}-b}_\infty<r/2$.
Choose a positive rational
$r_1$
smaller than both
$r/2$
and the supremum distance from
$\AvoidHead$
to the hyperplane.
If
$x$
satisfies the premise of \eqref{eq:avoid},
then
$\linForm{n}(x)\ne \lambda_j$.
Since
$\Chart(v,x-\LinePoint{v})=x$,
we have
$(v,x-\LinePoint{v})\notin\CoverMember_j$.
Also
$\norm{\Head{x}{\ell_0}-b}_\infty<r_1+r/2<r$.

Now assume that
$\CoverMember_j$
satisfies \eqref{item:blocked}.
Choose
$0<3\delta<\min\set{\rho,h}$.
For
$\ell_0,\delta$
take
$m,\SignPattern$
excluding the sign pattern as in \eqref{item:blocked} of Definition~\ref{def:cover}.
Extend
$b$
to a rational head
$\AvoidHead$
of length
$\ell_1=m+1$
so that for
$\ell_0\le i\le m$
we have
\[
 2\delta<\PatternSign{i} \AvoidHead_i-\max\set{\PatternSign{i} \LinePoint{u}(i),\PatternSign{i} \LinePoint{v_0}(i)}<3\delta.
\]
Since
$0,\Slope_i\in\SlopeRange{i}$,
both
$\LinePoint{u}(i),\LinePoint{v_0}(i)$
belong to
$\LineOrigin_i+u\SlopeRange{i}$
and their absolute difference is at most
$2h$.
Thus the distance from
$\AvoidHead_i$
to the interval is less than
$3\delta$.
We also have
$\abs{\AvoidHead_i-\LinePoint{u}(i)}<2h+3\delta<3h$,
so
$\Center(u,\AvoidHead)\in\AllowedPart$.
Choose a rational number satisfying
$0<r_1<\min\set{r,\delta}$.
Since
$\LinePoint{v}(i)$
lies between the two endpoint values,
the premise of \eqref{eq:avoid} implies
$\PatternSign{i}(x_i-\LinePoint{v}(i))>2\delta-r_1>\delta$.
This proves \eqref{eq:avoid}.
\end{proof}

\subsection{Time-zero slices and parameter regions}\label{subsec:regions}
We use the set
$\IdealKernel{A}{\Negligible}$
of Section~\ref{sec:segments} with
$A=P$.
Here
$\Negligible$
may contain a nonempty open set,
so we examine the interior of
$\IdealKernel{P}{\Negligible}$
directly without invoking Theorem~\ref{cit:ideal}.

\begin{lemma}\label{lem:localize}
Let
$P$
be second countable and let
$\Negligible$
be a
$\sigma$-ideal
on
$P$
containing all meager subsets of
$P$.
Put
\[
 \LargeOpen{P}{\Negligible}=\Int_P\IdealKernel{P}{\Negligible}.
\]
Then
$\LargeOpen{P}{\Negligible}$
is the largest open set none of whose nonempty open subsets belongs to
$\Negligible$.
Moreover,
\[
 P\setminus\LargeOpen{P}{\Negligible}\in\Negligible,\qquad
 \LargeOpen{P}{\Negligible}=\Int_P\cl_P(\LargeOpen{P}{\Negligible}).
\]
\end{lemma}
\begin{proof}
Put
$F=\IdealKernel{P}{\Negligible}$.
In a countable base of
$P$
the union of the elements belonging to
$\Negligible$
is
$P\setminus F$.
Thus
$F$
is closed and
$P\setminus F\in\Negligible$.
Since
$F\setminus\Int_P F$
is closed and nowhere dense,
$P\setminus\Int_P F\in\Negligible$.

For an open set
$U$
the condition that none of its nonempty open subsets belong to
$\Negligible$
is equivalent by the definition of
$F$
to
$U\subseteq F$.
Thus the largest such open set is
$\Int_P F=\LargeOpen{P}{\Negligible}$.
Since
$F$
is closed,
\[
 \Int_P F\subseteq\Int_P\cl_P(\Int_P F)\subseteq\Int_P F.
\]
Hence
$\LargeOpen{P}{\Negligible}=\Int_P\cl_P(\LargeOpen{P}{\Negligible})$.
\end{proof}

For two families
$\Witnesses{+},\Witnesses{-}$
fix a common starting point
$\LineOrigin$,
terminal time
$\EndTime$
and head
$a\in\Q^k$.
To each
$\gamma\in\Witnesses{+}\cup\Witnesses{-}$
associate,
as in Section~\ref{subsec:descent},
a slope
$\LineSlope{\gamma}$,
intervals
$\LineSlopeRange{\gamma}{i}$
for
$i\ge k$
and an open set
$\FiberOpen_\gamma\subseteq\Strip$.
Assume
$\norm{\LineSlope{\gamma}}_\infty\le2$
and
$0,\LineSlope{\gamma}_i\in\LineSlopeRange{\gamma}{i}\subseteq[-2,2]$.
The superscript
$\gamma$
indicates the segment and the subscript
$i$
the row.
For time
$t$
write
$\FiberOpen_{\gamma,t},\LineCenter{\gamma}(t,c),\DropAt{\gamma}(s)$
for the slice,
center and descent time,
respectively.
When
$\FiberOpen_\gamma$
admits a state
$s$
we also say that
$\gamma$
\emph{admits}
$s$.

Take a second countable Baire space
$\ParameterSpace$
and a map
\[
 \ParameterMap\colon\Witnesses{+}\cup\Witnesses{-}\to\ParameterSpace.
\]
For each
$i\ge k$
fix a real-valued function
$\ParameterSlope_i$
and a map
$\ParameterInterval{i}$
whose values are closed intervals in the real line.
Both maps are defined on
$\ParameterSpace$
and are common to the two families.
Assume that
$\ParameterSlope_i$
and the two endpoints of
$\ParameterInterval{i}$
depend continuously on the parameter.
For each
$\gamma$
require
\[
 \LineSlope{\gamma}_i=\ParameterSlope_i(\ParameterMap(\gamma)),\qquad
 \LineSlopeRange{\gamma}{i}=\ParameterInterval{i}(\ParameterMap(\gamma))
 \qquad(i\ge k).
\]
Thus two members with the same parameter have equal slopes and intervals from row
$k$
onward.

For a subfamily
$\WitnessPart\subseteq\Witnesses{+}\cup\Witnesses{-}$
consider all subsets
$\ArrayClosed$
of
$\ParameterSpace$
such that
$\ArrayClosed\cap\im{\ParameterMap}(\WitnessPart)$
is meager in
$\ParameterSpace$.
Denote this ideal by
$\ParamIdeal(\WitnessPart)$
and put
\[
 \Region(\WitnessPart)=\LargeOpen{\ParameterSpace}{\ParamIdeal(\WitnessPart)}.
\]
Even for
$\alpha\in\Region(\WitnessPart)$
there need not be a
$\gamma\in \WitnessPart$
with
$\ParameterMap(\gamma)=\alpha$.

\begin{lemma}\label{lem:regions}
Fix a subfamily
$\WitnessPart$.
Then
$\Region(\WitnessPart)$
is the largest open subset
$\ArrayThird$
of
$\ParameterSpace$
with the following property.
\begin{enumerate}[localimage]
\item\label{cond:local-image} For every nonempty open set
$\ArrayOpen\subseteq \ArrayThird$
the set
$\im{\ParameterMap}(\WitnessPart)\cap \ArrayOpen$
is nonmeager in
$\ParameterSpace$.
\end{enumerate}
Moreover,
$\im{\ParameterMap}(\WitnessPart)\setminus\Region(\WitnessPart)$
is meager.
\end{lemma}
\begin{proof}
The ideal
$\ParamIdeal(\WitnessPart)$
satisfies the hypotheses of Lemma~\ref{lem:localize}.
An open set
$\ArrayOpen$
lies outside
$\ParamIdeal(\WitnessPart)$
precisely when
$\im{\ParameterMap}(\WitnessPart)\cap \ArrayOpen$
is nonmeager.
Thus by Lemma~\ref{lem:localize} the set
$\Region(\WitnessPart)$
is the largest open set satisfying \eqref{cond:local-image} and we have
$\ParameterSpace\setminus\Region(\WitnessPart)\in\ParamIdeal(\WitnessPart)$.
By the definition of
$\ParamIdeal(\WitnessPart)$
the set
\[
 (\ParameterSpace\setminus\Region(\WitnessPart))\cap\im{\ParameterMap}(\WitnessPart)
 =\im{\ParameterMap}(\WitnessPart)\setminus\Region(\WitnessPart)
\]
is meager in
$\ParameterSpace$.
\end{proof}

\begin{proposition}\label{prop:parameters}
For each
$\gamma\in\Witnesses{+}\cup\Witnesses{-}$
consider the following conditions.
\begin{enumerate}[parameters]
\item\label{item:param-endpoint} The endpoint
$\LineCenter{\gamma}(\EndTime,a)$
belongs to
$\FiberOpen_{\gamma,\EndTime}$.
\item\label{item:param-boundary} The boundary
$\partial_{\Strip}\FiberOpen_\gamma$
belongs to
$\SmallSets$.
\item\label{item:param-open} The open set
$\FiberOpen_\gamma$
satisfies \eqref{cond:slice-closure} of Definition~\ref{def:descent-open}.
\end{enumerate}
For the two families consider also the following \emph{disjointness condition on the slices at time zero}.
\begin{enumerate}[disjointslices]
\item\label{cond:disjoint-slices}\label{eq:disjoint-zero} For every
$\lambda\in\Witnesses{+}$
and
$\mu\in\Witnesses{-}$
we have
\[
 \FiberOpen_{\lambda,0}\cap \FiberOpen_{\mu,0}=\EmptySet.
\]
\end{enumerate}
If each
$\gamma\in\Witnesses{+}\cup\Witnesses{-}$
satisfies \eqref{item:param-endpoint},
\eqref{item:param-boundary} and \eqref{item:param-open},
and if \eqref{cond:disjoint-slices} holds,
then
\[
 \Region(\Witnesses{+})\cap\Region(\Witnesses{-})=\EmptySet.
\]
\end{proposition}

\subsection{A game of choosing times and heads}\label{subsec:descent-game}
Under the hypotheses of Proposition~\ref{prop:parameters},
for each
$\gamma\in\Witnesses{+}\cup\Witnesses{-}$
use \eqref{item:param-boundary} to cover
$\partial_{\Strip}\FiberOpen_\gamma$
by a sequence
$\set{\CoverMember_{\gamma,j}}_{j\in\Nzero}$
of closed sets as in Section~\ref{subsec:descent}.
Each term satisfies \eqref{item:plane} or \eqref{item:blocked} and occurs infinitely often.

Define a game for each parameter
$\alpha\in\ParameterSpace$.
For
$i\ge k$,
if necessary,
truncate the slope and endpoints to
$[-2,2]$.
Take as new endpoints the minimum and maximum of the two truncated endpoints and
$0,\ParameterSlope_i(\alpha)$.
This preserves continuity and leaves all values unchanged at the parameters of the two families.
Thus for every
$\alpha$
we may assume
$0,\ParameterSlope_i(\alpha)\in\ParameterInterval{i}(\alpha)\subseteq[-2,2]$.

For
$i<k$
put
$\ParameterSlope_i(\alpha)=0$
and write
$\ParameterSlope(\alpha)=(\ParameterSlope_i(\alpha))_{i\in\Nzero}$.
In the game put
$\LinePoint{u}=\LineOrigin+u\ParameterSlope(\alpha)$.
Use this slope and the intervals
$\ParameterInterval{i}(\alpha)$
to define
$\Center(u,c)$
and
$\AllowedPart$.

The players Plus and Minus proceed as follows at a state
$s$
of Definition~\ref{def:descent}.
Let
$s$
have last time
$t$
and head
$c$
of length
$\ell$.
Times are rational numbers,
heads are finite rational sequences and radii are positive rational numbers.
\begin{enumerate}[gamerules]
\item\label{item:game-time} Plus and then Minus choose their respective times
$0\le r_+,r_-<t$.
Put
$u=\max\set{r_+,r_-}$.
If
$u=0$,
the game ends.
If
$u>0$,
mark this round precisely when
$u=r_+$.
In particular,
we mark the round if the two players choose the same positive time.
\item\label{item:game-tube} For time
$u$
take the index
$j$
of Definition~\ref{def:descent}.
Put
$h=2^{-j}$
and
$v_0=\max\set{0,u-h}$.
Plus and then Minus each choose an integer
$N_\pm\ge\ell$
and a radius
$\rho_\pm$.
Put
\[
 N=\max\set{N_+,N_-},\qquad
 \rho=\min\set{\rho_+,\rho_-,2^{-\ell}}
\]
and use
$u,c,N,\rho,h$
to define the open set
$\AllowedPart$
preceding Lemma~\ref{lem:avoid}.
\item\label{item:game-heads} Plus and then Minus each choose a head
$b_\pm$
and a radius
$d_\pm$.
Write
$L_\pm=\abs{b_\pm}$.
Require
$\Center(u,b_\pm)\in\AllowedPart$
for both players and
\[
 N<L_+<L_-,\qquad
 \norm{\Head{b_-}{L_+}-b_+}_\infty+d_-<d_+.
\]
\item\label{item:game-finish} Finally Plus chooses a head
$\NextHead$
of length
$L>L_-$.
Require
$\Center(u,\NextHead)\in\AllowedPart$
and
\[
 \SupMetric(\Center(u,\NextHead),\Center(u,b_-))<d_-/2,\qquad
 2^{1-L}<d_-/2.
\]
Append
$u$
to the time sequence,
replace the head by
$\NextHead$
and proceed to the next round.
\end{enumerate}
When extending a head
$c$
to a rational sequence of length
$L>\ell$,
we may choose the new entries arbitrarily close to the corresponding entries of
$\LinePoint{u}$.
Since
$\AllowedPart$
is open and contains
$\Center(u,c)$,
in \eqref{item:game-heads} Plus can choose a head
$b_+$
of length
$L_+>N$
satisfying
$\Center(u,b_+)\in\AllowedPart$.
Any positive rational
$d_+$
is allowed.
Similarly Minus can extend
$b_+$
so that
$\Center(u,b_-)\in\AllowedPart$
and choose
$0<d_-<d_+$.
Indeed,
$\Head{b_-}{L_+}=b_+$.
In \eqref{item:game-finish} first choose
$L>L_-$
with
$2^{1-L}<d_-/2$.
Then the open ball about
$\Center(u,b_-)$
of radius
$d_-/2$
meets
$\AllowedPart$,
and we can extend
$b_-$
to length
$L$
so that its center lies in this intersection.
We prove in Lemma~\ref{lem:game-baire} that the set of parameters admitting any fixed finite play is open.

If play ends at
$u=0$,
Plus wins precisely when
\[
 \Center(0,c)\in\bigcup_{\lambda\in\Witnesses{+}}\FiberOpen_{\lambda,0}.
\]
Otherwise Minus wins in this finite play.
The point
$\Center(0,c)$
is independent of
$\alpha$.
In an infinite play Plus wins if only finitely many rounds are marked,
and Minus wins if infinitely many are marked.
A \emph{winning strategy} is a rule for choosing moves in response to the opponent that ensures a win against every play of the opponent.

\begin{lemma}\label{lem:play-descent}
Let
$\SideSign\in\SideSigns$
and
$\gamma\in\Witnesses{\SideSign}$,
and put
$\alpha=\ParameterMap(\gamma)$.
From any state admitted by
$\gamma$
the player of sign
$\SideSign$
has a winning strategy that ensures descent along
$\FiberOpen_\gamma$
at every nonterminal round.
\end{lemma}
\begin{proof}
Since
$\alpha=\ParameterMap(\gamma)$,
the slopes
$\ParameterSlope(\alpha)$
and
$\LineSlope{\gamma}$
agree from row
$k$
onward.
Their difference therefore belongs to
$\NullSeq$.
As
$\abs{c}\ge k$,
we have
\[
 \LinePoint{u}+\NullSeq=\LineOrigin+u\LineSlope{\gamma}+\NullSeq,\qquad
 \Center(u,c)=\LineCenter{\gamma}(u,c).
\]
Moreover,
for
$i\ge k$
we have
$\ParameterInterval{i}(\alpha)=\LineSlopeRange{\gamma}{i}$.
Thus the set in \eqref{eq:allowed} and the set
$\AllowedPart$
are the same for the original segment and for the game.

In \eqref{item:game-time} the player chooses
$\DropAt{\gamma}(s)$.
Since
$u$
is the larger of the two proposed times,
$u\ge\DropAt{\gamma}(s)$
and
$\Center(u,c)\in\FiberOpen_{\gamma,u}$.
If
$u=0$,
the player wins by \eqref{cond:disjoint-slices}.
Let
$u>0$.
In \eqref{item:game-tube} the player chooses two numbers satisfying \eqref{cond:slice-closure}.
Increasing
$N$
and decreasing
$\rho$
preserve \eqref{eq:condition}.
Consequently
$\FiberOpen_{\gamma,u}\cap\AllowedPart$
is open and dense in
$\AllowedPart$.

To avoid the closed set
$\CoverMember_{\gamma,j}$,
express
$x$
in coordinates
$(v,x-\LineOrigin-v\LineSlope{\gamma})$
along the original segment.
Apply Lemma~\ref{lem:avoid} on this segment to choose the player's head
$b_\ast$
and radius
$d_\ast$
to satisfy the following condition.
\begin{enumerate}[gameavoid]
\item\label{cond:game-avoid} For every
$v\in[v_0,u]$
and
$x\in\LineOrigin+v\LineSlope{\gamma}+\NullSeq$,
if
$\norm{\Head{x}{\abs{b_\ast}}-b_\ast}_\infty\le d_\ast$,
then
\[
 (v,x-\LineOrigin-v\LineSlope{\gamma})\notin\CoverMember_{\gamma,j}.
\]
\end{enumerate}
We describe the choices for the two players separately.
\begin{itemize}
\item For Plus,
take a head with center in
$\AllowedPart$
and length at least
$N$.
With this head and radius
$1$
use Lemma~\ref{lem:avoid} to meet \eqref{cond:game-avoid} by a choice of
$b_+,d_+$.
After Minus chooses
$b_-,d_-$,
use the density and openness of
$\FiberOpen_{\gamma,u}\cap\AllowedPart$.
In the open ball about
$\Center(u,b_-)$
of radius
$d_-/2$
take a center
$\Center(u,\NextHead)$
belonging to
$\FiberOpen_{\gamma,u}\cap\AllowedPart$.
By Lemma~\ref{lem:dense-centers},
choosing
$L>L_-$
with
$2^{1-L}<d_-/2$
allows a head of length at least
$L$.
This ensures \eqref{item:game-finish}.
\item For Minus,
apply to
$b_+$
with radius
$d_+/2$
the conclusion of Lemma~\ref{lem:avoid} to obtain
$\AvoidHead,\widehat d$.
This pair satisfies \eqref{cond:game-avoid}.
Taking in \eqref{eq:avoid} the values
$v=u$
and
$x=\Center(u,\AvoidHead)$
yields
$\norm{\Head{\AvoidHead}{L_+}-b_+}_\infty<d_+/2$.
Put
$\eta=\min\set{\widehat d/3,d_+/8}$.
Require
\[
 \begin{gathered}
 L_->\abs{\AvoidHead},\quad \Center(u,b_-)\in\FiberOpen_{\gamma,u}\cap\AllowedPart,\\
 \SupMetric(\Center(u,b_-),\Center(u,\AvoidHead))<\eta
 \end{gathered}.
\]
The density and openness of
$\FiberOpen_{\gamma,u}\cap\AllowedPart$
together with Lemma~\ref{lem:dense-centers} allow us to choose
$b_-$
satisfying these conditions.
Next choose
$0<d_-<\eta$
so that the open ball in the slice with center
$\Center(u,b_-)$
and radius
$d_-$
is contained in
$\FiberOpen_{\gamma,u}$.
Now
$\norm{\Head{b_-}{L_+}-b_+}_\infty+d_-<d_+/2+2\eta<d_+$.
Moreover,
if the first
$L_-$
entries of
$x$
are within distance
$d_-$
of
$b_-$,
then the first
$\abs{\AvoidHead}$
entries are within distance
$2\eta<\widehat d$
of
$\AvoidHead$.
Thus
$b_-,d_-$
also satisfies \eqref{cond:game-avoid}.
If the final move of Plus satisfies \eqref{item:game-finish},
then
$\Center(u,\NextHead)\in\FiberOpen_{\gamma,u}$.
\end{itemize}

In either case
$\gamma$
admits the next state.
On the left of Figure~\ref{fig:game-heads} we show the order of choice of heads.
On the right we show the order of the estimates for the sequence
$x$.
Condition \eqref{item:time} of Definition~\ref{def:descent} follows from the choices of
$u$
and
$L$.
Condition \eqref{item:play} follows from
$\Center(u,\NextHead)\in\AllowedPart$
and
$\rho\le2^{-\ell}$.
If
$\norm{\Head{x}{L}-\NextHead}_\infty\le2^{1-L}$,
then applying \eqref{item:game-finish} and \eqref{item:game-heads} successively yields
\[
 \norm{\Head{x}{L_-}-b_-}_\infty<d_-/2+d_-/2=d_-,
 \qquad \norm{\Head{x}{L_+}-b_+}_\infty<d_+.
\]
Now \eqref{cond:game-avoid} for the player following the strategy implies \eqref{item:avoid}.

In an infinite descent,
by Lemma~\ref{lem:limit} only finitely many rounds satisfy
$u=\DropAt{\gamma}(s)$.
For Plus these are precisely the marked rounds.
For Minus every unmarked round satisfies
$u=\DropAt{\gamma}(s)$.
Hence the strategy wins for either player.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
 \node at (2.4,3.02) {Heads and lengths};
 \node at (8.28,3.02) {Bounds on initial segments};
 \foreach \y/\edge/\turn/\head/\len in {2.2/2.05/Plus/b_+/L_+,1.1/3.18/Minus/b_-/L_-,0/4.31/Plus/\NextHead/L}{
   \node[left] at (.03,\y) {\turn};
   \draw (.14,\y-.31) rectangle (\edge,\y+.31);
   \node at ({(.14+\edge)/2},\y) {$\head$};
   \node[right] at (\edge,\y) {$\len$};}
 \draw[densely dotted] (2.05,1.89)--(2.05,1.41) (3.18,.79)--(3.18,.31);
 \draw[->] (-.38,1.89)--(-.38,1.41);
 \draw[->] (-.38,.79)--(-.38,.31);
 \node at (8.28,2.2) {$\norm{\Head{x}{L_+}-b_+}_\infty<d_+$};
 \node at (8.28,1.1) {$\norm{\Head{x}{L_-}-b_-}_\infty<d_-$};
 \node at (8.28,0) {$\norm{\Head{x}{L}-\NextHead}_\infty\le 2^{1-L}$};
 \draw[->,thick] (8.28,.29)--(8.28,.81);
 \draw[->,thick] (8.28,1.39)--(8.28,1.91);
\end{tikzpicture}
\caption{Once the time
$u>0$
is fixed,
Plus,
Minus and Plus choose heads in that order.
The widths on the left indicate only the relative lengths of the heads.
On the right,
reading upward,
we shorten the initial segment of
$x$
to deduce both players' bounds from the estimate for the final head
$\NextHead$.}\label{fig:game-heads}
\end{figure}

\subsection{Winning strategies and parameter regions}\label{subsec:proof-parameters}
A set has the \emph{Baire property} if its symmetric difference with some open set is meager.
Equip
$\Baire$
with the topology of the countable product of the discrete space
$\yoomega$.

\begin{theorem}[{Kastner and Lyons \cite[Theorem~1, p.~1]{KastnerLyons}}]\label{cit:games}
Let
$Z$
be Polish and
$B$
a Borel subset of
$Z\times\Baire$.
For each
$z\in Z$
two players alternately choose natural numbers,
producing a sequence
$w\in\Baire$.
The second player wins exactly when
$(z,w)\in B$.
Then the set of
$z$
for which the second player has a winning strategy has the Baire property in
$Z$.
\end{theorem}

\begin{lemma}\label{lem:game-baire}
For the game of Section~\ref{subsec:descent-game} starting at the initial state,
the set
$\WinningSet$
of parameters for which Minus has a winning strategy has the Baire property in
$\ParameterSpace$.
\end{lemma}
\begin{proof}
Let Plus play first and Minus second.
Code each finite sequence of integers and rationals specifying a move by a natural number.
Between consecutive moves of the same player insert a turn on which the opponent must play
$0$.
The first player to make an illegal move loses.
Ignore moves after the outcome is decided.

For each finite play
$s$
let the set of parameters admitting
$s$
be
$\GameOpen_s$.
In each row
$i$
at or beyond the length of a head,
the entry of the center in row
$i$
equals
$\LinePoint{u}(i)$
and belongs to the permitted interval.
Two centers agree beyond the longer head.
Thus the parameter-dependent requirements for
$s$
are strict inequalities involving only finitely many rows.
Since slopes and interval endpoints vary continuously,
$\GameOpen_s$
is open.

If play ends at time zero,
the finite play determines the winner because
$\Center(0,c)$
is independent of the parameter.
There are only countably many finite plays.
In a legal infinite play Minus wins exactly when for every
$n$
some round at or after round
$n$
is marked.
Thus the set of pairs
$(\alpha,w)$
in which Minus wins is Borel in
$\ParameterSpace\times\Baire$.
This test does not involve the choice of moves for the individual sets
$\FiberOpen_\gamma$.

The case
$\ParameterSpace=\EmptySet$
is immediate.
If
$\ParameterSpace$
is Polish,
apply Theorem~\ref{cit:games}.
Now let
$\ParameterSpace$
be a nonempty second countable Baire space.
For
$\ParameterSpace$
choose a countable base
$\set{\ArrayOpen_n}_{n\in\Nzero}$
and put
\[
 \begin{gathered}
 \GameDomain=\ParameterSpace\setminus\bigcup_{n\in\yoomega}\partial_{\ParameterSpace} \ArrayOpen_n,
 \qquad \GameCode\colon \GameDomain\to\BinarySpace,\\
 \GameCode(\alpha)_n=\ind_{\ArrayOpen_n}(\alpha),
 \qquad Z=\cl_{\BinarySpace}(\im{\GameCode}(\GameDomain))
 \end{gathered}.
\]
Then
$\GameDomain$
is dense with meager complement.
Each
$\ArrayOpen_n\cap \GameDomain$
is clopen in
$\GameDomain$,
so
$\GameCode$
is continuous,
and
$Z$
is Polish.
In place of each
$\GameOpen_s$
use
\[
 \CodedGameOpen_s=\bigcup_{n:\ArrayOpen_n\subseteq \GameOpen_s}\set{z\in Z\mid z_n=1}
\]
to define a Borel winning set for the second player over
$Z$.
Indeed,
for
$\alpha\in\GameDomain$
we have
$\GameCode(\alpha)\in\CodedGameOpen_s$
exactly when
$\alpha\in\ArrayOpen_n\subseteq\GameOpen_s$
for some
$n$.
Since
$\set{\ArrayOpen_n}_{n\in\Nzero}$
is a base,
\[
 \inv{\GameCode}(\CodedGameOpen_s)=\GameDomain\cap\GameOpen_s.
\]
Thus the legal finite plays and outcomes agree for
$\alpha$
and
$\GameCode(\alpha)$.
In
$Z$
denote the set of parameters for which the second player has a winning strategy by
$\CodedWinningSet$.
Then
\[
 \inv{\GameCode}(\CodedWinningSet)=\GameDomain\cap\WinningSet.
\]

In
$Z$
take a closed nowhere dense set
$F$.
Then
$\inv{\GameCode}(F)$
is closed in
$\GameDomain$.
We show that this inverse image has empty interior.
Let
$\ArrayOpen_n\cap\GameDomain\ne\EmptySet$
and put
$V_n=\set{z\in Z\mid z_n=1}$.
By the definition of
$\GameCode$
we have
\[
 \im{\GameCode}(\ArrayOpen_n\cap\GameDomain)
 =\im{\GameCode}(\GameDomain)\cap V_n.
\]
Since
$V_n$
is nonempty and open in
$Z$
and
$\im{\GameCode}(\GameDomain)$
is dense in
$Z$,
the right-hand side is dense in
$V_n$.
As
$F$
is closed with empty interior,
$V_n\setminus F$
is nonempty and open.
Hence the left-hand side meets
$V_n\setminus F$.
Thus
$\ArrayOpen_n\cap\GameDomain$
is not contained in
$\inv{\GameCode}(F)$.

Since
$\GameDomain$
is dense in
$\ParameterSpace$,
a set nowhere dense in
$\GameDomain$
is nowhere dense in
$\ParameterSpace$.
Thus the inverse image of each meager subset of
$Z$
is meager in
$\ParameterSpace$.
By Theorem~\ref{cit:games} the set
$\CodedWinningSet$
has the Baire property.
Inverse images of open sets are open in
$\GameDomain$
and
$\ParameterSpace\setminus\GameDomain$
is meager,
so
$\WinningSet$
also has the Baire property.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:parameters}]
By \eqref{item:param-endpoint} each
$\gamma$
admits the initial state.
Both players cannot have winning strategies for the same game.
Hence Lemma~\ref{lem:play-descent} implies
\[
 \im{\ParameterMap}(\Witnesses{-})\subseteq\WinningSet,\qquad
 \im{\ParameterMap}(\Witnesses{+})\cap\WinningSet=\EmptySet.
\]
By Lemma~\ref{lem:game-baire} there is an open set
$\ArrayOpen\subseteq\ParameterSpace$
whose symmetric difference with
$\WinningSet$
is meager in
$\ParameterSpace$.
Put
\[
 \CommonRegion=\Region(\Witnesses{+})\cap\Region(\Witnesses{-}).
\]
For the sake of contradiction,
suppose that
$\CommonRegion\ne\EmptySet$.

If
$\CommonRegion\cap\ArrayOpen\ne\EmptySet$,
then
\[
 \im{\ParameterMap}(\Witnesses{+})\cap(\CommonRegion\cap\ArrayOpen)
 \subseteq\ArrayOpen\setminus\WinningSet.
\]
The right-hand side is meager.
Since
$\CommonRegion\cap\ArrayOpen$
is a nonempty open subset of
$\Region(\Witnesses{+})$,
by \eqref{cond:local-image} of Lemma~\ref{lem:regions} the left-hand side is nonmeager.
If instead
$\CommonRegion\cap\ArrayOpen=\EmptySet$,
then
\[
 \im{\ParameterMap}(\Witnesses{-})\cap\CommonRegion
 \subseteq\WinningSet\setminus\ArrayOpen.
\]
The right-hand side is meager.
Since
$\CommonRegion$
is a nonempty open subset of
$\Region(\Witnesses{-})$,
by \eqref{cond:local-image} the left-hand side is nonmeager.
Both cases lead to a contradiction.
\end{proof}

\subsection{Common moves in one round of descent}\label{subsec:joint}
For a single round we fix a negative segment and examine which subfamilies of positive segments admit the same moves.
\begin{lemma}\label{lem:joint}
Under the hypotheses of Proposition~\ref{prop:parameters} specify countably many pairs consisting of a state
$s$
and a subfamily
$\WitnessPart\subseteq\Witnesses{+}$
whose members admit
$s$.
For these pairs
$(s,\WitnessPart)$
there exists a meager set
$\BadParameters\subseteq\ParameterSpace$
with the following property.

For each specified pair
$(s,\WitnessPart)$
and each
$\mu\in\Witnesses{-}$
put
$\alpha=\ParameterMap(\mu)$.
If
$\mu$
admits
$s$
and
$\alpha\in\Region(\WitnessPart)\setminus \BadParameters$,
then there exist a rational number
$\PositiveTime$
and a state
$s_1$
with the following properties.
\begin{enumerate}[joint]
\item\label{item:joint-time} \emph{\JointTime}.
The last time recorded in the new state
$s_1$
is
$u=\max\set{\PositiveTime,\DropAt{\mu}(s)}>0$.
\item\label{item:joint-minus} \emph{\NegativeStep}.
The state
$s$
descends to
$s_1$
along
$\FiberOpen_\mu$.
\item\label{item:joint-plus} \emph{\PositiveRegion}.
For the positive subfamily
\[
 \WitnessPart_*=\set{\lambda\in \WitnessPart\mid \DropAt{\lambda}(s)=\PositiveTime,\
          s\text{ descends to }s_1\text{ along }\FiberOpen_\lambda}
\]
we have
$\alpha\in\Region(\WitnessPart_*)$.
\end{enumerate}
\end{lemma}
\begin{proof}
For each specified pair
$(s,\WitnessPart)$
and each
$\lambda\in \WitnessPart$
fix a strategy for Plus as in the proof of Lemma~\ref{lem:play-descent}.
For a finite play
$w$
within a single round,
consider those
$\lambda\in \WitnessPart$
for which
$w$
is legal at
$\ParameterMap(\lambda)$
and Plus follows this strategy.
Denote their family by
$\WitnessPart_w$.
For the empty play
$\WitnessPart_\EmptySet=\WitnessPart$.
Let
$\GameOpen_w$
be the open set of parameters admitting from state
$s$
the play
$w$.

On a turn of Plus,
as the next move
$m$
varies we have
$\WitnessPart_w=\bigcup_m \WitnessPart_{\AppendLetter{w}{m}}$.
Thus
\[
 \Region(\WitnessPart_w)\setminus\bigcup_m\Region(\WitnessPart_{\AppendLetter{w}{m}})
\]
is nowhere dense.
Indeed,
this difference is relatively closed in
$\Region(\WitnessPart_w)$.
If it contained a nonempty open set,
each
$\im{\ParameterMap}(\WitnessPart_{\AppendLetter{w}{m}})$
would be meager there by Lemma~\ref{lem:regions}.
Their union would also be meager there,
contradicting \eqref{cond:local-image}.
Over all specified pairs and finite plays take these differences at turns of Plus together with all boundaries
$\partial_{\ParameterSpace}\GameOpen_w$
for either player.
Denote their union by
$\BadParameters$.
There are only countably many pairs and plays,
so
$\BadParameters$
is meager.

Take
$(s,\WitnessPart),\mu,\alpha$
as in the hypothesis.
We preserve
$\alpha\in\Region(\WitnessPart_w)$
while extending the play
$w$.
On a turn of Plus,
since
$\alpha\notin \BadParameters$,
we can ensure
$\alpha\in\Region(\WitnessPart_{\AppendLetter{w}{m}})$
by choosing a move
$m$.
Put
$v=\AppendLetter{w}{m}$.
Since
$\im{\ParameterMap}(\WitnessPart_v)\subseteq \GameOpen_v$,
we have by Lemma~\ref{lem:regions} that
$\alpha\in\Region(\WitnessPart_v)\subseteq\cl_{\ParameterSpace}(\GameOpen_v)$.
As
$\partial_{\ParameterSpace}\GameOpen_v\subseteq \BadParameters$,
it follows that
$\alpha\in \GameOpen_v$,
so this move is legal.

On a turn of Minus use the strategy of Lemma~\ref{lem:play-descent} for
$\mu$
to choose a move
$m$.
Then
\[
 \WitnessPart_{\AppendLetter{w}{m}}=\WitnessPart_w\cap\inv{\ParameterMap}(\GameOpen_{\AppendLetter{w}{m}}),\qquad
 \alpha\in\Region(\WitnessPart_w)\cap \GameOpen_{\AppendLetter{w}{m}}\subseteq\Region(\WitnessPart_{\AppendLetter{w}{m}}),
\]
where the last inclusion follows from Lemma~\ref{lem:regions}.

Let
$w$
be the completed round.
Since
$\alpha\in\Region(\WitnessPart_w)$,
we have
$\WitnessPart_w\ne\EmptySet$.
Denote the time proposed by Plus by
$\PositiveTime$.
If
$u=0$,
every member of
$\WitnessPart_w$
would admit the same time-zero center as
$\mu$,
contradicting \eqref{cond:disjoint-slices}.
Hence
$u>0$.
Let
$s_1$
be the resulting state.
By the proof of Lemma~\ref{lem:play-descent},
for
$\mu$
and for every member of
$\WitnessPart_w$
we can descend from
$s$
to
$s_1$.
This proves \eqref{item:joint-time} and \eqref{item:joint-minus}.
The strategy of Plus and the choice of
$\PositiveTime$
imply
$\WitnessPart_w\subseteq\WitnessPart_*$.
Thus
$\alpha\in\Region(\WitnessPart_w)\subseteq\Region(\WitnessPart_*)$,
which proves \eqref{item:joint-plus}.
\end{proof}
\section{Choosing branches that avoid meager sets}\label{sec:branches}
In Section~\ref{sec:segments} we defined
$\BranchTails{p}$
as the set of tails
$\gamma$
satisfying
$p\Concat\gamma\in\BranchClass$.
We now restrict the tails allowed at each
$p\in\Tree$.
As we extend a finite word
$p$
by successively appending
$b_0,b_1,\ldots$,
at each node we impose a condition on the tail starting there.
For example,
the first two nodes use the following tails.
\begin{itemize}
\item At
$p$
we use
$(b_0,b_1,b_2,\ldots)$.
\item At
$\AppendLetter{p}{b_0}$
we delete the first Cantor letter and use
$(b_1,b_2,\ldots)$.
\end{itemize}
Each tail determines an array that must avoid a prescribed meager set.

\subsection{Conditions on the tail at each node}\label{subsec:tail-avoid}
In Section~\ref{subsec:rows} we denoted column
$i$
of the array by
\[
 \NodeColumn{i}=(\RowEntry{j}{i})_{j\in\Nzero}\in\ColumnSpace,
 \qquad \ColumnSpace=\ColumnSequence.
\]
Equip
$\ColumnSpace$
with the product topology of copies of the discrete three-point space.
Starting at
$p$
follow the tail
$\gamma=(b_0,b_1,\ldots)$
and list from left to right the columns of the successive nodes reached.
This yields the array
\[
 \TailMap{p}{0}(\gamma)
 =\bigl(\NodeColumn{\AppendLetter{p}{b_0}},
         \NodeColumn{p\Concat(b_0,b_1)},\ldots\bigr)
 \in\Params{0}=\ColumnSpace^{\yoomega}.
\]
Composing with the map deleting the first
$k$
rows from every column,
we obtain
\[
 \TailMap{p}{k}\colon\TreePaths{\Tree}\to
 \Params{k}=\bigl(\Alphabet^{\set{i\in\yoomega\mid i\ge k}}\bigr)^{\yoomega}.
\]
Equip
$\Params{k}$
with the product topology.
For
$k_1\ge k$
the projection from
$\Params{k}$
deleting the rows of index less than
$k_1$
is a continuous open surjection
$\proj_{k_1}\colon\Params{k}\to\Params{k_1}$
satisfying
$\proj_{k_1}\circ\TailMap{p}{k}=\TailMap{p}{k_1}$.

At each finite word
$q\in\Tree$
prescribe a meager set
$\ForbiddenSet{q}\subseteq\Params{0}$
to be avoided and put
$\Forbidden=\set{\ForbiddenSet{q}}_{q\in\Tree}$.
Among the tails
$\gamma=(b_j)_{j\in\Nzero}$
in
$\BranchTails{p}$
denote by
$\Survivors{p}(\Forbidden)$
those satisfying the following \emph{avoidance condition}.
\begin{enumerate}[avoidforbidden]
\item\label{cond:avoid-forbidden} For each
$n\in\yoomega$
put
$q=p\Concat(\Head{\gamma}{n})$.
Then
\[
 \TailMap{q}{0}\bigl((b_{n+h})_{h\in\Nzero}\bigr)\notin\ForbiddenSet{q}.
\]
\end{enumerate}
Put
$q_n=p\Concat(\Head{\gamma}{n})$
(see Figure~\ref{fig:tail-arrays}).
In the array starting at
$q_n$
the first column corresponds to the next node
$q_{n+1}$.
For
$n=0$
the array
$\TailMap{p}{0}(\gamma)$
must avoid
$\ForbiddenSet{p}$.
For
$n=1$
the same array with the first column deleted must avoid
$\ForbiddenSet{\AppendLetter{p}{b_0}}$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
 \node at (.46,3.10) {$q_0=p$};
 \foreach \i/\x in {1/2.72,2/4.72,3/6.72}
   \node at (\x,3.10) {$q_\i$};
 \node at (8.38,3.10) {$\cdots$};
 \foreach \a/\b/\i in {1.20/2.31/0,3.12/4.31/1,5.12/6.31/2,7.12/8.02/3}
   \draw[->] (\a,3.10)--(\b,3.10) node[midway,above] {$b_\i$};
 \node at (.46,2.16) {Start};
 \node at (5,2.16) {Columns along the branch};
 \node at (10.05,2.16) {Avoidance};
 \foreach \x in {2.72,4.72,6.72}
   \draw[densely dotted] (\x,2.76)--(\x,2.46) (\x,1.92)--(\x,1.72);
 \foreach \i/\row/\start in {0/1.4/1.72,1/.51/3.72,2/-.38/5.72}{
   \node at (.46,\row) {$q_\i$};
   \draw (\start,\row-.32) rectangle (8.91,\row+.32);
   \foreach \j/\x in {1/2.72,2/4.72,3/6.72}{
     \ifnum\j>\i
      \draw (\x+1,\row-.32)--(\x+1,\row+.32);
      \node at (\x,\row) {$\NodeColumn{q_\j}$};
     \fi}
   \node at (8.32,\row) {$\cdots$};
   \node at (10.05,\row) {$\notin\ForbiddenSet{q_\i}$};}
\end{tikzpicture}
\caption{Three arrays with different starting nodes on one branch.
Each box represents one column.
Passing from
$q_n$
to
$q_{n+1}$
deletes the first column and changes the forbidden set from
$\ForbiddenSet{q_n}$
to
$\ForbiddenSet{q_{n+1}}$.}\label{fig:tail-arrays}
\end{figure}

We use the following theorem to examine the condition after fixing the first column.

\begin{theorem}[{Kechris \cite[Lemma~8.42]{Kechris}}]\label{cit:sections}
Let
$P$
be a topological space and let
$Q$
be second countable.
If
$G$
is dense and open in
$P\times Q$,
then there is a meager set
$N\subseteq P$
such that for each
$z\in P\setminus N$
the section
$\set{y\in Q\mid(z,y)\in G}$
is dense and open in
$Q$.
\end{theorem}

\begin{lemma}\label{lem:branches}
For every family
$\Forbidden=\set{\ForbiddenSet{q}}_{q\in\Tree}$
of meager sets and every finite word
$p\in\Tree$
there exists a tail satisfying \eqref{cond:avoid-forbidden}.
In other words,
$\Survivors{p}(\Forbidden)\ne\EmptySet$.
\end{lemma}
\begin{proof}
For each
$q\in\Tree$
choose in
$\Params{0}$
a sequence
$\set{\ClosedArray_{q,j}}_{j\in\Nzero}$
of closed nowhere dense sets such that
$\ForbiddenSet{q}\subseteq\bigcup_{j\in\yoomega}\ClosedArray_{q,j}$.
Put
$\TailOpen{q}{j}=\Params{0}\setminus \ClosedArray_{q,j}$.
Each
$\TailOpen{q}{j}$
is dense and open in
$\Params{0}$
and
\[
 \bigcap_{j\in\yoomega}\TailOpen{q}{j}\subseteq\Params{0}\setminus\ForbiddenSet{q}.
\]

For
$p\preceq q\preceq r$
denote the columns fixed strictly after
$q$
through
$r$
by
$\PathColumns{q}{r}=(\NodeColumn{\Head{r}{h}})_{\abs{q}<h\le\abs{r}}$
and put
\[
 \TailSection{q}{j}{r}
 =\set{\alpha\in\Params{0}\mid\PathColumns{q}{r}\Concat\alpha\in\TailOpen{q}{j}}.
\]
For a finite word
$r$
extending
$p$
consider the following \emph{density condition on sections}.
\begin{enumerate}[densesections]
\item\label{cond:dense-sections} For every
$q$
satisfying
$p\preceq q\preceq r$
and every
$j\in\yoomega$
the set
$\TailSection{q}{j}{r}$
is dense and open in
$\Params{0}$.
\end{enumerate}
At the starting node
$p$
we have
$\TailSection{p}{j}{p}=\TailOpen{p}{j}$,
so \eqref{cond:dense-sections} holds.

Assume that
$r$
satisfies \eqref{cond:dense-sections}.
Associate the array
$(z_0,z_1,\ldots)$
with the pair
$(z_0,(z_1,z_2,\ldots))$
to identify
$\Params{0}$
with
$\ColumnSpace\times\Params{0}$.
The second factor
$\Params{0}$
is second countable.
Apply Theorem~\ref{cit:sections} to
$\TailSection{q}{j}{r}$,
denote the resulting meager set by
$\ColumnFailure{q}{j}{r}\subseteq\ColumnSpace$
and put
\[
 \BadColumns{r}=\bigcup_{p\preceq q\preceq r}\ \bigcup_{j\in\yoomega}\ColumnFailure{q}{j}{r}.
\]
There are only finitely many possibilities for
$q$
since it is an initial segment of
$r$.
Thus
$\BadColumns{r}$
is meager in
$\ColumnSpace$.
If a child
$i$
of
$r$
satisfies
$\NodeColumn{i}\notin\BadColumns{r}$,
then each section
\[
 \TailSection{q}{j}{i}=\set{\alpha\in\Params{0}\mid
    (\NodeColumn{i},\alpha)\in\TailSection{q}{j}{r}}
 \qquad(p\preceq q\preceq r,\ j\in\yoomega)
\]
is dense and open in
$\Params{0}$.
Since
$\TailSection{i}{j}{i}=\TailOpen{i}{j}$
is also dense and open in
$\Params{0}$,
the node
$i$
satisfies \eqref{cond:dense-sections}.
Consequently,
for any nonempty open subset
$\ColumnOpen$
of
$\ColumnSpace$
we can maintain \eqref{cond:dense-sections} by choosing a child
$i$
of
$r$
such that
$\NodeColumn{i}\in \ColumnOpen$.
Indeed,
applying \eqref{item:category} of Lemma~\ref{lem:rows} to the meager set
$\BadColumns{r}$
yields
$\yoconti$
children
$i$
satisfying
$\NodeColumn{i}\in\ColumnOpen\setminus\BadColumns{r}$.

Now fix
$p\preceq q\preceq r$
and
$j$.
Inside the dense open set
$\TailSection{q}{j}{r}$
take a nonempty basic open set
\[
 \ColumnOpen_0\times\cdots\times \ColumnOpen_{m-1}\times\Params{0}
 \qquad(\ColumnOpen_i\subseteq\ColumnSpace).
\]
Put
$s_0=r$.
For each
$0\le h<m$
choose a child
$s_{h+1}$
of
$s_h$
so that
$\NodeColumn{s_{h+1}}\in\ColumnOpen_h$
and
$s_{h+1}$
satisfies \eqref{cond:dense-sections}.
Put
$s=s_m$.
For every
$\alpha\in\Params{0}$
we have
\[
 \PathColumns{r}{s}\Concat\alpha
 \in\ColumnOpen_0\times\cdots\times\ColumnOpen_{m-1}\times\Params{0}
 \subseteq\TailSection{q}{j}{r},
\]
so
$\TailSection{q}{j}{s}=\Params{0}$.
Furthermore,
if
$s\preceq t$,
then
\[
 \TailSection{q}{j}{t}
 =\set{\alpha\in\Params{0}\mid\PathColumns{s}{t}\Concat\alpha\in\TailSection{q}{j}{s}}
 =\Params{0}.
\]

For each finite binary sequence
$a\in\BinaryTree$
construct a finite word
$r_a$
recursively.
Put
$r_{\EmptySet}=p$.
Let
$\abs{a}=n$
and assume that
$r_a$
satisfies \eqref{cond:dense-sections}.
In
$\ColumnSpace$
take disjoint nonempty open sets
$\ColumnOpen_0,\ColumnOpen_1$.
For
$h=0,1$
choose a child
$i_h$
of
$r_a$
such that
$\NodeColumn{i_h}\in\ColumnOpen_h$
and \eqref{cond:dense-sections} still holds.
Consider the conditions
\[
 p\preceq q\preceq r_a,\qquad \abs{q}\le\abs{p}+n,\qquad j\le n
\]
on pairs
$(q,j)$.
List the finitely many such pairs.
For each
$h=0,1$
start from
$i_h$.
For each pair
$(q,j)$
on the list extend the current word
$r$
to a word
$s$
satisfying \eqref{cond:dense-sections} and
$\TailSection{q}{j}{s}=\Params{0}$.
The equalities already obtained persist under further extensions of
$s$.
Denote the final word by
$r_{\AppendLetter{a}{h}}$.

For each
$u\in\BinarySpace$
put
$\TreeEmbedding(u)=\bigcup_{n\in\yoomega}r_{\Head{u}{n}}$.
We have
$\abs{r_{\Head{u}{n}}}\ge\abs{p}+n$,
and
$r_{\AppendLetter{a}{0}}$
and
$r_{\AppendLetter{a}{1}}$
extend distinct children of
$r_a$.
Thus
$\TreeEmbedding$
is a continuous injection into
$\TreePaths{\Tree}$.
Fix
$p\preceq q\preceq\TreeEmbedding(u)$
and
$j\in\yoomega$.
If
$n\ge\max\set{\abs{q}-\abs{p},j}$,
then
$q\preceq r_{\Head{u}{n}}$,
and stage
$n$
of the recursion ensures
\[
 \TailSection{q}{j}{r_{\Head{u}{(n+1)}}}=\Params{0}.
\]
Put
$r=r_{\Head{u}{(n+1)}}$
and write
$\TreeEmbedding(u)=q\Concat\gamma_q=r\Concat\gamma_r$.
By the definition of
$\TailSection{q}{j}{r}$
we have
\[
 \TailMap{q}{0}(\gamma_q)
 =\PathColumns{q}{r}\Concat\TailMap{r}{0}(\gamma_r)\in\TailOpen{q}{j}.
\]
This holds for every
$j$,
so
$\TailMap{q}{0}(\gamma_q)\notin\ForbiddenSet{q}$.

Since
$\im{\TreeEmbedding}(\BinarySpace)$
is homeomorphic to Cantor space,
by Lemma~\ref{lem:branch-split} we can choose
$u$
such that
$\TreeEmbedding(u)\in\BranchClass$.
Writing
$\TreeEmbedding(u)=p\Concat\gamma$,
we obtain
$\gamma\in\Survivors{p}(\Forbidden)$.

\end{proof}

\begin{lemma}\label{lem:first-column}
Let
$p\in\Tree$
and
$D\subseteq\LetterSet$.
The following conditions are equivalent.
\begin{enumerate}[columns]
\item\label{item:columns-large} The set
$\set{\NodeColumn{\AppendLetter{p}{b}}\mid b\in D}$
is nonmeager in
$\ColumnSpace$.
\item\label{item:columns-avoid} For every family
$\Forbidden$
of forbidden sets there is a tail in
$\Survivors{p}(\Forbidden)$
whose first letter belongs to
$D$.
\end{enumerate}
\end{lemma}
\begin{proof}
Assume \eqref{item:columns-large} and use the identification
$\Params{0}=\ColumnSpace\times\Params{0}$.
For each
$z\in\ColumnSpace$
put
\[
 (\ForbiddenSet{p})_z=\set{\alpha\in\Params{0}\mid(z,\alpha)\in\ForbiddenSet{p}}.
\]
Cover
$\ForbiddenSet{p}$
by countably many closed nowhere dense sets.
Apply Theorem~\ref{cit:sections} to their complements and denote the union of the resulting meager exceptional sets by
$\ColumnNull$.
If
$z\notin\ColumnNull$,
the section at
$z$
of each closed nowhere dense set is nowhere dense.
Thus
$(\ForbiddenSet{p})_z$
is meager in
$\Params{0}$.

Since
$\ColumnNull$
is meager in
$\ColumnSpace$,
by \eqref{item:columns-large} we can ensure
$\NodeColumn{\AppendLetter{p}{b}}\notin\ColumnNull$
for some
$b\in D$.
Put
$i=\AppendLetter{p}{b}$
and
$z=\NodeColumn{i}$.
Change only the forbidden set at
$i$,
replacing it by
\[
 \ForbiddenSet{i}\cup(\ForbiddenSet{p})_z.
\]
This is still meager.
By Lemma~\ref{lem:branches},
starting at
$i$
we can meet \eqref{cond:avoid-forbidden} for the enlarged family by a tail
$\gamma$.
In particular,
$\TailMap{i}{0}(\gamma)\notin(\ForbiddenSet{p})_z$,
so
\[
 \TailMap{p}{0}(\PrependLetter{b}{\gamma})=(z,\TailMap{i}{0}(\gamma))\notin\ForbiddenSet{p}.
\]
This verifies the condition at the starting node
$p$.
We enlarged the forbidden set at
$i$
and left those at all proper extensions of
$i$
unchanged.
Thus
$\gamma\in\Survivors{i}(\Forbidden)$
and
$\PrependLetter{b}{\gamma}\in\Survivors{p}(\Forbidden)$.

Conversely,
assume that the set in \eqref{item:columns-large} is meager.
Put
\[
 \ForbiddenSet{p}=\set{\NodeColumn{\AppendLetter{p}{b}}\mid b\in D}\times\Params{0}
\]
and for
$q\ne p$
put
$\ForbiddenSet{q}=\EmptySet$.
Every tail with first letter in
$D$
produces an array in
$\ForbiddenSet{p}$.
Thus \eqref{item:columns-avoid} fails.
\end{proof}

\subsection{Restrictions on tails and parameter regions}\label{subsec:tail-sets}
In Lemma~\ref{lem:branches} we prescribed the meager sets to be avoided.
Now we specify sets of tails and find regions in which their images are nonmeager on every nonempty open subset.
The same choices must also work when we extend the finite word by one letter.
\begin{proposition}\label{prop:tails}
For each finite word
$p\in\Tree$
specify countably many pairs consisting of
$k\in\yoomega$
and
$\TailSubset\subseteq\BranchTails{p}$.
Then we can choose a single family
$\Forbidden^\ast$
of forbidden sets for all nodes and an open set
$\Good{p}{k}{\TailSubset}\subseteq\Params{k}$
for each specified pair so that,
on putting
\[
 \Survivors{p}=\Survivors{p}(\Forbidden^\ast)\ne\EmptySet\qquad(p\in\Tree),
\]
the following hold.
\begin{enumerate}[tails]
\item\label{item:tail} \emph{\TailInheritance}.
If
$\PrependLetter{b}{\gamma}\in \Survivors{p}$,
then
$\gamma\in \Survivors{\AppendLetter{p}{b}}$.
\item\label{item:region} \emph{\ImageCategory}.
We have
$\im{\TailMap{p}{k}}(\TailSubset\cap \Survivors{p})\subseteq\Good{p}{k}{\TailSubset}$.
For every nonempty open subset
$\ArrayOpen$
of
$\Good{p}{k}{\TailSubset}$
the set
$\im{\TailMap{p}{k}}(\TailSubset\cap \Survivors{p})\cap \ArrayOpen$
is nonmeager.
Moreover,
$\Good{p}{k}{\TailSubset}$
is the interior of
$\cl_{\Params{k}}(\Good{p}{k}{\TailSubset})$.
\end{enumerate}
\end{proposition}
\begin{proof}
For each
$p$
denote its set of specified pairs by
$\Requests{p}$.
For a subset
$\BadBranchPart$
of
$\BranchTails{p}$
put
\[
 \BadBranchPart\in\TailIdeal{p}\quad\Longleftrightarrow\quad
 \BadBranchPart\cap\Survivors{p}(\Forbidden)=\EmptySet
 \text{ for some }\Forbidden.
\]
Since we can take countable unions of forbidden sets at each node,
$\TailIdeal{p}$
is a
$\sigma$-ideal.
By Lemma~\ref{lem:branches} we have
$\BranchTails{p}\notin\TailIdeal{p}$.

For each
$(k,\TailSubset)\in\Requests{p}$
define on
$\Params{k}$
the
$\sigma$-ideal
\[
 \ImageIdeal{p}{k}{\TailSubset}=\set{\NullPart\subseteq\Params{k}\mid
 \TailSubset\cap\inv{\TailMap{p}{k}}(\NullPart)\in\TailIdeal{p}}.
\]
The projection
$\proj_k\colon\Params{0}\to\Params{k}$
is a continuous open surjection,
so for each meager set
$\NullPart$
the inverse image
$\inv{\proj_k}(\NullPart)$
is meager.
Forbidding this inverse image at
$p$
yields
$\NullPart\in\ImageIdeal{p}{k}{\TailSubset}$.

For each
$(k,\TailSubset)\in\Requests{p}$
put
\[
 \Good{p}{k}{\TailSubset}=\LargeOpen{\Params{k}}{\ImageIdeal{p}{k}{\TailSubset}}.
\]
By Lemma~\ref{lem:localize} and the definition of
$\ImageIdeal{p}{k}{\TailSubset}$
we have
\begin{align*}
 \Good{p}{k}{\TailSubset}
 &=\Int_{\Params{k}}\cl_{\Params{k}}(\Good{p}{k}{\TailSubset}),\\
 \TailSubset\setminus\inv{\TailMap{p}{k}}(\Good{p}{k}{\TailSubset})&\in\TailIdeal{p}.
\end{align*}
Thus for some family
$\Forbidden^{p,k,\TailSubset}$
of forbidden sets we have
\[
 \TailSubset\cap\Survivors{p}(\Forbidden^{p,k,\TailSubset})
 \subseteq\inv{\TailMap{p}{k}}(\Good{p}{k}{\TailSubset}).
\]
At each node
$q$
put
\[
 \ForbiddenSet{q}^\ast=\bigcup_{p\preceq q}\ \bigcup_{(k,\TailSubset)\in\Requests{p}}
              \ForbiddenSet{q}^{p,k,\TailSubset}.
\]
Since
$q$
has finitely many initial segments and each
$\Requests{p}$
is countable,
$\ForbiddenSet{q}^\ast$
is meager.

For each
$p$
put
$\Survivors{p}=\Survivors{p}(\Forbidden^\ast)$.
By Lemma~\ref{lem:branches} the set
$\Survivors{p}$
is nonempty.
Let
$\PrependLetter{b}{\gamma}\in\Survivors{p}$.
Starting at
$\AppendLetter{p}{b}$
and following
$\gamma$
for
$n$
steps leads to the same node as starting at
$p$
and following
$\PrependLetter{b}{\gamma}$
for
$n+1$
steps.
At this node the two tails to be tested coincide,
so \eqref{cond:avoid-forbidden} implies \eqref{item:tail}.

Fix
$(k,\TailSubset)\in\Requests{p}$.
For each
$q$
with
$p\preceq q$
we have
$\ForbiddenSet{q}^{p,k,\TailSubset}\subseteq\ForbiddenSet{q}^\ast$.
Thus
$\Survivors{p}\subseteq\Survivors{p}(\Forbidden^{p,k,\TailSubset})$
and hence
\[
 \TailImage=\im{\TailMap{p}{k}}(\TailSubset\cap\Survivors{p})\subseteq\Good{p}{k}{\TailSubset}.
\]
Take a nonempty open subset
$\ArrayOpen$
of
$\Good{p}{k}{\TailSubset}$.
By the definition of
$\TailImage$
we have
\[
 \TailSubset\cap\inv{\TailMap{p}{k}}(\ArrayOpen\setminus\TailImage)
 \cap\Survivors{p}(\Forbidden^\ast)=\EmptySet.
\]
Thus
$\ArrayOpen\setminus\TailImage\in\ImageIdeal{p}{k}{\TailSubset}$.
By Lemma~\ref{lem:localize} we have
$\ArrayOpen\notin\ImageIdeal{p}{k}{\TailSubset}$,
so
$\ArrayOpen\cap\TailImage$
is also outside this ideal.
Since
$\ImageIdeal{p}{k}{\TailSubset}$
contains all meager subsets of
$\Params{k}$,
the set
$\ArrayOpen\cap\TailImage$
is nonmeager.
This proves \eqref{item:region}.
\end{proof}

\begin{lemma}\label{lem:projection}
For the same
$p$
take two specified pairs
$(k,\TailSubset),(k_1,\TailSubset_1)$
with
$k_1\ge k$.
Let
$\ArrayThird$
be an open subset of
$\Good{p}{k}{\TailSubset}$.
If
$\TailSubset\cap \Survivors{p}\cap\inv{\TailMap{p}{k}}(\ArrayThird)\subseteq \TailSubset_1$,
then
\begin{equation}\label{eq:project}
 \im{\proj_{k_1}}(\ArrayThird)\subseteq\Good{p}{k_1}{\TailSubset_1}.
\end{equation}
\end{lemma}
\begin{proof}
Put
$\ArrayImage=\im{\TailMap{p}{k}}(\TailSubset\cap\Survivors{p})\cap \ArrayThird$.
By \eqref{item:region} of Proposition~\ref{prop:tails} the set
$\ArrayImage$
is dense in
$\ArrayThird$.
Also
$\proj_{k_1}\circ\TailMap{p}{k}=\TailMap{p}{k_1}$
and the hypothesis imply
\[
 \im{\proj_{k_1}}(\ArrayImage)
 =\im{\TailMap{p}{k_1}}(\TailSubset\cap\Survivors{p}\cap\inv{\TailMap{p}{k}}(\ArrayThird))
 \subseteq\im{\TailMap{p}{k_1}}(\TailSubset_1\cap\Survivors{p}).
\]
The right-hand side lies in
$\Good{p}{k_1}{\TailSubset_1}$.
By continuity of
$\proj_{k_1}$
the set
$\im{\proj_{k_1}}(\ArrayImage)$
is dense in
$\im{\proj_{k_1}}(\ArrayThird)$.
Hence
\[
 \im{\proj_{k_1}}(\ArrayThird)\subseteq\cl_{\Params{k_1}}(\Good{p}{k_1}{\TailSubset_1}).
\]
Since the left-hand side is open,
it lies in the interior of the right-hand side.
By \eqref{item:region} of Proposition~\ref{prop:tails} this interior is
$\Good{p}{k_1}{\TailSubset_1}$.
This proves \eqref{eq:project}.
\end{proof}
\section{Open sets separating the endpoints and the slice closure condition}\label{sec:extension}

In
$\Ambient$
take two disjoint open sets
$\Side{-},\Side{+}$
and put
$\Separator=\Ambient\setminus(\Side{-}\cup\Side{+})$.
Since
$\Side{-}\cap\Side{+}=\EmptySet$,
the same endpoint cannot belong to both
$\Side{-}$
and
$\Side{+}$.
We therefore prescribe common symbols at finitely many positions of an array and choose one tail on each side realizing this prescription.

\subsection{Admissible intervals and regions}\label{subsec:side-regions}
As in Section~\ref{sec:segments} take a finite word
$p\in\Tree$,
a weight sequence
$\PrefixWeights=(\DepthNumber_0,\ldots,\DepthNumber_{\abs{p}})$
and a terminal time
$\EndTime$.
Take also a rational head
$a\in\Q^k$
and a positive rational
$e$
and put
\[
 \WindowData=(p,\PrefixWeights,\EndTime,a,e).
\]
For a tail
$\gamma\in\BranchTails{p}$
and
$t\in[0,\EndTime]$
assign to the branch
$p\Concat\gamma$
the weights through depth
$\abs{p}$
specified by
$\PrefixWeights$
and set all later weights equal to
$t$.
In the corresponding sequence
$\LinePoint{t}$
replace the first
$\abs{c}$
entries by a rational head
$c$.
Denote the resulting center by
$\DataCenter{p}{\PrefixWeights}{\gamma}(t,c)$.
When
$p,\PrefixWeights$
are fixed,
we use the notation of Section~\ref{sec:game} and write
$\LineCenter{\gamma}(t,c)$.

For the tuple
$\WindowData$
define the \emph{admissible interval}
$\EndpointRange_i(\WindowData)$
in each row and the function
$x\mapsto\WindowDeviation{\WindowData}{x}$
by
\begin{align*}
 \EndpointRange_i(\WindowData)&=\LineOrigin_i+\EndTime \StateRange(\State_i),\\
 \WindowDeviation{\WindowData}{x}&=\max\set*{\norm{\Head{x}{k}-a}_\infty,\,
       \sup_{i\ge k}\dist(x_i,\EndpointRange_i(\WindowData))}
       \qquad (x\in\Ambient).
\end{align*}
For
$k=0$
use the convention
$\norm{\Head{x}{k}-a}_\infty=0$.
Thus
$\WindowDeviation{\WindowData}{x}$
is the larger of the deviation of the first
$k$
entries from
$a$
and the supremum of the distances to the admissible intervals from row
$k$
onward.
For the tuple
$\WindowData$
define its \emph{region} and the positive and negative families of tails by
\begin{align*}
 \Window(\WindowData)&=\set{x\in\Ambient\mid\WindowDeviation{\WindowData}{x}<e},\\
 \EndpointFamily{\pm}(\WindowData)&=\set{\gamma\in \BranchTails{p}\mid
               \yoopenball{\LineCenter{\gamma}(\EndTime,a)}{e}{\SupMetric}\subseteq \Side{\pm}}.
\end{align*}
We call
$e$
the \emph{width} of the region
$\Window(\WindowData)$.
To compare regions include the head rows in a product of intervals by putting
\[
 \BoxFactor{i}{\WindowData}=
 \begin{cases}
 \set{a_i}& i<k,\\
 \EndpointRange_i(\WindowData)& i\ge k
 \end{cases}
 \qquad
 \WindowBox{\WindowData}=\prod_{i\in\yoomega}\BoxFactor{i}{\WindowData}.
\]
The product
$\WindowBox{\WindowData}$
is a subset of
$\BoundedSeq$
and need not lie in
$\Ambient$.

\begin{lemma}\label{lem:window-bound}
For each tuple
$\WindowData$
and each
$x\in\Ambient$
we have
$\WindowDeviation{\WindowData}{x}=\dist(x,\WindowBox{\WindowData})$.
For every tuple
$\AlternateData$
we also have
\begin{equation}\label{eq:box-comparison}
 \WindowDeviation{\WindowData}{x}\le \WindowDeviation{\AlternateData}{x}+
 \sup_{i\in\yoomega}\ \sup_{w\in\BoxFactor{i}{\AlternateData}}
               \dist(w,\BoxFactor{i}{\WindowData}).
\end{equation}
\end{lemma}
\begin{proof}
Take distances in
$\MetricSpace{\BoundedSeq}{\SupMetric}$.
In each row
$i$
choose a nearest point to
$x_i$
in
$\BoxFactor{i}{\WindowData}$.
Together these points form an element of
$\WindowBox{\WindowData}$
whose distance from
$x$
equals the supremum of the individual distances.
No other choice can reduce this distance.

Now in
$\WindowBox{\AlternateData}$
choose a nearest point to
$x$
and denote it by
$y$.
In each row
$i$
we have
\[
 \dist(x_i,\BoxFactor{i}{\WindowData})
 \le\abs{x_i-y_i}+\dist(y_i,\BoxFactor{i}{\WindowData}).
\]
Use
$y_i\in\BoxFactor{i}{\AlternateData}$
and
$\SupMetric(x,y)=\WindowDeviation{\AlternateData}{x}$
and take the supremum over
$i$.
\end{proof}

\begin{lemma}\label{lem:window-center}
Let
$\WindowData=(p,\PrefixWeights,\EndTime,a,e)$.
The region
$\Window(\WindowData)$
is open in
$\Ambient$
and for each
$\gamma\in\BranchTails{p}$
contains the open ball
$\yoopenball{y}{e}{\SupMetric}$
centered at the endpoint
$y=\LineCenter{\gamma}(\EndTime,a)$.
\end{lemma}
\begin{proof}
By the distance formula of Lemma~\ref{lem:window-bound},
for all
$x,z\in\Ambient$
we have
\[
 \abs{\WindowDeviation{\WindowData}{x}-\WindowDeviation{\WindowData}{z}}\le\SupMetric(x,z).
\]
Thus
$\Window(\WindowData)$
is open.
Put
$k=\abs{a}$.
The first
$k$
entries of the endpoint
$y$
agree with
$a$.
For
$i\ge k$
we have
$\Slope_i\in\StateRange(\State_i)$,
so
$y_i=\LineOrigin_i+\EndTime\Slope_i\in\EndpointRange_i(\WindowData)$.
Thus
$\WindowDeviation{\WindowData}{y}=0$,
and
$\SupMetric(x,y)<e$
implies
$\WindowDeviation{\WindowData}{x}<e$.
\end{proof}

Fix
$\WindowData=(p,\PrefixWeights,\EndTime,a,e)$.
For each tail
$\gamma\in\BranchTails{p}$
denote the map in Section~\ref{sec:segments} by
$\TailChart{\gamma}$.
For each sign
$\SideSign\in\SideSigns$
in
$\Strip$
take the open set
\[
 \LineOpen{\SideSign}{\gamma}{\WindowData}=\inv{\TailChart{\gamma}}(\Window(\WindowData)\cap\Side{\SideSign}).
\]
Denote the slice of this open set at time
$t$
by
\[
 \LineSlice{\SideSign}{\gamma}{t}{\WindowData}
 =\set{\TailChart{\gamma}(t,w)\mid(t,w)\in\LineOpen{\SideSign}{\gamma}{\WindowData}}.
\]

\subsection{A closed set with prescribed initial word and weights}\label{subsec:initial-region}
Write the initial tuple as
\[
 \StartData=(\StartWord,\StartWeights,\StartTime,a_\ast,e_\ast),\qquad
 \StartLength=\abs{\StartWord},\qquad
 \StartWeights=(\DepthNumber_i^\ast)_{0\le i\le\StartLength}.
\]
Here
$\DepthNumber_0^\ast=1$,
and for each
$1\le i\le\StartLength$
we choose a rational number
$\DepthNumber_i^\ast$
satisfying
$0<\DepthNumber_i^\ast\le \DepthNumber_{i-1}^\ast$.
Put
$\StartTime=\DepthNumber_{\StartLength}^\ast$
and take
$a_\ast\in\Q^k$
and a positive rational
$e_\ast$.
In particular,
when
$\StartWord=\EmptySet$
we have
$\StartWeights=(1)$
and
$\StartTime=1$.
Define
\begin{align*}
 \StartPrefix&=\set{x\in\Ambient\mid
 \WeightMap(x)(\Head{\StartWord}{i})=\DepthNumber_i^\ast\ (1\le i\le\StartLength)},\\
 \StartRegion&=\Window(\StartData),\qquad
 \ClosedRegion=\StartPrefix\cap\cl_{\Ambient}(\StartRegion).
\end{align*}
The set
$\StartPrefix$
fixes the initial word and weights.
By Proposition~\ref{lem:coordinate} and Proposition~\ref{prop:ambient} both
$\StartPrefix$
and
$\ClosedRegion$
are closed in
$\Ambient$.
The next weight to vary is
$\NextHeight$.
We illustrate this with two examples.
\begin{itemize}
\item If
$\StartWord=\EmptySet$,
then
$\StartPrefix=\Ambient$
and we vary the height
$\Height$.
\item If
$\StartWord=(b)$
and
$\StartWeights=(1,1/2)$,
the height is fixed at
$1/2$
and
$\DepthWeight{2}$
varies from
$0$
to
$1/2$.
\end{itemize}

Impose on
$\Side{-},\Side{+}$
the following \emph{endpoint separation condition}.
\begin{enumerate}[heightsides]
\item\label{cond:height-sides}\label{eq:sides} Among the points of
$\ClosedRegion$,
those at which
$\NextHeight$
vanishes belong to
$\Side{-}$
and those at which it equals
$\StartTime$
belong to
$\Side{+}$.
Thus
\[
 \begin{aligned}
 \set{x\in\ClosedRegion\mid\NextHeight(x)=0}&\subseteq\Side{-},\\
 \set{x\in\ClosedRegion\mid\NextHeight(x)=\StartTime}&\subseteq\Side{+}
 \end{aligned}.
\]
\end{enumerate}
For every
$\gamma\in\BranchTails{\StartWord}$
and
$0\le t\le\StartTime$
we have
$\LineCenter{\gamma}(t,a_\ast)\in\StartPrefix\cap\StartRegion\subseteq\ClosedRegion$.
Replacing the head by
$a_\ast$
leaves the weights unchanged,
and every weight beyond
$\StartWord$
equals
$t$.
Thus
$\NextHeight(\LineCenter{\gamma}(t,a_\ast))=t$.
In particular,
by \eqref{cond:height-sides} we have
\[
 \LineCenter{\gamma}(0,a_\ast)\in\Side{-},\qquad
 \LineCenter{\gamma}(\StartTime,a_\ast)\in\Side{+}.
\]

Put
$\Remainder=\ClosedRegion\cap\Separator$.
By \eqref{cond:height-sides} every point of
$\Remainder$,
say
$x$,
satisfies
$0<\NextHeight(x)<\StartTime$.
Hence exactly one child of
$\StartWord$
has positive weight.
For each
$b\in\LetterSet$
put
\begin{equation}\label{eq:child-remainder}
 \FirstChild{b}=\AppendLetter{\StartWord}{b},\qquad
 \ChildPart{b}=\set{x\in \ChosenSpace\cap\Remainder\mid \WeightMap(x)(\FirstChild{b})>0}.
\end{equation}
Collect the letters for which
$\ChildPart{b}$
has cardinality less than
$\yoconti$
in the set
\[
 \ExceptionalLetters=\set{b\in\LetterSet\mid \Card(\ChildPart{b})<\yoconti}.
\]
In Proposition~\ref{thm:separate} we show that the columns assigned to these children form a meager set.
We derive a contradiction from the following \emph{hypothesis on the columns of the exceptional children}.
\begin{enumerate}[smallremainder]
\item\label{cond:small-remainder}\label{eq:contradiction} The set
$\set{\NodeColumn{\FirstChild{b}}\mid b\in\ExceptionalLetters}$
is nonmeager in
$\ColumnSpace$.
\end{enumerate}

\subsection{Parameter regions with a restriction on the first child}\label{subsec:restricted-tail}
Under \eqref{cond:small-remainder} we use finite words
$p$
satisfying either
$p=\StartWord$
or,
for some
$b\in\ExceptionalLetters$,
the relation
$\FirstChild{b}\preceq p$.
For each such
$p$
put
\[
 \Eligible{p}=
 \begin{cases}
 \set{\gamma\in\BranchTails{p}\mid\gamma(0)\in\ExceptionalLetters}&p=\StartWord,\\
 \BranchTails{p}&\FirstChild{b}\preceq p\ \text{for some }b\in\ExceptionalLetters
 \end{cases}.
\]
Here
$\gamma(0)$
denotes the first Cantor letter of the tail
$\gamma$.

For each such
$p$
vary the weights,
terminal time,
head entries and width in
$\WindowData=(p,\PrefixWeights,\EndTime,a,e)$
over their allowed rational values.
Put
$k=\abs{a}$.
In Proposition~\ref{prop:tails} specify the pairs
\[
 (k,\EndpointFamily{\pm}(\WindowData)\cap\Eligible{p}).
\]
For all other words
$p$
specify no pairs.
Thus at each
$p$
at most countably many pairs are specified.
Using the family
$\Forbidden^\ast$
of forbidden sets and the open sets from Proposition~\ref{prop:tails},
put
\begin{align*}
 \RestrictedSurvivors{p}&=\Survivors{p}(\Forbidden^\ast)\cap\Eligible{p},\\
 \RestrictedGood{p}{k}{\TailSubset}&=\Good{p}{k}{\TailSubset\cap\Eligible{p}}
 \qquad(\TailSubset=\EndpointFamily{\pm}(\WindowData)).
\end{align*}
If
$p=\StartWord$,
then by \eqref{cond:small-remainder} and Lemma~\ref{lem:first-column} there is a tail with first letter in
$\ExceptionalLetters$
belonging to
$\Survivors{p}(\Forbidden^\ast)$.
If
$p\ne\StartWord$,
then
$\Eligible{p}=\BranchTails{p}$,
so by Lemma~\ref{lem:branches} we have
$\RestrictedSurvivors{p}\ne\EmptySet$.

If
$\PrependLetter{b}{\gamma}\in\RestrictedSurvivors{p}$,
the word
$\AppendLetter{p}{b}$
extends a child of
$\StartWord$
of the form
$\FirstChild{b_0}$
with
$b_0\in\ExceptionalLetters$.
Hence
$\Eligible{\AppendLetter{p}{b}}=\BranchTails{\AppendLetter{p}{b}}$
and by \eqref{item:tail} we have
$\gamma\in\RestrictedSurvivors{\AppendLetter{p}{b}}$.
Moreover,
\[
 \TailSubset\cap\RestrictedSurvivors{p}
 =(\TailSubset\cap\Eligible{p})\cap\Survivors{p}(\Forbidden^\ast).
\]
Thus for the image of
$\TailSubset\cap\RestrictedSurvivors{p}$
and the open set
$\RestrictedGood{p}{k}{\TailSubset}$
we can apply \eqref{item:region}.
Likewise,
when applying Lemma~\ref{lem:projection} we intersect each of the two sets of tails with
$\Eligible{p}$.

We call the open sets
$\RestrictedGood{p}{k}{\EndpointFamily{+}(\WindowData)}$
and
$\RestrictedGood{p}{k}{\EndpointFamily{-}(\WindowData)}$
the positive and negative \emph{parameter regions},
respectively.
For the tuple
$\WindowData$
define the following \emph{intersection condition on the parameter regions}.
\begin{enumerate}[parameteroverlap]
\item\label{cond:parameter-overlap}\label{eq:overlap} The positive and negative parameter regions intersect,
that is,
\[
 \RestrictedGood{p}{k}{\EndpointFamily{+}(\WindowData)}\cap\RestrictedGood{p}{k}{\EndpointFamily{-}(\WindowData)}\ne\EmptySet.
\]
\end{enumerate}

Under \eqref{cond:parameter-overlap} we can prescribe finitely many symbols simultaneously for tails on opposite sides by choosing two arrays in the same basic open set (see Figure~\ref{fig:shared-entries}).
The two endpoints are distinct since they belong to disjoint open sets.

\begin{lemma}\label{lem:common-symbols}
Let
$\WindowData=(p,\PrefixWeights,\EndTime,a,e)$
satisfy \eqref{cond:parameter-overlap} and put
$k=\abs{a}$.
If
$\ArrayOpen$
is a basic open subset of
$\Params{k}$
such that
\[
 \EmptySet\ne \ArrayOpen\subseteq
 \RestrictedGood{p}{k}{\EndpointFamily{+}(\WindowData)}\cap
 \RestrictedGood{p}{k}{\EndpointFamily{-}(\WindowData)},
\]
then
\[
 \gamma_\pm\in\EndpointFamily{\pm}(\WindowData)\cap\RestrictedSurvivors{p},\qquad
 \TailMap{p}{k}(\gamma_\pm)\in \ArrayOpen
\]
for some tails
$\gamma_+,\gamma_-$.
\end{lemma}
\begin{proof}
Fix
$\SideSign\in\SideSigns$
and put
$\TailSubset=\EndpointFamily{\SideSign}(\WindowData)$.
Then
$\ArrayOpen$
is nonempty and open in
$\RestrictedGood{p}{k}{\TailSubset}$.
By \eqref{item:region} of Proposition~\ref{prop:tails} the set
\[
 \im{\TailMap{p}{k}}(\TailSubset\cap\RestrictedSurvivors{p})\cap\ArrayOpen
\]
is nonmeager and hence nonempty.
We can therefore ensure
$\TailMap{p}{k}(\gamma_{\SideSign})\in\ArrayOpen$
by choosing
$\gamma_{\SideSign}\in\TailSubset\cap\RestrictedSurvivors{p}$
appropriately.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
 \node at (1.33,2.54) {Array};
 \node at (5.19,2.54) {Tail};
 \node at (9.07,2.54) {Endpoint};
 \foreach \y/\s in {1.24/+, -1.04/-}{
  \begin{scope}[shift={(0,\y)}]
   \foreach \i/\j/\v in {0/2/0,2/2/2,1/0/1}{
     \fill[black!15] (.51*\i,.51*\j-.765) rectangle (.51*\i+.51,.51*\j-.255);
     \node at (.51*\i+.255,.51*\j-.51) {$\v$};}
   \draw[step=.51cm,shift={(0,-.765)}] (0,0) grid (2.04,1.53);
   \node at (2.51,0) {$\cdots$};
   \node at (1.02,-1.00) {$\vdots$};
   \node at (5.19,0) {$\gamma_{\s}$};
   \draw[->] (4.79,0)--(2.95,0) node[midway,above] {$\TailMap{p}{k}$};
   \draw[->] (5.59,0)--(6.83,0);
   \node at (9.07,0) {$\LineCenter{\gamma_{\s}}(\EndTime,a)\in\Side{\s}$};
  \end{scope}}
\end{tikzpicture}
\caption{Each tail has its array on the left and endpoint on the right.
Here the basic open set
$\ArrayOpen$
prescribes three entries.
The symbols above and below agree at each shaded position.
They may differ at the unshaded positions.}\label{fig:shared-entries}
\end{figure}

\subsection{Where the image of each segment meets the separating set}\label{subsec:strip-intersection}
For a tuple
$\WindowData=(p,\PrefixWeights,\EndTime,a,e)$
consider the following condition relative to the initial tuple
$\StartData$.
\begin{enumerate}[initialregion]
\item\label{cond:initial-region} \emph{Preservation of initial segments and inclusion of regions}.
We have
$\StartWord\preceq p$,
$\Head{\PrefixWeights}{(\StartLength+1)}=\StartWeights$
and
$\Window(\WindowData)\subseteq\StartRegion$.
\end{enumerate}

\begin{lemma}\label{lem:local-strip}
If
$\WindowData$
satisfies \eqref{cond:initial-region},
then for every
$\gamma\in\BranchTails{p}$
we have
\begin{equation}\label{eq:local-strip}
 \im{\TailChart{\gamma}}(\Strip)\cap\cl_{\Ambient}(\Window(\WindowData))
       \subseteq\ClosedRegion.
\end{equation}
\end{lemma}
\begin{proof}
The weight of
$\TailChart{\gamma}(t,w)$
equals that of
$\TailChart{\gamma}(t,0)$
and agrees through depth
$\StartLength$
with
$\StartWeights$.
Thus
$\im{\TailChart{\gamma}}(\Strip)\subseteq\StartPrefix$.
Since
$\Window(\WindowData)\subseteq\StartRegion$,
we also have
\[
 \cl_{\Ambient}(\Window(\WindowData))\subseteq\cl_{\Ambient}(\StartRegion).
\]
Now
$\ClosedRegion=\StartPrefix\cap\cl_{\Ambient}(\StartRegion)$
implies \eqref{eq:local-strip}.
\end{proof}

In \eqref{eq:local-strip} we do not assume that the entire region lies in
$\StartPrefix$.

For
$\gamma\in\Eligible{p}$
put
\[
 \StripPart{\WindowData}{\gamma}=\Remainder\cap\im{\TailChart{\gamma}}(\Strip).
\]

\begin{lemma}\label{lem:boundary}
Assume \eqref{cond:height-sides} and \eqref{cond:small-remainder}.
If
$\WindowData=(p,\PrefixWeights,\EndTime,a,e)$
satisfies \eqref{cond:initial-region},
then for every tail
$\gamma\in\Eligible{p}$
we have
$\partial_{\Strip}\LineOpen{\pm}{\gamma}{\WindowData}\in\SmallSets$.
\end{lemma}
\begin{proof}
First count the points of
$\ChosenSpace$
belonging both to the union
$\im{\TailChart{\gamma}}(\Strip)$
of the slices along the segment and to the separating set
$\Remainder$.
By Lemma~\ref{lem:chart} the set
$\StripPart{\WindowData}{\gamma}$
is closed in
$\Ambient$.
The branch
$p\Concat\gamma$
passes through a child of
$\StartWord$,
say
$\FirstChild{b}$,
with
$b\in\ExceptionalLetters$.
If
$p=\StartWord$,
the time-zero slice misses
$\Remainder$
by \eqref{cond:height-sides} and in the slice at time
$t>0$
the weight at
$\FirstChild{b}$
is
$t$.
If
$\FirstChild{b}\preceq p$,
this weight is fixed and positive.
Hence
\begin{equation}\label{eq:small-strip}
 \ChosenSpace\cap\StripPart{\WindowData}{\gamma}\subseteq\ChildPart{b},\qquad
 \Card(\ChosenSpace\cap\StripPart{\WindowData}{\gamma})<\yoconti.
\end{equation}

Continuity of
$\TailChart{\gamma}$
implies
\[
 \partial_{\Strip}\LineOpen{\pm}{\gamma}{\WindowData}
 \subseteq \inv{\TailChart{\gamma}}(\Remainder)
        \cup\inv{\TailChart{\gamma}}(\partial_{\Ambient}\Window(\WindowData)).
\]
Indeed,
take
$(t,w)\in\partial_{\Strip}\LineOpen{\pm}{\gamma}{\WindowData}$
and put
$x=\TailChart{\gamma}(t,w)$.
By continuity,
\[
 x\in\cl_{\Ambient}(\Window(\WindowData))\cap\cl_{\Ambient}(\Side{\pm}).
\]
If
$x\notin\partial_{\Ambient}\Window(\WindowData)$,
then
$x\in\Window(\WindowData)$.
Since
$(t,w)$
is outside the open set
$\LineOpen{\pm}{\gamma}{\WindowData}$,
we have
$x\notin\Side{\pm}$.
Hence
$x\in\partial_{\Ambient}\Side{\pm}$.
The sets
$\Side{+}$
and
$\Side{-}$
are disjoint and open,
so
$\partial_{\Ambient}\Side{\pm}\subseteq\Separator$.
By \eqref{eq:local-strip} we also have
$x\in\ClosedRegion$
and hence
$x\in\Remainder$.

In view of \eqref{eq:small-strip} we can apply to the closed set
$\StripPart{\WindowData}{\gamma}$
the conclusion of Proposition~\ref{prop:thin} to obtain
\[
 \inv{\TailChart{\gamma}}(\Remainder)
 =\inv{\TailChart{\gamma}}(\StripPart{\WindowData}{\gamma})\in\SmallSets.
\]

Next consider
$\inv{\TailChart{\gamma}}(\partial_{\Ambient}\Window(\WindowData))$.
Since
$\LinePoint{t}(i)\in\EndpointRange_i(\WindowData)$
and
$w\in\NullSeq$,
we have
$\dist(\LinePoint{t}(i)+w_i,\EndpointRange_i(\WindowData))\le\abs{w_i}\to0$.
On the boundary the maximum defining
$\Window(\WindowData)$
equals
$e>0$
and is therefore attained in some row.
If
$i<k$,
the entry in that row is
$a_i\pm e$.
If
$i\ge k$,
it is
$\min\EndpointRange_i(\WindowData)-e$
or
$\max\EndpointRange_i(\WindowData)+e$.
Each equality defines a closed set satisfying \eqref{item:plane} of Definition~\ref{def:cover}.
There are at most two equalities per row and only countably many rows,
so
$\inv{\TailChart{\gamma}}(\partial_{\Ambient}\Window(\WindowData))\in\SmallSets$.
Thus
$\partial_{\Strip}\LineOpen{\pm}{\gamma}{\WindowData}\in\SmallSets$.
\end{proof}

\subsection{Segments for which the slice closure condition fails}\label{subsec:failure}
Fix
$\WindowData=(p,\PrefixWeights,\EndTime,a,e)$
and put
$k=\abs{a}$.
To apply Proposition~\ref{prop:parameters} we express slopes and intervals from row
$k$
onward as functions of the array
$\alpha\in\Params{k}$.
Fix
$i\ge k$.
Starting in state
$\State_i$,
read the symbols of
$\alpha$
in row
$i$
in order and denote the sum of the coefficients by
$\ParameterSlope_i(\alpha)$.
Denote the coefficient and state after the first symbol by
$\Coeff_i,\NextState_i$
and put
\[
 \ParameterInterval{i}(\alpha)=\Coeff_i+\StateRange(\NextState_i).
\]
By Lemma~\ref{lem:table} we have
$0,\ParameterSlope_i(\alpha)\in \ParameterInterval{i}(\alpha)\subseteq \StateRange(\State_i)$.
Uniform convergence of the series implies continuity of
$\ParameterSlope_i$.
The endpoints of
$\ParameterInterval{i}$
depend only on the first symbol and are therefore continuous.
For a tail
$\gamma\in\BranchTails{p}$
put
$\alpha=\TailMap{p}{k}(\gamma)$.
Row
$i$
of
$\alpha$
lists the symbols read along
$p\Concat\gamma$
immediately after
$p$.
Thus
$\ParameterSlope_i(\alpha)$
equals the slope
$\Slope_i$
for this branch.
Put
$\SlopeRange{i}=\ParameterInterval{i}(\alpha)$.

\begin{lemma}\label{lem:failure}
Assume \eqref{cond:height-sides} and \eqref{cond:small-remainder}.
Fix a tuple
$\WindowData=(p,\PrefixWeights,\EndTime,a,e)$
and a finite set
$D\subseteq\LetterSet$.
Put
$k=\abs{a}$.
If
$\WindowData$
satisfies \eqref{cond:initial-region} and \eqref{cond:parameter-overlap},
then there exist a sign
$\SideSign\in\SideSigns$
and a tail
\[
 \gamma\in\EndpointFamily{\SideSign}(\WindowData)\cap\RestrictedSurvivors{p},
 \qquad \gamma(0)\notin D
\]
such that,
on putting
$\alpha=\TailMap{p}{k}(\gamma)$,
the open set
$\LineOpen{\SideSign}{\gamma}{\WindowData}$
fails to satisfy \eqref{cond:slice-closure} for the intervals
$\set{\ParameterInterval{i}(\alpha)}_{i\ge k}$.
\end{lemma}
\begin{proof}
The children of
$p$
to be avoided are
$\AppendLetter{p}{b}$
for
$b\in D$.
For each sign put
\[
 \Witnesses{\pm}=\set{\gamma\in\EndpointFamily{\pm}(\WindowData)\cap\RestrictedSurvivors{p}
     \mid\gamma(0)\notin D}.
\]
For tails through these children there are only finitely many possible first columns of
$\TailMap{p}{k}$.
Fixing all entries in one column defines a closed set with empty interior since a basic open set specifies only finitely many entries.
Thus the image of the discarded tails lies in a finite union of closed nowhere dense sets.
By \eqref{item:region} of Proposition~\ref{prop:tails},
for each sign the set
$\im{\TailMap{p}{k}}(\Witnesses{\pm})$
meets every nonempty open subset of
$\RestrictedGood{p}{k}{\EndpointFamily{\pm}(\WindowData)}$
in a nonmeager set.

The families
$\Witnesses{+},\Witnesses{-}$
are disjoint since a common tail would have its endpoint in
$\Side{+}\cap\Side{-}$.
Put
$\ParameterSpace=\Params{k}$
and
$\ParameterMap(\gamma)=\TailMap{p}{k}(\gamma)$.
By \eqref{cond:local-image} of Lemma~\ref{lem:regions} and maximality of
$\Region$
we have
\[
 \RestrictedGood{p}{k}{\EndpointFamily{\pm}(\WindowData)}\subseteq\Region(\Witnesses{\pm}).
\]
Hence \eqref{cond:parameter-overlap} implies
$\Region(\Witnesses{+})\cap\Region(\Witnesses{-})\ne\EmptySet$.

We examine the hypotheses of Proposition~\ref{prop:parameters}.
Fix
$\SideSign\in\SideSigns$
and
$\gamma\in\Witnesses{\SideSign}$
and put
$\FiberOpen_\gamma=\LineOpen{\SideSign}{\gamma}{\WindowData}$.
By Lemma~\ref{lem:window-center} and the definition of
$\EndpointFamily{\SideSign}(\WindowData)$
we have
\[
 \LineCenter{\gamma}(\EndTime,a)\in\LineSlice{\SideSign}{\gamma}{\EndTime}{\WindowData},
\]
which verifies \eqref{item:param-endpoint}.
Since
$\gamma\in\Eligible{p}$,
we obtain from Lemma~\ref{lem:boundary} that \eqref{item:param-boundary} holds.
At time zero we have
$\LinePoint{0}=\LineOrigin$
on both sides and
\[
 \LineSlice{\SideSign}{\gamma}{0}{\WindowData}
 =(\LineOrigin+\NullSeq)\cap\Window(\WindowData)\cap\Side{\SideSign}.
\]
Since
$\Side{+}\cap\Side{-}=\EmptySet$,
we also have \eqref{cond:disjoint-slices}.

If all members of both families satisfied \eqref{cond:slice-closure},
then \eqref{item:param-open} would also hold.
By Proposition~\ref{prop:parameters} we would have
$\Region(\Witnesses{+})\cap\Region(\Witnesses{-})=\EmptySet$,
contradicting the nonemptiness deduced from \eqref{cond:parameter-overlap}.
\end{proof}

\begin{lemma}\label{lem:initial}
Take the initial tuple
$\StartData$
and a tail
$\gamma\in\Eligible{\StartWord}$.
If \eqref{cond:height-sides} and \eqref{cond:small-remainder} hold,
then the open set
$\LineOpen{+}{\gamma}{\StartData}$
with the intervals
$\SlopeRange{i}=\StateRange(\State_i)$
for
$i\ge\abs{a_\ast}$
fails \eqref{cond:slice-closure}.
\end{lemma}
\begin{proof}
For the initial tuple,
at time
$t$
each point
$x$
of the slice satisfies
$\NextHeight(x)=t$.
By \eqref{eq:local-strip} and \eqref{cond:height-sides} the part of the time-zero slice in
$\StartRegion$
lies in
$\Side{-}$.
The center at the terminal time belongs to
$\StartRegion\cap\Side{+}$.
Hence
\[
 \LineCenter{\gamma}(\StartTime,a_\ast)\in\LineSlice{+}{\gamma}{\StartTime}{\StartData},
 \qquad \LineSlice{+}{\gamma}{0}{\StartData}=\EmptySet.
\]
In Proposition~\ref{prop:parameters} let the parameter space
$\ParameterSpace$
be a singleton.
On both sides use the same single segment and the same open set
$\LineOpen{+}{\gamma}{\StartData}$.
The time-zero slice is empty,
so \eqref{cond:disjoint-slices} holds.
The boundary condition follows from Lemma~\ref{lem:boundary}.
If
$\LineOpen{+}{\gamma}{\StartData}$
satisfied \eqref{cond:slice-closure},
then by Proposition~\ref{prop:parameters} the sets
$\Region(\Witnesses{+})$
and
$\Region(\Witnesses{-})$
would be disjoint.
Yet both parameter images equal
$\ParameterSpace$.
Thus by Lemma~\ref{lem:regions} both open sets equal
$\ParameterSpace$,
a contradiction.
\end{proof}
\section{Extending finite words and constructing nested regions}\label{sec:separation}
Under \eqref{cond:height-sides} we show that
$\Card(\ChildPart{b})=\yoconti$
holds for
$\yoconti$
children
$\FirstChild{b}$.
We first compare the parameter regions when the head and width change.
Starting from a tuple satisfying \eqref{cond:initial-region} we then extend the word one letter at a time while keeping the two parameter regions intersecting.

\subsection{Changes of head and width}\label{subsec:heads}
Use the tails and parameter regions of Section~\ref{subsec:restricted-tail}.
In this subsection we do not require \eqref{cond:initial-region}.
Fix
$\WindowData=(p,\PrefixWeights,\EndTime,a,e)$
and put
$k=\abs{a}$.
Using the functions
$\ParameterSlope_i$
of Section~\ref{subsec:failure},
for each
$\alpha\in\Params{k}$
define a sequence
$\FormalEnd(\WindowData,\alpha)$
by
\[
 \FormalEnd_i(\WindowData,\alpha)=
 \begin{cases}
 a_i & i<k,\\
 \LineOrigin_i+\EndTime\ParameterSlope_i(\alpha)&i\ge k
 \end{cases}.
\]
We call
$\FormalEnd(\WindowData,\alpha)$
the \emph{formal endpoint}.
From row
$k$
onward each entry is continuous in
$\alpha$.
For each
$i\ge k$
we may choose the symbols of
$\alpha$
in row
$i$
freely.
Thus Lemma~\ref{lem:table} yields
\[
 \set{\FormalEnd_i(\WindowData,\alpha)\mid\alpha\in\Params{k}}
 =\LineOrigin_i+\EndTime\StateRange(\State_i)=\EndpointRange_i(\WindowData).
\]

If
$\alpha=\TailMap{p}{k}(\gamma)$,
then
$\FormalEnd(\WindowData,\alpha)=\LineCenter{\gamma}(\EndTime,a)$.
For general
$\alpha$
we assume neither that a tail realizes this array nor that the formal endpoint lies in
$\Ambient$.

\begin{lemma}\label{lem:head-change}
Fix
$\WindowData=(p,\PrefixWeights,\EndTime,a,e)$
and put
$k=\abs{a}$.
For an integer
$\ell\ge k$,
a head
$b\in\Q^\ell$
and a positive rational
$d$
put
$\HeadData=(p,\PrefixWeights,\EndTime,b,d)$.
Take
$\alpha\in\Params{k}$.
If
\begin{equation}\label{eq:head-bound}
 \HeadGap=\norm{\Head{\FormalEnd(\WindowData,\alpha)}{\ell}-b}_\infty,\qquad
 \HeadGap+d<e,
\end{equation}
then the following hold.
\begin{enumerate}[headchange]
\item\label{item:head-project} For each
$\SideSign\in\SideSigns$,
if
$\alpha\in\RestrictedGood{p}{k}{\EndpointFamily{\SideSign}(\WindowData)}$,
then
\[
 \proj_\ell(\alpha)\in\RestrictedGood{p}{\ell}{\EndpointFamily{\SideSign}(\HeadData)}.
\]
\item\label{item:head-closure} We have
$\cl_{\Ambient}(\Window(\HeadData))\subseteq\Window(\WindowData)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Under the hypothesis of \eqref{item:head-project} choose an open neighborhood
$\ArrayThird\subseteq\RestrictedGood{p}{k}{\EndpointFamily{\SideSign}(\WindowData)}$
of
$\alpha$
such that for every
$\eta\in \ArrayThird$
we have
\[
 \norm{\Head{\FormalEnd(\WindowData,\eta)}{\ell}-b}_\infty<e-d.
\]
This is an open condition on finitely many rows.
Take any
$\gamma\in\EndpointFamily{\SideSign}(\WindowData)\cap\RestrictedSurvivors{p}$
satisfying
$\TailMap{p}{k}(\gamma)\in\ArrayThird$
and put
$\eta=\TailMap{p}{k}(\gamma)$.
As in Figure~\ref{fig:change-head},
replacing
$a$
by
$b$
leaves all entries from row
$\ell$
onward unchanged.
Computing the difference on just the first
$\ell$
rows yields
\[
 \SupMetric(\LineCenter{\gamma}(\EndTime,a),\LineCenter{\gamma}(\EndTime,b))
 =\norm{\Head{\FormalEnd(\WindowData,\eta)}{\ell}-b}_\infty<e-d.
\]
Thus by the triangle inequality
\[
 \yoopenball{\LineCenter{\gamma}(\EndTime,b)}{d}{\SupMetric}
 \subseteq\yoopenball{\LineCenter{\gamma}(\EndTime,a)}{e}{\SupMetric}
 \subseteq\Side{\SideSign}.
\]
Hence
$\gamma\in\EndpointFamily{\SideSign}(\HeadData)$
and Lemma~\ref{lem:projection} implies \eqref{item:head-project}.

For
$i<\ell$
we have
$\BoxFactor{i}{\HeadData}=\set{b_i}$.
Since
$\FormalEnd_i(\WindowData,\alpha)\in\BoxFactor{i}{\WindowData}$,
we obtain
$\dist(b_i,\BoxFactor{i}{\WindowData})\le\HeadGap$.
The intervals from row
$\ell$
onward are unchanged.
Thus if
$x\in\cl_{\Ambient}(\Window(\HeadData))$,
then by \eqref{eq:box-comparison} we have
\[
 \WindowDeviation{\WindowData}{x}\le\WindowDeviation{\HeadData}{x}+\HeadGap\le d+\HeadGap<e,
\]
which proves \eqref{item:head-closure}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
 \node at (2.55,2.63) {$0\le i<k$};
 \node at (5.51,2.63) {$k\le i<\ell$};
 \node at (9.13,2.63) {$\ell\le i$};
 \foreach \y in {0,1.91}{
  \draw (1.35,\y-.37) rectangle (10.92,\y+.37);
  \draw[very thick] (7.34,\y-.37)--(7.34,\y+.37);}
 \draw (3.75,1.54)--(3.75,2.28);
 \node at (.54,1.91) {$\WindowData$};
 \node at (.54,0) {$\HeadData$};
 \node at (2.55,1.91) {$a_i$};
 \node at (5.55,1.91) {$\FormalEnd_i(\WindowData,\alpha)$};
 \node at (9.13,1.91) {$\FormalEnd_i(\WindowData,\alpha)$};
 \node at (4.35,0) {$b_i$};
 \node at (9.13,0) {$\FormalEnd_i(\HeadData,\proj_\ell(\alpha))$};
 \draw[<->] (2.17,1.46)--(2.17,.45);
 \node at (4.8,.96) {difference at most $\HeadGap$};
 \node at (9.13,.96) {equal};
\end{tikzpicture}
\caption{Formal endpoints before and after a change of head from
$a$
to
$b$
when
$0<k<\ell$.
To the left of the thick vertical line the original entry differs from
$b_i$
by at most
$\HeadGap$.
On the right the projection
$\proj_\ell$
retains row
$i$,
so the entries agree.}\label{fig:change-head}
\end{figure}

\subsection{Extending the word and shrinking the region}\label{subsec:extend}
Starting from the initial tuple we first achieve \eqref{cond:parameter-overlap} without changing the word.
We then append one Cantor letter at a time while preserving this condition.
At each stage we use a segment on which \eqref{cond:slice-closure} fails.

\begin{lemma}\label{prop:extend}
Assume \eqref{cond:height-sides} and \eqref{cond:small-remainder}.
Fix
$\WindowData=(p,\PrefixWeights,\EndTime,a,e)$,
$\varepsilon>0$
and a finite set
$D\subseteq\LetterSet$.
If
$\WindowData$
satisfies \eqref{cond:initial-region},
then in each of the following cases we can choose a tuple
$\WindowData_1=(p_1,\LongWeights,\EndTime_1,\NewHead,e_1)$
as indicated.
\begin{enumerate}[extensioncases]
\item\label{item:extend-root} \emph{\RootCase}.
Starting from
$\WindowData=\StartData$
we take
$p_1=\StartWord$
and
$\LongWeights=\StartWeights$.
\item\label{item:extend-child} \emph{\ChildCase}.
When
$\WindowData$
satisfies \eqref{cond:parameter-overlap} we take
$p_1=\AppendLetter{p}{b_0}$
with
$b_0\in\LetterSet\setminus D$.
In particular,
if
$p=\StartWord$
we require
$b_0\in\ExceptionalLetters\setminus D$.
The new weight sequence is
$\LongWeights=(\DepthNumber_0,\ldots,\DepthNumber_{\abs{p}},\EndTime_1)$.
\end{enumerate}
In either case we can choose
$\WindowData_1$
with all three of the following properties.
\begin{enumerate}[extensionbounds]
\item\label{item:extend-overlap} The tuple
$\WindowData_1$
satisfies \eqref{cond:parameter-overlap}.
\item\label{item:extend-sizes} The terminal time,
head length and width satisfy
$0<\EndTime_1<\EndTime$,
$k_1=\abs{\NewHead}\ge k=\abs{a}$
and
$0<e_1<\varepsilon$,
respectively.
\item\label{item:extend-window} The two regions satisfy
\[
 \cl_{\Ambient}(\Window(\WindowData_1))\subseteq\Window(\WindowData).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
First choose a segment on which \eqref{cond:slice-closure} fails.
In case \eqref{item:extend-root} choose a member of
$\RestrictedSurvivors{p}$
and denote it by
$\gamma_0$.
By Lemma~\ref{lem:initial} we can take
$\SideSign=+$.
In this case put
$p_1=\StartWord$,
$\LongWeights=\StartWeights$
and
$\gamma=\gamma_0$.

In case \eqref{item:extend-child} apply Lemma~\ref{lem:failure} to
$D$
to obtain a tail
$\gamma_0$
satisfying
$\gamma_0(0)\notin D$
and a sign
$\SideSign$.
Denote the first Cantor letter of this tail by
$b_0$,
write
$\gamma_0=\PrependLetter{b_0}{\gamma}$
and put
$p_1=\AppendLetter{p}{b_0}$.
In particular,
if
$p=\StartWord$,
then
$\gamma_0\in\Eligible{p}$
implies
$b_0\in\ExceptionalLetters$.
By \eqref{item:tail} of Proposition~\ref{prop:tails} we have
$\gamma\in\RestrictedSurvivors{p_1}$.

In either case
$p\Concat\gamma_0=p_1\Concat\gamma$.
For the original tuple
$\WindowData$
the open set
$\LineOpen{\SideSign}{\gamma_0}{\WindowData}$
fails \eqref{cond:slice-closure}.
Thus by Definition~\ref{def:descent-open} there are a rational time
$0<t<\EndTime$
and a rational head
$c$
of length
$\ell\ge k$
such that
\[
 \DataCenter{p}{\PrefixWeights}{\gamma_0}(t,c)\in\LineSlice{\SideSign}{\gamma_0}{t}{\WindowData}
\]
but for no integer
$N\ge\ell$
and positive rational
$\rho$
does \eqref{eq:condition} hold.
Take this
$t$
as the new terminal time
$\EndTime_1$.

Consider the case where we append a Cantor letter to
$p$
to obtain
$p_1$.
Put weight
$t$
at the added node and set
$\LongWeights=(\DepthNumber_0,\ldots,\DepthNumber_{\abs{p}},t)$.
Then the sum through
$p_1$
is
$\NextOrigin_i=\LineOrigin_i+t\Coeff_i$
and the state becomes
$\NextState_i$.
Even for
$i<k$
define
$\SlopeRange{i}=\Coeff_i+\StateRange(\NextState_i)$
using the symbol at the added node.
In case \eqref{item:extend-root} put
$\NextOrigin=\LineOrigin$,
$\NextState_i=\State_i$
and
$\SlopeRange{i}=\StateRange(\State_i)$.
For
$\WindowData_1$
we have yet to choose the head
$\NewHead$
and width
$e_1$.
However,
the interval
$\EndpointRange_i(\WindowData_1)$
depends only on
$p_1,\LongWeights,\EndTime_1$.
In either case
\begin{equation}\label{eq:newinterval}
 \EndpointRange_i(\WindowData_1)=\NextOrigin_i+t\StateRange(\NextState_i)
 =\LineOrigin_i+t\SlopeRange{i}\subseteq \EndpointRange_i(\WindowData).
\end{equation}
The inclusion follows from
$0\in\SlopeRange{i}\subseteq\StateRange(\State_i)$
and
$0<t<\EndTime$.

We have
$p_1\Concat\gamma=p\Concat\gamma_0$.
Both sequences have weights
$\PrefixWeights$
through depth
$\abs{p}$,
and at time
$t$
all later weights equal
$t$.
Hence the sequences coincide.
They remain equal after replacing the first
$\abs{b}$
entries by the same rational head
$b$.
Thus
\[
 \DataCenter{p}{\PrefixWeights}{\gamma_0}(t,b)
 =\DataCenter{p_1}{\LongWeights}{\gamma}(t,b)
 \qquad(\abs{b}\ge k).
\]

Since
$\gamma\in \RestrictedSurvivors{p_1}$,
by \eqref{item:region} of Proposition~\ref{prop:tails} for every rational head
$b$
and every positive rational
$d$
we have
\begin{equation}\label{eq:generic}
 \gamma\in \EndpointFamily{\pm}(p_1,\LongWeights,t,b,d)\quad\Longrightarrow\quad
 \TailMap{p_1}{\abs{b}}(\gamma)\in\RestrictedGood{p_1}{\abs{b}}{\EndpointFamily{\pm}(p_1,\LongWeights,t,b,d)}.
\end{equation}
We use this implication first for
$b=c$
and then for a new head
$b=\NewHead$
chosen below.

First take
$b=c$
and put
\[
 x=\DataCenter{p_1}{\LongWeights}{\gamma}(t,c)
  =\DataCenter{p}{\PrefixWeights}{\gamma_0}(t,c)
  \in\LineSlice{\SideSign}{\gamma_0}{t}{\WindowData}.
\]
Thus
$x\in\Window(\WindowData)\cap\Side{\SideSign}$.
Choose a positive rational
$d$
such that
\[
 d<e-\WindowDeviation{\WindowData}{x},\qquad
 \yoopenball{x}{d}{\SupMetric}\subseteq\Side{\SideSign}.
\]
The ball inclusion means
$\gamma\in\EndpointFamily{\SideSign}(p_1,\LongWeights,t,c,d)$.
Hence by \eqref{eq:generic} we have
\[
 \TailMap{p_1}{\ell}(\gamma)\in \ArrayOpen\subseteq\RestrictedGood{p_1}{\ell}{\EndpointFamily{\SideSign}(p_1,\LongWeights,t,c,d)}
\]
for some basic open set
$\ArrayOpen$.
Choose an integer
$N$
greater than
$\ell$
and all row indices specified by
$\ArrayOpen$.
Choose a rational
$0<\rho<d/2$.

Let
$z\in\Allowed(t,c;N,\rho)$.
In the first
$N$
rows we have
$\norm{\Head{z}{N}-\Head{x}{N}}_\infty<\rho$.
From row
$N$
onward,
by \eqref{eq:newinterval} we have
\[
 \sup_{i\ge N}\dist(z_i,\EndpointRange_i(\WindowData))
 \le\sup_{i\ge N}\dist(z_i,\LineOrigin_i+t\SlopeRange{i})<\rho.
\]
Thus
\begin{equation}\label{eq:tube-box}
 \WindowDeviation{\WindowData}{z}\le\WindowDeviation{\WindowData}{x}+\rho<e,
\end{equation}
whence
$\Allowed(t,c;N,\rho)\subseteq\Window(\WindowData)$.

We chose the time
$t$
and head
$c$
so that \eqref{eq:condition} fails.
Thus
\[
 \SegmentSet=\Allowed(t,c;N,\rho)\setminus\cl_{\LinePoint{t}+\NullSeq}(\LineSlice{\SideSign}{\gamma_0}{t}{\WindowData})
\]
is a nonempty open subset of
$\LinePoint{t}+\NullSeq$.
By \eqref{eq:tube-box} and \eqref{eq:local-strip} we have
\[
 \SegmentSet\subseteq\Window(\WindowData)\cap\im{\TailChart{\gamma_0}}(\Strip)
 \subseteq\ClosedRegion.
\]
From
$\Remainder=\ClosedRegion\cap\Separator$
and
$\StripPart{\WindowData}{\gamma_0}=\Remainder\cap\im{\TailChart{\gamma_0}}(\Strip)$
we obtain
\[
 \SegmentSet\cap\Separator=\SegmentSet\cap\Remainder
 =\SegmentSet\cap\StripPart{\WindowData}{\gamma_0}.
\]
By \eqref{eq:small-strip} the closed set
$\StripPart{\WindowData}{\gamma_0}$
satisfies the hypothesis of Corollary~\ref{cor:slice}.
Thus
$(\LinePoint{t}+\NullSeq)\setminus\StripPart{\WindowData}{\gamma_0}$
is dense in
$\LinePoint{t}+\NullSeq$,
whence
$\SegmentSet\setminus\Separator\ne\EmptySet$.

Since
$\SegmentSet\subseteq\Window(\WindowData)$,
any point of
$\SegmentSet$
belonging to
$\Side{\SideSign}$
would lie in the slice
$\LineSlice{\SideSign}{\gamma_0}{t}{\WindowData}$,
contrary to the definition of
$\SegmentSet$.
Consequently
\[
 \SegmentSet\setminus\Separator=\SegmentSet\cap\Side{-\SideSign}
\]
is a nonempty open subset of
$\LinePoint{t}+\NullSeq$.
Applying Lemma~\ref{lem:dense-centers} with
$L=N+1$
to this open set,
we obtain
\[
 k_1=\abs{\NewHead}>N,\qquad
 y=\DataCenter{p_1}{\LongWeights}{\gamma}(t,\NewHead)\in\Allowed(t,c;N,\rho)\cap\Side{-\SideSign}
\]
for some rational head
$\NewHead$.
Ensure
$\yoopenball{y}{d_1}{\SupMetric}\subseteq\Side{-\SideSign}$
by choosing a positive rational
$d_1$.
Then \eqref{eq:generic} yields
\[
 \TailMap{p_1}{k_1}(\gamma)\in\RestrictedGood{p_1}{k_1}{\EndpointFamily{-\SideSign}(p_1,\LongWeights,t,\NewHead,d_1)}.
\]

For sign
$\SideSign$
denote the tuple obtained above by
$\WindowData_c=(p_1,\LongWeights,t,c,d)$.
Modify the parameter
$\TailMap{p_1}{\ell}(\gamma)$
in rows
$N$
through
$k_1-1$
to obtain
\[
 \alpha\in \ArrayOpen,\qquad
 \norm{\Head{\FormalEnd(\WindowData_c,\alpha)}{k_1}-\NewHead}_\infty<\rho,
 \qquad \proj_{k_1}(\alpha)=\TailMap{p_1}{k_1}(\gamma)
\]
for some
$\alpha$.
Indeed,
for
$i<N$
the error is already less than
$\rho$
since
$y\in\Allowed(t,c;N,\rho)$.
For
$N\le i<k_1$,
by \eqref{eq:newinterval} the distance from
$\NewHead_i$
to the new admissible interval is less than
$\rho$.
In each such row take a value in the interval at distance less than
$\rho$
from
$\NewHead_i$.
By Lemma~\ref{lem:table} choose a symbol sequence realizing this value.
None of the modified rows is specified by
$\ArrayOpen$,
and the projection
$\proj_{k_1}$
deletes all of them.

Choose the new width
$e_1$
to be a rational number satisfying
\[
 0<e_1<\min\set{\varepsilon,d_1,d/2}
\]
and put
$\WindowData_1=(p_1,\LongWeights,t,\NewHead,e_1)$.
We apply \eqref{item:head-project} of Lemma~\ref{lem:head-change} twice.
\begin{itemize}
\item For sign
$\SideSign$,
in
$\WindowData_c$
replace the head
$c$
by
$\NewHead$.
We have
$\alpha\in \ArrayOpen$
and
$\HeadGap+e_1<\rho+d/2<d$.
\item For sign
$-\SideSign$,
change only the width of
$(p_1,\LongWeights,t,\NewHead,d_1)$
to
$e_1$.
The parameter is
$\TailMap{p_1}{k_1}(\gamma)$
and
$\HeadGap=0$.
\end{itemize}
Consequently
\[
 \TailMap{p_1}{k_1}(\gamma)\in
 \RestrictedGood{p_1}{k_1}{\EndpointFamily{+}(\WindowData_1)}
 \cap\RestrictedGood{p_1}{k_1}{\EndpointFamily{-}(\WindowData_1)},
\]
which proves \eqref{item:extend-overlap}.
Our choices of time,
head length and width ensure \eqref{item:extend-sizes}.

Finally we prove the inclusion in \eqref{item:extend-window},
namely
$\cl_{\Ambient}(\Window(\WindowData_1))\subseteq\Window(\WindowData)$.
For
$i<k_1$
we have
$\BoxFactor{i}{\WindowData_1}=\set{y_i}$,
and for
$i\ge k_1$
we have by \eqref{eq:newinterval} that
$\BoxFactor{i}{\WindowData_1}\subseteq\BoxFactor{i}{\WindowData}$.
Thus for
$z\in\cl_{\Ambient}(\Window(\WindowData_1))$,
applying \eqref{eq:box-comparison} and using for
$y$
the estimate in \eqref{eq:tube-box},
we obtain
\[
 \WindowDeviation{\WindowData}{z}
 \le e_1+\WindowDeviation{\WindowData}{y}
 \le e_1+\rho+\WindowDeviation{\WindowData}{x}<e.
\]
The last inequality uses
$e_1+\rho<d$.
\end{proof}

\subsection{Nested regions and the separating set}\label{subsec:closed-separator}
Recall from Section~\ref{sec:extension} that
$\ExceptionalLetters$
consists of the letters
$b$
for which fewer than
$\yoconti$
points of
$\ChosenSpace\cap\Remainder$
have positive weight at the child
$\FirstChild{b}$.
We first show that the set of columns corresponding to these children is meager.
\begin{proposition}\label{thm:separate}
Take the initial tuple
$\StartData$
and disjoint open sets
$\Side{-},\Side{+}$
in
$\Ambient$.
Put
$\Remainder=\ClosedRegion\setminus(\Side{-}\cup\Side{+})$.
For the sets
$\ChildPart{b}$
defined in \eqref{eq:child-remainder},
if \eqref{cond:height-sides} holds,
then
\[
 \set{\NodeColumn{\FirstChild{b}}\mid b\in\LetterSet,\ \Card(\ChildPart{b})<\yoconti}
\]
is meager in
$\ColumnSpace$.
\end{proposition}
\begin{proof}
For the sake of contradiction,
suppose that \eqref{cond:small-remainder} holds.
By \eqref{item:extend-root} of Lemma~\ref{prop:extend} keep the word and weights
$\StartWord,\StartWeights$
fixed and impose \eqref{cond:parameter-overlap} on a tuple
$\WindowData_0$
with width
$e_0<1$
and
$\cl_{\Ambient}(\Window(\WindowData_0))\subseteq\StartRegion$.
Apply \eqref{item:extend-child} of Lemma~\ref{prop:extend} to
$\WindowData_0$
to achieve
$e_1<2^{-1}$
for a tuple
$\WindowData_1$.
Write its word as
$p_1=\FirstChild{b_\ast}$.
Then
$b_\ast\in\ExceptionalLetters$.
Fix this child throughout the proof.

Fix the first two terms
$\WindowData_0,\WindowData_1$
and consider the sequences
\[
 \xi=(\WindowData_n)_{n\in\Nzero},\qquad
 \WindowData_n=(p_n,\PrefixWeights_n,\EndTime_n,a_n,e_n)
\]
satisfying the following conditions.
Denote their set by
$\WindowPaths$.
\begin{enumerate}[windowpaths]
\item\label{item:path-width} Each
$\WindowData_n$
satisfies \eqref{cond:initial-region},
\eqref{cond:parameter-overlap} and
$0<e_n<2^{-n}$.
\item\label{item:path-child} The word
$p_{n+1}$
is a child of
$p_n$,
and
$0<\EndTime_{n+1}<\EndTime_n$
and
$\PrefixWeights_{n+1}=\PrefixWeights_n\Concat(\EndTime_{n+1})$
hold.
\item\label{item:path-nested} We have
$\cl_{\Ambient}(\Window(\WindowData_{n+1}))\subseteq\Window(\WindowData_n)$.
\end{enumerate}
The first two terms satisfy \eqref{cond:initial-region} by the choice of word and weights and the inclusion of the regions.
To append a term apply \eqref{item:extend-child} of Lemma~\ref{prop:extend}.
This preserves the initial word and weights,
and by \eqref{item:extend-window} the new region still lies in
$\StartRegion$.
Hence we may extend finite sequences satisfying \eqref{item:path-width} through \eqref{item:path-nested} one term at a time to obtain an element of
$\WindowPaths$.

For two sequences
$\xi,\eta\in\WindowPaths$
define
\[
 \PathMetric(\xi,\eta)=
 \begin{cases}
  0 & (\xi=\eta),\\
  2^{-n} & (n=\min\set{j\in\yoomega\mid \xi_j\ne\eta_j},\ \xi\ne\eta)
 \end{cases}.
\]
This metric induces the subspace topology of the product of discrete spaces of tuples.
In a Cauchy sequence with respect to
$\PathMetric$,
for every
$n$
the first
$n$
terms eventually stabilize.
The resulting limit satisfies \eqref{item:path-width} through \eqref{item:path-nested} since each condition involves just one term or two consecutive terms.
Thus the metric space
$\MetricSpace{\WindowPaths}{\PathMetric}$
is complete.

Fix
$\xi\in\WindowPaths$
and put
$r_n=\abs{p_n}$.
Every admissible interval has length at most twice the bound
$\TailBound{r_n}$
on the sum of the absolute coefficients beyond depth
$r_n$.
Thus \eqref{item:path-width} and \eqref{item:path-child} imply
\begin{equation}\label{eq:path-diameter}
 \diam_{\SupMetric}\cl_{\Ambient}(\Window(\WindowData_n))
       \le 2e_n+2\TailBound{r_n}\longrightarrow0.
\end{equation}
Indeed,
in the first
$\abs{a_n}$
rows each entry lies within
$e_n$
of the prescribed head entry.
In every subsequent row it lies within
$e_n$
of the admissible interval.

For each
$n$
put
$k_n=\abs{a_n}$.
Since
$\WindowData_n$
satisfies \eqref{cond:parameter-overlap},
in
$\Params{k_n}$
choose a basic open set
$\ArrayOpen_n$
such that
\[
 \EmptySet\ne\ArrayOpen_n\subseteq
 \RestrictedGood{p_n}{k_n}{\EndpointFamily{+}(\WindowData_n)}\cap
 \RestrictedGood{p_n}{k_n}{\EndpointFamily{-}(\WindowData_n)}.
\]
By Lemma~\ref{lem:common-symbols} for each sign we can achieve
\[
 \gamma_n^\pm\in\EndpointFamily{\pm}(\WindowData_n)\cap\RestrictedSurvivors{p_n},\qquad
 \TailMap{p_n}{k_n}(\gamma_n^\pm)\in\ArrayOpen_n
\]
with a tail
$\gamma_n^\pm$.
By Lemma~\ref{lem:window-center} and the definition of
$\EndpointFamily{\pm}(\WindowData_n)$
we obtain
\[
 y_n^\pm=\DataCenter{p_n}{\PrefixWeights_n}{\gamma_n^\pm}(\EndTime_n,a_n)
 \in\Side{\pm}\cap\Window(\WindowData_n).
\]
Since
$\Side{+}\cap\Side{-}=\EmptySet$,
we have
$y_n^+\ne y_n^-$.
Moreover,
\eqref{item:path-child} preserves the initial word
$\StartWord$
and weights
$\StartWeights$.
By the choice of
$\WindowData_0$
and by \eqref{item:path-nested} we have
\[
 \Window(\WindowData_n)\subseteq\Window(\WindowData_0)\subseteq\StartRegion.
\]
Thus
$\WindowData_n$
satisfies \eqref{cond:initial-region} and by Lemma~\ref{lem:local-strip} we obtain
$y_n^\pm\in\ClosedRegion$.

Consequently each
$\cl_{\Ambient}(\Window(\WindowData_n))$
is a nonempty closed set.
By \eqref{item:path-nested} these sets decrease as
$n$
increases.
By completeness of
$\MetricSpace{\Ambient}{\SupMetric}$
and by \eqref{eq:path-diameter} we can define two maps
$\PointMap\colon\WindowPaths\to\Ambient$
and
$\PathMap\colon\WindowPaths\to\TreePaths{\Tree}$
by
\[
 \set{\PointMap(\xi)}=\bigcap_{n\in\yoomega}\cl_{\Ambient}(\Window(\WindowData_n)),
 \qquad \PathMap(\xi)=\bigcup_{n\in\yoomega}p_n.
\]
For sequences agreeing through term
$n$
the distance between their images under
$\PointMap$
is bounded by the right-hand side of \eqref{eq:path-diameter} and their images under
$\PathMap$
agree in the first
$r_n$
letters.
Thus both maps are continuous.
Moreover,
\[
 \lim_{n\to\infty}y_n^+=\PointMap(\xi)=\lim_{n\to\infty}y_n^-.
\]
Indeed,
for
$m\ge n$
the points
$y_m^+,y_m^-$
and
$\PointMap(\xi)$
all lie in
$\cl_{\Ambient}(\Window(\WindowData_n))$
(see Figure~\ref{fig:two-limits}),
whose diameter tends to zero as
$n$
increases.
Since all
$y_n^+,y_n^-$
lie in the closed set
$\ClosedRegion$,
the limit
$\PointMap(\xi)$
belongs to
$\ClosedRegion$.
If
$\PointMap(\xi)\in\Side{+}$,
openness of
$\Side{+}$
would imply that for all sufficiently large
$n$
we have
$y_n^-\in\Side{+}$,
contrary to
$y_n^-\in\Side{-}$.
Likewise convergence of
$y_n^+$
implies
$\PointMap(\xi)\notin\Side{-}$.
Thus
$\PointMap(\xi)\in\ClosedRegion\setminus(\Side{+}\cup\Side{-})=\Remainder$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
 \node at (1.52,1.06) {$\Side{+}\cap\ClosedRegion$};
 \node at (9.42,1.06) {$\Side{-}\cap\ClosedRegion$};
 \node at (5.47,1.06) {$\Remainder$};
 \draw[->,thick] (2.95,.27)--(4.62,.27) node[midway,above=1pt] {$m\to\infty$};
 \draw[->,thick] (7.99,.27)--(6.32,.27) node[midway,above=1pt] {$m\to\infty$};
 \foreach \x/\n/\sgn in {.40/n/+,2.38/m/+,8.56/m/-,10.54/n/-}
   \node at (\x,.27) {$y_{\n}^{\sgn}$};
 \node at (5.47,.27) {$\PointMap(\xi)$};
 \draw (.02,-.01)--(.02,-1.44)--(10.92,-1.44)--(10.92,-.01);
 \draw (1.79,-.01)--(1.79,-.48)--(9.15,-.48)--(9.15,-.01);
 \node[fill=white] at (5.47,-.48) {$\cl_{\Ambient}(\Window(\WindowData_{n+1}))$};
 \node[fill=white] at (5.47,-1.44) {$\cl_{\Ambient}(\Window(\WindowData_n))$};
\end{tikzpicture}
\caption{For
$m\ge n+1$
the points
$y_m^+,y_m^-$
and
$\PointMap(\xi)$
lie in the closed set indicated by the inner brackets.
The closed set indicated by the outer brackets also contains
$y_n^+,y_n^-$.
Its diameter tends to zero as
$n$
increases.}\label{fig:two-limits}
\end{figure}

Fix a depth
$j\ge1$.
Once
$r_n\ge j$,
the weight of
$y_n^+$
is a fixed positive rational at
$\Head{\PathMap(\xi)}{j}$
and zero at all other nodes of that depth.
By Proposition~\ref{lem:coordinate} and Proposition~\ref{prop:ambient} the weight at each node depends continuously on the point.
Thus these values persist at the limit
$\PointMap(\xi)$.
Hence
$\PathMap(\xi)$
represents
$\WeightMap(\PointMap(\xi))$
and all the weights are rational.
In particular
$\WeightMap(\PointMap(\xi))(\FirstChild{b_\ast})=\EndTime_1>0$,
so
\begin{equation}\label{eq:fixed-child}
 \ChosenSpace\cap\im{\PointMap}(\WindowPaths)\subseteq\ChildPart{b_\ast}.
\end{equation}

We verify the three hypotheses of Lemma~\ref{lem:select-map}.
In
$\WindowPaths$
take a nonempty basic open set
$\PathOpen$.
Here we use basic open sets fixing terms
$0$
through
$n$
with
$n\ge1$.
Denote the last tuple fixed by
$\PathOpen$
by
$\WindowData=(p,\PrefixWeights,\EndTime,a,e)$
and put
$k=\abs{a}$.
Apply \eqref{item:extend-child} of Lemma~\ref{prop:extend} twice,
excluding in the second application the child selected in the first.
This yields two different children of
$p$.
Both finite sequences extend to infinite ones.
Hence
$\PathMap$
is nonconstant on
$\PathOpen$.
This proves \eqref{item:map-branch}.

To prove the remaining conditions \eqref{item:map-form} and \eqref{item:map-sign} we examine the projections of
$\im{\PointMap}(\PathOpen)$
onto finitely many rows.
First fix any
\[
 \alpha\in\RestrictedGood{p}{k}{\EndpointFamily{+}(\WindowData)}
          \cap\RestrictedGood{p}{k}{\EndpointFamily{-}(\WindowData)}.
\]
If
$\ell\ge k$,
$b\in\Q^\ell$
and a positive rational
$d$
satisfy \eqref{eq:head-bound},
then
\begin{equation}\label{eq:real-head}
 \text{for some }\xi\in \PathOpen\ \quad
 \norm{\Head{\PointMap(\xi)}{\ell}-b}_\infty<d.
\end{equation}
Indeed,
by Lemma~\ref{lem:head-change} the tuple
$\HeadData=(p,\PrefixWeights,\EndTime,b,d)$
satisfies \eqref{cond:parameter-overlap} and
$\cl_{\Ambient}(\Window(\HeadData))\subseteq\Window(\WindowData)$.
Apply to
$\HeadData$
the conclusion of Lemma~\ref{prop:extend}.
Use the resulting tuple with one more letter as the term following
$\WindowData$.
Choose its width to satisfy \eqref{item:path-width}.
We omit the intermediate tuple
$\HeadData$
itself.
Extend this finite sequence indefinitely.
For the resulting
$\xi\in \PathOpen$
we have
$\PointMap(\xi)\in\Window(\HeadData)$,
proving \eqref{eq:real-head}.

Take a nonempty basic open set
$\ArrayOpen$
contained in the intersection of the two parameter regions.
Fix
$\alpha_0\in \ArrayOpen$.
Choose
$N\ge k$
greater than every row index specified by
$\ArrayOpen$
and put
$u=\FormalEnd(\WindowData,\alpha_0)$.
For each
$\ell>N$
we have in
$\R^\ell$
the inclusion
\begin{equation}\label{eq:projection-box}
 \begin{aligned}
 &\prod_{i<N}(u_i-e,u_i+e)
 \times\prod_{N\le i<\ell}\bigl(\EndpointRange_i(\WindowData)+(-e,e)\bigr)\\
 &\hspace{18mm}\subseteq
 \cl_{\R^\ell}\bigl(\set{\Head{\PointMap(\xi)}{\ell}\mid\xi\in \PathOpen}\bigr)
 \end{aligned}.
\end{equation}
Indeed,
take a point
$w$
on the left.
From row
$N$
onward
$\ArrayOpen$
prescribes no symbols.
By Lemma~\ref{lem:table} we can therefore keep the first
$N$
rows of
$\alpha_0$
unchanged and choose the symbols independently in all remaining rows to obtain
\[
 \alpha\in \ArrayOpen,\qquad
 \norm{\Head{\FormalEnd(\WindowData,\alpha)}{\ell}-w}_\infty<e.
\]
In
$\R^\ell$
take any open neighborhood of
$w$
and denote it by
$\HeadNeighborhood$.
Choose
$\eta>0$
such that
\[
 \set{z\in\R^\ell\mid\norm{z-w}_\infty<2\eta}\subseteq \HeadNeighborhood,\qquad
 \norm{\Head{\FormalEnd(\WindowData,\alpha)}{\ell}-w}_\infty+2\eta<e.
\]
Ensure
$\norm{b-w}_\infty<\eta$
by choosing
$b\in\Q^\ell$
and ensure
$0<d<\eta$
by choosing a rational
$d$.
The triangle inequality yields \eqref{eq:head-bound}.
By \eqref{eq:real-head} we can achieve
$\norm{\Head{\PointMap(\xi)}{\ell}-b}_\infty<d$
for some
$\xi\in\PathOpen$.
Then
\[
 \norm{\Head{\PointMap(\xi)}{\ell}-w}_\infty
 \le\norm{\Head{\PointMap(\xi)}{\ell}-b}_\infty+\norm{b-w}_\infty
 <d+\eta<2\eta,
\]
so
$\Head{\PointMap(\xi)}{\ell}\in\HeadNeighborhood$.
Hence every open neighborhood of
$w$
meets
$\set{\Head{\PointMap(\xi)}{\ell}\mid \xi\in\PathOpen}$.
This proves \eqref{eq:projection-box}.

\begin{itemize}
\item Fix
$h\in\yoomega$
and choose
$\ell>N$
greater than all row indices used by
$\linForm{h}$.
If
$\linForm{h}\circ\PointMap$
were constant on
$\PathOpen$,
the right-hand side of \eqref{eq:projection-box} would lie in a proper affine hyperplane of
$\R^\ell$.
This is impossible since the left-hand side is nonempty and open.
Thus \eqref{item:map-form} holds.
\item Fix
$m\ge N$
and
$\SignPattern\in\SignSpace{N}{m}$
and put
$\ell=m+1$.
For each
$N\le i\le m$
write
$\EndpointRange_i(\WindowData)$
as
$[\lambda_i^-,\lambda_i^+]$.
On the left of \eqref{eq:projection-box} restrict factor
$i$
to
$(\lambda_i^+,\lambda_i^++e)$
if
$\PatternSign{i}=1$
and to
$(\lambda_i^--e,\lambda_i^-)$
if
$\PatternSign{i}=-1$.
The resulting set is nonempty and open.
Choose
$\xi\in \PathOpen$
so that
$\Head{\PointMap(\xi)}{\ell}$
belongs to it.
Put
$x=\PointMap(\xi)$.
Beyond
$p$
the weights are nonincreasing and at most
$\EndTime$.
Thus by \eqref{item:weighted-bound} of Lemma~\ref{lem:weighted} we have
\[
 \Embedding(\WeightMap(x))_i\in\LineOrigin_i+\EndTime\StateRange(\State_i)
 =\EndpointRange_i(\WindowData).
\]
Hence
$\PatternSign{i}\Correction(x)_i>0$
in every prescribed row.
This proves \eqref{item:map-sign}.
\end{itemize}

By Corollary~\ref{cor:select-image} and \eqref{eq:fixed-child} we obtain
\[
 \yoconti=\Card(\ChosenSpace\cap\im{\PointMap}(\WindowPaths))\le\Card(\ChildPart{b_\ast})<\yoconti.
\]
This contradiction rules out \eqref{cond:small-remainder}.
\end{proof}

\begin{corollary}\label{cor:many-children}
Under the hypotheses of Proposition~\ref{thm:separate} we have
\[
 \Card\bigl(\set{b\in\LetterSet\mid\Card(\ChildPart{b})=\yoconti}\bigr)=\yoconti.
\]
\end{corollary}
\begin{proof}
By Proposition~\ref{thm:separate} the set
$\ColumnNull=\set{\NodeColumn{\FirstChild{b}}\mid b\in\ExceptionalLetters}$
is meager.
Apply \eqref{item:category} of Lemma~\ref{lem:rows} with
$p=\StartWord$,
$\ColumnOpen=\ColumnSpace$
and this set
$\ColumnNull$.
We obtain
$\yoconti$
letters
$b$
satisfying
$\NodeColumn{\FirstChild{b}}\notin\ColumnNull$.
Each such
$b$
lies outside
$\ExceptionalLetters$,
whence
\[
 \yoconti\le\Card(\ChildPart{b})\le\Card(\ChosenSpace)\le\Card(\BoundedSeq)=\yoconti.
\]
\end{proof}
\section{Lower and upper bounds for covering dimension}\label{sec:dimension}

Consider the space
$\ChosenSpace$
selected in Theorem~\ref{thm:choose}.
We first derive the lower bound for covering dimension from Corollary~\ref{cor:many-children}.
For the upper bound we separate the points whose weights eventually vanish from those whose weights are positive at every depth.
We use the definition of covering dimension in terms of the multiplicity of finite open refinements of finite open covers.

\subsection{Density and a lower bound for the covering dimension of open sets}\label{subsec:lower}
As in Section~\ref{sec:extension} take any initial tuple
$\StartData$.
The closed set
$\ClosedRegion$
fixes the initial word and weights and restricts the entries in each row.
We show that positive dimension persists within this set.

\begin{lemma}\label{lem:lower}
Let
$\Retained\subseteq \ChosenSpace$
and
$\dens(\ChosenSpace\setminus \Retained)<\yoconti$.
In
$\Ambient$
take disjoint open sets
$\Side{-},\Side{+}$
and put
$\Remainder=\ClosedRegion\setminus(\Side{-}\cup\Side{+})$.
If \eqref{cond:height-sides} holds,
then
\[
 \dens(\Retained\cap\Remainder)=\yoconti.
\]
\end{lemma}
\begin{proof}
Put
$r=\StartLength+1$.
By Corollary~\ref{cor:many-children} the equality
$\Card(\ChildPart{b})=\yoconti$
holds for
$\yoconti$
children
$\FirstChild{b}$.
On the other hand,
by Lemma~\ref{lem:node-count} we have
\[
 \Card(\ActiveNodes{r}{\ChosenSpace\setminus \Retained})\le\dens(\ChosenSpace\setminus \Retained)<\yoconti.
\]
Thus for
$\yoconti$
children
$\FirstChild{b}$
we have both
$\ChildPart{b}\ne\EmptySet$
and
$\FirstChild{b}\notin\ActiveNodes{r}{\ChosenSpace\setminus \Retained}$.
For each such child \eqref{eq:child-remainder} implies
$\ChildPart{b}\subseteq \Retained\cap\Remainder$
(see Figure~\ref{fig:child}).
Applying Lemma~\ref{lem:node-count} again yields
\[
 \yoconti\le\Card(\ActiveNodes{r}{\Retained\cap\Remainder})
 \le\dens(\Retained\cap\Remainder)\le\Card(\Ambient)=\yoconti.
\]
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
 \node at (0,2.06) {A word and its children};
 \draw[thick] (0,1.16)--(-1.24,-.18) (0,1.16)--(1.24,-.18);
 \draw[densely dotted] (0,1.16)--(-.37,-.18) (0,1.16)--(.37,-.18);
 \fill (0,1.16) circle (2pt);
 \node[right=2pt] at (0,1.16) {$\StartWord$};
 \node at (0,-.18) {$\cdots$};
 \foreach \x/\b in {-1.24/b,1.24/c}{
   \fill (\x,-.18) circle (2pt);
   \node at (\x,-.52) {$\FirstChild{\b}$};
   \draw[->] (\x,-.83)--(\x,-1.19);
   \node at (\x,-1.47) {$\ChildPart{\b}$};}
 \begin{scope}[shift={(3.75,-1.18)}]
   \node at (1.13,3.24) {Weights at two nodes};
   \draw[->] (-.16,0)--(2.97,0) node[right] {$\ChildValue{b}$};
   \draw[->] (0,-.16)--(0,2.80) node[left=3pt] {$\ChildValue{c}$};
   \node[below left] at (0,0) {$0$};
   \draw[very thick] (.10,0)--(2.24,0) (0,.10)--(0,2.24);
   \foreach \x/\y in {0/0,2.24/0,0/2.24}
     \draw[fill=white] (\x,\y) circle (2pt);
   \node[below=2pt] at (2.24,0) {$\StartTime$};
   \node[left=2pt] at (0,2.24) {$\StartTime$};
   \fill (1.59,0) circle (2pt) (0,1.25) circle (2pt);
   \node[above right] at (1.59,0) {$x\in\ChildPart{b}$};
   \node[right=2pt] at (0,1.25) {$y\in\ChildPart{c}$};
 \end{scope}
\end{tikzpicture}
\caption{At two distinct children
$\FirstChild{b},\FirstChild{c}$
consider the functions
$\ChildValue{b}=\WeightMap(\cdot)(\FirstChild{b})$
and
$\ChildValue{c}=\WeightMap(\cdot)(\FirstChild{c})$.
Points of
$\ChildPart{b}$
map to the horizontal axis and those of
$\ChildPart{c}$
to the vertical axis.
The positive weights lie strictly between
$0$
and
$\StartTime$.}\label{fig:child}
\end{figure}

\begin{proposition}\label{lem:density}
Let
$\Retained\subseteq \ChosenSpace$
and let
$\StartData$
be an initial tuple.
If
$\dens(\ChosenSpace\setminus \Retained)<\yoconti$,
then
\[
 \dens(\Retained\cap\ClosedRegion)=\yoconti,\qquad \yotdim{\Retained\cap\ClosedRegion}>0.
\]
\end{proposition}
\begin{proof}
Put
$\SeparatorPart=\Retained\cap\ClosedRegion$.
In
$\Ambient$
take the disjoint open sets
\[
 \begin{aligned}
 \Side{-}&=\set{x\in\Ambient\mid\NextHeight(x)<\StartTime/3},\\
 \Side{+}&=\set{x\in\Ambient\mid\NextHeight(x)>2\StartTime/3}
 \end{aligned}.
\]
These two open sets satisfy \eqref{cond:height-sides}.
Since
$\Retained\cap\Remainder\subseteq\SeparatorPart$
and density does not increase on passing to a subspace of a metric space,
Lemma~\ref{lem:lower} yields
\[
 \yoconti=\dens(\Retained\cap\Remainder)\le\dens(\SeparatorPart)
 \le\Card(\SeparatorPart)\le\yoconti.
\]

Denote the sets on which
$\NextHeight$
takes the values
$0$
and
$\StartTime$
in
$\ClosedRegion$
by
$\NearEnd^-,\NearEnd^+$,
respectively.
Both are closed.
For any
$\gamma\in\BranchTails{\StartWord}$
the set
$\NearEnd^-$
contains
$\LineCenter{\gamma}(0,a_\ast)$
and
$\NearEnd^+$
contains
$\LineCenter{\gamma}(\StartTime,a_\ast)$.

For the sake of contradiction,
suppose that
$\yotdim{\SeparatorPart}\le0$.
In
$\SeparatorPart$
take the disjoint closed sets
\[
 \FarEnd^-=\set{x\in \SeparatorPart\mid\NextHeight(x)\le\StartTime/4},\quad
 \FarEnd^+=\set{x\in \SeparatorPart\mid\NextHeight(x)\ge3\StartTime/4}.
\]
By Theorem~\ref{cit:katetov-morita} we can arrange
$\FarEnd^-\subseteq \SeparatorPart^-$
and
$\FarEnd^+\subseteq \SeparatorPart^+$
for disjoint clopen sets
$\SeparatorPart^-,\SeparatorPart^+$
covering
$\SeparatorPart$.
Put
\[
 \EndClosed^-=\cl_{\Ambient}(\SeparatorPart^-)\cup \NearEnd^-,\qquad
 \EndClosed^+=\cl_{\Ambient}(\SeparatorPart^+)\cup \NearEnd^+.
\]
By continuity of
$\NextHeight$,
on
$\EndClosed^-$
we have
$\NextHeight\le3\StartTime/4$
and on
$\EndClosed^+$
we have
$\NextHeight\ge\StartTime/4$.
Thus
$\NearEnd^\pm$
misses
$\EndClosed^\mp$.
Moreover,
since
$\SeparatorPart^\mp$
is closed in
$\SeparatorPart$,
\[
 \SeparatorPart\cap\cl_{\Ambient}(\SeparatorPart^\mp)=\SeparatorPart^\mp.
\]
Hence
$\SeparatorPart^\pm$
misses both
$\cl_{\Ambient}(\SeparatorPart^\mp)$
and
$\NearEnd^\mp$.
Put
\[
 \Side{\pm}=\set{x\in\Ambient\mid\dist(x,\EndClosed^\pm)<\dist(x,\EndClosed^\mp)}.
\]
These open sets are disjoint and satisfy
$\NearEnd^\pm\cup \SeparatorPart^\pm\subseteq\Side{\pm}$.
Thus \eqref{cond:height-sides} holds.
Yet the two open sets cover
$\SeparatorPart$,
so
\[
 \Retained\cap\Remainder=\SeparatorPart\setminus(\Side{-}\cup\Side{+})=\EmptySet,
\]
contradicting Lemma~\ref{lem:lower}.
\end{proof}

\begin{lemma}\label{lem:local-window}
Let
$J\subseteq\yoomega$
be finite and nonempty and let
$x\in\Ambient$
and
$\rho>0$.
If for each
$j\in J$
the weight
$\DepthWeight{j}(x)$
is a positive rational number,
then there exists an initial tuple
$\StartData$
such that
\[
 \ClosedRegion\subseteq\yoopenball{x}{\rho}{\SupMetric},\qquad
 \DepthWeight{j}(y)=\DepthWeight{j}(x)\quad (y\in\ClosedRegion,\ j\in J).
\]
\end{lemma}
\begin{proof}
Put
$\NodeWeight=\WeightMap(x)$
and fix a representing branch of
$\NodeWeight$.
Choose
$0<\delta<\rho/5$
and ensure
$\TailBound{n}<\delta$
by taking a positive integer
$n\ge\max J$
sufficiently large.
For
$\StartWord$
use the initial segment of length
$n$
of this branch.

On
$\StartWord$
preserve the weights at the root and at the depths in
$J$
and approximate the others by positive rationals.
More precisely,
require for every
$j\in J$
that
$L\DepthNumber_j$
be integral and that
$L^{-1}\sum_{j=1}^n\CoeffBound{j}<\delta$
hold.
Choose a positive integer
$L$
meeting these requirements and put
\[
 \DepthNumber_j^\ast=L^{-1}\max\set{1,\floor{L\DepthNumber_j}}\qquad(0\le j\le n).
\]
The weights thus remain nonincreasing.
Put
$\StartWeights=(\DepthNumber_0^\ast,\ldots,\DepthNumber_n^\ast)$
and
$\StartTime=\DepthNumber_n^\ast$.
Truncating these weights at depth
$n$
yields a sequence
$\LineOrigin$
with
\[
 \norm{\LineOrigin-\Embedding(\NodeWeight)}_\infty
 \le L^{-1}\sum_{j=1}^n\CoeffBound{j}+\TailBound{n}<2\delta.
\]

For
$i\ge k$
require
$\abs{\Correction(x)_i}<\delta$
and choose
$k$
accordingly.
Ensure
$\norm{a_\ast-\Head{x}{k}}_\infty<\delta$
by choosing
$a_\ast\in\Q^k$
and take a rational
$0<e_\ast<\delta$.
This determines
$\StartData$.
For every
$y\in\ClosedRegion$
and each
$j\in J$
we have
$\DepthWeight{j}(y)=\DepthNumber_j^\ast=\DepthNumber_j$.
Since
$y\in\cl_{\Ambient}(\StartRegion)$,
the inequalities defining the region hold with equality allowed,
so
\[
 \norm{\Head{y}{k}-a_\ast}_\infty\le e_\ast,\qquad
 \dist(y_i,\EndpointRange_i(\StartData))\le e_\ast\quad(i\ge k).
\]
Thus in the first
$k$
rows we have
$\norm{\Head{y}{k}-\Head{x}{k}}_\infty\le e_\ast+\delta$.
From row
$k$
onward,
by Lemma~\ref{lem:table} each value in
$\EndpointRange_i(\StartData)$
is within
$\TailBound{n}$
of
$\LineOrigin_i$.
Indeed,
the difference is the sum of a sequence of coefficients beyond depth
$n$
multiplied by
$\StartTime$.
Thus
\[
 \abs{y_i-x_i}\le e_\ast+\TailBound{n}
       +\norm{\LineOrigin-\Embedding(\NodeWeight)}_\infty+\abs{\Correction(x)_i}
 \le 5\delta.
\]
This bound is uniform in
$i\ge k$,
so
$\SupMetric(y,x)\le5\delta<\rho$.
\end{proof}

\begin{corollary}\label{cor:open-lower}
Let
$\Retained\subseteq \ChosenSpace$.
If
$\dens(\ChosenSpace\setminus \Retained)<\yoconti$,
then
$\cl_{\Ambient}(\Retained)=\Ambient$
and every nonempty open subset of
$\Retained$,
say
$\ChosenOpen$,
satisfies
$\dens \ChosenOpen=\yoconti$
and
$\yotdim{\ChosenOpen}>0$.
\end{corollary}
\begin{proof}
Take any
$x\in\Ambient$
and
$\rho>0$.
Since
$\DepthWeight{0}(x)=1$,
by Lemma~\ref{lem:local-window} with
$J=\set{0}$
we can choose an initial tuple such that
$\ClosedRegion\subseteq\yoopenball{x}{\rho}{\SupMetric}$.
By Proposition~\ref{lem:density} the set
$\Retained\cap\ClosedRegion$
is nonempty.
Hence
$\Retained$
is dense in
$\Ambient$.

Now take
$x\in \ChosenOpen$
and ensure
$\yoopenball{x}{\rho}{\SupMetric}\cap \Retained\subseteq \ChosenOpen$
by choosing
$\rho>0$
sufficiently small.
For this pair
$x,\rho$
again apply Lemma~\ref{lem:local-window} with
$J=\set{0}$
and choose an initial tuple such that
$\ClosedRegion\subseteq\yoopenball{x}{\rho}{\SupMetric}$.
Then
$\Retained\cap\ClosedRegion$
is closed in
$\ChosenOpen$.
By the proof of Proposition~\ref{lem:density},
for
$r=\StartLength+1$
the set
$\ActiveNodes{r}{\Retained\cap\ClosedRegion}$
has cardinality
$\yoconti$
and lies in
$\ActiveNodes{r}{\ChosenOpen}$.
Thus by Lemma~\ref{lem:node-count} we have
$\dens \ChosenOpen=\yoconti$.
Also Proposition~\ref{lem:density} and monotonicity of covering dimension for closed subspaces imply
$\yotdim{\ChosenOpen}>0$.
\end{proof}

\subsection{Approximation by clopen sets and separable subspaces}\label{subsec:clopen-pieces}
We turn to the upper bound.
First we approximate open balls for a star rigid metric by clopen sets.
We then use distance to a separable subspace to construct partitions into relatively open sets of small diameter.

The clopen neighborhood used by Hattori in the proof of Theorem~\ref{cit:hattori} contains the open ball of half the radius about the same center.

\begin{lemma}\label{lem:ball-sandwich}
Let
$\MetricSpace{X}{d}$
be a star rigid metric space.
For each
$a\in X$
and
$r>0$
there is in
$X$
a clopen set
$V$
such that
\[
 \yoopenball{a}{r/2}{d}\subseteq V\subseteq\yoopenball{a}{r}{d}.
\]
\end{lemma}
\begin{proof}
Put
$U=\yoopenball{a}{r}{d}$.
Every point of
$\cl_X(U)\setminus U$
belongs to the sphere about
$a$
of radius
$r$.
If this sphere is empty,
take
$V=U$.
Otherwise,
since
$d$
is star rigid,
the sphere consists of a single point
$b$.
Put
\[
 H=\set{x\in X\mid d(x,a)<d(x,b)},\qquad V=U\cap H.
\]
Since
$a\ne b$
and
$d$
is star rigid,
for all
$x\in X$
we have
$d(x,a)\ne d(x,b)$.
Thus
$X\setminus H=\set{x\in X\mid d(x,a)>d(x,b)}$.
Hence
$H$
is clopen.
Since
$b\notin H$,
\[
 \cl_X(V)\subseteq\cl_X(U)\cap H=U\cap H=V,
\]
so the open set
$V$
is also closed.
Moreover,
if
$d(x,a)<r/2$,
then
$d(x,b)\ge r-d(x,a)>d(x,a)$,
whence
$x\in V$.
\end{proof}

\begin{lemma}\label{lem:near-separable}
Let
$\MetricSpace{E}{d}$
be a metric space and let
$S\subseteq E$.
Assume that the restriction of
$d$
to
$S$
is star rigid.
Fix
$\varepsilon>0$.
If
$E$
contains a separable subspace
$P$
such that for all
$x\in S$
we have
\[
 \dist_d(x,P)<\varepsilon/16,
\]
then
$S$
admits a partition into relatively open sets of diameter less than
$\varepsilon$.
\end{lemma}
\begin{proof}
Assume
$S\ne\EmptySet$.
Take a countable dense subset of
$P$.
Open balls of radius
$\varepsilon/16$
in
$E$
centered at these points cover
$S$.
List their nonempty intersections with
$S$
as
$A_0,A_1,\ldots$,
allowing repetitions if there are only finitely many.
For each
$i$
choose
$a_i\in A_i$.
Since
$\diam_d A_i\le\varepsilon/8<\varepsilon/6$,
we can apply Lemma~\ref{lem:ball-sandwich} on
$S$
with
$r=\varepsilon/3$
to obtain in
$S$
a clopen set
$V_i$
satisfying
\[
 A_i\subseteq S\cap\yoopenball{a_i}{\varepsilon/6}{d}
 \subseteq V_i\subseteq S\cap\yoopenball{a_i}{\varepsilon/3}{d}.
\]
For each
$i$
the set
$V_i\setminus\bigcup_{k<i}V_k$
is open in
$S$
since we removed only finitely many clopen sets.
Its diameter is at most
$2\varepsilon/3$.
The nonempty sets so obtained form the desired partition.
\end{proof}

For metric spaces
$\MetricSpace{P}{d}$
and
$\MetricSpace{Q}{e}$
a map
$f$
from the first to the second is \emph{uniformly zero-dimensional} if for each
$\varepsilon>0$
there exists
$\eta>0$
with the following property.
Whenever
$\diam_e\im{f}(S)<\eta$
and
$S\subseteq P$,
the set
$S$
has a pairwise disjoint relatively open cover whose members have diameter with respect to
$d$
less than
$\varepsilon$.

\begin{theorem}[{Kat\v{e}tov \cite[2.3 B, 2.7 B, Theorem~3.3, pp.~361, 368]{Katetov}}]\label{cit:uniform}
Let
$\MetricSpace{P}{d}$
and
$\MetricSpace{Q}{e}$
be metric spaces.
If there is a uniformly zero-dimensional continuous map
$f\colon P\to Q$,
then
$\yotdim{P}\le\yotdim{Q}$.
\end{theorem}

In particular,
if a metric space
$\MetricSpace{X}{d}$
admits for every
$\varepsilon>0$
a partition into open sets of diameter less than
$\varepsilon$,
then the constant map to a singleton is uniformly zero-dimensional.
Hence Theorem~\ref{cit:uniform} implies
$\yotdim{X}\le0$.

Applying Lemma~\ref{lem:near-separable} to the quotient by a separable closed linear subspace yields the following consequence.
\begin{corollary}\label{cor:separable-quotient}
Let
$E$
be a normed space,
$F$
a separable closed linear subspace and
$q\colon E\to E/F$
the quotient map.
Equip
$E/F$
with the quotient norm.
If on
$X\subseteq E$
the metric induced by the norm of
$E$
is star rigid,
then
$q\restr X$
is uniformly zero-dimensional and
\[
 \yotdim{X}\le\yotdim{\im{q}(X)}.
\]
\end{corollary}
\begin{proof}
Let
$\varepsilon>0$.
Assume
$\diam\im{q}(S)<\varepsilon/16$
for a nonempty set
$S\subseteq X$
and choose
$a$.
For each
$x\in S$
we have
\[
 \dist(x,a+F)=\norm{q(x)-q(a)}<\varepsilon/16.
\]
Since
$a+F$
is separable,
by Lemma~\ref{lem:near-separable} the map
$q\restr X$
is uniformly zero-dimensional.
The quotient map is continuous,
so we can apply to
$q\restr X\colon X\to\im{q}(X)$
the dimension bound of Theorem~\ref{cit:uniform}.
\end{proof}

In Corollary~\ref{cor:separable-quotient} take
$E=\BoundedSeq$
and
$F=\NullSeq$.
By \eqref{eq:limsup} of Proposition~\ref{prop:ambient} and by Theorem~\ref{cit:quotient} we have
\[
 \norm{\QuotientMap x-\QuotientMap y}
 =\WeightDist(\WeightMap(x),\WeightMap(y))\qquad(x,y\in\Ambient).
\]
Thus on every subspace of
$\Ambient$
on which
$\SupMetric$
is star rigid the weight map
$\WeightMap$
is uniformly zero-dimensional.

\subsection{Points with eventually zero weights and points with positive weights at every depth}\label{subsec:two-parts}
Fix a depth
$n$
and a node
$p$
at that depth.
We can approximate all points with representing branches through this node using a single separable linear subspace determined by
$p$.
For each node
$i\in\TreeNodes$
form the vector of its coefficients in all rows,
\[
 \NodeVector{i}=(\CoeffFunction_i(\RowAssignment{k}))_{k\in\Nzero}\in\BoundedSeq.
\]
For
$p\in\Tree$
put
\[
 \PrefixSpace{p}=\NullSeq+\spanR\set{\NodeVector{\Head{p}{j}}\mid 1\le j\le\abs{p}}.
\]
At the root take
$\PrefixSpace{\EmptySet}=\NullSeq$.

\begin{lemma}\label{lem:prefix-approx}
Let
$x\in\Ambient$
and let
$\RepresentingBranch$
represent
$\WeightMap(x)$.
Then
\begin{equation}\label{eq:node-expansion}
 x=\sum_{j\ge1}\DepthWeight{j}(x)\NodeVector{\Head{\RepresentingBranch}{j}}+\Correction(x),
 \qquad \Correction(x)\in\NullSeq.
\end{equation}
For each
$n\in\yoomega$
put
$p=\Head{\RepresentingBranch}{n}$.
The subspace
$\PrefixSpace{p}$
is separable and
\begin{equation}\label{eq:node-approx}
 \dist(x,\PrefixSpace{p})\le
 \sum_{j>n}\DepthWeight{j}(x)\CoeffBound{j}\le\TailBound{n}.
\end{equation}
If
$\DepthWeight{n+1}(x)=0$,
then
$x\in\PrefixSpace{p}$.
\end{lemma}
\begin{proof}
In \eqref{item:ambient-unique} of Proposition~\ref{prop:ambient} expand each coordinate of
$\Embedding(\WeightMap(x))$
along the representing branch
$\RepresentingBranch$
to obtain \eqref{eq:node-expansion}.
Since
$\norm{\NodeVector{i}}_\infty\le\CoeffBound{\abs{i}}$
and
$\sum_{j\ge1}\CoeffBound{j}<\infty$,
the series converges absolutely in the supremum norm.

The space
$\PrefixSpace{p}$
is separable as the sum of a separable space
$\NullSeq$
and a finite-dimensional subspace.
Since
$\Head{\RepresentingBranch}{j}=\Head{p}{j}$
for
$1\le j\le n$,
we have
\[
 v=\Correction(x)+\sum_{j=1}^n\DepthWeight{j}(x)\NodeVector{\Head{p}{j}}
 \in\PrefixSpace{p}.
\]
For
$n=0$
interpret the sum as zero and put
$v=\Correction(x)$.
Subtracting from \eqref{eq:node-expansion} the vector
$v$
yields
\[
 \dist(x,\PrefixSpace{p})\le\norm{x-v}_\infty
 \le\sum_{j>n}\DepthWeight{j}(x)\CoeffBound{j}
 \le\sum_{j>n}\CoeffBound{j}=\TailBound{n}.
\]
Since the weights are nonincreasing,
if
$\DepthWeight{n+1}(x)=0$,
then for every
$j>n$
we have
$\DepthWeight{j}(x)=0$,
so
$x=v$.
\end{proof}

The weights in the sum in \eqref{eq:node-approx} are all at most
$\DepthWeight{n+1}(x)$.
This yields an open partition both when the depth
$n$
is large and when the next weight is small.

\begin{lemma}\label{lem:weight-cut}
Let
$\SamplePart\subseteq\Ambient$
and assume that on
$\SamplePart$
the supremum metric
$\SupMetric$
is star rigid.
Fix
$\varepsilon>0$
and
$r\in\yoomega$.
If the following condition holds,
then
$\SamplePart$
admits a partition into relatively open sets of diameter less than
$\varepsilon$.
\begin{enumerate}[weightcut]
\item\label{cond:weight-cut} For each
$x\in\SamplePart$
we have
\[
 \DepthWeight{r}(x)>0,\qquad
 \TailBound{r}\DepthWeight{r+1}(x)<\varepsilon/16.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
For
$r\ge1$
and each
$p\in\LetterSet^r$
put
\[
 \NodeSlice{\SamplePart}{p}=\set{x\in\SamplePart\mid\WeightMap(x)(p)>0}.
\]
By \eqref{cond:weight-cut},
for each
$x\in\SamplePart$
there is at depth
$r$
a unique node
$p$
of positive weight.
By Proposition~\ref{lem:coordinate} and Proposition~\ref{prop:ambient} the map
$x\mapsto\WeightMap(x)(p)$
is continuous.
Hence the nonempty sets
$\NodeSlice{\SamplePart}{p}$
form an open partition of
$\SamplePart$.
For
$r=0$
put
$\NodeSlice{\SamplePart}{\EmptySet}=\SamplePart$
at the root.

In either case,
if
$x\in\NodeSlice{\SamplePart}{p}$,
then every representing branch of
$\WeightMap(x)$
passes through
$p$.
By \eqref{eq:node-approx} of Lemma~\ref{lem:prefix-approx} and the fact that the weights are nonincreasing,
\[
 \dist(x,\PrefixSpace{p})
 \le\sum_{j>r}\DepthWeight{j}(x)\CoeffBound{j}
 \le\DepthWeight{r+1}(x)\TailBound{r}<\varepsilon/16.
\]
Since
$\PrefixSpace{p}$
is separable,
by Lemma~\ref{lem:near-separable} each
$\NodeSlice{\SamplePart}{p}$
admits a partition into relatively open sets of diameter less than
$\varepsilon$.
Since
$\NodeSlice{\SamplePart}{p}$
is open in
$\SamplePart$,
the union of these partitions suffices.
\end{proof}

The case
$n=2$
of Lemma~\ref{lem:prefix-approx} is illustrated in Figure~\ref{fig:prefix-sum}.
At depth
$2$
fix a node
$p$.
A point
$x\in\SamplePart$
of positive weight at this node belongs,
in the proof of Lemma~\ref{lem:weight-cut},
to
$\NodeSlice{\SamplePart}{p}$.
In the upper row
$\DepthWeight{3}(x)=0$
and the error vanishes.
In the lower row
$\DepthWeight{3}(x)\TailBound{2}$
bounds the error.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
 \node at (2.12,1.94) {Depth $\le2$};
 \node at (6,1.94) {Depth $\ge3$};
 \node at (9.47,1.94) {Approximation};
 \draw[densely dashed] (4.02,-1.03)--(4.02,1.6);
 \foreach \y in {1,-.46}{
   \draw[thick] (.35,\y)--(6.68,\y);
   \foreach \x in {.35,1.94,3.53}
      \fill (\x,\y) circle (2.15pt);
   \node at (7.24,\y) {$\cdots$};
   \node[below=2pt] at (.35,\y) {$\EmptySet$};
   \node[below=2pt] at (1.94,\y) {$\Head{p}{1}$};
   \node[below=2pt] at (3.53,\y) {$p$};}
 \foreach \x in {4.57,5.63,6.68}{
    \draw[fill=white] (\x,1) circle (2.15pt);
    \fill (\x,-.46) circle (2.15pt);}
 \node at (9.44,1) {$x\in\PrefixSpace{p}$};
 \node at (9.44,-.46) {$\dist(x,\PrefixSpace{p})\le\TailBound{2}$};
\end{tikzpicture}
\caption{A representing branch in each row.
At the node
$p$
the point
$x$
has positive weight.
Solid dots indicate positive weights and hollow dots zero weights.
In the upper row the first two terms plus the correction term equal
$x$.
In the lower row the weights remain positive from depth
$3$
onward and the norm of the remaining sum is at most
$\TailBound{2}$.}\label{fig:prefix-sum}
\end{figure}

A countable union of locally finite families is called \emph{$\sigma$-locally
finite}.
We use two sum theorems.
\begin{theorem}[{Sum theorem for closed covers, Engelking \cite[Theorem~3.1.11]{Engelking}, Sakai \cite[Corollary~5.2.10]{Sakai}}]\label{lem:closed-sum}
Let
$Y$
be metrizable and let
$\ClosedCover$
be a closed cover of
$Y$
that is
$\sigma$-locally
finite.
If for every
$D\in\ClosedCover$
we have
$\yotdim{D}\le 0$,
then
$\yotdim{Y}\le 0$.
\end{theorem}
\begin{theorem}[{Kat\v{e}tov \cite[Theorem~3.4 (1), (5)]{Katetov}, Morita \cite[Theorems~5.4, 8.6]{Morita}}]\label{cit:addition}
Let
$A,B$
be subspaces of a common metrizable space.
If
$\yotdim{A}\le0$
and
$\yotdim{B}\le0$,
then
$\yotdim{A\cup B}\le1$.
\end{theorem}

For any
$\SpacePart\subseteq\Ambient$
put
\[
 \begin{aligned}
 \FinitePart{\SpacePart}
  &=\set{x\in\SpacePart\mid\text{for some }j\ge1\text{, }\DepthWeight{j}(x)=0},\\
 \InfinitePart{\SpacePart}
  &=\set{x\in\SpacePart\mid\text{for all }j\ge1\text{, }\DepthWeight{j}(x)>0}
 \end{aligned}.
\]

\begin{proposition}\label{prop:upper}
Let
$\SpacePart$
be a subspace of
$\Ambient$.
If on
$\SpacePart$
the supremum metric
$\SupMetric$
is star rigid,
then
\[
 \yotdim{\FinitePart{\SpacePart}}\le0,\qquad
 \yotdim{\InfinitePart{\SpacePart}}\le0,\qquad
 \yotdim{\SpacePart}\le1.
\]
\end{proposition}
\begin{proof}
For
$\InfinitePart{\SpacePart}$
let
$\varepsilon>0$.
Ensure
$\TailBound{r}<\varepsilon/16$
by choosing a sufficiently large positive integer
$r$.
For every
$x\in\InfinitePart{\SpacePart}$
we have
$\DepthWeight{r}(x)>0$
and
$\DepthWeight{r+1}(x)\le1$,
so \eqref{cond:weight-cut} holds.
By Lemma~\ref{lem:weight-cut} the space
$\InfinitePart{\SpacePart}$
admits a partition into relatively open sets of diameter less than
$\varepsilon$.
Applying Theorem~\ref{cit:uniform} to the constant map to a singleton yields
$\yotdim{\InfinitePart{\SpacePart}}\le0$.

Next classify the points of
$\FinitePart{\SpacePart}$
by the last depth
$j$
of positive weight.
For
$j,m\in\yoomega$
put
\[
 \DepthSet{j}{m}=\set{x\in\SpacePart\mid\DepthWeight{j}(x)\ge2^{-m},\
                                  \DepthWeight{j+1}(x)=0}.
\]
Since the weight at each depth is continuous,
$\DepthSet{j}{m}$
is closed in
$\SpacePart$.
As
$\DepthWeight{0}(x)=1$
and the weights are nonincreasing,
\[
 \FinitePart{\SpacePart}=\bigcup_{j,m\in\yoomega}\DepthSet{j}{m}.
\]
For each
$j,m$
we have on
$\DepthSet{j}{m}$
both
$\DepthWeight{j}\ge2^{-m}>0$
and
$\DepthWeight{j+1}=0$.
Thus even when
$j=0$,
taking
$r=j$
ensures for each
$\varepsilon>0$
that \eqref{cond:weight-cut} holds.
By Lemma~\ref{lem:weight-cut} and Theorem~\ref{cit:uniform} we obtain
$\yotdim{\DepthSet{j}{m}}\le0$.
Apply Theorem~\ref{lem:closed-sum} to the space
$\FinitePart{\SpacePart}$
with its countable closed cover
$\set{\DepthSet{j}{m}}_{j,m\in\yoomega}$
to obtain
$\yotdim{\FinitePart{\SpacePart}}\le0$.

Finally,
to
$\SpacePart=\FinitePart{\SpacePart}\cup\InfinitePart{\SpacePart}$
apply Theorem~\ref{cit:addition} to conclude that
$\yotdim{\SpacePart}\le1$.
\end{proof}

\subsection{Proof of Theorem~\ref*{thm:main} (a strongly rigid metric space of covering dimension one)}\label{subsec:proof-main}
The lower bound in Corollary~\ref{cor:open-lower} applies to nonempty open subsets of
$\Retained$.
The upper bound in Proposition~\ref{prop:upper} applies to every subspace of
$\Retained$.
Together these determine the covering dimension of
$\Retained$
and of each of its nonempty open subsets.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
On the space
$\ChosenSpace$
selected in Theorem~\ref{thm:choose} use the metric
$d_\ChosenSpace=\SupMetric\restr(\ChosenSpace\times \ChosenSpace)$.
Let
$\Retained\subseteq \ChosenSpace$
and
$\dens(\ChosenSpace\setminus \Retained)<\yoconti$
and put
$d_\Retained=d_\ChosenSpace\restr(\Retained\times \Retained)$.
By Corollary~\ref{cor:open-lower} the space
$\Retained$
is nonempty and every nonempty open subset
$\ChosenOpen$
satisfies
$\dens \ChosenOpen=\yoconti$
and
$\yotdim{\ChosenOpen}>0$.
Since
$d_\ChosenSpace$
is strongly rigid,
its restriction to
$\ChosenOpen$
is star rigid.
Thus by Proposition~\ref{prop:upper} we have
$\yotdim{\ChosenOpen}=1$.
In particular,
taking
$\ChosenOpen=\Retained$
and using Corollary~\ref{cor:ambient-complete},
we obtain
\[
 \yoconti=\dens \Retained\le\Card(\Retained)\le\Card(\Ambient)=\yoconti,\qquad \yotdim{\Retained}=1.
\]
Since
$d_\Retained$
is strongly rigid and hence star rigid,
Theorem~\ref{cit:hattori} implies
$\sind \Retained=0$.
\end{proof}

\begin{corollary}\label{cor:dense-parts}
Let
$\Retained\subseteq\ChosenSpace$.
If
$\dens(\ChosenSpace\setminus\Retained)<\yoconti$,
then
$\FinitePart{\Retained}$
and
$\InfinitePart{\Retained}$
are both dense in
$\Retained$
and both have covering dimension zero.
Moreover,
$\FinitePart{\Retained}$
is a meager
$\Retained$
subset of
$F_\sigma$
and
$\InfinitePart{\Retained}$
is a
$\Retained$
subset of
$G_\delta$.
\end{corollary}
\begin{proof}
If a nonempty open subset of
$\Retained$,
say
$\ChosenOpen$,
lay in either
$\FinitePart{\Retained}$
or
$\InfinitePart{\Retained}$,
then
$\ChosenOpen=\FinitePart{\ChosenOpen}$
or
$\ChosenOpen=\InfinitePart{\ChosenOpen}$.
Applying Proposition~\ref{prop:upper} with
$\SpacePart=\ChosenOpen$
would yield
$\yotdim{\ChosenOpen}\le0$,
contrary to Corollary~\ref{cor:open-lower}.
Thus
$\ChosenOpen$
meets both sets.
Both are therefore nonempty,
so by Proposition~\ref{prop:upper} both have covering dimension zero.

In the proof of Proposition~\ref{prop:upper} take
$\SpacePart=\Retained$.
Then
$\FinitePart{\Retained}$
is the countable union of the closed sets
$\DepthSet{j}{m}$.
Each
$\DepthSet{j}{m}$
misses the dense set
$\InfinitePart{\Retained}$
and hence has empty interior.
Thus
$\FinitePart{\Retained}$
is a meager
$F_\sigma$
set and its complement
$\InfinitePart{\Retained}$
is a
$G_\delta$
set.
\end{proof}

Strong rigidity precludes equality of distances for distinct unordered pairs.
The metric in the proof of Theorem~\ref{thm:main} nevertheless admits the following linear relation among four distances.

\begin{corollary}\label{cor:dependent-distances}
For the space
$\ChosenSpace$
of Theorem~\ref{thm:choose},
every nonempty open subset
$\ChosenOpen$
contains four distinct points
$x_0,x_1,y_0,y_1$
satisfying
\[
 \SupMetric(x_0,y_0)+\SupMetric(x_1,y_1)
 =\SupMetric(x_0,y_1)+\SupMetric(x_1,y_0).
\]
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:open-lower} with
$\Retained=\ChosenSpace$
every nonempty open subset of
$\ChosenSpace$
has density
$\yoconti$.
Choose distinct
$x,y\in\ChosenOpen$.
Apply Corollary~\ref{cor:local-row} to
$x,y$
to obtain respective open neighborhoods
$\PairNeighborhood{x},\PairNeighborhood{y}$.
By \eqref{item:locally-fixed-row} we have
$\PairNeighborhood{x}\cap\PairNeighborhood{y}=\EmptySet$.
Since
$\ChosenOpen\cap\PairNeighborhood{x}$
and
$\ChosenOpen\cap\PairNeighborhood{y}$
are nonempty and open,
choose distinct
$x_0,x_1\in\ChosenOpen\cap\PairNeighborhood{x}$
and distinct
$y_0,y_1\in\ChosenOpen\cap\PairNeighborhood{y}$.
Apply \eqref{item:four-distances} to these four points.
\end{proof}
\section{Covering dimension of subspaces defined by restrictions on weights}\label{sec:weight-levels}

Take the space
$\ChosenSpace$
of Theorem~\ref{thm:choose} and a subspace
$\Retained\subseteq \ChosenSpace$
satisfying
$\dens(\ChosenSpace\setminus \Retained)<\yoconti$.
As shown in the proof of Theorem~\ref{thm:main},
every nonempty open subset of
$\Retained$
has covering dimension one.
Restricting the weights at finitely many depths can produce a subspace of covering dimension zero.

For example,
at height
$1/2$
every nonempty relatively open set has covering dimension one.
The set of points whose height is zero or irrational has covering dimension at most zero.
In Theorem~\ref{thm:height-criterion} we examine this distinction for finite tuples of weights.

\subsection{The map recording the weight at each depth}\label{subsec:depth-map}
When we specify the weights at each depth without fixing a node
$p$,
the nodes of positive weight may vary with the point.
We show that the map recording only the values of the weights cannot decrease covering dimension.

The weight
$\DepthWeight{0}(x)$
at the root is always
$1$,
so we record only weights at positive depths.
Define the weight sequence map and a metric on the countable product containing its range by
\[
 \AllHeights\colon \Ambient\to\WeightCube,\quad
 \AllHeights(x)=(\DepthWeight{r}(x))_{r\ge1},\qquad
 \CubeMetric(s,t)=\sup_{r\ge1}2^{-r}\abs{s_r-t_r}.
\]
Here
$\Npos$
denotes the positive integers and
$\CubeMetric$
induces the product topology.

\begin{proposition}\label{prop:weight-image}
Let
$\SpacePart\subseteq\Ambient$.
If on
$\SpacePart$
the supremum metric
$\SupMetric$
is star rigid,
then the map from
$\MetricSpace{\SpacePart}{\SupMetric}$
to
$\MetricSpace{\WeightCube}{\CubeMetric}$
defined by
$\AllHeights\restr\SpacePart$
is uniformly zero-dimensional and continuous.
\end{proposition}
\begin{proof}
By Proposition~\ref{lem:coordinate} and Proposition~\ref{prop:ambient} for every
$x,y\in\Ambient$
we have
\[
 \CubeMetric(\AllHeights(x),\AllHeights(y))
 \le\WeightDist(\WeightMap(x),\WeightMap(y))\le\SupMetric(x,y),
\]
so
$\AllHeights$
is continuous.

For
$\varepsilon>0$
ensure
$\TailBound{n}<\varepsilon/16$
by taking a sufficiently large positive integer
$n$.
Put
$\rho=2^{-n}\varepsilon/64$.
Let
$\SamplePart\subseteq\SpacePart$
be nonempty with
\[
 \diam_{\CubeMetric}\im{\AllHeights}(\SamplePart)<\rho.
\]
Among the depths through
$n$
take the last one at which all points of
$\SamplePart$
have positive weight,
\[
 r=\max\set{j\in\set{0,\ldots,n}\mid
          \text{for all }x\in\SamplePart\text{, }\DepthWeight{j}(x)>0}.
\]
Since
$\DepthWeight{0}=1$,
this defines
$r$.

At depth
$r$
we verify \eqref{cond:weight-cut}.
If
$r=n$,
then for each
$x\in\SamplePart$
we have
$\TailBound{r}\DepthWeight{r+1}(x)\le\TailBound{n}<\varepsilon/16$.
If
$r<n$,
maximality of
$r$
implies that for some
$a\in\SamplePart$
we have
$\DepthWeight{r+1}(a)=0$.
Thus for every
$x\in\SamplePart$
we obtain
\[
 \begin{aligned}
 \DepthWeight{r+1}(x)
 &=\abs{\DepthWeight{r+1}(x)-\DepthWeight{r+1}(a)}\\
 &\le 2^{r+1}\CubeMetric(\AllHeights(x),\AllHeights(a))
 < 2^n\rho=\varepsilon/64
 \end{aligned}.
\]
Since
$\TailBound{r}\le\TailBound{0}=2\sum_{k\ge0}2^{-k}=4$,
we again have
$\TailBound{r}\DepthWeight{r+1}(x)<\varepsilon/16$.
By Lemma~\ref{lem:weight-cut} the set
$\SamplePart$
admits a partition into relatively open sets of diameter less than
$\varepsilon$.
Thus
$\AllHeights\restr\SpacePart$
is uniformly zero-dimensional.
\end{proof}

\begin{corollary}\label{cor:weight-dimension}
Let
$\SpacePart\subseteq\Ambient$.
If on
$\SpacePart$
the supremum metric
$\SupMetric$
is star rigid,
then
\begin{equation}\label{eq:weight-dimension}
 \yotdim{\SpacePart}\le\yotdim{\im{\AllHeights}(\SpacePart)}.
\end{equation}
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:weight-image} the map
$\AllHeights\restr\SpacePart\colon\SpacePart\to\im{\AllHeights}(\SpacePart)$
is uniformly zero-dimensional and continuous.
Thus Theorem~\ref{cit:uniform} implies \eqref{eq:weight-dimension}.
\end{proof}

\subsection{An irrational or zero weight at a prescribed depth}\label{subsec:zero-values}
Denote the positive rationals at most one by
$\PositiveRat=(0,1]\cap\Q$.
For
$r\ge1$
and
$A\subseteq[0,1]$
put
\[
 \WeightPreimage{r}{\Retained}{A}=\set{x\in \Retained\mid\DepthWeight{r}(x)\in A}.
\]
In particular,
$\WeightPreimage{1}{\Retained}{A}=\bigcup_{s\in A}\LevelSet{\Retained}{s}$.

If a weight at a specified depth is irrational,
we can translate all entries by the same real number so that every entry becomes irrational.
We choose this number continuously from the weight sequence in such a way that it can be recovered from the translated sequence.

\begin{theorem}[{Sakai \cite[Theorem~5.4.6]{Sakai}}]\label{cit:clopen-basis}
If a metrizable space
$Y$
has a countable clopen base,
then
$\yotdim{Y}\le0$.
\end{theorem}

\begin{proposition}\label{lem:irrational-depth}
Let
$J$
be a finite nonempty set of positive integers and
$\SpacePart$
a subspace of
$\ChosenSpace$.
If for every
$x\in \SpacePart$
either
$\Height(x)=0$
or for some
$j\in J$
the weight
$\DepthWeight{j}(x)$
is irrational,
then
$\yotdim{\SpacePart}\le0$.
\end{proposition}
\begin{proof}
Put
$N=\Card(J)$.
Define two maps
\[
 \WeightShift{J}\colon\WeightCube\to\R,\qquad
 \ShiftMap{J}\colon\WeightCube\to\R^{\Npos}
\]
by the following formulas for
$s=(s_r)_{r\ge1}\in\WeightCube$,
\[
 \WeightShift{J}(s)=\frac{1}{N+1}\sum_{j\in J}s_j,\qquad
 \ShiftMap{J}(s)=(s_r-\WeightShift{J}(s))_{r\ge1}.
\]
If
$t=\ShiftMap{J}(s)$,
then
\[
 \sum_{j\in J}t_j=\WeightShift{J}(s),\qquad
 s_r=t_r+\sum_{j\in J}t_j\quad(r\ge1).
\]
Each coordinate of
$\ShiftMap{J}$
and of its inverse on the image is a linear combination of finitely many coordinates.
Hence
$\ShiftMap{J}$
is a homeomorphism onto its image in the product topologies.

Take
$x\in \SpacePart$
and put
$s=\AllHeights(x)$.
If
$\Height(x)=0$,
all
$s_r$
vanish.
If
$\Height(x)>0$,
by hypothesis for some
$j\in J$
the entry
$s_j$
is irrational.
Denote this value by
$\alpha$.
By \eqref{item:irrational} of Theorem~\ref{thm:choose} the only irrational number occurring in
$s$
is
$\alpha$.
Count the occurrences of
$s_j=\alpha$
for
$j\in J$
and denote their number by
$m$.
Then
$1\le m\le N$.
Thus
$\WeightShift{J}(s)$
is the sum of a rational and
$m\alpha/(N+1)$.
In each
$s_r-\WeightShift{J}(s)$
the coefficient of
$\alpha$
is either
$-m/(N+1)$
or
$1-m/(N+1)$.
Both are nonzero rational numbers,
so every coordinate is irrational.

Thus
$\im{\ShiftMap{J}}(\im{\AllHeights}(\SpacePart))$
lies in
$((\R\setminus\Q)\cup\set{0})^{\Npos}$.
Each factor has a countable clopen base formed by intersections with open intervals whose endpoints are nonzero rationals.
Restricting finitely many coordinates to such basic sets yields a countable clopen base for the product.
Restrict this base to the image and pull it back by
$\ShiftMap{J}$
to obtain a countable clopen base for
$\im{\AllHeights}(\SpacePart)$.
By Theorem~\ref{cit:clopen-basis} and by \eqref{eq:weight-dimension} of Corollary~\ref{cor:weight-dimension} we obtain
$\yotdim{\SpacePart}\le\yotdim{\im{\AllHeights}(\SpacePart)}\le0$.
\end{proof}

Even when one weight vanishes,
the image under the weight sequence map can have positive covering dimension.
For example,
for each
$s\in[0,1]$
consider the sequence with weight at depth
$1$
equal to
$s$
and all weights from depth
$2$
onward zero.
By Proposition~\ref{lem:dense-fiber} some point of
$\ChosenSpace$
has this sequence.
Conversely,
if
$\DepthWeight{2}(x)=0$,
then
$\DepthWeight{j}(x)=0$
for
$j\ge2$
since the weights are nonincreasing.
Thus
\[
 \im{\AllHeights}(\WeightPreimage{2}{\ChosenSpace}{\set{0}})
 =\set{(s,0,0,\ldots)\mid s\in[0,1]}.
\]
In the proof of Proposition~\ref{lem:zero-depth} we therefore apply Proposition~\ref{prop:upper} directly.

\begin{proposition}\label{lem:zero-depth}
Let
$r\ge1$.
Every subspace of
$\WeightPreimage{r}{\Retained}{\set{0}}$,
say
$\SpacePart$,
satisfies
$\yotdim{\SpacePart}\le0$.
\end{proposition}
\begin{proof}
For every
$x\in\SpacePart$
we have
$\DepthWeight{r}(x)=0$,
so
$\SpacePart=\FinitePart{\SpacePart}$.
Since the supremum metric on
$\SpacePart\subseteq\ChosenSpace$
is strongly rigid,
Proposition~\ref{prop:upper} implies
$\yotdim{\SpacePart}\le0$.
\end{proof}

\subsection{Determining dimension by tuples of positive rational numbers}\label{subsec:tuples}
Let
$\Retained\subseteq\ChosenSpace$
and let
$J$
be a nonempty finite set of positive integers.
The map
$\DepthWeight{j}$
records the weight at depth
$j$.
To record the weights at all depths in
$J$
simultaneously,
define
\[
 \DepthTuple{J}\colon\Retained\to[0,1]^J,\qquad \DepthTuple{J}(x)=(\DepthWeight{j}(x))_{j\in J}.
\]
Among tuples
$t=(t_j)_{j\in J}\in[0,1]^J$
require that for
$i,j\in J$
with
$i<j$
we have
$t_i\ge t_j$
and that
$\Card(\set{t_j\mid j\in J}\setminus\Q)\le1$.
Denote the set of all such tuples by
$\LegalTuples{J}$.
Put
$\ZeroTuple{J}=(0)_{j\in J}$.

\begin{theorem}\label{thm:height-criterion}
Let
$\Retained\subseteq \ChosenSpace$
and
$\dens(\ChosenSpace\setminus \Retained)<\yoconti$
and let
$J$
be a nonempty finite set of positive integers.
Then the following hold.
\begin{enumerate}[weights]
\item\label{item:tuples} \emph{\TupleRange}.
\[
 \im{\DepthTuple{J}}(\Retained)=
 \begin{cases}
 \LegalTuples{J}\setminus\set{\ZeroTuple{J}}
  &\text{if }  1\in J\text{ and }\LevelSet{\Retained}{0}=\EmptySet,\\
 \LegalTuples{J}&\text{otherwise}
 \end{cases}.
\]
\item\label{item:tuple-local} \emph{\TupleDimension}.
For every
$A\subseteq[0,1]^J$
and every nonempty relatively open subset
$\LevelOpen$
of
$\set{x\in \Retained\mid\DepthTuple{J}(x)\in A}$
we have
\[
 \yotdim{\LevelOpen}=
 \begin{cases}
 1 & \text{for some }x\in \LevelOpen\text{ and all }j\in J\text{, }\DepthWeight{j}(x)\in\PositiveRat,\\
 0 & \text{otherwise}
 \end{cases}.
\]
\end{enumerate}
\end{theorem}
\begin{proof}
We first prove \eqref{item:tuples}.
Since the weights are nonincreasing,
\eqref{item:irrational} of Theorem~\ref{thm:choose} implies
$\im{\DepthTuple{J}}(\Retained)\subseteq\LegalTuples{J}$.
If
$1\in J$,
then
$\DepthTuple{J}(x)=\ZeroTuple{J}$
is equivalent to
$\Height(x)=0$.

Conversely,
take
$t=(t_j)_{j\in J}\in\LegalTuples{J}$.
We have already treated the case
$1\in J$
and
$t=\ZeroTuple{J}$,
so exclude that case.
Put
$I=J\cup\set{1}$
and if
$1\notin J$
set
$t_1=1$.
Then
$t_1>0$.
At depth
$r$
define the weight by
\[
 \DepthNumber_0=1,\qquad
 \DepthNumber_r=\begin{cases}
  t_{\max(I\cap[1,r])} & 1\le r\le\max I,\\
  0 & r>\max I
 \end{cases}.
\]
This sequence is nonincreasing,
and for
$j\in J$
we have
$\DepthNumber_j=t_j$.

By Lemma~\ref{lem:node-count} we can choose a node of length one satisfying
$i\notin\ActiveNodes{1}{\ChosenSpace\setminus \Retained}$.
On a branch through
$i$
place the weights
$(\DepthNumber_r)_{r\in\Nzero}$
and denote the result by
$\NodeWeight$.
For
$r>\max I$
we have
$\DepthNumber_r=0$.
Since
$t\in\LegalTuples{J}$,
at most one distinct irrational number occurs.
Thus by Proposition~\ref{lem:dense-fiber} we have
$\ChosenSpace\cap\WeightFiber{\NodeWeight}\ne\EmptySet$.
For each
$x\in \ChosenSpace\cap\WeightFiber{\NodeWeight}$
we have
$\WeightMap(x)(i)=\DepthNumber_1>0$,
so by the choice of
$i$
we obtain
$x\notin \ChosenSpace\setminus \Retained$.
Hence
$x\in \Retained$
and
$\DepthTuple{J}(x)=t$.

We prove \eqref{item:tuple-local}.
Assume that for every
$j\in J$
the condition
$\DepthWeight{j}(x)\in\PositiveRat$
holds at a single point
$x\in \LevelOpen$.
Choose
$\rho>0$
so small that
\[
 \yoopenball{x}{\rho}{\SupMetric}\cap\set{y\in \Retained\mid\DepthTuple{J}(y)\in A}\subseteq \LevelOpen.
\]
By Lemma~\ref{lem:local-window},
inside this ball we may require for every
$j\in J$
that
$\DepthWeight{j}$
equal
$\DepthWeight{j}(x)$
throughout a closed set
$\ClosedRegion$
of the type constructed above.
Since
$\Retained\cap\ClosedRegion$
is closed in
$\LevelOpen$,
by Proposition~\ref{lem:density} and Proposition~\ref{prop:upper} we obtain
$\yotdim{\LevelOpen}=1$.

Finally,
assume that at every point of
$\LevelOpen$
at least one specified weight is zero or irrational.
Put
$b=\max J$
and write
\[
 \LevelOpen=(\LevelOpen\cap\WeightPreimage{b}{\Retained}{\set{0}})\ \cup\
 \bigcup_{m\in\yoomega}\left(\LevelOpen\cap\WeightPreimage{b}{\Retained}{[2^{-m},1]}\right).
\]
Since
$\DepthWeight{b}$
is continuous,
this is a countable closed cover of
$\LevelOpen$.
The set
$\LevelOpen\cap\WeightPreimage{b}{\Retained}{\set{0}}$
has covering dimension at most zero by Proposition~\ref{lem:zero-depth}.
Now take
$x\in \LevelOpen\cap\WeightPreimage{b}{\Retained}{[2^{-m},1]}$.
Since the weights are nonincreasing,
we have
$\DepthWeight{j}(x)>0$
for every
$j\in J$.
By hypothesis at least one specified weight is irrational.
By Proposition~\ref{lem:irrational-depth} each
$\LevelOpen\cap\WeightPreimage{b}{\Retained}{[2^{-m},1]}$
also has covering dimension at most zero.
Since
$\LevelOpen\ne\EmptySet$,
applying Theorem~\ref{lem:closed-sum} yields
$\yotdim{\LevelOpen}=0$.
\end{proof}

If
$\Card(\ChosenSpace\setminus \Retained)<\yoconti$,
applying Proposition~\ref{lem:dense-fiber} with
$\NodeWeight=\ZeroWeight$
yields
$\LevelSet{\Retained}{0}\ne\EmptySet$
and hence
$\im{\DepthTuple{J}}(\Retained)=\LegalTuples{J}$.
The density hypothesis also holds when
$\Retained=\ChosenSpace\setminus\LevelSet{\ChosenSpace}{0}$.
In that case,
for example,
if
$J=\set{1,2}$
the tuple
$(0,0)$
does not occur,
whereas if
$J=\set{2}$
the weight
$\DepthWeight{2}$
takes the value zero.

In Figure~\ref{fig:tuple} we illustrate Theorem~\ref{thm:height-criterion} with
$\Retained=\ChosenSpace$
and
$J=\set{1,2}$.
Fixing
$(\DepthWeight{1},\DepthWeight{2})$
at
$(1/2,1/3)$
yields a set in which every nonempty relatively open subset has dimension one.
For all irrational numbers
$s$
satisfying
$1/3<s<1/2$,
collect the points with tuple
$(1/2,s)$,
$(s,1/3)$
or
$(s,s)$.
Their union has covering dimension zero.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.72cm,y=3.72cm,>=stealth,font=\small]
 \draw[->] (-.04,0)--(1.12,0) node[right] {$\DepthWeight{1}$};
 \draw[->] (0,-.04)--(0,1.12) node[above] {$\DepthWeight{2}$};
 \draw[black!60] (0,0)--(1,1)--(1,0);
 \draw[densely dotted] (0,1)--(1,1);
 \node[below left] at (0,0) {$0$};
 \node[below] at (1,0) {$1$};
 \node[left] at (0,1) {$1$};
 \draw[thick] (.75,0)--(.75,.75);
 \node[below=2pt] at (.75,0) {$3/4$};
 \fill (.75,.5) circle (2.3pt) node[right=3pt] {$A$};
 \draw[fill=white] (.75,.176777) circle (2.1pt) node[right=3pt] {$B$};
 \draw[fill=white] (.75,0) circle (2.1pt) node[above right=1pt] {$C$};
 \node[inner sep=0pt] at (.471405,.235702) {$\times$};
 \node[below left=-1pt] at (.471405,.235702) {$D$};
 \node[anchor=west,inner sep=0pt] at (1.37,.52) {$
 \renewcommand{\arraystretch}{1.46}
 \begin{array}{c@{\quad}c@{\quad}c}
 &(\DepthWeight{1},\DepthWeight{2})&\text{Preimage}\\ \hline
 A&(3/4,1/2)&\text{dimension one}\\
 B&(3/4,\sqrt 2/8)&\text{dimension zero}\\
 C&(3/4,0)&\text{dimension zero}\\
 D&(\sqrt 2/3,\sqrt 2/6)&\EmptySet
 \end{array}$};
\end{tikzpicture}
\caption{The first two weights for
$\Retained=\ChosenSpace$.
The triangle represents
$0\le\DepthWeight{2}\le\DepthWeight{1}\le1$.
Every tuple on the vertical segment occurs.
The point
$D$
has two distinct irrational coordinates and hence cannot occur.}\label{fig:tuple}
\end{figure}

\subsection{Partition into two dense subspaces according to height}\label{subsec:height-partition}
In Corollary~\ref{cor:dense-parts} we partitioned
$\Retained$
according to whether the weights eventually vanish.
Both dense subspaces had covering dimension zero.
We now partition according to whether the height is a positive rational number.
One part then has covering dimension one.

When
$J=\set{1}$
we identify each element of
$[0,1]^J$
with its only coordinate.
Thus
$\DepthTuple{J}(x)=\Height(x)$.

\begin{corollary}\label{cor:height-parts}
Let
$\Retained\subseteq \ChosenSpace$
and
$\dens(\ChosenSpace\setminus \Retained)<\yoconti$.
The set
$\WeightPreimage{1}{\Retained}{\PositiveRat}$
of points of positive rational height is a dense meager
$F_\sigma$
subset of
$\Retained$.
Every nonempty relatively open subset of it has covering dimension one.
The complement
$\Retained\setminus\WeightPreimage{1}{\Retained}{\PositiveRat}$
is a dense
$G_\delta$
subset of
$\Retained$
and has covering dimension zero.
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:height-map} the map
$\RestrictedHeight{\Retained}\colon \Retained\to[0,1]$
is continuous and open.
Hence the image of every nonempty open subset of
$\Retained$
contains both a positive rational and an irrational number.
This proves both density assertions.
For each
$s\in[0,1]$
the set
$\LevelSet{\Retained}{s}$
is closed with empty interior.
Thus
$\WeightPreimage{1}{\Retained}{\PositiveRat}$
is a countable union of closed nowhere dense sets and its complement is a
$G_\delta$
set.
Apply \eqref{item:tuple-local} of Theorem~\ref{thm:height-criterion} with
$J=\set{1}$
to
$\PositiveRat$
and
$[0,1]\setminus\PositiveRat$
separately to obtain the dimension assertions.
\end{proof}

\begin{corollary}\label{cor:height-preimage}
Let
$\Retained\subseteq \ChosenSpace$
and
$\dens(\ChosenSpace\setminus \Retained)<\yoconti$.
For
$A\subseteq[0,1]$,
if
$\WeightPreimage{1}{\Retained}{A}\ne\EmptySet$,
then
\[
 \yotdim{\WeightPreimage{1}{\Retained}{A}}=
 \begin{cases}
 1 &\text{if }  A\cap\PositiveRat\ne\EmptySet,\\
 0 &\text{if }  A\cap\PositiveRat=\EmptySet
 \end{cases}.
\]
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:height-map} we have
$\PositiveRat\subseteq\im{\Height}(\Retained)$.
Thus
$\WeightPreimage{1}{\Retained}{A}$
contains a point of positive rational height exactly when
$A\cap\PositiveRat\ne\EmptySet$.
Apply \eqref{item:tuple-local} of Theorem~\ref{thm:height-criterion} with
$J=\set{1}$
and
$\LevelOpen=\WeightPreimage{1}{\Retained}{A}$.
\end{proof}
\section{Branching trees and zero sets of continuous functions}\label{sec:fibers}
In the five spaces of Appendix~\ref{sec:classical} we seek subspaces on which a continuous real-valued function is constant.
We use two topologies on the set
$\FirstUncountable$
of ordinals.
The space
$\OrdB$
is the countable power of the discrete space
$\FirstUncountable$.
To form
$\OldZ$
we equip
$\FirstUncountable$
with the order topology and take a subspace of its countable power.
A copy of
$\OrdB$
always means a subspace homeomorphic to the power formed using the discrete topology.

\subsection{Simultaneously obtaining closed images for finitely many embeddings}\label{subsec:closed-copy}
A copy of
$\OrdB$
need not be closed in the ambient space.
For each finite word of
$\OrdB$
we choose children whose images are separated from one another by a common positive distance.
To vary three points simultaneously in Section~\ref{sec:triangles} we make these choices for finitely many embeddings at once.

\begin{proposition}\label{lem:closedcopy}
Let
$I$
be finite and nonempty.
For each
$i\in I$
let
$\MetricSpace{Y_i}{d_i}$
be a metric space and
$\FamilyMap{i}\colon\OrdB\to Y_i$
a topological embedding.
Then there exists a topological embedding
$\ThinMap\colon\OrdB\to\OrdB$
such that
$\im{\ThinMap}(\OrdB)$
is closed in
$\OrdB$
and for each
$i\in I$
the image
$\im{(\FamilyMap{i}\circ \ThinMap)}(\OrdB)$
is closed in
$Y_i$.
\end{proposition}
\begin{proof}
For a finite word
$p\in\OrdinalTree$
put
$\OrdBasic{p}=\set{\xi\in\OrdB\mid\Head{\xi}{\abs{p}}=p}$.
To each
$s\in\OrdinalTree$
assign a finite word
$\CopyWord{s}$.
Start with
$\CopyWord{\EmptySet}=\EmptySet$
and assume we have defined
$\CopyWord{s}=p$.

For each
$\alpha<\FirstUncountable$
choose
$u_\alpha\in\OrdBasic{\AppendLetter{p}{\alpha}}$.
Since
$\FamilyMap{i}$
is a topological embedding,
$\im{\FamilyMap{i}}(\OrdBasic{\AppendLetter{p}{\alpha}})$
is open in
$\im{\FamilyMap{i}}(\OrdB)$.
Finiteness of
$I$
allows us to arrange for every
$i\in I$
that
\[
 \yoopenball{\FamilyMap{i}(u_\alpha)}{r_\alpha}{d_i}\cap\im{\FamilyMap{i}}(\OrdB)
 \subseteq\im{\FamilyMap{i}}(\OrdBasic{\AppendLetter{p}{\alpha}})
\]
with the same
$r_\alpha>0$.
Since
$\FirstUncountable$
is not a countable union of countable sets,
for some
$k\in\yoomega$
the inequality
$r_\alpha>2^{-k}$
holds for uncountably many
$\alpha$.
Enumerate these
$\alpha$
without repetitions as
$\alpha_\nu$
for
$\nu<\FirstUncountable$.

For each
$\nu<\FirstUncountable$
put
$\alpha=\alpha_\nu$.
Choose a finite initial segment
$t$
of
$u_\alpha$
extending
$\AppendLetter{p}{\alpha}$
such that for every
$i\in I$
we have
\[
 \im{\FamilyMap{i}}(\OrdBasic{t})\subseteq\yoopenball{\FamilyMap{i}(u_\alpha)}{2^{-k-2}}{d_i}.
\]
This is possible by continuity of each
$\FamilyMap{i}$
and finiteness of
$I$.
Set
$\CopyWord{\AppendLetter{s}{\nu}}=t$.
For distinct
$\alpha,\beta$
we have
$u_\beta\notin\OrdBasic{\AppendLetter{p}{\alpha}}$,
so
$d_i(\FamilyMap{i}(u_\alpha),\FamilyMap{i}(u_\beta))\ge r_\alpha$.
Hence if
$\nu\ne\mu$,
then for every
$i\in I$
we have
\begin{equation}\label{eq:copy-gap}
 d_i(\FamilyMap{i}(x),\FamilyMap{i}(y))\ge 2^{-k-1}
 \quad\bigl(x\in\OrdBasic{\CopyWord{\AppendLetter{s}{\nu}}},\
            y\in\OrdBasic{\CopyWord{\AppendLetter{s}{\mu}}}\bigr).
\end{equation}
Here
$k$
may depend on
$s$.

For each
$\xi\in\OrdB$
put
\[
 \ThinMap(\xi)=\bigcup_{n\in\yoomega}\CopyWord{\Head{\xi}{n}}.
\]
The lengths of the words on the right strictly increase,
so
$\ThinMap$
is continuous.
At each node
$s$
the digit
$\alpha_\nu$
immediately following
$\CopyWord{s}$
determines the child index
$\nu$.
Thus
$\ThinMap$
is injective,
and
$\im{\ThinMap}(\OrdBasic{s})=\OrdBasic{\CopyWord{s}}\cap\im{\ThinMap}(\OrdB)$
implies continuity of the inverse on the image.

Fix
$i\in I$
and assume that
$\FamilyMap{i}(\ThinMap(\xi_n))$
converges in
$Y_i$.
This sequence is Cauchy,
so applying \eqref{eq:copy-gap} at the root shows that for all sufficiently large
$n$
the word
$\Head{\xi_n}{1}$
is fixed.
Once the initial segment of length
$j$
has stabilized at
$s$,
applying \eqref{eq:copy-gap} at
$s$
shows that the next entry also stabilizes.
Thus for some
$\xi\in\OrdB$
we have
$\xi_n\to\xi$.
By continuity of
$\FamilyMap{i}\circ \ThinMap$
the limit is
$\FamilyMap{i}(\ThinMap(\xi))$.
Hence
$\im{(\FamilyMap{i}\circ \ThinMap)}(\OrdB)$
is closed in
$Y_i$.
Moreover,
since
$\FamilyMap{i}$
is an embedding,
$\im{\ThinMap}(\OrdB)=\inv{\FamilyMap{i}}(\im{(\FamilyMap{i}\circ \ThinMap)}(\OrdB))$
is closed in
$\OrdB$.
\end{proof}

\subsection{Ordinary and exceptional letters}\label{subsec:box-trees}
To treat all five spaces together,
fix the letters before position
$i\ge1$
and specify the letters allowed to vary from position
$i$
onward.
We use the points and neighborhoods defined in Appendix~\ref{sec:classical}.
\begin{itemize}
\item In
$\RoySpace,\OldP$
include the sign in the letter.
We call the letters of points of the first kind \emph{ordinary letters}.
At a point
$(t,y,w)$
of the second kind an \emph{exception} occurs immediately after the finite word
$t$.
\item In
$\OldZ$
the members of
$\OrdS$
are ordinary letters and those of
$\oldL$
are \emph{exceptional letters}.
\item In
$\OldE$
the members of
$\IsolatedPart$
are ordinary letters and those of
$\CountablePart$
are exceptional.
In
$\StarZ$
a letter is ordinary if its ordinal component belongs to
$\OrdS$
and exceptional if it belongs to
$\oldL$.
\end{itemize}
\begin{lemma}\label{lem:ordinary-dense}
In each of the five spaces the points consisting entirely of ordinary letters form a dense set.
\end{lemma}
\begin{proof}
In
$\RoySpace,\OldP$
every neighborhood in \eqref{eq:shell} contains a point of the first kind.
In
$\OldZ$
we can approximate a limit ordinal from below by isolated ordinals.
In
$\StarZ$
density of each
$\CoordinatePiece{\gamma}$
also allows us,
for the chosen isolated ordinal
$\gamma$,
to take the Cantor component in the prescribed basic open set.
In
$\OldE$
the set
$\IsolatedPart$
is dense in the usual Cantor space.
In every case fill the finitely many positions specified by a basic neighborhood with ordinary letters and use ordinary letters at all remaining positions.
\end{proof}

For
$\OldE,\StarZ$,
at each position
$j\ge i$
let the number
$r_j\in\set{1,2}$
of sequences being varied be nondecreasing with the position.
When passing from one sequence to two,
both sequences share the preceding segment.
Even for two sequences we treat the following tuple at each position as one letter.
\begin{itemize}
\item In
$\OldE$
take ordinary letters from
$\IsolatedPart^{r_j}$
and exceptional letters from
$\CountablePart^{r_j}$.
\item In
$\StarZ$
use a common ordinal.
Write the letter as
$(\gamma,u)$
with
$u\in\CoordinatePiece{\gamma}^{r_j}$.
\end{itemize}
For
$\OldE,\StarZ$
and each
$j\ge i$
take a nonempty basic clopen set
$\BoxFactorSet_j\subseteq(\CantorSpace)^{r_j}$
with
$\BoxFactorSet_j=(\CantorSpace)^{r_j}$
for all but finitely many positions.
Call the product
$\BoxProduct=\prod_{j\ge i}\BoxFactorSet_j$
a \emph{box} and restrict the Cantor component at position
$j$
to
$\BoxFactorSet_j$.
A \emph{subbox} results from shrinking the factors,
allowing equality.
For
$\RoySpace,\OldP,\OldZ$
we use a single sequence without box restrictions.
In these three spaces
$\BoxProduct$
denotes the absence of restrictions.

In each sequence fix an ordinary word before position
$i$.
In the box
$\BoxProduct$
consider all ordinary sequences starting at position
$i$
and all sequences with one exception subject to the same box restrictions.
Denote their set by
$\TailDomain{i}{\BoxProduct}$.
When there are two sequences we count the pair as one element.
Use the topology induced by the original space or the product of two spaces after adjoining the fixed words.
An exceptional letter at position
$j$
imposes the following restrictions.
\begin{itemize}
\item In
$\OldZ,\StarZ$,
if the exceptional ordinal is
$\alpha$,
the ordinal at position
$j+1$
must be
$\alpha+j$
and all ordinals from position
$j+2$
onward must belong to
$\OrdinalLayer{j}$.
\item In
$\OldE$,
if the exceptional letter has component
$\CountablePoint{h}$,
all letters in that sequence from position
$j+1$
onward must belong to
$\DensePiece{h}{j}$.
If the exception occurs before a single sequence splits into two,
both sequences obey the same restriction.
\end{itemize}
For points of the second kind in
$\RoySpace,\OldP$
use the neighborhoods in \eqref{eq:shell}.
We denote the result of placing an ordinary letter
$a$
before a tail
$w$
by
$\PrependLetter{a}{w}$.
For a point of the second kind this means prepending
$a$
to the finite word in the first component.

\subsection{Trees contained in or disjoint from an open set}\label{subsec:avoid-trees}
For
$\OldE$,
Kulesza introduced a way to select ordinary letters forming a nonmeager set in every nonempty open set (\cite[Definitions~1.2--1.3]{KuleszaMore}) and proved the following theorem.
\begin{theorem}[{Kulesza \cite[Theorem~1.16]{KuleszaMore}}]\label{cit:clopen-borel}
Some closed subset of
$\OldE$
lies outside the
$\sigma$-algebra
generated by the clopen subsets of
$\OldE$.
\end{theorem}

We extend Kulesza's branching argument for a single sequence (\cite[proof of Lemma~1.14]{KuleszaMore}) to two sequences.

\begin{definition}\label{def:box-branching}
In a box
$\BoxProduct$
take a tree
$\BoxTree$
of finite words of ordinary letters ordered by extension,
rooted at the empty word.
For
$\StarZ$
record only ordinals in the tree and for each ordinal
$\gamma$
allow every choice in
$\BoxFactorSet_j\cap\CoordinatePiece{\gamma}^{r_j}$.
Denote by
$\BoxBranches{\BoxTree}{\BoxProduct}$
the set of all ordinary sequences obtained along infinite branches of
$\BoxTree$
under this convention.

At position
$j$
the possible entries
$\AdmissibleChildren_j$
in the tree depend on the space
$Y$
as follows.
\[
 \AdmissibleChildren_j=
 \begin{cases}
 \set{\sigma a\mid \sigma\in\Signs,\ a\in\SignedAlphabet}
      & Y\in\set{\RoySpace,\OldP},\\
 \OrdS & Y\in\set{\OldZ,\StarZ},\\
 \BoxFactorSet_j\cap\IsolatedPart^{r_j} & Y=\OldE .
 \end{cases}
\]
Here take
$\SignedAlphabet=(0,\infty)$
for
$Y=\RoySpace$
and
$\SignedAlphabet=\FirstUncountable$
for
$Y=\OldP$,
and let
$\sigma a$
denote a signed letter.
For each node
$s\in\BoxTree$
put
$j=i+\abs{s}$
and define
\[
 \Children{s}=\set{u\in\AdmissibleChildren_j\mid s\Concat(u)\in\BoxTree}.
\]
Each of the next two conditions on
$\BoxTree$
concerns every node
$s$.
\begin{enumerate}[splitting]
\item\label{cond:large-tree} \emph{Branching condition}.
The set
$\Children{s}$
is uncountable.
For
$\OldE$
we further require that in each nonempty open subset of
$\BoxFactorSet_j$
the set
$\Children{s}$
be nonmeager.
\end{enumerate}
\begin{enumerate}[avoiding]
\item\label{cond:full-tree} \emph{Exclusion condition}.
The set
$\AdmissibleChildren_j\setminus\Children{s}$
is at most countable.
For
$\OldE$
replace this requirement by meagerness of
$\AdmissibleChildren_j\setminus\Children{s}$
in
$\BoxFactorSet_j$.
\end{enumerate}
For
$\OldE$
we always take category in the usual Cantor topology.
\end{definition}

For a subbox
$\SmallerBox\subseteq\BoxProduct$
denote by
$\BoxTree\restr\SmallerBox$
the tree retaining only the allowed finite words.
For
$\StarZ$
the ordinal tree is unchanged.
We restrict only the Cantor components allowed at each ordinal.

\begin{lemma}\label{lem:box-intersections}
In a box
$\BoxProduct$
assume \eqref{cond:large-tree} or \eqref{cond:full-tree} for a tree
$\BoxTree$.
Let
$\set{\AvoidTree_n}_{n\in J}$
be a family of at most countably many trees satisfying \eqref{cond:full-tree} in the same box.
For any subbox
$\SmallerBox$
the tree
\[
  (\BoxTree\restr\SmallerBox)\cap\bigcap_{n\in J}(\AvoidTree_n\restr\SmallerBox)
\]
satisfies in
$\SmallerBox$
the same condition as
$\BoxTree$.
If
$J=\EmptySet$,
take just
$\BoxTree\restr\SmallerBox$.
\end{lemma}
\begin{proof}
At each retained node in
$\OldE$
we restrict the children to a nonempty open subset and remove at most countably many meager sets.
Their union is meager.
This preserves both nonmeagerness in each open subset and meagerness of the complement,
as applicable.
In the other four spaces we remove at most countably many children in total.
In
$\StarZ$
the density of each
$\CoordinatePiece{\gamma}$
ensures that restricting to a subbox removes no ordinals.
\end{proof}

\begin{lemma}\label{lem:open-trees}
In a box
$\BoxProduct$
let
$\OpenEvent$
be relatively open in the space of ordinary sequences.
Exactly one of the following holds.
\begin{enumerate}[treedichotomy]
\item\label{item:tree-inside} Some subbox
$\SmallerBox$
admits a tree
$\BoxTree$
satisfying \eqref{cond:large-tree} with
$\BoxBranches{\BoxTree}{\SmallerBox}\subseteq\OpenEvent$.
\item\label{item:tree-outside} The original box
$\BoxProduct$
admits a tree
$\AvoidTree$
satisfying \eqref{cond:full-tree} with
$\BoxBranches{\AvoidTree}{\BoxProduct}\cap\OpenEvent=\EmptySet$.
\end{enumerate}
\end{lemma}
\begin{proof}
Consider a finite word
$s$.
If in some subbox we can attach a tree satisfying \eqref{cond:large-tree} so that every resulting sequence belongs to
$\OpenEvent$,
mark
$s$.
For
$\OldE$
shrink only factors following
$s$.
For
$\StarZ$
the word
$s$
records ordinals,
so we may also shrink the Cantor factors at the positions of
$s$.
In this case every choice of Cantor components allowed by the smaller box must yield a sequence in
$\OpenEvent$.

Just before choosing the letter at position
$j$
consider a node
$s$.
In
$\OldE$
assume that the letters of marked children form a nonmeager subset of
$\BoxFactorSet_j$.
In the other four spaces assume that uncountably many children are marked.
We show in all cases that
$s$
is marked.

For each marked child choose a witnessing subbox and tree.
There are only countably many subboxes.
Thus in
$\OldE$
some common subbox occurs for a set of child letters nonmeager in
$\BoxFactorSet_j$.
In the other four spaces some common subbox occurs for uncountably many children.
Keep just the children with this subbox.

For
$\OldE$
shrink also the factor at position
$j$.
Let
$\LetterChoices$
be the set of retained child letters and put
\[
 \Negligible=\set{F\subseteq \BoxFactorSet_j\mid F\cap \LetterChoices\text{ is meager in }\BoxFactorSet_j}.
\]
Since
$\BoxFactorSet_j\cap\LetterChoices=\LetterChoices$
is nonmeager in
$\BoxFactorSet_j$,
we have
$\BoxFactorSet_j\notin\Negligible$.
By Lemma~\ref{lem:localize} the set
$\LargeOpen{\BoxFactorSet_j}{\Negligible}$
is therefore nonempty and open.
Choose a nonempty basic clopen set
$V$
inside it.
No nonempty open subset of
$V$,
say
$W$,
belongs to
$\Negligible$.
Thus
$W\cap\LetterChoices$
is nonmeager in
$\BoxFactorSet_j$.
In particular,
$V\cap\LetterChoices$
is uncountable.
Shrink the factor at position
$j$
to
$V$
and keep only children with letters in
$V$.

In each of the five spaces attach its chosen tree to each retained child.
The tree rooted at
$s$
satisfies \eqref{cond:large-tree}.
Thus
$s$
is marked.

If the root is marked,
we obtain \eqref{item:tree-inside}.
Otherwise remove all marked children at every stage.
The resulting tree satisfies \eqref{cond:full-tree}.
If a remaining sequence belonged to
$\OpenEvent$,
openness would ensure membership in
$\OpenEvent$
from a finite initial segment alone.
For
$\StarZ$
we fix the ordinals and prescribe basic neighborhoods of the Cantor components at those finitely many positions.
Since all ordinary tails can be appended,
this finite word would be marked,
a contradiction.
This proves \eqref{item:tree-outside}.

If both alternatives held,
then by Lemma~\ref{lem:box-intersections} the restriction
$\AvoidTree\restr\SmallerBox$
would satisfy \eqref{cond:full-tree} and
$\BoxTree\cap(\AvoidTree\restr\SmallerBox)$
would satisfy \eqref{cond:large-tree}.
The sequence determined by any branch of this intersection would both belong to
$\OpenEvent$
and lie outside it,
a contradiction.
\end{proof}

\begin{corollary}\label{cor:tree-cover}
In a countable relatively open cover of the ordinary sequences in a box,
some member contains all sequences obtained along the branches of a tree satisfying \eqref{cond:large-tree} in some subbox.
\end{corollary}
\begin{proof}
Let
$\set{\OpenEvent_n}_{n\in\Nzero}$
be such a cover.
If for each
$\OpenEvent_n$
the alternative \eqref{item:tree-inside} of Lemma~\ref{lem:open-trees} fails,
then by \eqref{item:tree-outside} choose a tree
$\AvoidTree_n$
avoiding this open set.
By Lemma~\ref{lem:box-intersections} the tree
$\bigcap_{n\in\Nzero}\AvoidTree_n$
satisfies \eqref{cond:full-tree}.
An ordinary sequence along a branch of this tree belongs to none of the sets
$\OpenEvent_n$,
contradicting the cover property.
\end{proof}

\subsection{Approximating one exceptional point by two sequences}\label{subsec:common-limits}
We use the next theorem to choose letters for two sequences.
The subsets of the factors need not have the Baire property.

\begin{theorem}[{Kechris \cite[Lemma~8.43]{Kechris}}]\label{cit:product}
Let
$P_0,P_1$
be second countable.
If for each
$j\in\BinaryAlphabet$
the set
$A_j\subseteq P_j$
is nonmeager in
$P_j$,
then
$A_0\times A_1$
is nonmeager in
$P_0\times P_1$.
\end{theorem}

At position
$i$
a set
$\RootLetters$
of ordinary letters satisfies the \emph{root branching condition} if some tree satisfying \eqref{cond:large-tree} has precisely
$\RootLetters$
as its set of allowed letters at the root.
For
$\StarZ$
this means that for some uncountable set
$\RootOrdinals\subseteq\OrdS$
we have
\[
 \RootLetters=\set{(\gamma,u)\mid\gamma\in \RootOrdinals,\quad
          u\in \BoxFactorSet_i\cap\CoordinatePiece{\gamma}^{r_i}}.
\]
Denote the box with position
$i$
deleted by
$\BoxTail{i}$.

\begin{lemma}\label{lem:common-limit}
Starting at position
$i\ge1$
take a box
$\BoxProduct$
and two sets
$\RootLetters_0,\RootLetters_1$
satisfying the root branching condition.
In the product
$\RootLetters_0\times\RootLetters_1$
define the following admissible pairs.
In
$\StarZ$
the ordinal components of
$a,b$
must differ for a pair
$(a,b)$
to be admissible.
In the other four spaces we require only
$a\ne b$
for a pair
$(a,b)$.
Denote the set of admissible pairs by
$\LetterPairs$.
For each
$(a,b)\in\LetterPairs$
prescribe in the box
$\BoxTail{i}$
a tree
$\AvoidTree(a,b)$
satisfying \eqref{cond:full-tree}.

Then
$\TailDomain{i}{\BoxProduct}$
contains a copy
$\Plateau$
of
$\OrdB$
with the following properties.
\begin{enumerate}[limits]
\item\label{item:approx-limit} For every
$z\in\Plateau$
we can choose
$(a_n,b_n)\in\LetterPairs$
and
$u_n,v_n\in\BoxBranches{\AvoidTree(a_n,b_n)}{\BoxTail{i}}$
for
$n\in\Nzero$
such that
\[
 \PrependLetter{a_n}{u_n}\longrightarrow z,\qquad
 \PrependLetter{b_n}{v_n}\longrightarrow z.
\]
For
$\OldE,\StarZ$
we can take
$u_n=v_n$.
\item\label{item:approx-projections} When two sequences are used,
each coordinate projection onto one sequence restricts to a topological embedding on
$\Plateau$.
\end{enumerate}
\end{lemma}
\begin{proof}
In each space we choose two letters at position
$i$
and a tail to follow each.
Denote the fixed word before position
$i$
by
$t$.

We first approximate a point of
$\OldZ$
containing a limit ordinal.
Following Levin (\cite[1, Case~(b), p.~624]{Levin}),
choose
$a_n\in \RootLetters_0$
and
$b_n\in \RootLetters_1$
with
\[
 a_n<b_n<a_{n+1}.
\]
Choose
$a_{n+1}$
above every ordinal excluded at the root of
$\AvoidTree(a_n,b_n)$.
This is possible because the excluded set is countable and
$\RootLetters_0,\RootLetters_1$
are unbounded in
$\FirstUncountable$.

Put
$\alpha=\sup_n b_n$.
Then
$\alpha\in\oldL$,
and both
$a_n,b_n$
converge to
$\alpha$.
Every tree allows
$\alpha+i$
at its root.
In
$\AvoidTree(a_n,b_n)$
after choosing
$\alpha+i$
denote the subtree by
$\AvoidTree_n$.
By Lemma~\ref{lem:box-intersections} the tree
$\bigcap_{n\in\Nzero}\AvoidTree_n$
satisfies \eqref{cond:full-tree}.
At each node keep only the children in
$\OrdinalLayer{i}$.
Since
$\OrdinalLayer{i}$
is uncountable,
uncountably many children remain at each node.
For any branch
$w$
of this tree the two sequences
\[
 t\Concat(a_n,\alpha+i)\Concat w,\qquad
 t\Concat(b_n,\alpha+i)\Concat w
\]
both converge to
$t\Concat(\alpha,\alpha+i)\Concat w\in\OldZ$.

Next in
$\RoySpace,\OldP$
we approximate a point of the second kind.
Use the letters of Appendix~\ref{app:signed}.
Choose
$a_n\in \RootLetters_0$
and
$b_n\in \RootLetters_1$
so that all letters remain distinct after deleting their signs.
This is possible since each unsigned letter has just two possible signs.
Write
\[
 \sigma_{2n}r_{2n}=a_n,\qquad
 \sigma_{2n+1}r_{2n+1}=b_n,\qquad
 \AvoidTree_{2n}=\AvoidTree_{2n+1}=\AvoidTree(a_n,b_n),
\]
where
$\sigma_j\in\Signs$
and
$r_j\in\SignedAlphabet$.

There are uncountably many parameters
$y$
for which the injective sequence
$\set{\ColumnLetter{h}(y)}_{h\in\Nzero}$
contains every
$r_j$.
In
$\RoySpace$
take
$y=(u,r_0,r_1,\ldots)$
and vary its first entry
$u$
outside the remaining entries.
In
$\OldP$
take any countably infinite ordinal above
$\sup_j r_j$.
On the set of such
$y$,
for each
$j$
the map
$y\mapsto\PartnerLetter(r_j,y)$
is injective.
Indeed,
in
$\RoySpace$
we have
$y\in\RoyTarget{r_j}$
and
$\PartnerLetter(r_j,y)=\InverseMap{\RoyBijection{r_j}}(y)$.
In
$\OldP$
we have
$\PartnerLetter(r_j,y)=y$.
Thus we can arrange that
\[
 -\sigma_j\PartnerLetter(r_j,y)
 \ \text{ is allowed at the root of }\AvoidTree_j
 \qquad(j\in\yoomega)
\]
for a single
$y$.
For each
$j$
we exclude at most countably many values of
$y$
and there are only countably many indices
$j$.
For this
$y$
and any
$w\in\SignedAlphabet^{\yoomega}$,
Figure~\ref{fig:signed-limit} shows the signs required to enter a neighborhood of the point
$(t,y,w)$
of the second kind.
Write
$\ColumnLetter{h_j}(y)=r_j$.
When
$h_j\ge h$,
immediately after
$t$
put
$\sigma_j r_j$
and use for the next
$h+1$
letters the sign
$-\sigma_j$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
 \node at (4.9,2.9) {$r_j=\ColumnLetter{h_j}(y),\qquad h_j\ge h$};
 \foreach \y/\sgn/\one/\two/\three in {2/+1/{+r_j}/{-\PartnerLetter(r_j,y)}/{-(\Head{w}{h})},.97/-1/{-r_j}/{+\PartnerLetter(r_j,y)}/{+(\Head{w}{h})}}{
   \node at (.55,\y) {$\sigma_j=\sgn$};
   \draw (2.04,\y-.35) rectangle (9.5,\y+.35);
   \foreach \x in {3.10,4.61,7.14}
     \draw (\x,\y-.35)--(\x,\y+.35);
   \node at (2.57,\y) {$t$};
   \node at (3.855,\y) {$\one$};
   \node at (5.875,\y) {$\two$};
   \node at (8.32,\y) {$\three$};
   \node at (9.98,\y) {$\cdots$};}
 \draw[thick,->] (2.04,2)--(1.73,2)--(1.73,-.64)--(3.34,-.64);
 \draw[thick,->] (9.20,.54)--(9.20,-.64)--(7.56,-.64);
 \node at (5.45,-.64) {$\SignedNeighborhood{t}{y}{\Head{w}{h}}\ni(t,y,w)$};
\end{tikzpicture}
\caption{In
$\RoySpace$
and
$\OldP$
these initial segments describe points of the first kind in a neighborhood of a point
$(t,y,w)$
of the second kind.
Reversing the sign of
$r_j$
reverses the sign of the next letter and of the
$h$
letters following it.
Points with either initial segment lie in the neighborhood below.}\label{fig:signed-limit}
\end{figure}

In
$\AvoidTree_j$
after this first choice require every remaining letter to have sign
$-\sigma_j$.
Remove the signs and intersect the resulting trees on
$\SignedAlphabet$
over all
$j$.
At each node we exclude at most countably many letters in total.
For every branch
$w$
of the intersection we have
\[
 t\Concat\bigl(\sigma_j r_j,-\sigma_j\PartnerLetter(r_j,y)\bigr)\Concat(-\sigma_j w)
 \longrightarrow (t,y,w).
\]
Indeed,
in
$\ColumnLetter{h_j}(y)=r_j$
the indices
$h_j$
are distinct.
For every
$h$
we thus have
$h_j\ge h$
with finitely many exceptions.
Consequently the sequence eventually belongs to the neighborhood of \eqref{eq:shell} defined by
$\Head{w}{h}$.
The even and odd subsequences establish \eqref{item:approx-limit}.

For
$\OldE$
we start by fixing the exceptional letter.
Take
$e\in\CountablePart^{r_i}\cap \BoxFactorSet_i$.
Since
$\RootLetters_0,\RootLetters_1$
are nonmeager in every nonempty open subset of
$\BoxFactorSet_i$,
choose
$a_n\in \RootLetters_0$
and
$b_n\in \RootLetters_1$
such that
$a_n\ne b_n$
and
$a_n,b_n\to e$.
The intersection
$\bigcap_n\AvoidTree(a_n,b_n)$
satisfies \eqref{cond:full-tree}.
Impose on it the restrictions at position
$i$
corresponding to the exceptional letter
$e$.
Namely,
for each component of
$e$
equal to
$\CountablePoint{h}$,
restrict the letters after position
$i$
in that sequence to
$\DensePiece{h}{i}$.

The set
$\DensePiece{h}{i}$
is nonmeager in each nonempty basic clopen set
$\BoxNeighborhood$
of the usual Cantor topology.
Indeed,
if
$\BoxNeighborhood\cap\DensePiece{h}{i}$
were meager,
countability of
$\CountablePart$
would imply that
$\BoxNeighborhood\cap\BernsteinPart{h}{i}$
is meager.
Since
$\BoxNeighborhood$
is a Polish space without isolated points,
by Corollary~\ref{cor:comeager-cantor} the set
$\BoxNeighborhood\setminus\BernsteinPart{h}{i}$
would contain a copy of Cantor space,
contrary to the definition of a Bernstein set.
For two sequences,
by Theorem~\ref{cit:product} the product of the two sets of candidates is nonmeager in every product of nonempty basic open sets.
Thus \eqref{cond:large-tree} persists after the restriction.

For any branch
$w$
of the restricted tree,
both
$\PrependLetter{a_n}{w}$
and
$\PrependLetter{b_n}{w}$
converge to
$\PrependLetter{e}{w}$
since we may use basic neighborhoods in the usual Cantor topology at each component of the exceptional letter.

For
$\StarZ$
we pass to a subsequence along which both ordinal and Cantor components converge.
Enumerate the nonempty basic clopen subsets of
$\BoxFactorSet_i$
as
$\set{\BoxNeighborhood_n}_{n\in\Nzero}$
with each occurring infinitely often.
Choose
$a_n\in \RootLetters_0$
and
$b_n\in \RootLetters_1$
with respective ordinal components
$\gamma_n,\lambda_n$
such that
\[
 \gamma_n<\lambda_n<\gamma_{n+1}.
\]
After fixing
$\gamma_n,\lambda_n$,
use density of
$\CoordinatePiece{\gamma_n},\CoordinatePiece{\lambda_n}$
to choose the Cantor components of
$a_n,b_n$
in
$\BoxNeighborhood_n$.
Having fixed
$a_n,b_n$,
choose above all ordinals excluded at the root of
$\AvoidTree(a_n,b_n)$
the next ordinal
$\gamma_{n+1}$.

Put
$\alpha=\sup_n\lambda_n$
and choose
$u\in\CoordinatePiece{\alpha}^{r_i}\cap \BoxFactorSet_i$.
We can choose a neighborhood base shrinking to
$u$
as a subsequence of
$\BoxNeighborhood_n$.
Along this subsequence both
$a_n,b_n$
converge to
$(\alpha,u)$.
At position
$i+1$
use
$\alpha+i$,
allowed by every tree.
From position
$i+2$
onward proceed as for
$\OldZ$
and in the intersection of the subtrees take ordinals in
$\OrdinalLayer{i}$.
At each position
$j$,
once we choose the ordinal
$\gamma$,
choose one element of
$\CoordinatePiece{\gamma}^{r_j}\cap \BoxFactorSet_j$.
Using the same resulting tail
$w$,
we have along the chosen subsequence convergence of both
$\PrependLetter{a_n}{w}$
and
$\PrependLetter{b_n}{w}$
to
$\PrependLetter{(\alpha,u)}{w}$.

We finish by extracting the desired copy from the set of limit points in each case.
In all cases we may take the variable tail
$w$
after the fixed part from a tree with uncountably many children at every node.
In
$\OldZ,\StarZ$
retain at each node
$\FirstUncountableCard$
distinct ordinals.
In
$\StarZ$
fix one Cantor component for each child.
In
$\RoySpace,\OldP$
retain at each node
$\FirstUncountableCard$
distinct unsigned letters.

In
$\OldE$
choose children at each node in the order
$\beta<\FirstUncountable$,
avoiding in each component all values already chosen in that component at this node.
At each stage the excluded set is a countable union of closed nowhere dense sets obtained by fixing one component.
Nonmeagerness therefore allows the selection to continue.

Let
$\Plateau$
be the set of limit points arising from branches of the retained tree.
In each sequence for
$\OldE$
the chosen ordinary letters are isolated.
In
$\OldZ,\StarZ$
the ordinal components are isolated.
In
$\RoySpace,\OldP$
with
$t,y$
fixed,
by \eqref{eq:shell} finite initial segments determine neighborhoods of
$w$.
Hence finitely many successive child indices determine the corresponding initial segment in each sequence,
and conversely these indices can be recovered from either sequence.
This proves that
$\Plateau$
is a copy of
$\OrdB$
and establishes \eqref{item:approx-projections}.
\end{proof}

\subsection{From two inequalities to equality}\label{subsec:two-signs}
Consider words having both a positive and a negative extension for the function in question.
If at each stage we can select uncountably many children preserving this property,
continuity forces the function to vanish along every branch of the resulting tree.
Otherwise we use the two sequences of Lemma~\ref{lem:common-limit}.
\begin{proposition}\label{prop:zero-tree}
Starting at position
$i\ge1$
let
$\BoxProduct$
be a box and let
$\SignFunction\colon\TailDomain{i}{\BoxProduct}\to\R$
be continuous.
If two trees
$\BoxTree_0,\BoxTree_1$
in the box satisfy \eqref{cond:large-tree} and
\[
 \SignFunction(u)<0\quad(u\in\BoxBranches{\BoxTree_0}{\BoxProduct}),\qquad
 \SignFunction(u)>0\quad(u\in\BoxBranches{\BoxTree_1}{\BoxProduct}),
\]
then
$\inv{\SignFunction}(\set{0})$
contains a copy of
$\OrdB$.
For two sequences the copy can be chosen so that each projection onto a single sequence restricts to a topological embedding.
\end{proposition}
\begin{proof}
For the sake of contradiction,
suppose that in the single sequence case
$\inv{\SignFunction}(\set{0})$
contains no copy of
$\OrdB$,
or in the two sequence case the zero set contains no such copy on which both projections are embeddings.
For
$\ell=0,1$
denote the set of letters allowed at the root of
$\BoxTree_\ell$
by
$\RootLetters_\ell$.
For each
$a\in \RootLetters_0\cup \RootLetters_1$
define
$\SignFunction_a\colon\TailDomain{i+1}{\BoxTail{i}}\to\R$
by
\[
 \SignFunction_a(w)=\SignFunction(\PrependLetter{a}{w}).
\]
Prepending an ordinary letter
$a$
is continuous,
so
$\SignFunction_a$
is continuous.

Let
$\GoodChildren_0$
consist of the
$a\in\RootLetters_0$
for which the open condition
$\SignFunction_a>0$
on ordinary tails satisfies \eqref{item:tree-inside} of Lemma~\ref{lem:open-trees}.
If
$a\in\GoodChildren_0$,
in some subbox there is a tree satisfying \eqref{cond:large-tree} such that
$\SignFunction_a>0$
holds on every branch.
In
$\BoxTree_0$
fix the first letter
$a$
and restrict the remaining tree to the same subbox.
This yields a tree satisfying \eqref{cond:large-tree} with
$\SignFunction_a<0$
on every branch.

Similarly collect the
$a\in\RootLetters_1$
for which
$\SignFunction_a<0$
satisfies \eqref{item:tree-inside} in a set
$\GoodChildren_1$.
In this case restricting
$\BoxTree_1$
yields a tree whose branches all satisfy
$\SignFunction_a>0$.

From
$\GoodChildren_0\cup \GoodChildren_1$
choose letters in the order
$\beta<\FirstUncountable$
without repeating any component value in its sequence.
In
$\StarZ$
avoid repeated ordinals.
If the selection stops,
from each of
$\RootLetters_0,\RootLetters_1$
remove all letters agreeing with a previous choice in any corresponding component.
In
$\StarZ$
remove all previously chosen ordinals.
For
$\OldE$
the removed set is meager,
and in the other four spaces we remove at most countably many children from the tree.
The remaining sets
$\RootLetters_0^\ast,\RootLetters_1^\ast$
satisfy the root branching condition and both miss
$\GoodChildren_0\cup \GoodChildren_1$.

For each
$a\in\RootLetters_0^\ast$
we have
$a\notin\GoodChildren_0$.
By \eqref{item:tree-outside} of Lemma~\ref{lem:open-trees},
in the box
$\BoxTail{i}$
we can require \eqref{cond:full-tree} and the inequality
$\SignFunction_a\le0$
along every branch of a tree
$\AvoidTree_{0,a}$.
Similarly for each
$b\in\RootLetters_1^\ast$
we can require
$\SignFunction_b\ge0$
on every branch of a tree
$\AvoidTree_{1,b}$
satisfying \eqref{cond:full-tree}.
By Lemma~\ref{lem:box-intersections} the tree
\[
 \AvoidTree(a,b)=\AvoidTree_{0,a}\cap\AvoidTree_{1,b}
\]
also satisfies \eqref{cond:full-tree}.
Thus for
$\RootLetters_0^\ast,\RootLetters_1^\ast$
and each pair
$(a,b)\in\LetterPairs$
formed from them we can use the tree
$\AvoidTree(a,b)$
in Lemma~\ref{lem:common-limit}.
At each point
$z$
of the resulting copy
$\Plateau$,
condition \eqref{item:approx-limit} and continuity imply
\[
 0\ge\lim_n\SignFunction_{a_n}(u_n)=\SignFunction(z)
   =\lim_n\SignFunction_{b_n}(v_n)\ge0.
\]
Hence
$\Plateau$
is the required copy,
a contradiction.

Thus from
$\GoodChildren_0\cup\GoodChildren_1$
we may choose
$\FirstUncountableCard$
letters with no repetitions in either sequence.
After each letter fix a subbox and two trees on it witnessing opposite signs.
Any desired copy in this subbox would yield one in the original space by prepending the fixed letter.
Hence we can repeat the argument after each choice.

Use the tree
$\ChoiceTree=\OrdinalTree$
to record the choices.
To each node
$s\in\ChoiceTree$
associate a word
$\ChoicePrefix{s}$
of length
$\abs{s}$
listing the chosen letters in order.
Put
$\ChoicePrefix{\EmptySet}=\EmptySet$.
At
$s$
denote the letter with index
$\beta$
by
$\SelectedLetter{s}{\beta}$.
Then
\[
 \ChoicePrefix{\AppendLetter{s}{\beta}}=\AppendLetter{\ChoicePrefix{s}}{\SelectedLetter{s}{\beta}}
 \qquad(\beta<\FirstUncountable).
\]
For
$\xi\in\OrdB$
put
\[
 \ChoiceCoding(\xi)=\bigcup_{n\in\yoomega}\ChoicePrefix{\Head{\xi}{n}}.
\]
At each stage we have shrunk only the remaining factors without changing any previous letters,
so
$\ChoiceCoding(\xi)\in\TailDomain{i}{\BoxProduct}$.
Every basic neighborhood of this point specifies only finitely many positions.
An initial segment
$\ChoicePrefix{\Head{\xi}{n}}$
covering those positions has both an extension on which
$\SignFunction$
is positive and one on which it is negative.
By continuity
$\SignFunction(\ChoiceCoding(\xi))=0$.

For
$\xi$
the first
$n$
entries determine the first letters of
$\ChoiceCoding(\xi)$
through length
$n$,
so
$\ChoiceCoding$
is continuous.
Conversely,
the ordinary letters distinguishing children in each sequence are isolated.
For
$\StarZ$
the isolated ordinals distinguish the children.
Hence either sequence allows continuous recovery of the child indices.
Thus
$\im{\ChoiceCoding}(\OrdB)$
is the desired copy,
a contradiction.
\end{proof}

\subsection{Closed sets on which a continuous real-valued function is constant}\label{subsec:ordinal-fibers}
In
$\OldZ$
two disjoint closed sets need not admit separation by a clopen set.
When one is separable we have the following theorem.

\begin{theorem}[{Kulesza \cite[Theorem~5.14]{Kulesza}, Levin \cite[p.~624, 2]{Levin}}]\label{cit:separable-closed}
Let
$C,F$
be disjoint closed subsets of
$\OldZ$.
If
$C$
is separable,
then in
$\OldZ$
there is a clopen set
$\BoxNeighborhood$
with
$C\subseteq \BoxNeighborhood\subseteq\OldZ\setminus F$.
\end{theorem}

Levin presented short proofs of Theorem~\ref{cit:separable-closed} and
$\yotdim{\OldZ}>0$.
We now seek closed sets on which a continuous real-valued function is constant.
For
$\OldP,\RoySpace$
we again treat each letter together with its sign as a single child.
We can therefore omit the enumeration condition \ListingCondition{} that Ostaszewski uses in his argument with trees of finite height (\cite[pp.~104--105]{Ostaszewski}).

\begin{proposition}\label{prop:ordfiber}
Let
$Y\in\FixedCenterSpaces$,
let
$W$
be a nonempty open subset of
$Y$
and let
$\TestLevel\colon W\to\R$
be continuous.
Then for some
$r\in\R$
the fiber
$\inv{\TestLevel}(\set{r})$
contains a copy of
$\OrdB$
closed in
$Y$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:ordinary-dense} the set
$W$
contains a point consisting entirely of ordinary letters.
Choose an ordinary word
$s$
of positive length such that all points extending
$s$
lie in
$W$.
For each
$q\in\Q$,
on the ordinary sequences extending
$s$
consider the open conditions
$\TestLevel<q$
and
$\TestLevel>q$.

Assume that for some
$q\in\Q$
both conditions satisfy \eqref{item:tree-inside} of Lemma~\ref{lem:open-trees}.
Put
$i=\abs{s}$
and let
$\BoxProduct$
impose no restrictions from position
$i$
onward.
Denote the result of placing
$s$
before a tail
$w$
by
$s\Concat w$.
Then
\[
 \SignFunction\colon\TailDomain{i}{\BoxProduct}\to\R,\qquad
 \SignFunction(w)=\TestLevel(s\Concat w)-q
\]
is continuous.
For
$\RoySpace,\OldP,\OldZ$
there are no box restrictions.
Thus in the same box
$\BoxProduct$
we have trees on which
$\SignFunction$
takes opposite signs.
By Proposition~\ref{prop:zero-tree} the set
$\inv{\SignFunction}(\set{0})$
contains a copy of
$\OrdB$.
Prepending
$s$
to every point yields in
$\inv{\TestLevel}(\set{q})$
a copy of
$\OrdB$.

Now assume that for no
$q\in\Q$
do both conditions satisfy \eqref{item:tree-inside}.
By \eqref{item:tree-outside} of Lemma~\ref{lem:open-trees},
for each
$q\in\Q$
there is a tree
$\AvoidTree_q$
satisfying \eqref{cond:full-tree} that avoids one of the open conditions.
By Lemma~\ref{lem:box-intersections} the intersection
$\AvoidTree=\bigcap_{q\in\Q}\AvoidTree_q$
also satisfies \eqref{cond:full-tree}.
The function
$\TestLevel$
is constant on the sequences obtained by prepending
$s$
to the branches of
$\AvoidTree$.
Indeed,
if there were two values,
for a rational
$q$
strictly between them one branch would satisfy
$\TestLevel<q$
and another
$\TestLevel>q$.
Both belong to
$\AvoidTree_q$,
a contradiction.
Retaining
$\FirstUncountableCard$
children at each node yields for some
$r\in\R$
a subset of
$\inv{\TestLevel}(\set{r})$
homeomorphic to
$\OrdB$.

In either case we have some
$r\in\R$
and an embedding with image in
$\inv{\TestLevel}(\set{r})$,
say
$f\colon\OrdB\to Y$.
Equip
$Y$
with a compatible metric and apply Proposition~\ref{lem:closedcopy} to the single map
$f$
to obtain
$\ThinMap$.
Then
$\im{(f\circ\ThinMap)}(\OrdB)$
is the desired closed subset of
$Y$.
\end{proof}
\section{Prescribed centers and isosceles triangles}\label{sec:triangles}
In \eqref{item:oldmoving} of Theorem~\ref{thm:old} we show that for every compatible metric each nonempty open set contains an isosceles triangle.
We first examine why the common endpoint of the two equal sides must also be allowed to vary.

\subsection{Distances of pairs meeting a prescribed set}\label{subsec:one-centre}
In
$\OldE$
and
$\StarZ$,
for a prescribed
$\sigma$-compact
closed set
$F$
we can arrange that for all
$a\in F$
the map
$x\mapsto d(a,x)$
is injective for a compatible metric
$d$.
In Proposition~\ref{prop:one} we go further.
For
$a,b\in F$
we require that
$d(a,x)=d(b,y)>0$
imply
$\set{a,x}=\set{b,y}$
when choosing
$d$.

We use the metric cone of Repov\v{s} and Zarichnyi.
The original paper introduces the distance formula as a definition.
We verify here that the formula defines a metric.

\begin{theorem}[{Metric cone, Repov\v{s} and Zarichnyi \cite[\S 2.3, p.~2]{RepovsZarichnyi}}]\label{cit:cone}
Let
$\MetricSpace{Y}{\delta}$
be a nonempty metric space of diameter at most one.
In
$Y\times[0,\infty)$
identify all points of height zero to a single point and denote the resulting set by
$\MetricCone{Y}$.
Write the class of
$(x,s)$
as
$[x,s]$.
Then
\begin{equation}\label{eq:cone}
 \ConeMetric([x,s],[y,t])=\abs{s-t}+\min\set{s,t}\delta(x,y)
\end{equation}
defines a metric on
$\MetricCone{Y}$.
\end{theorem}
\begin{proof}
When
$s=0$
or
$t=0$
the right-hand side is independent of
$x,y$.
It vanishes precisely when
$[x,s]=[y,t]$.
Associate to each
$[x,s]$
the bounded function on
$Y$
defined by
$z\mapsto s(1-\delta(x,z))$.
If
$s\ge t$,
then by
$\delta(x,z)\le1$
and the triangle inequality,
\[
 \begin{aligned}
 &\abs{s(1-\delta(x,z))-t(1-\delta(y,z))}\\
 &\quad\le (s-t)(1-\delta(x,z))+t\abs{\delta(y,z)-\delta(x,z)}\\
 &\quad\le s-t+t\delta(x,y)
 \end{aligned}
\]
with equality at
$z=x$.
For
$s<t$
interchange the two points.
Thus
$\ConeMetric$
is the supremum distance between the corresponding functions.
\end{proof}

We call
$\MetricSpace{\MetricCone{Y}}{\ConeMetric}$
the \emph{metric cone} over
$\MetricSpace{Y}{\delta}$
and its point of height zero the \emph{vertex}.

Let
$F\subseteq Y$.
Denote the family of all two-point subsets of
$Y$
meeting
$F$
by
\[
 \IncidentPairs{Y}{F}=\set{u\in\PointPairs{Y}\mid u\cap F\ne\EmptySet}.
\]
For
$u=\set{x,y}$
write
$d(u)=d(x,y)$.
First we construct on
$Y$
a continuous strongly rigid metric
$e$.
The topology induced by
$e$
may be coarser than that of
$Y$.
We then map
$F$
to the cone vertex,
preserving the distances on
$\IncidentPairs{Y}{F}$
while recovering the original topology at each point of
$Y\setminus F$.

\begin{lemma}\label{lem:radial}
Let
$Y$
be a metrizable space with a clopen base and
$F$
a nonempty separable subspace of
$Y$.
Assume that
$Y$
admits a continuous injection into Cantor space
$\BinarySpace$
and that
$F$
is a countable intersection of clopen subsets of
$Y$.
Then the map
\[
 \IncidentPairs{Y}{F}\to(0,\infty),\qquad u\mapsto d(u)
\]
is injective for some compatible metric
$d$
on
$Y$.
\end{lemma}
\begin{proof}
On
$Y$
choose a compatible metric
$\rho$
with
$\diam_\rho Y\le1$.
Take a continuous injection
$\RadialProjection\colon Y\to\BinarySpace$
and write
$F=\bigcap_{n\in\yoomega}U_n$,
where the sets
$U_n$
are clopen in
$Y$.
For each
$n\in\yoomega$
choose in
$Y$
clopen sets
$V_{n,i}$,
$i\in\yoomega$,
such that
\[
 F\subseteq\bigcup_{i\in\yoomega}V_{n,i},\qquad
 \diam_\rho V_{n,i}<2^{-n}.
\]
Indeed,
at each point of
$F$
take a clopen neighborhood in
$Y$
satisfying the diameter bound.
The separable metric space
$\MetricSpace{F}{\rho}$
is second countable,
so take a countable subcover,
allowing repetitions if it is finite.

List all
$U_n$,
$V_{n,i}$
and
$\inv{\RadialProjection}(\BinaryBasic{t})$
for
$t\in\BinaryTree$
as
$\set{\ClopenCode{k}}_{k\in\Nzero}$
and put
\[
 \RadialEncoding\colon Y\to\BinarySpace,\qquad
 \RadialEncoding(x)=(\ind_{\ClopenCode{k}}(x))_{k\in\yoomega}.
\]
Since each
$\ClopenCode{k}$
is clopen,
$\RadialEncoding$
is continuous.
The images of distinct points under
$\RadialProjection$
can be separated by a basic clopen set
$\BinaryBasic{t}$,
so
$\RadialEncoding$
is injective.

By the theorem of Janos (Theorem~\ref{cit:janos}),
on the separable Cantor space
$\BinarySpace$
of covering dimension zero choose a compatible strongly rigid metric
$\delta$.
Put
\[
 e(x,y)=\delta(\RadialEncoding(x),\RadialEncoding(y)).
\]
Then
$e$
is a strongly rigid metric on
$Y$
and is continuous with respect to
$\rho$.
Each
$\ClopenCode{k}$
consists of the points for which
$\RadialEncoding$
has coordinate
$k$
equal to
$1$.
It is therefore clopen also in
$\MetricSpace{Y}{e}$.
Thus
$F=\bigcap_{n\in\yoomega}U_n$
is closed in
$\MetricSpace{Y}{e}$.

For every
$a\in F$
the spaces
$\MetricSpace{Y}{e}$
and
$\MetricSpace{Y}{\rho}$
have the same neighborhoods at
$a$.
Indeed,
$e$
is continuous with respect to
$\rho$
and for every
$n\in\yoomega$
there exists
$i\in\yoomega$
with
\[
 a\in V_{n,i}\subseteq\yoopenball{a}{2^{-n}}{\rho}.
\]
The set
$V_{n,i}$
is open in
$\MetricSpace{Y}{e}$.
Hence even for a sequence in
$Y\setminus F$
we can test convergence to
$a$
using
$e$.

Now put
$\ConeHeight(x)=\dist_e(x,F)$.
Under the map
$Y\to\MetricCone{Y}$,
$x\mapsto[x,\ConeHeight(x)]$,
pull back the cone metric over
$\MetricSpace{Y}{\rho}$.
By Theorem~\ref{cit:cone} the function
\[
 \ConePullback(x,y)=\abs{\ConeHeight(x)-\ConeHeight(y)}
       +\min\set{\ConeHeight(x),\ConeHeight(y)}\rho(x,y)
\]
is a pseudometric.
Thus
\[
 d(x,y)=\max\set{e(x,y),\ConePullback(x,y)}
\]
is a metric.
For each
$a\in F$
we have
$\ConeHeight(a)=0$,
so for every
$x\in Y$
we obtain
\[
 \ConePullback(a,x)=\ConeHeight(x)\le e(a,x),\qquad d(a,x)=e(a,x).
\]
Thus on
$\IncidentPairs{Y}{F}$
the metric
$d$
agrees with
$e$.
Strong rigidity of
$e$
implies injectivity of
$u\mapsto d(u)$.

Finally we verify compatibility of
$d$
with the topology of
$Y$.
In
$Y$
take a sequence
$\set{x_j}_{j\in\Nzero}$
and a point
$x\in Y$.
If
$\rho(x_j,x)\to0$,
then
$e(x_j,x)\to0$.
Since
$\abs{\ConeHeight(x_j)-\ConeHeight(x)}\le e(x_j,x)$,
we obtain
$\ConePullback(x_j,x)\to0$.
Hence
$d(x_j,x)\to0$.
Conversely,
if
$d(x_j,x)\to0$,
then
$e(x_j,x)\to0$.
If
$x\in F$,
the metrics
$e$
and
$\rho$
have the same neighborhoods at
$x$,
so
$\rho(x_j,x)\to0$.
If
$x\notin F$,
closedness of
$F$
in
$\MetricSpace{Y}{e}$
implies
$\ConeHeight(x)>0$.
Since
$\ConeHeight(x_j)\to\ConeHeight(x)$,
for sufficiently large
$j$
we have
\[
 \frac{\ConeHeight(x)}{2}\rho(x_j,x)
 \le\ConePullback(x_j,x)\le d(x_j,x),
\]
so again
$\rho(x_j,x)\to0$.
\end{proof}

\begin{proposition}\label{prop:one}
Let
$Y$
be one of
$\OldE,\StarZ$
and let
$F\subseteq Y$.
If either of the following conditions holds,
then the map
\[
 \IncidentPairs{Y}{F}\to(0,\infty),\qquad u\mapsto d(u)
\]
is injective for some compatible metric
$d$
on
$Y$.
\begin{enumerate}[centres]
\item\label{item:centres-compact} The set
$F$
is closed in
$Y$
and
$\sigma$-compact.
\item\label{item:centres-separable} We have
$Y=\StarZ$
and
$F$
is separable.
\end{enumerate}
\end{proposition}
\begin{proof}
If
$F=\EmptySet$,
any compatible metric suffices,
so assume
$F\ne\EmptySet$.
By Theorem~\ref{cit:cantor} the space
$Y$
is metrizable with a clopen base.
Using the description in Appendix~\ref{app:cantor} define a map from
$Y$
to
$\BinarySpace^{\yoomega}$.
For
$\OldE$
use the identity restoring the usual Cantor topology in each coordinate.
For
$\StarZ$
use the projection
$(\sigma,u)\mapsto u$.
Both maps are continuous.
In
$\StarZ$
each
$u_i$
belongs to exactly one equivalence class
$\CoordinatePiece{\sigma(i)}$,
so
$u$
determines
$\sigma$.
Thus both maps are injective.
Since
$\BinarySpace^{\yoomega}$
is homeomorphic to
$\BinarySpace$,
we obtain a continuous injection
$\RadialProjection\colon Y\to\BinarySpace$.

First assume \eqref{item:centres-compact}.
Write
$F=\bigcup_{i\in\yoomega}C_i$
with each
$C_i$
compact.
Since every
$C_i$
is separable,
so is
$F$.
On
$Y$
fix a compatible metric
$\rho$.
For each
$n,i\in\yoomega$
choose in
$Y$
a clopen set
$W_{n,i}$
with
\[
 C_i\subseteq W_{n,i}\subseteq
 \set{x\in Y\mid\dist_\rho(x,F)<2^{-n-i}}.
\]
Indeed,
cover
$C_i$
by clopen subsets of the open set on the right and take their union over a finite subcover as
$W_{n,i}$.

Put
$U_n=\bigcup_{i\in\yoomega}W_{n,i}$.
Then
$U_n$
is open and contains
$F$.
To show that
$U_n$
is closed take
$x\in Y\setminus U_n$.
Since
$F$
is closed,
$s=\dist_\rho(x,F)>0$.
Ensure
$2^{-n-m}<s/2$
by choosing
$m\in\yoomega$
sufficiently large.
If
$i\ge m$
and
$y\in\yoopenball{x}{s/2}{\rho}$,
then
$\dist_\rho(y,F)\ge s-\rho(x,y)>s/2>2^{-n-i}$,
whence
$y\notin W_{n,i}$.
Thus
\[
 \yoopenball{x}{s/2}{\rho}\setminus\bigcup_{i<m}W_{n,i}
\]
is disjoint from
$U_n$
and is an open neighborhood of
$x$.
Hence each
$U_n$
is clopen,
and
$F\subseteq U_n\subseteq\set{x\in Y\mid\dist_\rho(x,F)<2^{-n}}$
implies
$F=\bigcap_{n\in\yoomega}U_n$.
Thus Lemma~\ref{lem:radial} applies to
$F$.

Now assume \eqref{item:centres-separable}.
We construct a separable closed set containing
$F$
to which Lemma~\ref{lem:radial} applies.
In
$F$
take a countable dense subset
$S$
and put
\[
 \xi=\sup\set{\sigma(i)\mid(\sigma,u)\in S,\ i\in\yoomega}.
\]
A countable supremum of countable ordinals is countable,
so
$\xi<\FirstUncountable$.
In
$\FirstUncountable$
with the order topology the interval
$[0,\xi]=[0,\xi+1)$
is clopen.
Put
\[
 \BoundedStar{\xi}
 =\bigcap_{i\in\yoomega}\set{(\sigma,u)\in\StarZ\mid\sigma(i)\le\xi}.
\]
Thus
$\BoundedStar{\xi}$
is a countable intersection of clopen subsets of
$\StarZ$.
By the choice of
$\xi$
we have
$S\subseteq\BoundedStar{\xi}$.
Since
$\BoundedStar{\xi}$
is closed,
$F\subseteq\cl_{\StarZ}(S)\subseteq\BoundedStar{\xi}$.
The countable ordinal interval
$[0,\xi]$
is second countable.
Thus
$\BoundedStar{\xi}$
is separable as a subspace of the second countable space
$[0,\xi]^{\yoomega}\times\BinarySpace^{\yoomega}$.
By Lemma~\ref{lem:radial} we can ensure that
$u\mapsto d(u)$
is injective on
$\IncidentPairs{\StarZ}{\BoundedStar{\xi}}$
for some compatible metric
$d$.
Since
$\IncidentPairs{\StarZ}{F}\subseteq\IncidentPairs{\StarZ}{\BoundedStar{\xi}}$,
this
$d$
suffices.
\end{proof}

\subsection{Initial segments determining the order of two distances}\label{subsec:prefix-gap}
Fix
$Y\in\MovingCenterSpaces$.
For each ordinary word
$p$
of length
$k\ge1$
define
\[
 \PrefixCylinder{p}{Y}=\set{x\in Y\mid\Head{x}{k}=p}.
\]
In
$\StarZ$
we fix both the ordinal and the Cantor component at positions
$0$
through
$k-1$.

Take
$u\in\PrefixCylinder{p}{Y}$
consisting entirely of ordinary letters.
For
$Y=\StarZ$
write
$u=(\sigma_u,w)$.
At position
$k$
fix the letter in
$\OldE$
and only the ordinal in
$\StarZ$.
Put
\[
 \FixedAt{k}{u}=
 \begin{cases}
 \set{x\in Y\mid x_k=u_k} & Y=\OldE,\\
 \set{(\sigma,v)\in Y\mid \sigma(k)=\sigma_u(k)} & Y=\StarZ
 \end{cases}.
\]
In
$\OldE$
the point
$u_k\in\IsolatedPart$
is isolated.
In
$\StarZ$
the ordinal
$\sigma_u(k)\in\OrdS$
is isolated.
Thus in either case
$\FixedAt{k}{u}$
is an open neighborhood in
$Y$
of
$u$.

\begin{lemma}\label{lem:positive-prefix}
Let
$Y\in\MovingCenterSpaces$
and let
$d$
be a compatible metric on
$Y$.
Fix an ordinary word
$p$
of length
$k\ge1$.
Then there exist
$m>k$,
a box
$\BoxProduct$
for one sequence starting at position
$k$
and a tree
$\BoxTree$
in this box satisfying \eqref{cond:large-tree},
with the following property.
\begin{enumerate}[prefixgap]
\item\label{cond:prefix-gap} Let
$u=p\Concat w$
with
$w\in\BoxBranches{\BoxTree}{\BoxProduct}$.
If
$x,z\in Y$
satisfy
$\Head{x}{m}=\Head{z}{m}=\Head{u}{m}$
and
$y\in Y\setminus\FixedAt{k}{u}$,
then
$d(x,y)>d(x,z)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Among the elements of
$\PrefixCylinder{p}{Y}$
denote those consisting entirely of ordinary letters by
$\NormalPart$.
For each
$m>k$
consider the set of all
$u\in\NormalPart$
for which the distance inequality in \eqref{cond:prefix-gap} holds for all the specified
$x,y,z$.
Denote the interior of this set relative to
$\NormalPart$
by
$\PosOpenSet_m$.

Take
$u\in\NormalPart$.
Ensure
$\yoopenball{u}{4\eta}{d}\subseteq\FixedAt{k}{u}$
by choosing
$\eta>0$
sufficiently small.
In
$Y$
take at
$u$
a basic neighborhood
$V$
satisfying
$V\subseteq\yoopenball{u}{\eta}{d}$.
Require all positions specified by
$V$
to be less than
$m$
and choose
$m>k$
accordingly.

Take
$v\in V\cap\NormalPart$.
Since
$v\in\FixedAt{k}{u}$,
we have
$\FixedAt{k}{v}=\FixedAt{k}{u}$.
If
$x,z\in Y$
satisfy
$\Head{x}{m}=\Head{z}{m}=\Head{v}{m}$,
then
$x,z\in V$
and hence
$d(u,x)<\eta$
and
$d(u,z)<\eta$.
For
$y\in Y\setminus\FixedAt{k}{v}$
we have
$d(u,y)\ge4\eta$.
Thus by the triangle inequality
\[
 d(x,z)\le d(x,u)+d(u,z)<2\eta<3\eta<d(u,y)-d(u,x)\le d(x,y).
\]
Therefore every point of
$V\cap\NormalPart$
satisfies the inequality in \eqref{cond:prefix-gap} and we have
$u\in\PosOpenSet_m$.

Thus
$\set{\PosOpenSet_m}_{m>k}$
is an open cover of
$\NormalPart$.
Delete the fixed word
$p$.
On the unrestricted box for one sequence starting at position
$k$
apply Corollary~\ref{cor:tree-cover}.
\end{proof}

\subsection{Proof of Theorem~\ref*{thm:old} (spheres and three closed sets)}\label{subsec:proof-old}
In
$\RoySpace,\OldP,\OldZ$
we use one level set of a distance function.
In
$\OldE,\StarZ$
we take the difference of two distances and obtain three closed sets simultaneously from its zero set.
\begin{proof}[Proof of Theorem~\ref{thm:old}]
Let
$d$
be any compatible metric on the space
$Y$
in question.
First take
$Y\in\FixedCenterSpaces$
and prove \eqref{item:oldfixed}.
Fix
$a\in Y$
and
$\varepsilon>0$
and put
$W=\yoopenball{a}{\varepsilon}{d}$.
Define a continuous function
$\TestLevel\colon W\to\R$
by
$\TestLevel(x)=d(a,x)$.
By Proposition~\ref{prop:ordfiber} some fiber
$\inv{\TestLevel}(\set{r})$
contains a copy of
$\OrdB$
closed in
$Y$.
Since
$\inv{\TestLevel}(\set{0})=\set{a}$
and
$\im{\TestLevel}(W)\subseteq[0,\varepsilon)$,
we have
$0<r<\varepsilon$.
Hence
$\inv{\TestLevel}(\set{r})=\IsoSphere{d}{a}{r}$.
By the constructions in Appendix~\ref{sec:classical} each point of these three spaces can be represented by a countable sequence in a set of cardinality at most
$\yoconti$,
so
$\Card(Y)\le\yoconti^{\CountableCard}=\yoconti$.
Since
$\Card(\OrdB)=\FirstUncountableCard^{\CountableCard}=\yoconti$,
the sphere has cardinality
$\yoconti$.

We prove \eqref{item:oldmoving}.
Take
$Y\in\MovingCenterSpaces$
and a nonempty open set
$W\subseteq Y$.
By Lemma~\ref{lem:ordinary-dense} choose a point
$x_0\in W$
consisting entirely of ordinary letters.
At
$x_0$
take a basic neighborhood
$V$
with
$V\subseteq W$.
Choose an integer
$k\ge1$
greater than all positions specified by
$V$
and put
$p=\Head{x_0}{k}$.
Every point extending
$p$
satisfies all the requirements of
$V$,
so
$\PrefixCylinder{p}{Y}\subseteq V\subseteq W$.

Use Lemma~\ref{lem:positive-prefix} to choose
$m,\BoxProduct,\BoxTree$.
Retain only the specifications at positions
$k$
through
$m-1$.
Every node of
$\BoxTree$
of length
$m-k$
extends to a branch.
Condition \eqref{cond:prefix-gap} uses only the first
$m-k$
letters of this branch.
At the root of
$\BoxTree$
denote the set of allowed letters by
$\RootLetters$.
In
$\StarZ$
pair each allowed ordinal with every Cantor component permitted by the box.

Starting at position
$k$
form a new box
$\PairBox$
as follows.
\begin{itemize}
\item From position
$k$
to
$m-1$
use a single sequence and keep the factors of
$\BoxProduct$.
\item From position
$m$
onward use two sequences.
At position
$m$
prescribe disjoint nonempty basic clopen sets for the two Cantor components.
Leave all later Cantor components unrestricted.
In
$\StarZ$
the sequences share the ordinal at each position.
\end{itemize}
Denote the box with position
$k$
deleted by
$\PairBoxTail{k}$.
If
$m=k+1$,
this box uses two sequences from the start.

Take
$a,b\in \RootLetters$
distinct in
$\OldE$
and with distinct ordinal components in
$\StarZ$,
as applicable.
For
$(u,v)\in\TailDomain{k+1}{\PairBoxTail{k}}$
put
\[
 x=\AppendLetter{p}{a}\Concat u,\quad
 y=\AppendLetter{p}{b}\Concat u,\quad
 z=\AppendLetter{p}{a}\Concat v.
\]
All three points lie in
$\PrefixCylinder{p}{Y}$.
Indeed,
if an exception occurs before position
$m$,
its restrictions hold in both sequences.
The point
$y$
differs at position
$k$
from both
$x,z$,
and
$x$
and
$z$
differ at position
$m$.
In Figure~\ref{fig:three-words},
changing in
$x$
only coordinate
$k$
produces
$y$,
while changing coordinates from
$m$
onward produces
$z$.
Since projections and insertion of fixed letters are continuous,
the function
\[
 \SignFunction_{a,b}(u,v)=d(x,y)-d(x,z)
\]
is continuous.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
 \node at (1.7,3.23) {$i<k$};
 \node at (3.38,3.23) {$i=k$};
 \node at (5.79,3.23) {$k<i<m$};
 \node at (9.18,3.23) {$i\ge m$};
 \fill[black!10] (4.22,.79) rectangle (10.88,2.85);
 \fill[black!10] (.86,-.24) rectangle (4.22,1.82);
 \foreach \y/\point/\letter/\tail in {2.335/y/b/u,1.305/x/a/u,.275/z/a/v}{
   \node at (.32,\y) {$\point$};
   \node at (1.7,\y) {$p$};
   \node at (3.38,\y) {$\letter$};
   \node at (5.79,\y) {common};
   \node at (9.18,\y) {tail of $\tail$};}
 \draw (.86,-.24) rectangle (10.88,2.85);
 \draw (.86,.79)--(10.88,.79) (.86,1.82)--(10.88,1.82);
 \foreach \x in {2.54,4.22,7.41}
   \draw (\x,-.24)--(\x,2.85);
 \draw[very thick] (4.22,.79) rectangle (10.88,2.85);
 \draw[very thick] (.86,-.24) rectangle (4.22,1.82);
\end{tikzpicture}
\caption{Coordinates of
$y,x,z$
from top to bottom.
The heavy upper right frame encloses the tail common to
$x,y$,
namely
$u$.
The lower left frame encloses the initial segment common to
$x,z$,
namely
$\AppendLetter{p}{a}$.
The points
$x,z$
agree up to but excluding position
$m$.
If
$m=k+1$,
there are no columns with
$k<i<m$.}\label{fig:three-words}
\end{figure}

We show that for some pair
$a,b$
a subbox of
$\PairBoxTail{k}$
admits a tree satisfying \eqref{cond:large-tree} with
$\SignFunction_{a,b}<0$
along every branch.
For the sake of contradiction,
suppose that no such pair exists.
By \eqref{item:tree-outside} of Lemma~\ref{lem:open-trees},
for each pair
$a,b$
in the box
$\PairBoxTail{k}$
we can require \eqref{cond:full-tree} and the inequality
$\SignFunction_{a,b}\ge0$
on every branch of a tree
$\AvoidTree(a,b)$.

Apply Lemma~\ref{lem:common-limit} to the box
$\PairBox$,
the sets
$\RootLetters_0=\RootLetters_1=\RootLetters$
and the trees
$\AvoidTree(a,b)$.
For
$\OldE,\StarZ$,
in \eqref{item:approx-limit} we can take the same tail after both letters
$a_n,b_n$.
Here a single tail is a pair of sequences
$(u_n,v_n)$.
Thus there exist
$(\xi,\eta)\in\TailDomain{k}{\PairBox}$
and
$(u_n,v_n)\in\BoxBranches{\AvoidTree(a_n,b_n)}{\PairBoxTail{k}}$
with
\begin{align*}
 (\PrependLetter{a_n}{u_n},\PrependLetter{a_n}{v_n})&\longrightarrow(\xi,\eta),\\
 (\PrependLetter{b_n}{u_n},\PrependLetter{b_n}{v_n})&\longrightarrow(\xi,\eta).
\end{align*}
Prepend
$p$
to each sequence and put
\[
 x_n=\AppendLetter{p}{a_n}\Concat u_n,\quad
 y_n=\AppendLetter{p}{b_n}\Concat u_n,\quad
 z_n=\AppendLetter{p}{a_n}\Concat v_n.
\]
By convergence in the first component both
$x_n,y_n$
converge to
$x_\ast=p\Concat\xi$.
By convergence in the second component
$z_n$
converges to
$z_\ast=p\Concat\eta$.
At position
$m$
the limiting Cantor components still belong to disjoint clopen sets,
so
$x_\ast\ne z_\ast$.
Continuity of the metric implies
\[
 0\le\lim_n\SignFunction_{a_n,b_n}(u_n,v_n)
 =d(x_\ast,x_\ast)-d(x_\ast,z_\ast)<0,
\]
a contradiction.

Fix the pair
$a,b$
and the subbox
$\SmallerBox$
for which we obtained a tree with negative values.
In the same
$\SmallerBox$
we construct a tree with positive values.
In
$\BoxTree$
after choosing
$a$
restrict the tree through position
$m-1$
to
$\SmallerBox$.
From position
$m$
onward append every pair of ordinary sequences allowed by
$\SmallerBox$.
This yields a tree satisfying \eqref{cond:large-tree}.

Take a branch
$(u,v)$
of this tree.
The specifications from position
$k$
through
$m-1$
form a node of
$\BoxTree$.
Extend it to a branch
$w\in\BoxBranches{\BoxTree}{\BoxProduct}$
and put
$q=p\Concat w$.
Then
\[
 \Head{x}{m}=\Head{z}{m}=\Head{q}{m},\qquad
 y\notin\FixedAt{k}{q}.
\]
Indeed,
at position
$k$
the letter of
$q$
is
$a$
and that of
$y$
is
$b$.
These letters differ in
$\OldE$
and have distinct ordinals in
$\StarZ$.
Hence \eqref{cond:prefix-gap} implies
$d(x,y)>d(x,z)$,
that is,
$\SignFunction_{a,b}(u,v)>0$.

Apply Proposition~\ref{prop:zero-tree} to
$\SmallerBox$
and
$\SignFunction_{a,b}$.
The zero set contains a copy
$\Plateau$
of
$\OrdB$
such that the projections
$(u,v)\mapsto u$
and
$(u,v)\mapsto v$
both restrict to embeddings on
$\Plateau$.
To each
$(u,v)\in\Plateau$
assign the three points
$x,y,z$
defined earlier,
using the maps
\[
 \Vertex{0}(u,v)=x,\qquad \Vertex{1}(u,v)=y,\qquad\Vertex{2}(u,v)=z.
\]
Each is a projection followed by insertion of a fixed initial word and hence is a topological embedding from
$\Plateau$
into
$W$.
Coordinate
$k$
separates the image of
$\Vertex{1}$
from the other two images.
The disjoint restrictions on the Cantor components at position
$m$
separate the images of
$\Vertex{0}$
and
$\Vertex{2}$.

Choose a homeomorphism
$\FinalHomeo\colon\OrdB\to\Plateau$.
To the three embeddings
$\Vertex{j}\circ\FinalHomeo\colon\OrdB\to Y$
for
$j=0,1,2$
apply Proposition~\ref{lem:closedcopy} to obtain a common embedding
$\ThinMap\colon\OrdB\to\OrdB$.
The maps
\[
 \VertexMap{j}=\Vertex{j}\circ\FinalHomeo\circ \ThinMap\qquad(j=0,1,2)
\]
have images closed in
$Y$,
contained in
$W$
and pairwise disjoint.
For each
$\xi\in\OrdB$
the three points correspond to the same point of
$\Plateau$,
namely
$\FinalHomeo(\ThinMap(\xi))$.
Since
$\SignFunction_{a,b}(\FinalHomeo(\ThinMap(\xi)))=0$,
\[
 d(\VertexMap{0}(\xi),\VertexMap{1}(\xi))
 =d(\VertexMap{0}(\xi),\VertexMap{2}(\xi)).
\]
This proves \eqref{item:oldmoving}.

In \eqref{item:oldfixed} choose two distinct points on the sphere.
In \eqref{item:oldmoving} take the three points corresponding to a single
$\xi$.
In either case some point is equidistant from two distinct points.
Thus
$d$
is neither star rigid nor strongly rigid.
\end{proof}
\section{Open problems and a conjecture}\label{sec:open-problems}

We present four problems and one conjecture arising from Theorem~\ref{thm:main} and Theorem~\ref{thm:old}.

By Theorem~\ref{cit:wiman} for each positive integer
$n$
there exists a metrizable space
$X$
with
$\sind X=0$
and
$\yotdim{X}=n$.
In Theorem~\ref{thm:main} for
$n=1$
we constructed such a space with a compatible strongly rigid metric.
By Proposition~\ref{prop:upper},
however,
any subspace of
$\Ambient$
on which the supremum metric
$\SupMetric$
is star rigid has covering dimension at most one.

\begin{problem}\label{prob:higher-dimension}
For every integer
$n\ge2$,
does there exist in ZFC a strongly rigid metric space
$\MetricSpace{X}{d}$
with
$\yotdim{X}=n$?
\end{problem}

Every strongly rigid metric is star rigid.
Conversely,
starting from a star rigid metric,
can we construct a strongly rigid metric inducing the same topology?
Let
$X$
be a nonempty space with a compatible star rigid metric
$d$.
For any
$a\in X$
the map
$X\to[0,\infty)$,
$x\mapsto d(a,x)$,
is injective,
so
$\Card(X)\le\yoconti$.
For
$\yotdim{X}=0$
the theorem of Martin (Theorem~\ref{cit:martin}) therefore answers this question affirmatively.

\begin{problem}\label{prob:star-to-strong}
Let
$X$
be a metrizable space of positive covering dimension admitting a compatible star rigid metric.
Does
$X$
admit a compatible strongly rigid metric?
\end{problem}

We next impose a stronger condition on the distances.
By Theorem~\ref{cit:algebraic} a metrizable space of covering dimension zero and cardinality at most
$\yoconti$
admits a compatible metric whose distances indexed by unordered pairs are algebraically independent over
$\Q$.
For the supremum metric in the proof of Theorem~\ref{thm:main} every nonempty open set contains four distinct unordered pairs whose distances satisfy a linear relation over
$\Q$
(see Corollary~\ref{cor:dependent-distances}).
In the next conjecture we allow a new choice of both space and metric.

\begin{conjecture}\label{conj:independent-distances}
In ZFC there is a metric space
$\MetricSpace{\ChosenSpace}{d}$
satisfying the conclusions of Theorem~\ref{thm:main} such that the family
\[
 \set{d(u)}_{u\in\PointPairs{\ChosenSpace}}
\]
is algebraically independent over
$\Q$.
\end{conjecture}

Consider the possible sets
$F$
of prescribed centers in Proposition~\ref{prop:one}.
In
$\StarZ$,
when
$F$
was separable,
we found a common upper bound
$\xi$
for the ordinal coordinates.
This allowed us to enclose
$F$
in a separable closed set
$\BoundedStar{\xi}$
and apply Lemma~\ref{lem:radial}.
For
$\OldE$,
in \eqref{item:centres-compact} of Proposition~\ref{prop:one} we treated the case where
$F$
is closed and
$\sigma$-compact.

\begin{problem}\label{prob:separable-centres}
Let
$F$
be any separable subset of
$\OldE$.
Is the map
\[
 \IncidentPairs{\OldE}{F}\to(0,\infty),\qquad u\mapsto d(u)
\]
injective for some compatible metric
$d$
on
$\OldE$?
\end{problem}

Finally we ask for a topological characterization of spaces admitting compatible strongly rigid metrics.
For a nonempty separable metrizable space
$X$
the necessary and sufficient condition is
$\yotdim{X}=0$
(see Theorem~\ref{cit:janos}).
For a metrizable space
$X$
of covering dimension zero the condition is
$\Card(X)\le\yoconti$
(see Theorem~\ref{cit:cardinality}).

Compare the space
$\ChosenSpace$
of Theorem~\ref{thm:main} with Roy's space
$\RoySpace$.
For each
$X\in\set{\ChosenSpace,\RoySpace}$
we have
\[
 \Card(X)=\yoconti,\qquad \sind X=0,\qquad \yotdim{X}=1
\]
(see Theorem~\ref{thm:main},
Theorem~\ref{cit:roy} and Lemma~\ref{lem:roy-size}).
Despite these equalities of cardinality,
small inductive dimension and covering dimension,
$\ChosenSpace$
admits a compatible strongly rigid metric and
$\RoySpace$
does not (see Theorem~\ref{thm:old}).

\begin{problem}\label{prob:topological-characterization}
Find a necessary and sufficient topological condition for a metrizable space
$X$
to admit a compatible strongly rigid metric.
\end{problem}
\appendix
\section{Construction of the five spaces}\label{sec:classical}
We number positions starting at zero.
Write
$s\Concat t$
for the concatenation of
$s$
and
$t$.
When a letter
$b$
is itself a sequence,
write
$\AppendLetter{s}{b}$
to append it as one term.
Write
$\Head{s}{h}$
for the initial segment of
$s$
of length
$h$.

\subsection{The spaces of Roy and Ostaszewski}\label{app:signed}
For an alphabet
$\SignedAlphabet$
denote a letter
$a$
with sign
$\sigma\in\Signs$
by
$\sigma a$.
Write
$\sigma w$
for the result of attaching that sign to each letter of a sequence
$w$.
A \emph{point of the first kind} is an infinite sequence of signed letters.
A \emph{point of the second kind} is a triple
$(t,y,z)$
where
$t$
is a finite signed word,
$y$
a parameter specified below and
$z\in \SignedAlphabet^{\yoomega}$.
For a finite signed word
$t$
collect all points of the first kind starting with
$t$
and all points of the second kind whose first component extends
$t$
in a set
$\Cylinder{t}$.
Extensions include
$t$
itself.
At a point of the first kind the sets
$\Cylinder{t}$
for its initial segments form a neighborhood base.

To each
$y$
associate an injective sequence
$\set{\ColumnLetter{j}(y)}_{j\in\Nzero}$.
For
$r=\ColumnLetter{j}(y)$
specify a letter
$\PartnerLetter(r,y)$.
With
$w=\Head{z}{h}$
define the basic neighborhoods at a point of the second kind by
\begin{equation}\label{eq:shell}
\begin{split}
 \SignedNeighborhood{t}{y}{w}={}&\set{(t,y,u)\mid u\in\SignedAlphabet^{\yoomega},\  \Head{u}{h}=w}\\
 &{}\cup\bigcup_{\substack{j\ge h\\ \sigma\in\Signs}}
 \Cylinder{t\Concat(\sigma \ColumnLetter{j}(y),-\sigma \PartnerLetter(\ColumnLetter{j}(y),y))\Concat(-\sigma w)},
\end{split}
\end{equation}
where
$h$
runs through
$\yoomega$.

For \emph{Roy's space
$\RoySpace$} take
$\SignedAlphabet=(0,\infty)$
and let
$\OldParameter$
consist of all infinite sequences of distinct letters.
For each
$r\in \SignedAlphabet$
put
\[
 \RoyTarget{r}=\set{y\in \OldParameter\mid
     \text{for some }j\in\yoomega\ y_j=r}
\]
and fix a bijection
$\RoyBijection{r}\colon\SignedAlphabet\to\RoyTarget{r}$.
Define
\begin{align*}
 \ColumnLetter{j}(y)&=y_j
     &&(y\in\OldParameter,\ j\in\yoomega),\\
 \PartnerLetter(r,y)&=\InverseMap{\RoyBijection{r}}(y)
     &&(r\in\SignedAlphabet,\ y\in\RoyTarget{r})
\end{align*}
(Roy \cite[1.1--1.3, pp.~118--119]{Roy}).
In finite words we omit the initial
$0$
in position zero of the original notation and replace the original index
$n$
by
$h+1$.

For \emph{Ostaszewski's space
$\OldP$} take
$\SignedAlphabet=\FirstUncountable$,
distinguishing
$+0$
and
$-0$.
The parameter
$y=\alpha$
of a point of the second kind ranges over the ordinals admitting a bijection
$\OrdinalListing{\alpha}\colon\yoomega\to\alpha$,
namely
$\yoomega\le\alpha<\FirstUncountable$.
For each
$\alpha$
put
\[
 \ColumnLetter{j}(\alpha)=\OrdinalListing{\alpha}(j),\qquad \PartnerLetter(r,\alpha)=\alpha
\]
(Ostaszewski \cite[formula~(1), pp.~96--97]{Ostaszewski}).
The enumeration condition \ListingCondition{} requires for each
$\yoomega\le\beta<\FirstUncountable$
that the inequalities
\[
 \InverseMap{\OrdinalListing{\alpha}}(\OrdinalListing{\beta}(i))>i\qquad(i\in\yoomega)
\]
hold for a set of
$\alpha>\beta$
unbounded in
$\FirstUncountable$.
To achieve \ListingCondition{},
enumerate the pairs of
$\yoomega\le\beta<\FirstUncountable$
and
$\xi<\FirstUncountable$
in order type
$\FirstUncountable$.
For each pair in turn choose a previously unused countable ordinal exceeding both
$\beta+\yoomega$
and
$\xi$
and place it in
$\ListingIndices{\beta}$.
This yields pairwise disjoint unbounded sets.
Define the bijections in increasing order of
$\alpha$.
For
$\alpha\in \ListingIndices{\beta}$
put
$\OrdinalListing{\alpha}(2i+1)=\OrdinalListing{\beta}(i)$
and enumerate
$\alpha\setminus\beta$
without repetitions at the even positions.
For all remaining
$\alpha$
take arbitrary bijections.

\subsection{Kulesza's ordinal space}\label{app:ord}
Equip
$\FirstUncountable$
with the order topology.
Denote the set of nonzero countable limit ordinals by
$\oldL$
and the isolated ordinals by
$\OrdS=\FirstUncountable\setminus\oldL$.
Define the following sets indexed by the positive integers
$k$.
\[
 \OrdinalLayer{1}=\yoomega\cup\set{\alpha+1\mid\alpha\in\oldL},\qquad
 \OrdinalLayer{k}=\set{\alpha+k\mid\alpha\in\oldL}\quad(k\ge2)
\]
We have
$\OrdS=\bigcup_{k\ge1}\OrdinalLayer{k}$,
and if
$k\ne \ell$,
then
$\OrdinalLayer{k}\cap\OrdinalLayer{\ell}=\EmptySet$.

We write
$\OldZ$
for the space denoted by
$Z$
in Kulesza \cite[pp.~110--111, \S\S 1--2]{Kulesza}.
It is the subspace of
$\FirstUncountable^{\yoomega}$
consisting of the points of
$\OrdS^{\yoomega}$
and all points of the form
\[
 t\Concat(\alpha,\alpha+k)\Concat w,\qquad
 k\ge1,\quad t\in\OrdS^k,\quad\alpha\in\oldL,\quad w\in \OrdinalLayer{k}^{\yoomega}.
\]

\subsection{Two spaces constructed from Cantor space}\label{app:cantor}
To construct \emph{the space
$\OldE$},
equip
$\CantorSpace$
with the product topology.
Following Kulesza (\cite[\S IV.1, p.~771]{KuleszaTrans},
\cite[Example~1.1, p.~298]{KuleszaMore}),
enumerate the eventually constant sequences in
$\CantorSpace$
as
$\CountablePart=\set{\CountablePoint{j}\mid j\in\yoomega}$
and put
$\IsolatedPart=\CantorSpace\setminus \CountablePart$.
By Theorem~\ref{cit:bernstein} partition
$\CantorSpace$
into countably infinitely many Bernstein sets
$\BernsteinPart{j}{k}$
for
$j,k\in\yoomega$
and put
\[
 \DensePiece{j}{k}=\BernsteinPart{j}{k}\setminus\CountablePart.
\]

In
$\CantorSpace$
isolate each point of
$\IsolatedPart$
and denote the resulting space by
$\ModifiedCantor$.
Then
$\OldE$
is the subspace of
$\ModifiedCantor^{\yoomega}$
consisting of the elements of
$\IsolatedPart^{\yoomega}$
and all points of the form
\[
 \AppendLetter{p}{\CountablePoint{j}}\Concat w,\qquad p\in \IsolatedPart^k,\quad w\in \DensePiece{j}{k}^{\yoomega}
 \qquad(j,k\in\yoomega).
\]

To construct \emph{the space
$\StarZ$},
declare two points of
$\CantorSpace$
equivalent if they agree outside a finite set of coordinates.
Choose pairwise distinct equivalence classes
$\CoordinatePiece{\gamma}$
for
$\gamma<\FirstUncountable$.
Each is countable and dense.
Following Kulesza (\cite[\S 2, pp.~303--304]{KuleszaMore}),
equip
\[
 \StarZ=\set{(\sigma,u)\in\OldZ\times(\CantorSpace)^{\yoomega}\mid
                   u_i\in \CoordinatePiece{\sigma(i)}\ \text{for every $i$}}
\]
with the subspace topology from the product.
The letter at position
$i$
is
$(\sigma(i),u_i)$.

\end{document}